\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Hankel pivots, Pade heights and the reduced denominators of Lambert sums, with an application to the Feigenbaum resolvent}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\title[Hankel pivots and Pad\'e heights]{Hankel pivots, Pad\'e heights and the reduced denominators of Lambert sums, with an application to the Feigenbaum resolvent}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 21, 2026}

\begin{document}

\begin{abstract}
For power series whose coefficients are moments of geometrically contracting nodes and weights, we compare how precisely Pad\'e approximants detect the poles with the height of exact data describing them. Both are read off from the shifted Hankel determinants, which we determine uniformly in the shift.
A detecting polynomial is a monic polynomial close enough to a Pad\'e denominator to locate a pole. On structured nodes, every detecting polynomial $V$ of degree $r$ at shift $n$ has $D(h(V)+\log(r+1))\gg r(n+r)$, where $D$ is its field degree and $h$ the height. Without node relations two approximants still constrain each other, and at an algebraic node the local degree sets the sharp constant.
On the $q$-harmonic grid, an estimate for the reduced denominators of signed Lambert sums shows that the integer linear forms of the ordinary Pad\'e table, at $1$ and at fixed displacements, grow like $a^{(3/\pi^2+o(1))N^2}$.
For $\zeta_q(2)$, Borchardt's identity makes the reduced ordinary row explicit up to one scalar greatest common divisor. For fixed $\epsilon>0$ only $O_{a,\epsilon}(\log(2X))$ rows with $1\le r\le N\le X$ have reduced denominator at most $a^{(1-\epsilon)(N+1)(r+1)}$, so these rows cannot meet the regular-scale criterion for an irrationality measure.
For the Feigenbaum resolvent and its companion, the coefficient $2-1/d$ of $r\log r$ in their Hankel determinants determines the critical order $d$, uniformly near $2$. Exact eigenvalues give height bounds at rational orders.
No new irrationality measure is claimed.
\end{abstract}

\maketitle

\section{Introduction}\label{se:intro}

Let $F(z)=\sum_{k\ge0}u_kz^k$ be a power series whose coefficients are moments,
\begin{equation}\label{eq:intromoments}
u_k=\sum_iw_ix_i^k,\qquad\frac{x_{i+1}}{x_i}\to q,\qquad\frac{w_{i+1}}{w_i}\to b,\qquad0<|q|,|b|<1,
\end{equation}
possibly after a finite confluent head.
Then $F$ is meromorphic in the plane with poles accumulating at infinity, and its Pad\'e approximants of type $[n+r-1/r]$ are governed by the shifted Hankel determinants $\Delta_{n,r}=\det(u_{n+i+k})_{0\le i,k<r}$.
We measure the information an approximant carries analytically, by the precision at which it sees the poles, and arithmetically, by the height of the exact data that describe it.
Both are read off from the pivots $\Delta_{n,r+1}/\Delta_{n,r}$ and $\Delta_{n+1,r}/\Delta_{n,r}$.

\subsection{Main results}\label{su:mainresults}

\emph{Pivots.}
Write $\ell_i=-\log|x_i|$, with head slots counted with multiplicity, and set $\varpi_i=-\log|w_i|$ in the tail and $\varpi_i=0$ in the head.
Theorem~\ref{h:th:det} shows that, uniformly in the shift $n\ge0$,
\[
-\log|\Delta_{n,r}|=\sum_{i=1}^r\bigl[(n+2(r-i))\ell_i+\varpi_i\bigr]+O(r),
\]
and that the size pivot is comparable to $S_{n,r+1}=|w_{r+1}x_{r+1}^n|\prod_{i\le r}|x_i|^2$.
Lemma~\ref{h:th:crit} identifies the only correction, $\sigma r\log r$, that survives at precision $O(n+r)$.
The size pivot is the scale of a perturbation that makes the Hankel block singular (Lemma~\ref{h:le:stab}), of the error at $z\in(0,1]$ for positive data after the factor $z^{n+2r}$, up to $e^{O(r)}$ (Proposition~\ref{h:pr:markov}), and of the precision needed to detect a pole after explicit local factors (Lemma~\ref{h:le:eval} and Proposition~\ref{h:pr:fixed}).

\emph{Heights.}
Theorem~\ref{h:th:height} shows that if a bulk interval contains $\gg r^2$ exact triples $x_ix_k=x_j^2$ or $\gg r$ exact square pairs $x_i^2=x_j$, then every monic polynomial $V$ that detects a pole satisfies
\[
D\bigl(h(V)+\log(r+1)\bigr)\gg r(n+r),
\]
where $D$ is the degree of its coefficient field, and rounding shows that this order is attained.
Without relations a single approximant can be cheap (Propositions~\ref{h:pr:nested} and~\ref{h:pr:edge}), but two distinct approximants of comparable degrees and large comparable shifts constrain each other (Theorem~\ref{h:th:twopair}).
So in a doubling range of orders and shifts at most one pair in a fixed field can admit a large-shift witness with $DH_r(V)<c_0nr$, for each fixed $c_0<L_0/12$, where $L_0=-\log|q|$ and $H_r(V)=h(V)+\log(r+1)$ (Corollary~\ref{h:co:isolation}).
Theorem~\ref{h:th:block} and Proposition~\ref{h:pr:erase} treat exact matrices that agree with the Hankel block up to a perturbation of bounded rank or erasures.

\emph{Detection at an algebraic node.}
Let $x$ be a fixed simple algebraic slot and $T=L_0r(n+r)$.
For monic $V$ within the precision needed to move a zero of the Pad\'e denominator $p_{n,r}$ onto $x$ (test~(T3) of Subsection~\ref{h:su:height}) whose coefficients together with $x$ generate a field of degree $E$ at most a fixed cap, with the degree cap at least $[\mathbb Q(x):\mathbb Q]$, the least value of $Eh(V)$ is $T+o(T)$ when $x$ and the moments are real, and $2T+o(T)$ when $x$ is not real (Corollary~\ref{h:co:algsharp}).
The factor is the local degree at the given embedding, and Example~\ref{h:ex:algnode} shows that it cannot be dropped and that charging only the coefficient field changes the answer.
The constant is attained with coefficients in $\mathbb Q(x)$, and Theorem~\ref{h:th:ratnode} shows that for every algebraic node there are moment data on which rational detectors attain the per-degree constant $\kappa/e$, where $\kappa\in\{1,2\}$ is the local degree and $e=[\mathbb Q(x):\mathbb Q]$.

\emph{The $q$-harmonic table.}
For an integer $a\ge2$ let $F(z)=\sum_kz^k/(a^{k+1}-1)$, so that $F(1)=E=\sum_i1/(a^i-1)$ is the $q$-harmonic series at $q=1/a$.
Theorem~\ref{q:th:fixed} shows that the value $A_{N,r}=u/v$ at $1$ of the approximant of type $[N-1/r]$ with $1\le r\le N$ is
\[
A_{N,r}=S_N+S_r-\sum_{i\le N,\ j\le r}a^{-ij},\qquad S_m=\sum_{i\le m}\frac1{a^i-1},
\]
with error $\sum_{i>N,\,j>r}a^{-ij}\asymp a^{-(N+1)(r+1)}$, and that uniformly for $1\le r\le N$
\[
\log_av=Nr+\frac{3N^2}{\pi^2}+O_a(N\log(2N)),\qquad\log_a(vE-u)=\frac{3N^2}{\pi^2}+O_a(N\log(2N)).
\]
So these values never give integer linear forms tending to zero.
The arithmetic input is Theorem~\ref{l:th:signed}, which determines the reduced denominator of every signed Lambert sum $\sum_{j\le N}b_j/(a^j-1)$ with coefficients of polynomial size up to $O_{a,C}(N\log(2N))$ in the logarithm.
The denominator polynomial has height $Nr\log a+O_a(1)$, with optimal leading term for detection at every fixed node $a^{-j}$ when the coefficient-field degree is bounded (Proposition~\ref{q:pr:detect}).
A moving evaluation gives a uniform displacement estimate and recovers the moving construction of~\cite[Theorem~1]{VanAssche01} and the bound $\mu(E)\le2\pi^2/(\pi^2-2)$ of~\cite[p.~178]{BundschuhVaananen} (Proposition~\ref{q:pr:moving}).
A fixed displacement $t$ does not help: the corrected value $S_t+a^{-t}P(a^{-t})/Q(a^{-t})$ obeys the same two laws, and the power of $a$ in its denominator is exactly $a^{(N-t)(r-t)}$ for $r>t$ (Theorem~\ref{q:th:displaced}).

\emph{The table of $\zeta_q(2)$.}
For the squared moments $m_j=a^j/(a^j-1)^2$, whose sum is $\zeta_q(2)$, a denominator of type $[N-1/r]$ has coefficients proportional to $c_ia^i\operatorname{per}C_{\hat\imath}$, where $c_i$ are the harmonic coefficients and $C_{\hat\imath}$ is obtained by deleting column $i$ of the harmonic Cauchy matrix (Theorem~\ref{q:th:qzeta}).
A matching count gives a common integral clearer, so the reduced denominator $v$ is explicit up to the scalar greatest common divisor $g$ of an explicit integer pair, and the integer form $\mathcal E_{N,r}=v\zeta_q(2)-u$ has $\log_a\mathcal E_{N,r}=\log_av-(N+1)(r+1)+\log_a(r+1)+O_a(1)$.
For $r=o(\sqrt N)$ both $\log_av$ and $\log_a\mathcal E_{N,r}$ are $(6/\pi^2+o(1))N^2$ (Theorem~\ref{q:th:qsize}).
In general we do not determine $g$, and exact computations show that it can contain primes outside the clearing factors.
For each fixed $\epsilon>0$ at most $O_{a,\epsilon}(\log(2X))$ rows with $1\le r\le N\le X$ satisfy $\log_av\le(1-\epsilon)(N+1)(r+1)$ (Theorem~\ref{q:th:qcount} below).
Consequently no selection of these rows with bounded row multiplicity has $\log_av_j=O(t_j)$ and primitive error $v_j\zeta_q(2)-u_j\le a^{-ct_j}$ for a fixed $c>0$ on scales $t_j\to\infty$ with $t_{j+1}/t_j\to1$ (Corollary~\ref{q:co:qregular} below).

\emph{An application: the Feigenbaum resolvent.}
Let $\mathcal R_d(z)=\sum_k(\mathbf T_d^k1)(1)z^k$ be the resolvent of the linearized period-doubling operator at critical order $d$, and $\mathcal C_d=(1-e_dz-1/\mathcal R_d)/z^2$ its companion.
By the companion paper~\cite{Resolvent}, on an open interval $J_0\ni2$ every nonzero eigenvalue of the operator is real, algebraically simple and visible in $\mathcal R_d$.
So both functions have the moment structure~\eqref{eq:intromoments} with $q=b=q_d$ (Propositions~\ref{p:pr:moments} and~\ref{p:pr:dmoments}), and the coefficient $2-1/d$ of $r\log r$ in $-\log|\Delta_{0,r}|$ determines the critical order (Theorem~\ref{p:th:orders}, Corollary~\ref{p:co:dorder} and, uniformly in $d$, Theorem~\ref{p:th:unifdet}).
The slot offsets are $2$ and $1$ on $J_0$, and on $J_2$ the offset of $\mathcal R_d$ is $2-c_d$, where $c_d$ counts exterior spectral multiplicity missing from the poles of $\mathcal R_d$ (Corollary~\ref{p:co:offsets} and Proposition~\ref{p:pr:index}).
At each fixed rational order $d=A/B\in J_0$ the resolvent has the exact nodes $x_{tj+2}=q_d^{tj}$ for all large $j$, where $t=\operatorname{lcm}(2,A)$, and for $r,n/r\to\infty$ each monic algebraic $V$ within $e^{-(L_d-o(1))nr}$ of the denominator satisfies $D(h(V)+\log(r+1))\ge(L_d/(12t)-o(1))nr$ (Theorem~\ref{p:th:rational}).
For the quadratic companion, Proposition~\ref{p:pr:Cstructure} rules out late square pairs and positive-density bulk progression triples, and Theorem~\ref{p:th:C} isolates cheap pairs below $L_0/12$ in a fixed field.
For irrational $d\in J_0$ the resolvent has the simple node $1$ (Proposition~\ref{p:pr:unit}). Along sequences with $r\to\infty$ and $n/r\to\infty$, every detector with $DH_r(V)=o(nr)$ eventually contains the factor $X-1$.

All arithmetic statements concern heights of objects produced from the moments, and say nothing about the arithmetic of the Feigenbaum constants or of the Taylor coefficients.
No new irrationality measure is claimed.

\subsection{Background}\label{su:literature}

\emph{Pad\'e approximation and $q$-series.}
Erd\H{o}s proved that $\sum_n1/(2^n-1)$ is irrational~\cite{Erdos48}.
Borwein found explicit Pad\'e approximants for the $q$-analogues of the logarithm and the exponential~\cite{Borwein88} and used them to prove the irrationality of $\sum_n1/(q^n+r)$ and of the $q$-harmonic series~\cite{Borwein91,Borwein92}.
Bundschuh and V\"a\"an\"anen studied an infinite product and obtained irrationality measures for the $q$-harmonic series and the $q$-logarithm, including $\mu(\zeta_q(1))\le2\pi^2/(\pi^2-2)$~\cite[p.~178]{BundschuhVaananen}.
Van Assche identified the relevant denominators as little $q$-Legendre polynomials and recovered this bound by evaluating at a moving point and correcting by a partial sum~\cite{VanAssche01}.
Zudilin used Heine's transformation group to prove $\mu(\zeta_q(1))\le2.46497868\ldots$~\cite[Theorem~1]{ZudilinActa} and obtained $\mu(\zeta_q(2))\le4.07869374\ldots$~\cite{ZudilinSbornik,ZudilinQzeta}, for $q^{-1}\in\mathbb Z\setminus\{0,\pm1\}$.
Smet and Van Assche improved the latter to $\mu(\zeta_q(2))\le10\pi^2/(5\pi^2-24)=3.8936\ldots$ by Hermite--Pad\'e approximation with little $q$-Jacobi polynomials~\cite{SmetVanAssche}.
Since $\zeta_q(2)=\sum_{n\ge1}\bigl(\sum_{d\mid n}d\bigr)a^{-n}=(1-E_2(1/a))/24$ with Ramanujan's Eisenstein series $E_2$, Nesterenko's theorem~\cite{Nesterenko96} shows that $\zeta_q(2)$ is transcendental, but algebraic independence gives no irrationality measure.
Postelmans and Van Assche treated $\zeta_q(1)$ and $\zeta_q(2)$ simultaneously~\cite{PostelmansVanAssche}.
Coussement and Smet found Pad\'e approximants with little $q$-Jacobi denominators for the Lambert series $\sum_kq_1^k/(1\pm q_2^k)$ and bound a sufficient common denominator by a count of cyclotomic factors~\cite{CoussementSmet}.
Pr\'evost~\cite{Prevost98} and Matala-aho and Pr\'evost~\cite{MatalaahoPrevost} treated reciprocals of recurrence sequences, and Amdeberhan and Zeilberger gave $q$-WZ proofs~\cite{AmdeberhanZeilberger}.
In all these works the analytic size of a remainder is set against a sufficient common denominator.
For the ordinary harmonic table at $1$ and at each fixed displacement, the present paper estimates the actual reduced denominators and proves that the corresponding integer linear forms grow.
For $\zeta_q(2)$ the constructions of Zudilin, of Postelmans and Van Assche and of Smet and Van Assche use other approximants and a sufficient common denominator, while here the reduced ordinary row is determined up to one greatest common divisor.

\emph{Analytic Pad\'e theory.}
The analytic Pad\'e theory of functions with geometrically accumulating poles includes Gonchar's theorem on diagonal convergence~\cite{Gonchar82}, the work of Lubinsky and Saff on partial theta functions~\cite{LubinskySaff} and Lubinsky's treatment of the Rogers--Ramanujan fraction~\cite{Lubinsky03}, with further context on geometric grids in~\cite[Section~1]{PadeGeometric} and on the Rogers--Ramanujan fraction in~\cite[Section~4]{Circle}.

\emph{Hankel determinants and heights.}
Hankel determinants of special sequences enter irrationality proofs through Pad\'e approximation, as in the work of Bugeaud, Han, Wen and Yao~\cite{BHWY}, and Chudnovsky uses heights of Pad\'e-type data systematically~\cite{Chudnovsky}.
Ismail, Jang, Kim and Stanton compute resultants of orthogonal polynomials~\cite{IJKS}, and Prokhorov studies products of best rational approximation errors~\cite{Prokhorov}.
For explicit $q$-Pad\'e approximants Krisman uses the cyclotomic content to improve irrationality exponents of other $q$-series, in a recent preprint that is not used here~\cite{Hexagon01216}.
For the exact geometric grid the Pad\'e denominators are little $q$-Jacobi polynomials~\cite{KoornwinderSwarttouw}, and Joshi and Lasic Latimer give asymptotics on two-sided lattices~\cite{JoshiLatimer}.
For Hankel singular values and meromorphic continuation at fixed pole count see~\cite[Section~3.2]{Beauduin2026}.
For finite rational moment reconstruction and Hankel--resultant identities see~\cite{Martinevski2026P18}.
Here we estimate pivots and exact matrix heights in growing blocks of geometrically contracting moments.
We use heights as in Bombieri and Gubler~\cite{BombieriGubler}, and least common multiples of random $q$-integers and binary recurrences were studied by Sanna~\cite{SannaBinary,SannaQint}.

\emph{Companion papers.}
The determinant law, stability, evaluation and height theorems, block bounds and quadratic Feigenbaum applications first appeared in Sections~8--9 and~11 of the original combined Pad\'e paper~\cite{LitseyCombined2612} and are proved here. The exact test for exceptional pairs of~\cite[Theorem~37]{LitseyCombined2612} is only described here (Remark~\ref{p:re:test}). The geometric theorems on the pole locations are now in~\cite[Theorems~1 and~12]{PadeGeometric}.
New in the present paper are Theorems~\ref{h:th:twopair}, \ref{h:th:ratnode}, \ref{l:th:signed}, \ref{q:th:fixed}, \ref{q:th:displaced}, \ref{q:th:qzeta}, \ref{q:th:qsize}, \ref{q:th:qcount}, \ref{p:th:unifdet} and~\ref{p:th:rational}, Corollaries~\ref{h:co:isolation}, \ref{h:co:algsharp}, \ref{l:co:subsets}, \ref{l:co:random}, \ref{q:co:qregular} and~\ref{p:co:offsets}, and Propositions~\ref{h:pr:algnode}, \ref{h:pr:algupper}, \ref{q:pr:detect}, \ref{q:pr:moving}, \ref{p:pr:index} and~\ref{p:pr:unit}, with the lemmas that prove them.
Proposition~\ref{q:pr:moving} re-derives the construction of Van Assche and the bound of Bundschuh and V\"a\"an\"anen; its uniform displacement estimate is new. The eigenvalue $1$ in Proposition~\ref{p:pr:unit} is the rescaling eigenvalue~\cite[Subsection~2.2]{Resolvent}, and its eigenfunction is the case $j=0$ of~\cite[Proposition~12.14(a)]{Resolvent}; what is new there is that this case needs no rationality, and the height consequence.
Proposition~\ref{h:pr:markov} is the classical Markov error formula with explicit constants.
The fixed-order coefficient and the earlier companion threshold are in~\cite[Theorems~36(c) and~38]{LitseyCombined2612}.
The uniform nearby-order remainder and the threshold $L_0/12$ are obtained here: Theorem~\ref{p:th:C}(c) improves the threshold $L_0/24$ of Theorem~36(c) of the original combined Pad\'e paper to every $c_0<L_0/12$. The remaining results carried over from that version have their proofs in Sections~\ref{se:contracting}--\ref{se:blocks} and~\ref{se:application}.
We quote from~\cite{Resolvent} the spectral census, slit geometry and amplitude laws of the quadratic resolvent as~(R1)--(R3), and its results at nearby orders, which use the fixed points of Gorbovickis and Yampolsky~\cite{GY} and Epstein~\cite{Epstein}, as~(R4)--(R8).
The nearby-order census and exact eigenvalues are taken from~\cite{Resolvent}.
The offset and height theorems apply those results to Hankel determinants and detectors, for the ordinary squared table.

\subsection{What is needed}\label{su:needed}

Four gaps separate the existing methods from the results above.
First, the pivots predict the analytic size of an error but not the arithmetic size of the rational number produced.
The obstruction for the ordinary harmonic table uses the reduced denominators, which we bound by accounting for cyclotomic cancellation at full prime-power multiplicity.
Second, the pointwise bulk height theorem for a single approximant uses exact relations among the nodes.
In the Feigenbaum application those relations come from eigenvalues that are visible in the scalar function at known slots, and a determinant law uniform in the order must allow the head multiplicities to change.
Third, when exact relations are absent, a statement about all approximants must use the interaction between different approximants on the same sequence.
Fourth, for squared moments the partial fractions of the harmonic table do not apply, and the reduced denominator involves a cancellation that neither the analytic size nor a sufficient clearer can see.

\subsection{New ideas}\label{su:newideas}

\begin{enumerate}
\item \emph{Pivots as a common scale.}
The size pivot controls the error for positive data, the instability of the block and pole detection (Proposition~\ref{h:pr:markov} and Lemmas~\ref{h:le:stab} and~\ref{h:le:eval}).
\item \emph{The Lambert rectangle.}
A cross product of neighboring approximants is a single monomial, and the unique corner term of the rectangle makes the reduction modulo the primes of $a$ exact (Lemma~\ref{q:le:neighbor} and Theorem~\ref{q:th:fixed}).
\item \emph{Specialization at full multiplicity.}
For an odd prime $p$ with $\operatorname{ord}_p(a)=d>\sqrt N$ and $e=v_p(a^d-1)$, the congruence $(a^d-1)T(a)\equiv h_d\pmod{p^e}$ charges the loss at $p$ to the numerator of a harmonic sum $h_d$ (Theorem~\ref{l:th:signed}).
\item \emph{Grouped products over nonzero evaluations.}
Height bounds come from the product of the nonzero values of one polynomial at the roots, or squared roots, of another, priced by the product formula (Lemma~\ref{h:le:grouped} and Theorem~\ref{h:th:twopair}).
\item \emph{Contour heads.}
Writing the head of the moment functional as a contour integral makes the determinant law insensitive to collisions of head nodes (Theorem~\ref{p:th:unifdet}).
\item \emph{Exact relations from exact eigenvalues.}
At a rational order the exact eigenvalues of~(R8) sit at known slots of $\mathcal R_d$, which supplies the square relations for the height bound (Theorem~\ref{p:th:rational}).
For $d\in J_0$ the same coordinate change produces the eigenvalue $1$ (Proposition~\ref{p:pr:unit}).
\item \emph{Squared Cauchy matrices.}
Borchardt's identity $\det M^{\circ2}=\det M\operatorname{per}M$ turns the squared-moment system into permanents, and a matching count in residue classes gives a common cyclotomic clearer (Theorem~\ref{q:th:qzeta}).
\item \emph{Interpolation in the shift.}
Two reduced values that approximate $\zeta_q(2)$ well in $\mathbb R$ and in $\mathbb Q_p$, for a prime $p$ dividing $a$, give a nonzero integer that is too divisible.
The work is to show that the rows approximate the $p$-adic value outside a logarithmic set of rows.
At a prime of $a$ the error of a row of the $\zeta_q(2)$ table is a quotient of two partition sums, and a large defect forces the row to solve an implicit equation in $a^{N-r}$ to high precision.
After row scaling, the Taylor determinant is a unit at a prime of exact order. Its nonvanishing bounds how many shifts can do so, and a cross determinant then counts the rows with a large saving (Theorem~\ref{q:th:qcount} below).
\item \emph{The offset as a visibility count.}
The coefficient of $r^2$ in $-\log|\Delta_{0,r}|$ detects exterior spectral multiplicity that is absent from the scalar pole count (Proposition~\ref{p:pr:index}).
\end{enumerate}

\subsection{Organization}\label{su:organization}

Section~\ref{se:prelim} recalls Pad\'e pairs and Hankel determinants, and Section~\ref{se:contracting} gives the comparison with the geometric model.
Section~\ref{se:heights} proves the determinant law, the stability of the block, the Markov transfer and the evaluation estimates.
Section~\ref{se:heightsthm} proves the height bounds for approximate denominators, and Section~\ref{se:blocks} treats Hankel blocks.
Section~\ref{se:lambert} proves the theorem on signed Lambert sums, and Section~\ref{se:qharm} treats the $q$-harmonic table and the table of $\zeta_q(2)$.
Sections~\ref{se:application} and~\ref{se:orders} apply the theory to the Feigenbaum resolvent, at the quadratic order and at nearby orders, with pointwise restrictions at irrational orders in Subsection~\ref{p:su:irrational}.
Section~\ref{se:open} lists open problems.

The letter $n$ is always a shift and $r$ a denominator degree.
In Sections~\ref{se:heightsthm}--\ref{se:blocks} and~\ref{se:application}--\ref{se:orders} the letter $D$ denotes the degree of a number field, and $h$ is the logarithmic projective height of Subsection~\ref{h:su:heightsdef}.
In Section~\ref{se:orders} the letter $d$ is the critical order, and the inverse coordinate $h_d$ always carries its index.
In Sections~\ref{se:lambert} and~\ref{se:qharm} the letter $d$ denotes a cyclotomic index in cyclotomic products and a Taylor degree in Subsection~\ref{q:su:qcount}, and $D(X)$, $D_N$ and $D_r$ are products of cyclotomic values, not field degrees.
The letter $c_0$ is a positive constant fixed in the statement where it occurs, except in Section~\ref{se:qharm}, where $c_0$ is the constant coefficient of the denominator polynomial $Q$.
\section{Preliminaries}\label{se:prelim}

This section fixes the notation and collects the standard facts about Pad\'e approximants and Hankel determinants that the paper uses.
Each fact is classical, and we give short proofs so that the paper is self-contained.

\subsection{Notation}\label{su:notation}

The open disk $\{|z|<s\}$ is $D_s$, and $D(c,s)$ is the open disk of radius $s$ about $c$.
We write $(a;q)_k=\prod_{s=0}^{k-1}(1-aq^s)$ for $0\le k\le\infty$.
For an integer $a\ge2$ and integers $0\le j\le m$ the Gaussian binomial coefficient in base $a$ is
\[
{m\brack j}_a=\frac{G_m}{G_jG_{m-j}},\qquad G_m=\prod_{i=1}^m(a^i-1),\quad G_0=1 .
\]
For a polynomial $V$ we write $\|V\|_1$ for the sum of the moduli of its coefficients.
Logarithms are natural unless a base is indicated, and $\log_a$ is the logarithm to base $a$.
For a rational number $x$ we write $\operatorname{den}x$ for its positive reduced denominator, with $\operatorname{den}0=1$.
The letter $n$ always denotes a shift, with Pad\'e entries of type $[n+r-1/r]$, and $r$ a denominator degree.
The letter $q$ denotes the limit ratio of consecutive nodes, $0<|q|<1$.
In Sections~\ref{se:application} and~\ref{se:orders} the letter $d$ denotes the critical order, except that $d_k$ are the Taylor coefficients of $\mathcal R$.
In Section~\ref{se:lambert} the letter $d$ is a cyclotomic index.
A relation $A\asymp B$ between positive quantities means $c\le A/B\le C$ with constants that depend only on the data and the parameters named.

\subsection{Pad\'e approximants}\label{su:padeprelim}

Let $F(z)=\sum_{k\ge0}u_kz^k$ be a power series, with $u_k=0$ for $k<0$.
For integers $m,r\ge0$ consider pairs of polynomials $(P,Q)$ with
\begin{equation}\label{eq:padepair}
\deg P\le m,\qquad\deg Q\le r,\qquad Q\ne0,\qquad QF-P=O(z^{m+r+1}).
\end{equation}
Such pairs exist, since there are more unknown coefficients than conditions.
For two pairs the polynomial $PQ'-P'Q=Q(Q'F-P')-Q'(QF-P)$ has degree at most $m+r$ and vanishes to order $m+r+1$, so it is zero.
So all pairs give the same rational function, the Pad\'e approximant $[m/r]_F$~\cite{BakerGM}.
Written in lowest terms with denominator equal to one at $0$, it is the \emph{reduced pair} $(\tilde P,\tilde Q)$.
The poles of $[m/r]_F$ are the zeros of $\tilde Q$, with multiplicity.
A pair with $Q(0)=1$ is called \emph{normalized}, and when one exists we say that the entry of type $[m/r]$ \emph{exists}, or that the index has normalized full contact.
The entry has \emph{full degree and exact contact} if a normalized pair has $\deg P=m$, $\deg Q=r$, $\gcd(P,Q)=1$ and $QF-P$ vanishes to order exactly $m+r+1$.

For a given shift $n\ge0$ let $\Lambda$ be the linear functional on polynomials with $\Lambda(X^k)=u_{n+k}$.
For a function $g$ for which the entries make sense put
\[
\Delta_s[g]=\det\bigl(\Lambda(X^{i+k}g)\bigr)_{0\le i,k<s},\qquad\Delta_s=\Delta_s[1],
\]
so that $\Delta_s[X]$ is the Hankel determinant at shift $n+1$.
The coefficient of $z^{n+r+i}$ in $QF$, for $Q=z^rp(1/z)$ with $p=\sum_kp_kt^k$, is $\sum_kp_ku_{n+i+k}=\Lambda(X^ip)$.

\begin{lemma}\label{le:hankel}
Let $r\ge1$ and consider the entries of type $[n+r-1/r]_F$.
\begin{enumerate}
\item[(a)] If $\Delta_r\ne0$, there is a unique monic polynomial $p$ of degree $r$ with $\Lambda(X^ip)=0$ for $0\le i<r$, and
\[
p(t)=\frac{\Delta_r[t-X]}{\Delta_r},\qquad Q(z)=z^rp(1/z)=\frac{\Delta_r[1-zX]}{\Delta_r}.
\]
The normalized pair of type $[n+r-1/r]$ exists and is unique.
Its denominator is $Q$, its numerator is the truncation of $QF$ at degree $n+r-1$, and $QF-P=\sum_{i\ge r}\Lambda(X^ip)z^{n+r+i}$ with $\Lambda(X^rp)=\Delta_{r+1}/\Delta_r$.
\item[(b)] If moreover $\Delta_r[X]\ne0$, then $p(0)=(-1)^r\Delta_r[X]/\Delta_r\ne0$, $\deg Q=r$, and $\gcd(P,Q)=1$.
\item[(c)] If moreover $\Delta_{r+1}\ne0$, the contact has order exactly $n+2r$.
\item[(d)] For the diagonal, $n=1$, the numerator has degree $r$ if $\det(u_{a+b})_{0\le a,b\le r}\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The conditions on $p=\sum_kp_kt^k$, $p_r=1$, form a linear system with matrix $H=(\Lambda(X^{i+k}))_{i,k<r}$.
Let $H_1=(\Lambda(X^{i+k+1}))_{i,k<r}$.
In the monomial basis, $H^{-1}H_1$ is the matrix of the map $\phi\mapsto$ the unique polynomial $\tilde\phi$ of degree less than $r$ with $\Lambda(f\tilde\phi)=\Lambda(fX\phi)$ for $\deg f<r$.
It sends $X^k$ to $X^{k+1}$ for $k<r-1$ and $X^{r-1}$ to $X^r-p$, so it is a companion matrix with characteristic polynomial $p$.
Hence $\Delta_r[t-X]=\det(tH-H_1)=\Delta_rp(t)$, and similarly for $\Delta_r[1-zX]$.
By the remark before the lemma a polynomial $Q$ of degree at most $r$ with $Q(0)=1$ is the denominator of a normalized pair exactly when its reversal $t^rQ(1/t)$ satisfies the conditions, so the normalized pair is unique.
Replacing the last column of $(\Lambda(X^{i+k}))_{i,k\le r}$ by $\sum_kp_k$ times column $k$ gives $\Delta_{r+1}=\Delta_r\Lambda(X^rp)$.
(b) $p(0)=(-1)^r\det(H^{-1}H_1)$, so $\deg Q=r$.
A common factor $\varsigma$ of $P$ and $Q$ has $\varsigma(0)\ne0$, and dividing by it gives a normalized pair with a denominator of degree less than $r$, contrary to uniqueness.
(c) follows from (a).
(d) For $n=1$ the coefficient of $z^r$ in $P$ is $\sum_i([z^i]Q)\,u_{r-i}$.
If it vanished, the coefficient vector of $Q$, reversed, would be a nonzero kernel vector of $(u_{a+b})_{0\le a,b\le r}$, by the conditions in (a).
\end{proof}

The model of the contracting setting is the functional $\Lambda(X^k)=1/(1-cq^k)$.
Its Hankel determinants are Cauchy determinants: for $a_i=q^i$, $b_k=cq^k$ and $j\ge1$,
\begin{equation}\label{eq:cauchy}
\det\Bigl(\frac1{1-cq^{i+k}}\Bigr)_{0\le i,k<j}=\frac{\prod_{0\le i<k<j}(a_k-a_i)(b_k-b_i)}{\prod_{0\le i,k<j}(1-a_ib_k)}
=\frac{c^{j(j-1)/2}\prod_{0\le i<k<j}(q^k-q^i)^2}{\prod_{0\le i,k<j}(1-cq^{i+k})}.
\end{equation}
\section{Contracting geometric tails}\label{se:contracting}

This section collects the analytic input on which everything else rests.
Theorem~\ref{th:pole} locates each pole of the approximant and its displacement, and Theorem~\ref{th:error} gives the error.
Both rest on one comparison of determinants with the exact geometric model (Lemma~\ref{le:comparison}).
We prove the analytic inputs here to make the arithmetic arguments self-contained. These inputs appeared in Section~8 of the original combined Pad\'e paper~\cite{LitseyCombined2612}. For the sharpened pole and error results, see \cite[Theorems~1 and~5]{PadeGeometric}.

\subsection{The setting}\label{su:setting}

Let $F(z)=\sum_{k\ge0}u_kz^k$ with
\begin{equation}\label{eq:moments}
u_k=\sum_\xi P_\xi(k)\xi^k+\sum_{i>\kappa}w_ix_i^k,\qquad
\frac{x_{i+1}}{x_i}\to q,\qquad \frac{w_{i+1}}{w_i}\to b,\qquad 0<|q|,|b|<1.
\end{equation}
The finite head has distinct nonzero nodes $\xi$ and nonzero polynomials $P_\xi$.
Each $\xi$ is listed in the first $\kappa$ slots with multiplicity $m_\xi=1+\deg P_\xi$, and for a simple head slot $j$ we write $w_j$ for the constant $P_{x_j}$.
The tail nodes $x_i$ are simple, distinct and different from the head nodes, and all nodes and weights are nonzero.
We call $i$ a slot and $x_i$ its node.
The head may be empty, and then every statement about it is void.

Absorbing finitely many tail terms into the head changes neither $F$ nor any quantity below.
So we may assume that there are $0<\lambda\le\rho<1$ and $0<\gamma<1$ with
\begin{equation}\label{c:eq:norm}
t_0:=|x_{\kappa+1}|<\xi_0:=\min_\xi|\xi|,\qquad
\lambda\le\Bigl|\frac{x_{i+1}}{x_i}\Bigr|\le\rho,\qquad \Bigl|\frac{w_{i+1}}{w_i}\Bigr|\le\gamma\qquad(i>\kappa).
\end{equation}
Then $\lambda\le|q|\le\rho$ and $|b|\le\gamma$.
Put $\xi_1=\max_\xi|\xi|$ and $\theta=t_0/\xi_0<1$.
For $f$ analytic near a point write $f^{[a]}=f^{(a)}/a!$.

\begin{lemma}\label{c:le:mero}
The function $F$ is meromorphic in $\C$ with poles at the points $1/x_i$, of order $m_\xi$ at $1/\xi$ and simple otherwise.
There are numbers $c_{\xi,a}$, $0\le a<m_\xi$, with $c_{\xi,m_\xi-1}\ne0$, such that
\[
L(f)=\sum_\xi\sum_{a<m_\xi}c_{\xi,a}f^{[a]}(\xi)+\sum_{i>\kappa}w_if(x_i)
\]
satisfies $L(X^k)=u_k$ for $k\ge0$, and $F(z)=L\bigl((1-zX)^{-1}\bigr)$ off the poles.
\end{lemma}

\begin{proof}
Write $P_\xi(k)=\sum_{a<m_\xi}\beta_{\xi,a}\binom ka$ and put $c_{\xi,a}=\beta_{\xi,a}\xi^a$.
Since $(X^k)^{[a]}(\xi)=\binom ka\xi^{k-a}$, we get $L(X^k)=u_k$.
Summing $\sum_k\binom kaw^k=w^a/(1-w)^{a+1}$ gives $F(z)=\sum_\xi\sum_a\beta_{\xi,a}(\xi z)^a(1-\xi z)^{-a-1}+\sum_{i>\kappa}w_i/(1-zx_i)$ near $0$.
The tail sum converges normally on compact sets off its poles, since $|w_i|\le|w_{\kappa+1}|\gamma^{i-\kappa-1}$ and $|zx_i|\le1/2$ for large $i$.
\end{proof}

For integers $n\ge0$ and $r\ge1$ let $R=P/Q=[n+r-1/r]_F$ with $Q(0)=1$. The diagonal is $n=1$.
Put
\[
p(t)=t^rQ(1/t),\qquad \pi_r(t)=\prod_{i=1}^r(t-x_i),\qquad h^0=w_{r+1}x_{r+1}^{\,n}\pi_r(x_{r+1})^2\quad(r>\kappa),
\]
\[
D^{(s)}(z)=\prod_{i=1}^s(1-zx_i),\qquad D(z)=\prod_{i\ge1}(1-zx_i),
\]
products over slots with multiplicity.
The zeros of $p$ are the reciprocals of the poles of $R$ once Proposition~\ref{c:pr:pair} shows that $P/Q$ is reduced, and we call them reciprocal poles.

\subsection{Results}\label{su:contresults}

\begin{theorem}[Individual reciprocal poles]\label{th:pole}
For all sufficiently large $r$, simultaneously for every $n\ge0$, the normalized pair $(P,Q)$ exists uniquely,
is coprime, has $\deg Q=r$, and $QF-P$ vanishes to order exactly $n+2r$.
There is $\eta>0$ such that along every sequence with
\[
r\to\infty,\qquad j\le r\ \text{simple},\qquad d=r-j,\qquad n+d\to\infty,
\]
the polynomial $p$ has eventually exactly one zero $y$, counted with multiplicity,
in $|t-x_j|<\eta|x_j|$. It satisfies $y/x_j\to1$ and
\begin{equation}\label{eq:displacement}
y-x_j=-\frac{h^0}{w_jx_j^n(x_j-x_{r+1})\pi_r'(x_j)^2}\,(1+o(1)).
\end{equation}
\end{theorem}

The displacement of the pole $1/y$ from $1/x_j$ is $-(y-x_j)/x_j^2$ to leading order.
The products and powers in~\eqref{eq:displacement} use the actual nodes, even for arbitrarily large shifts.

\begin{theorem}[Strong error]\label{th:error}
As $r\to\infty$, uniformly in $n\ge0$,
\begin{equation}\label{eq:error}
Q(z)\to D(z),\qquad\frac{F(z)-R(z)}{z^{n+2r}h^0}\to\frac1{D(z)^2}.
\end{equation}
The first limit is locally uniform in the plane.
The second is locally uniform off the poles, with the quotient continued at $0$.
On every pole-free compact $K\subset\{|z|\le M\}$, eventually $R$ has no poles and
$\sup_K|F-R|\le C_K|h^0|M^{n+2r}\to0$.
Near each fixed pole the number of poles of $R$ is eventually its multiplicity.
At every fixed nonzero regular point,
\[
\log|F(z)-R(z)|=(\log|q|)(r^2+nr)+o(r^2+nr).
\]
Moreover, for every $\delta>0$ and every $\varepsilon_r\downarrow0$, on the set
$|zx_r|\le\varepsilon_r$, $\inf_i|1-zx_i|\ge\delta$ one has uniformly $Q/D\to1$ and
$D^2(F-R)/(z^{n+2r}h^0)\to1$.
\end{theorem}

For a fixed row the theorem of de Montessus de Ballore gives convergence and recovery of the poles~\cite{Montessus}.
Theorem~\ref{th:pole} and Theorem~\ref{th:error} concern the opposite regime, $r\to\infty$.
For the exact grid $x_i=q^{i-1}$, $w_i=b^{i-1}$ the polynomials $p$ are little $q$-Jacobi polynomials~\cite{KoornwinderSwarttouw}.
Joshi and Lasic Latimer give scaled limits and outer asymptotics for a two-sided exact lattice~\cite{JoshiLatimer}.
Here the nodes and weights are only asymptotically geometric with complex ratios, the head may be confluent, and the shift may tend to infinity.
The $q$-Bessel limit at the last slots and the resolution law for power deformations are treated in~\cite[Theorems~1 and~6, Section~4]{PadeGeometric}.

\subsection{Truncated determinants and the comparison lemma}\label{c:su:trunc}

All limits are along sequences of the parameters, and convergence along a sequence is proved along subsequences.
Every sequence of shifts has a subsequence that is constant (Case F) or tends to infinity (Case L).
Constants $C,c$ depend only on the setting and on the numbers named.

\begin{lemma}\label{c:le:nodes}
There are $C_0\ge1$ and $c_1\in(0,1)$ with: (a) $|x_k/x_i|\le C_0\rho^{k-i}$ for $i\le k$, and $|x_k/x_i|\ge\lambda^{k-i}$ for $\kappa<i\le k$. (b) $|x_i-x_k|\ge c_1\max(|x_i|,|x_k|)$ whenever $x_i\ne x_k$. (c) $|x_i|\le t_0\rho^{i-\kappa-1}$ and $|w_i|\le|w_{\kappa+1}|\gamma^{i-\kappa-1}$ for $i>\kappa$. (d) $\log|x_i|=i\log|q|+o(i)$ and $\log|w_i|=i\log|b|+o(i)$.
\end{lemma}

\begin{proof}
Multiply the ratios in~\eqref{c:eq:norm}.
The constant $C_0=\rho^{-\kappa}\max(1,\xi_1/\xi_0)$ covers head slots.
For (b), head nodes are finitely many, $|\xi-x_i|\ge(1-\theta)|\xi|$, and $|x_i-x_k|\ge(1-\rho)|x_i|$ for tail slots $i<k$.
\end{proof}

\begin{lemma}\label{c:le:prod}
Let $|a_h^{(\nu)}|\le C'\rho^h$ with $a_h^{(\nu)}\to a_h$ for each $h$, and $H_\nu\to\infty$ in $\mathbb N\cup\{\infty\}$.
Then $\prod_{h=1}^{H_\nu}(1+a_h^{(\nu)})\to\prod_{h\ge1}(1+a_h)$.
\end{lemma}

\begin{proof}
Products over $h>K$ differ from one by at most $\exp(C'\rho^{K+1}/(1-\rho))-1$, uniformly, and the finite products over $h\le K$ converge.
\end{proof}

We use the constant $B=\prod_{h\ge1}(1+\rho^h)/(1-\rho^h)$.
A \emph{slot set} is a finite set $R$ of slots containing the whole group of each head slot in it. Let $s=|R|$.
A \emph{retained list} is $R=\{1,\dots,N\}\setminus D_0$ with $N>\kappa+1$ and $D_0$ empty or a single simple slot $j<N$.
Let $\Lambda^R(f)=L^R(X^nf)$, where $L^R$ keeps only the terms of $L$ at slots in $R$, and
\[
G_R(g)=\bigl(\Lambda^R(X^{i+k}g)\bigr)_{0\le i,k<s},\qquad T_R(g)=\det G_R(g).
\]
Let $v(t)=(1,t,\dots,t^{s-1})^{\mathsf T}$ and let $V_R$ be the matrix with columns $v^{[a]}(\xi)$, $a<m_\xi$, for the head groups in $R$, followed by $v(x_i)$ for the tail slots in $R$.
By the classical confluent Vandermonde formula (the limit of the Vandermonde determinant after triangular column operations by divided differences), $\det V_R=\pm\prod(x_k-x_i)$ over pairs $i<k$ of slots of $R$ with $x_i\ne x_k$.

\begin{lemma}[Truncation]\label{c:le:trunc}
Let $R$ be a slot set and $g$ analytic and nonzero near each node of $R$.
\begin{enumerate}
\item[(a)] $G_R(g)=V_RW_R(g)V_R^{\mathsf T}$, with $W_R(g)$ block diagonal: a block $w_ix_i^ng(x_i)$ for each tail slot and a symmetric block $N_\xi(g)$ for each head group.
\item[(b)] $T_R(g)=T_R(1)\prod_{i\in R}g(x_i)\ne0$, the product with multiplicity.
\item[(c)] $\|N_\xi(g)^{-1}\|_\Sigma\le C(1+n)^M|\xi|^{-n}\max_{e<m_\xi}|(1/g)^{[e]}(\xi)|$ for the sum norm, with $C,M$ depending only on the head.
\item[(d)] If $j\in R$ is simple, then $T_R(1)=T_{R\setminus\{j\}}(1)\,w_jx_j^n\prod_{i\in R\setminus\{j\}}(x_j-x_i)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For polynomials $f,h$ of degree less than $s$, $\Lambda^R(fhg)$ depends only on the values of $f,h$ at the tail nodes and their jets of order less than $m_\xi$ at the head nodes, which are $V_R^{\mathsf T}$ applied to the coefficient vectors.
With $\ell_\xi(f)=\sum_ac_{\xi,a}f^{[a]}(\xi)$ and $u=X^ng$, the head block is $N_\xi(g)_{a,h}=\ell_\xi(u(X-\xi)^{a+h})$.
This proves (a).
Expanding $u=\sum_eu_e(X-\xi)^e$ gives $N_\xi(g)=H_\xi T_u$, where $H_\xi=(\ell_\xi((X-\xi)^{a+e}))_{a,e}$ vanishes below the antidiagonal and has $c_{\xi,m_\xi-1}\ne0$ on it, and $T_u=(u_{e-h})$ is lower triangular Toeplitz with diagonal $\xi^ng(\xi)$.
So $\det N_\xi(g)=\det H_\xi(\xi^ng(\xi))^{m_\xi}$, which with $\det G_R=\det V_R^2\det W_R$ gives (b).
For (c), $N_\xi(g)^{-1}=T_{1/u}H_\xi^{-1}$, and the Leibniz rule with $|(X^{-n})^{[e]}(\xi)|\le(1+n)^e|\xi|^{-n-e}$ bounds the Taylor coefficients of $1/u=X^{-n}/g$.
For (d), the Vandermonde factors of $R$ and $R\setminus\{j\}$ differ by the pairs containing $j$, and the block of $j$ is $w_jx_j^n$.
\end{proof}

Let $c_R(t)=V_R^{-1}v(t)$, the vector of Hermite cardinal polynomials of $R$.
For a tail slot $i\in R$, $c_i(t)=\prod_{k\in R,k\ne i}(t-x_k)/(x_i-x_k)$.
For a head group, $c_{\xi,h}=J_\xi\tau_{\xi,h}$ with $J_\xi(t)=\prod_{k\in R,x_k\ne\xi}(t-x_k)$ and $\tau_{\xi,h}$ the Taylor polynomial of order $m_\xi-1$ of $(t-\xi)^h/J_\xi$ at $\xi$.
For a tail slot $i\in R$ let $a(i)$ be the number of slots of $R$ after $i$. These numbers are distinct.

\begin{lemma}[Cardinal polynomials]\label{c:le:card}
There are $C_2,C_3,C_4,c_0>0$ such that for every retained list and $|t|\le|x_{N+1}|$:
(a) $|c_i(t)|\le C_2\rho^{a(i)(a(i)+1)/2}$ for tail slots. (b) $\|c_{\xi,\cdot}(t)\|_1\le C_3e^{-c_0N^2}$ for head groups. (c) $\|c_R(t)\|_1\le C_4$.
\end{lemma}

\begin{proof}
(a) For a later slot $k$, $|t-x_k|/|x_i-x_k|\le|x_k/x_i|(1+\rho^{N+1-k})/(1-\rho^{k-i})$. The distances $k-i$ are $a(i)$ distinct positive integers, so these factors give at most $B\rho^{a(a+1)/2}$.
Earlier tail slots give at most $B$, and the $\kappa$ head slots at most $((\xi_1+t_0)/(\xi_0-t_0))^\kappa$.
(b) The head factors of $J_\xi(t)$ are at most $2\xi_1$ and the tail factors at most $|x_k|(1+\rho^{N+1-k})$, so $|J_\xi(t)|\le(2\xi_1)^\kappa B\prod_{i\in R,i>\kappa}|x_i|\le C^N\rho^{N^2/2}$ by Lemma~\ref{c:le:nodes}(c), dividing by $|x_j|\ge\lambda^Nt_0$ for a deleted slot.
On the circle $|t'-\xi|=c_*$ with $c_*=\min(1,\frac12\min_{\xi'\ne\xi}|\xi-\xi'|,\frac12(\xi_0-t_0))$ every factor of $J_\xi$ is at least $c_*$, so Cauchy's estimate gives $|\tau_{\xi,h}(t)|\le Cc_*^{-N}$.
Take $c_0=\frac14\log(1/\rho)$.
(c) follows from (a) and (b).
\end{proof}

Write $\Delta_s[g]$ as in Subsection~\ref{su:padeprelim} for the functional $\Lambda(f)=L(X^nf)$, and $\Delta_s^{(n)}$ when the shift matters.
A superscript $0$ means that only the first $s$ slots are used, so $\Delta_s^0=T_{\{1,\dots,s\}}(1)$.
Fix a retained list $R$ and write $u_l^*=x_{N+l}$ for the omitted tail.
Let $\mathcal T_R(g)=T_R(g)$, and let $\mathcal A_R(g)$ be the determinant of size $s$ built from the slots of $R$ together with all slots $N+l$, $l\ge1$.
Its matrix is $G_R(g)+\sum_{l\ge1}w_{N+l}(u_l^*)^ng(u_l^*)v(u_l^*)v(u_l^*)^{\mathsf T}$.
If $g$ vanishes at a deleted slot, or if $D_0=\emptyset$ and $N=s$, then $\mathcal A_R(g)=\Delta_s[g]$.

\begin{lemma}[Comparison]\label{le:comparison}
Fix constants $C,T\ge1$.
Let $g$ be holomorphic and nonzero at the retained nodes, with finite values on the omitted tail.
For a retained tail index $i$ let $a$ be the number of retained slots after it.
Assume that for all $l\ge1$,
\begin{equation}\label{eq:g5}
\left|\frac{g(u_l^*)}{g(x_i)}\right|\le CT^a,\qquad
|g(u_l^*)|\max_{0\le h<m_\xi}\bigl|(1/g)^{[h]}(\xi)\bigr|\le CT^N\ \text{at every surviving head group.}
\end{equation}
Then $\mathcal T_R(g)=\mathcal T_R(1)\prod_{i\in R}g(x_i)\ne0$ and
\[
\bigl|\mathcal A_R(g)/\mathcal T_R(g)-1\bigr|\le C_\ast\rho^n
\]
for all $N\ge N_\ast$, where $C_\ast$ and $N_\ast$ depend only on the setting, $C$ and $T$.

Suppose also that $n$ is fixed and that $\mathcal A$ and $\mathcal T$ are formed along a sequence of data with $N\to\infty$, such that either no slot is deleted or the deleted slot $j$ has $N-j\to\infty$.
Let $g^\circ$ be a sequence of multipliers satisfying~\eqref{eq:g5} with the same $C,T$ in the exact model $x_i^\circ=q^{i-1}$, $w_i^\circ=b^{i-1}$ with $N^\circ=s=|R|$, no head and no deletion, and the same shift.
Assume that for all fixed $a\ge0$ and $l\ge1$
\begin{equation}\label{eq:g6}
\frac{g(x_{N+l})}{g(x_{N-a})}-\frac{g^\circ(q^{s+l-1})}{g^\circ(q^{s-a-1})}\to0.
\end{equation}
Then $\mathcal A/\mathcal T-\mathcal A^\circ/\mathcal T^\circ\to0$, where $\mathcal A^\circ,\mathcal T^\circ$ are the model determinants of size $s$.
The conclusion is uniform in any auxiliary parameter on which $g,g^\circ,N,D_0$ depend, since it holds along every sequence of the data.
\end{lemma}

The model is an instance of the setting with empty head and the same $\rho,\lambda,\gamma$, so every statement below applies to it with the same constants.

\begin{proof}
The first identity is Lemma~\ref{c:le:trunc}(b).
With $W=W_R(g)$ and $v(t)=V_Rc_R(t)$, the matrix of $\mathcal A$ is $V_RW(I+\mathcal X)V_R^{\mathsf T}$ with
\[
\mathcal X=\sum_{l\ge1}\omega_l\,W^{-1}c_R(u_l^*)c_R(u_l^*)^{\mathsf T},\qquad\omega_l=w_{N+l}(u_l^*)^ng(u_l^*),
\]
so $\mathcal A_R(g)/\mathcal T_R(g)=\det(I+\mathcal X)$.

\emph{Step 1.}
For a tail slot $i$ with $a=a(i)$, Lemma~\ref{c:le:nodes}(c), \eqref{eq:g5} and Lemma~\ref{c:le:card}(a) give
\[
\frac{|\omega_l|\,|c_i(u_l^*)|}{|w_ix_i^ng(x_i)|}\le CC_2\gamma^{a+l}\rho^{n(a+l)}T^a\rho^{a(a+1)/2},
\]
and summing over the distinct $a$ and over $l$ gives $O(\rho^n)$.
For a head group, Lemma~\ref{c:le:trunc}(c), \eqref{eq:g5} and Lemma~\ref{c:le:card}(b) give $|\omega_l|\,\|N_\xi(g)^{-1}c_{\xi,\cdot}(u_l^*)\|_1\le C'\gamma^l\rho^{nl}\theta^n(1+n)^MT^Ne^{-c_0N^2}$, which is $O(\rho^n)$ and tends to zero with $N$.
With Lemma~\ref{c:le:card}(c) this gives $\|\mathcal X\|_\Sigma\le C_\ast'\rho^n$ for $N\ge N_\ast$.

\emph{Step 2.}
Hadamard's inequality applied column by column gives $|\det(I+U)|\le\exp\|U\|_\Sigma$ and
\begin{equation}\label{c:eq:detdiff}
|\det(I+U)-\det(I+U')|\le\|U-U'\|_\Sigma\exp\bigl(\|U\|_\Sigma+\|U'\|_\Sigma\bigr).
\end{equation}
With $U'=0$ and Step~1 this proves the first assertion.

\emph{Step 3.}
Let $n$ be fixed.
Order the tail rows and columns of $\mathcal X$ by $a=0,1,\dots$ and those of the model matrix $\mathcal X^\circ$ of size $s$ likewise.
The tail entry of $\mathcal X$ is $\sum_l\tau_N(a,b,l)$ with $\tau_N(a,b,l)=\omega_lc_i(u_l^*)c_k(u_l^*)/(w_ix_i^ng(x_i))$, $a(i)=a$, $a(k)=b$, and Step~1 bounds $|\tau_N|$ and $|\tau_N^\circ|$ by the summable majorant $M(a,b,l)=C\gamma^{a+l}T^a\rho^{a(a+1)/2+b(b+1)/2}$.
For fixed $(a,b,l)$, eventually $i=N-a$ and $k=N-b$, and $\omega_l/(w_ix_i^ng(x_i))$ is a product of $a+l$ consecutive weight and node ratios times $g(x_{N+l})/g(x_{N-a})$, so it differs from its model value by $o(1)$ by~\eqref{eq:g6}.
In $c_i(x_{N+l})$ the factors of the $a$ later slots tend to $(q^{a+l}-q^e)/(1-q^e)$, the model factors.
The factors of earlier slots at distance $h$ deviate from one by at most $C\rho^h$ and tend to the model factors $(1-q^{a+l+h})/(1-q^h)$. A deleted slot is at distance tending to infinity, and Lemma~\ref{c:le:prod} applies with $a_{i-j}=0$ there.
So $\tau_N-\tau_N^\circ\to0$ for fixed indices, and dominated convergence gives convergence of the tail parts in $\|\cdot\|_\Sigma$.
The head entries of $\mathcal X$ tend to zero by Step~1, and the model entries with $a$ or $b$ at least the number of tail slots of $R$ have vanishing total.
Hence $\|\mathcal X-\mathcal X^\circ\|_\Sigma\to0$, and~\eqref{c:eq:detdiff} concludes.
\end{proof}

\subsection{The base factor and the Pad\'e pair}\label{c:su:base}

\begin{lemma}[Base factor]\label{c:le:base}
Put $\Phi(c)=\prod_{h\ge0}(1-cq^h)^{-h-1}$.
There are numbers $0<\varphi_1\le\varphi_2$ with $\varphi_1\le|\Phi(c)|\le\varphi_2$ for $|c|\le|b|$.
For $s>\kappa+1$ and $n\ge0$ one has $\Delta_s^{0,(n)}\ne0$, and
\begin{equation}\label{eq:base}
\frac{\Delta_s^{(n)}}{\Delta_s^{0,(n)}}=\Phi(bq^n)+o(1)\quad(s\to\infty),
\end{equation}
uniformly over $n\ge0$.
In particular there is $s_0$ with $\Delta_s^{(n)}\ne0$ for all $s\ge s_0$ and all $n\ge0$.
\end{lemma}

\begin{proof}
The bounds on $\Phi$ hold since $\sum(h+1)|q|^h<\infty$, and $\Delta_s^0\ne0$ by Lemma~\ref{c:le:trunc}(b).
Apply Lemma~\ref{le:comparison} with $R=\{1,\dots,s\}$ and $g=g^\circ=1$.
In Case L it gives $\Delta_s/\Delta_s^0=1+O(\rho^n)$ and $\Phi(bq^n)\to1$.
In Case F it reduces the claim to the model, where the moments are $1/(1-cq^k)$ with $c=bq^n$.
By~\eqref{eq:cauchy} and $\Delta_s^{\circ,0}=c^{s(s-1)/2}\prod_{i<k}(q^k-q^i)^2$ we get $\Delta_s^\circ/\Delta_s^{\circ,0}=\prod_{i,k<s}(1-cq^{i+k})^{-1}$.
Here $(1-cq^h)^{-1}$ has exponent $h+1$ for $h<s$, so the ratio to $\Phi(c)$ has logarithm at most $\sum_{h\ge s}4(h+1)|b||q|^h$, uniformly in $|c|\le|b|$.
\end{proof}

\begin{proposition}\label{c:pr:pair}
There is $r_0$ such that for $r\ge r_0$ and every $n\ge0$ the following hold.
\begin{enumerate}
\item[(a)] $\Delta_r$, $\Delta_{r+1}$ and $\Delta_r[X]=\Delta_r^{(n+1)}$ are nonzero.
\item[(b)] There is a unique monic polynomial $p$ of degree $r$ with $\Lambda(X^ip)=0$ for $0\le i<r$.
Moreover
\begin{equation}\label{c:eq:pdet}
p(t)=\frac{\Delta_r[t-X]}{\Delta_r},\qquad Q(z)=z^rp(1/z)=\frac{\Delta_r[1-zX]}{\Delta_r},\qquad p(0)=(-1)^r\frac{\Delta_r[X]}{\Delta_r}\ne0.
\end{equation}
\item[(c)] The normalized pair $(P,Q)$ with $\deg P\le n+r-1$, $\deg Q\le r$, $Q(0)=1$ and $QF-P=O(z^{n+2r})$ exists and is unique.
It has $\deg Q=r$, the pair is coprime, and $QF-P$ vanishes to order exactly $n+2r$.
\item[(d)] The coefficient of $z^{n+r+i}$ in $QF$ is $\Lambda(X^ip)$ for $i\ge0$, and $\Lambda(X^rp)=\Delta_{r+1}/\Delta_r$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (a) is Lemma~\ref{c:le:base} with $r_0=s_0$, and (b)--(d) are Lemma~\ref{le:hankel}.
\end{proof}

By Proposition~\ref{c:pr:pair} and Lemma~\ref{c:le:mero}, for $r\ge r_0$ the poles of $R$ are exactly the reciprocals of the zeros of $p$, which is the first assertion of Theorem~\ref{th:pole}.

\subsection{Proofs}\label{su:contproofs}

Each proof chooses a multiplier $g$ and checks~\eqref{eq:g5} and~\eqref{eq:g6}.
Throughout $r\ge r_0$ and $r>\kappa+1$.

\begin{proof}[Proof of Theorem~\ref{th:pole}]
Pass to Case F, where $n+d\to\infty$ means $d\to\infty$, or Case L.
Fix $0<\eta<\min(1/4,c_1/4)$, let $B=\{|t-x_j|<\eta|x_j|\}$ and $\Gamma=\partial B$.
For slots $i\le r$, $i\ne j$, and $t\in\overline B$, $|t-x_i|\ge\frac34c_1\max(|x_i|,|x_j|)$, and $|t-x_{r+l}|\le3|x_j|$ on $\Gamma$.

\emph{The circle.}
For $t\in\Gamma$ take $R=\{1,\dots,r\}$ and $g(X)=t-X$.
Then $|g(u_l^*)/g(x_i)|\le\max(4/c_1,3/\eta)$, and $|g(u_l^*)||(1/g)^{[h]}(\xi)|\le C\xi_0^{-h}$, so~\eqref{eq:g5} holds with $T=1$, uniformly on $\Gamma$.
In Case F, $(t-x_{r+l})/(t-x_{r-a})\to1$ uniformly on $\Gamma$, so~\eqref{eq:g6} holds with $g^\circ=1$, and the model ratio is $\Phi(c)+o(1)$ by the proof of Lemma~\ref{c:le:base}.
Since $p(t)=\mathcal A_R(g)/\Delta_r$ and $\mathcal T_R(g)=\Delta_r^0\pi_r(t)$, Lemma~\ref{c:le:base} gives in both cases
\begin{equation}\label{c:eq:circle}
\frac{p(t)}{\pi_r(t)}=\frac{\mathcal A_R(g)/\mathcal T_R(g)}{\Delta_r/\Delta_r^0}=1+o(1)\quad\text{uniformly on }\Gamma.
\end{equation}

\emph{The value at $x_j$.}
Take $R=\{1,\dots,r+1\}\setminus\{j\}$, which has $r$ elements, and $g(X)=x_j-X$.
The checks are as before, with $T=1$, and~\eqref{eq:g6} holds since $N-j=d+1\to\infty$.
Since $g(x_j)=0$, $\mathcal A_R(g)=\Delta_rp(x_j)$, and Lemma~\ref{c:le:trunc}(b),(d) give $\mathcal T_R(g)=\Delta_{r+1}^0/(w_jx_j^n(x_j-x_{r+1})\pi_r'(x_j))$ and $\Delta_{r+1}^0/\Delta_r^0=h^0$.
Hence
\begin{equation}\label{c:eq:center}
p(x_j)=\frac{\mathcal A_R(g)/\mathcal T_R(g)}{\Delta_r/\Delta_r^0}\cdot\frac{\mathcal T_R(g)}{\Delta_r^0}=\frac{h^0}{w_jx_j^n(x_j-x_{r+1})\pi_r'(x_j)}(1+o(1)).
\end{equation}

\emph{Rouch\'e.}
Put $G(t)=p(t)/\prod_{i\le r,i\ne j}(t-x_i)$, holomorphic near $\overline B$ with the zeros of $p$ in $B$.
By~\eqref{c:eq:circle}, $|G(t)-(t-x_j)|\le\epsilon_r|x_j|$ on $\Gamma$, hence on $\overline B$, with $\epsilon_r\to0$.
Rouch\'e's theorem gives exactly one zero $y$ in $B$, simple, with $|y-x_j|\le\epsilon_r|x_j|$.
Cauchy's estimate gives $|G'-1|\le2\epsilon_r/\eta$ on the disk of radius $\eta|x_j|/2$, so $y-x_j=-G(x_j)(1+o(1))=-p(x_j)(1+o(1))/\pi_r'(x_j)$, and~\eqref{c:eq:center} gives~\eqref{eq:displacement}.
No derivative of a product of $r$ moving factors is estimated.
\end{proof}

\begin{lemma}[The error identity]\label{c:le:err}
For $r\ge r_0$ and $n\ge0$ the function $z\mapsto\Delta_{r+1}[1/g_z]$, with $g_z(X)=1-zX$, is meromorphic with poles only at the points $1/x_i$.
For $z$ off the poles,
\begin{equation}\label{c:eq:err}
Q(z)F(z)-P(z)=z^{n+2r}\,\frac{\Delta_{r+1}[1/g_z]}{\Delta_r}.
\end{equation}
\end{lemma}

\begin{proof}
By Proposition~\ref{c:pr:pair}(d), near $0$,
\[
QF-P=z^{n+2r}\sum_{m\ge0}z^m\Lambda(X^{r+m}p)=z^{n+2r}\Lambda(X^rp/g_z).
\]
In $\Delta_{r+1}[1/g_z]$ subtract $z$ times column $k+1$ from column $k$ for $k=0,\dots,r-1$, which turns the first $r$ columns into those of the untilted Hankel matrix, and then replace the last row by $\sum_ip_i$ times row $i$.
The matrix becomes block triangular with blocks $H$ and $\Lambda(X^rp/g_z)$.
Both sides of~\eqref{c:eq:err} are meromorphic in $\C$ by Lemma~\ref{c:le:mero}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:error}]
Let $\delta>0$, $\varepsilon_r\downarrow0$ with $\varepsilon_r\le1/2$, and $\mathcal S_r=\{z:|zx_r|\le\varepsilon_r,\ |1-zx_i|\ge\delta\ \forall i\}$.

\emph{Step 1.}
For $N\in\{r,r+1\}$, $R=\{1,\dots,N\}$ and $g_z=1-zX$ we have $|g_z(u_l^*)/g_z(x_i)|\le2/\delta$ and $|(1/g_z)^{[h]}(\xi)|\le\delta^{-1}((1+\delta^{-1})/\xi_0)^h$, and the ratios in~\eqref{eq:g6} tend to one uniformly on $\mathcal S_r$.
So $Q(z)=\Delta_r[1-zX]/\Delta_r=D^{(r)}(z)(1+o(1))$ uniformly on $\mathcal S_r$, as in~\eqref{c:eq:circle}, and $Q\ne0$ there.

\emph{Step 2.}
With $N=r+1$ and the multiplier $1/g_z$, $|1/g_z(u_l^*)|\le2$, $|g_z(x_i)|\le2\lambda^{-a}$ for a tail slot with $a$ slots after it, and the head jets of $g_z$ are $O(\lambda^{-N})$ since $|z|\le\varepsilon_r/|x_r|$. So~\eqref{eq:g5} holds with $T=1/\lambda$ and~\eqref{eq:g6} with $g^\circ=1$.
Lemma~\ref{c:le:trunc}(b) gives $\mathcal T=\Delta_{r+1}^0/D^{(r+1)}(z)$, so $\Delta_{r+1}[1/g_z]/\Delta_r=h^0(1+o(1))/D^{(r+1)}(z)$.
By~\eqref{c:eq:err}, $\mathcal G_r=(F-R)/z^{n+2r}=\Delta_{r+1}[1/g_z]/(\Delta_rQ)$, analytic at $0$, equals $h^0(1+o(1))/(D^{(r)}D^{(r+1)})$ on $\mathcal S_r$.
Since $\sum_{i>N}|zx_i|=O(\varepsilon_r)$, $D/D^{(N)}\to1$ on $\mathcal S_r$, which is the last assertion of the theorem, uniformly in $n$.

\emph{Step 3.}
A pole-free compact $K\subset\{|z|\le M\}$ lies in $\mathcal S_r$ for large $r$, with $\varepsilon_r=M|x_r|$ and a suitable $\delta$, and $|D|$ is bounded below on $K$.
This gives the second limit in~\eqref{eq:error}, the absence of poles on $K$ and $\sup_K|F-R|\le C_K|h^0|M^{n+2r}$.
On a pole-free circle $|z|=M'$ we get $Q-D\to0$, and the maximum principle gives the first limit in~\eqref{eq:error}.
Rouch\'e's theorem with $Q\to D$ near a pole of multiplicity $m$, where $D$ has a zero of order $m$, gives the pole count, since $P$ and $Q$ are coprime.

\emph{Step 4. The size of $h^0$.}
By Lemmas~\ref{c:le:nodes} and~\ref{c:le:prod}, $\sum_{i\le r}\log|1-x_{r+1}/x_i|$ is bounded, $\log|w_{r+1}|=O(r)$, $n\log|x_{r+1}|=nr\log|q|+n\,o(r)+O(n)$ and $\sum_{i\le r}\log|x_i|=\frac12r^2\log|q|+o(r^2)$.
So $\log|h^0|=(r^2+nr)\log|q|+o(r^2+nr)$ uniformly in $n$, and $(n+2r)\log^+M=o(r^2+nr)$ gives $|h^0|M^{n+2r}\to0$.
At a regular point $z\ne0$, $F(z)-R(z)=z^{n+2r}h^0(D(z)^{-2}+o(1))$ gives the logarithmic asymptotic.
\end{proof}
\section{Hankel determinants and pivots}\label{se:heights}

This section keeps the setting of Section~\ref{se:contracting}.
A Pad\'e approximant sees the poles of $F$ only through its denominator.
When the poles accumulate, the denominator fixes them with very unequal precision.
By Lemma~\ref{h:le:eval} below, the zero of the denominator $p$ near a bulk node $x_i$ lies at relative distance $e^{-\Theta_i(n,r)}$ from it, up to constant factors, and $\Theta_i(n,r)$ is of order $r(n+r)$.
A monic polynomial of degree $r$ has a zero at the same relative distance when it agrees with $p$ to within a fraction of $|p(x_i)|$, a number of order $e^{-cr(n+r)}$.

All these scales are read off from the Hankel determinants $\Delta_{n,r}$ and their ratios, the pivots.
Theorem~\ref{h:th:det} gives $\log|\Delta_{n,r}|$ up to $O(r)$, uniformly in the shift, and identifies the two pivots.
Lemma~\ref{h:th:crit} isolates the one correction $\sigma r\log r$ that survives at precision $O(n+r)$.
The size pivot is the scale at which the Hankel block becomes unstable (Lemma~\ref{h:le:stab}), the scale of the error of the approximant for positive data after factoring out $z^{n+2r}$ (Proposition~\ref{h:pr:markov}), and, after division by the local factors of Lemma~\ref{h:le:eval}, the precision needed to detect a pole (Proposition~\ref{h:pr:fixed}).
The arithmetic consequences of these facts are drawn in Sections~\ref{se:heightsthm} and~\ref{se:blocks}.

All arithmetic statements in this paper concern heights of polynomials and matrices that approximate $p$ or the Hankel block, or of the rational numbers produced by explicit approximants.
They give no information about the arithmetic of the Taylor coefficients of $F$ or of the nodes.

\subsection{Notation}\label{h:su:notation}

We keep~\eqref{eq:moments} and the normalization~\eqref{c:eq:norm}.
The constants $\lambda,\rho,\gamma,\theta,t_0,\xi_0,\xi_1$ are those of Section~\ref{su:setting}.
We write $\Delta_{n,s}=\Delta_s^{(n)}=\det(u_{n+i+k})_{0\le i,k<s}$.
The monic polynomial of Proposition~\ref{c:pr:pair} is $p=p_{n,r}$.
Put
\[
L_0=\log\frac1{|q|},\qquad L_b=\log\frac1{|b|},\qquad \ell_i=-\log|x_i|,
\]
for every slot $i$, head slots counted with multiplicity, and $\varpi_i=-\log|w_i|$ for tail slots, $\varpi_i=0$ for head slots.
For a tail slot $m$ and $n\ge0$ put
\[
S_{n,m}=|w_mx_m^n|\prod_{i<m}|x_i|^2 .
\]
A relation $A\asymp B$ between positive quantities means $c\le A/B\le C$ with constants that depend only on the setting and on the parameters named, never on $n$ or $r$.
Lemma~\ref{c:le:nodes} gives $\ell_i=L_0i+o(i)$ and $\varpi_i=L_bi+o(i)$.
By~\eqref{c:eq:norm}, $\ell_{i+1}-\ell_i\ge\log(1/\rho)$ and $\varpi_{i+1}-\varpi_i\ge\log(1/\gamma)$ for tail slots $i$.

We use one elementary estimate many times.
For every tail slot $k$,
\begin{equation}\label{h:eq:pairs}
\sum_{i<k}\Bigl|\log\Bigl|1-\frac{x_k}{x_i}\Bigr|\Bigr|\le C_P,\qquad
C_P^{-1}\le\prod_{i\ne k}\frac{\max(|x_i|,|x_k|)}{|x_i-x_k|}\le C_P ,
\end{equation}
the product over all slots $i$ with $x_i\ne x_k$ up to any bound, head slots with multiplicity.
The second statement holds for every slot $k$, with $C_P$ depending on the head.
Indeed $|x_k/x_i|\le\rho^{k-i}$ for tail slots $i<k$, $|x_i/x_k|\le\rho^{i-k}$ for tail slots $i>k$, and the ratio of the smaller to the larger modulus is at most $\theta$ for a head slot and a tail slot.
So every such ratio $w$ satisfies $|w|\le\max(\rho,\theta)<1$, and $|\log|1-w||\le|w|/(1-|w|)$ and $1-|w|\le|1-w|\le1+|w|$ give~\eqref{h:eq:pairs}.
The finitely many pairs of distinct head nodes are covered by Lemma~\ref{c:le:nodes}(b).

\subsection{Determinants}\label{h:su:det}

\begin{lemma}\label{h:le:delta0}
There is $C_H\ne0$, independent of $n$ and $s$, such that for every $s\ge\kappa$ and $n\ge0$,
\[
\Delta^{0,(n)}_s=C_H\prod_{i\le\kappa}x_i^n\prod_{\kappa<i\le s}w_ix_i^n\prod_{\kappa<k\le s}\ \prod_{i<k}(x_k-x_i)^2 .
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{c:le:trunc}(d) with $R=\{1,\dots,j\}$ and the simple slot $j$, for $j=s,s-1,\dots,\kappa+1$.
This reduces the claim to $T_{\{1,\dots,\kappa\}}(1)$.
Write $V_H=V_{\{1,\dots,\kappa\}}$.
By Lemma~\ref{c:le:trunc}(a), $T_{\{1,\dots,\kappa\}}(1)=\det(V_H)^2\prod_\xi\det N_\xi(1)$.
In the proof of Lemma~\ref{c:le:trunc} we found $N_\xi(1)=H_\xi T_u$ with $\det T_u=\xi^{nm_\xi}$, and $H_\xi$ does not depend on $n$.
So $C_H=\det(V_H)^2\prod_\xi\det H_\xi$, with $C_H=1$ for an empty head.
\end{proof}

\begin{theorem}[Hankel determinants]\label{h:th:det}
As $r\to\infty$, uniformly over $n\ge0$,
\begin{equation}\label{h:eq:det}
-\log|\Delta_{n,r}|=\sum_{i=1}^r\bigl[(n+2(r-i))\ell_i+\varpi_i\bigr]+O(r).
\end{equation}
Moreover, uniformly over $n\ge0$,
\begin{equation}\label{h:eq:pivot}
\Bigl|\frac{\Delta_{n,r}}{\Delta_{n,r-1}}\Bigr|\asymp S_{n,r},\qquad
\Bigl|\frac{\Delta_{n+1,r}}{\Delta_{n,r}}\Bigr|\asymp\prod_{i\le r}|x_i| .
\end{equation}
\end{theorem}

\begin{proof}
By Lemma~\ref{c:le:base} there is $s_1$ such that $\varphi_1/2\le|\Delta_{n,s}/\Delta_{n,s}^0|\le2\varphi_2$ for all $s\ge s_1$ and $n\ge0$.
So it suffices to prove the three statements for $\Delta^0$, with $O(1)$ errors in place of $\asymp$.
By Lemma~\ref{h:le:delta0},
\[
-\log|\Delta_{n,r}^0|=-\log|C_H|+n\sum_{i\le r}\ell_i+\sum_{\kappa<i\le r}\varpi_i
+2\sum_{\kappa<k\le r}\sum_{i<k}\Bigl(\ell_i-\log\Bigl|1-\frac{x_k}{x_i}\Bigr|\Bigr).
\]
The logarithms contribute $O(r)$ by~\eqref{h:eq:pairs}.
The double sum of $\ell_i$ equals $2\sum_{i\le r}(r-i)\ell_i-2\sum_{i\le\kappa}(\kappa-i)\ell_i$, and the last term is a constant.
This proves~\eqref{h:eq:det}.
Lemma~\ref{h:le:delta0} also gives $\Delta^0_{n,r}/\Delta^0_{n,r-1}=w_rx_r^n\prod_{i<r}(x_r-x_i)^2$, whose modulus is $S_{n,r}$ times a factor in $[e^{-2C_P},e^{2C_P}]$, and $\Delta^0_{n+1,r}/\Delta^0_{n,r}=\prod_{i\le r}x_i$.
\end{proof}

The next lemma identifies the terms of~\eqref{h:eq:det} that survive at precision $O(n+r)$.
Fix a real number $\tau$ and put $\beta=L_b/L_0$,
\[
P_\tau(n,r)=\sum_{i=1}^r\bigl[(n+2(r-i))(i-\tau)+\beta i\bigr]
=nr\Bigl(\frac{r+1}2-\tau\Bigr)+\frac{r(r^2-1)}3-\tau r(r-1)+\beta\frac{r(r+1)}2,
\]
and
\[
e_i=\ell_i-L_0(i-\tau),\qquad f_i=\varpi_i-L_bi,\qquad E_j=\sum_{i\le j}e_i .
\]

\begin{lemma}[The logarithmic correction]\label{h:th:crit}
Uniformly over $n\ge0$,
\begin{equation}\label{h:eq:crit}
-\log|\Delta_{n,r}|=L_0P_\tau(n,r)+nE_r+2\sum_{j<r}E_j+\sum_{i\le r}f_i+O(r).
\end{equation}
There are real numbers $\tau,\sigma$ with
\begin{equation}\label{h:eq:sigma}
-\log|\Delta_{n,r}|=L_0P_\tau(n,r)+\sigma r\log r+O(n+r)
\end{equation}
uniformly over $n\ge0$ if and only if, for some $\tau$, $E_r=O(1)$ and $\sum_{i\le r}f_i=\sigma r\log r+O(r)$.
The numbers $\tau$ and $\sigma$ are then unique.
\end{lemma}

\begin{proof}
Since $\ell_i=L_0(i-\tau)+e_i$ and $\varpi_i=L_0\beta i+f_i$, the right side of~\eqref{h:eq:det} is $L_0P_\tau(n,r)+\sum_i(n+2(r-i))e_i+\sum_if_i$.
Summation by parts gives $\sum_{i\le r}(r-i)e_i=\sum_{j<r}E_j$, which proves~\eqref{h:eq:crit}.
The closed form of $P_\tau$ follows from $\sum_{i\le r}i^2=r(r+1)(2r+1)/6$.

If $E_r=O(1)$ and the condition on the $f_i$ holds, then $nE_r=O(n)$ and $\sum_{j<r}E_j=O(r)$, so~\eqref{h:eq:crit} gives~\eqref{h:eq:sigma}.
Conversely assume~\eqref{h:eq:sigma}.
Then $|nE_r+X_r|\le C(n+r)$ with $X_r=2\sum_{j<r}E_j+\sum_{i\le r}f_i-\sigma r\log r$, which does not depend on $n$.
Dividing by $n$ and letting $n\to\infty$ at fixed $r$ gives $|E_r|\le C$.
Taking $n=0$ then gives $X_r=O(r)$, hence $\sum_{i\le r}f_i=\sigma r\log r+O(r)$.
Replacing $\tau$ by $\tau'$ adds $L_0(\tau'-\tau)r$ to $E_r$, which is bounded only if $\tau'=\tau$.
Two values of $\sigma$ would give $(\sigma-\sigma')r\log r=O(r)$.
\end{proof}

All the tests in Lemma~\ref{h:th:crit} involve only the cumulative deviations of the logarithms of the nodes and weights from their linear trends.
The following sufficient form covers the examples of Section~\ref{se:application}.

\begin{corollary}[Power laws]\label{h:co:power}
Suppose that for large tail slots
\[
|x_i|=|A|\,|q|^i(1+\eta_i)\quad\text{with}\quad\sum_i|\eta_i|<\infty,\qquad
|w_i|\asymp|b|^ii^{-\nu},
\]
with $A\ne0$ and $\nu$ real.
Then~\eqref{h:eq:sigma} holds with $\tau=\log|A|/L_0$ and $\sigma=\nu$.
\end{corollary}

\begin{proof}
For large $i$, $e_i=-\log(1+\eta_i)$, which is summable, so $E_r=O(1)$.
Also $f_i=\nu\log i+O(1)$, and $\sum_{i\le r}\log i=r\log r+O(r)$ by Stirling's formula.
\end{proof}

For example, a tail $x_{\kappa+j}=Aq^j$ has $\tau=\kappa+\log|A|/L_0$.
The hypotheses of Lemma~\ref{h:th:crit} cannot be weakened to the ratio limits, as three examples show.

\begin{remark}\label{h:pr:sigmacounter}
Take no head and $q=b=1/2$.
\begin{enumerate}
\item[(a)] For $x_i=2^{-i}$ and $w_i=2^{-i}\exp(\sqrt i)$, no pair $(\tau,\sigma)$ satisfies~\eqref{h:eq:sigma}.
In fact $-\log|\Delta_{0,r}|=L_0P_0(0,r)-\frac23r^{3/2}+O(r)$.
\item[(b)] For $x_i=2^{-i}$ and $w_i=2^{-i}i^{-\sigma}$, \eqref{h:eq:sigma} holds with $\tau=0$ and the given real $\sigma$.
\item[(c)] For $x_i=2^{-i}e^{1/i}$ and $w_i=2^{-i}$, no pair $(\tau,\sigma)$ satisfies~\eqref{h:eq:sigma}.
\end{enumerate}
\end{remark}

\begin{proof}
In each case the node and weight ratios tend to $1/2$, the nodes are distinct, and $\beta=1$.
(a) Here $e_i=L_0\tau$, so $E_r=L_0\tau r$ is bounded only for $\tau=0$.
Then $f_i=-\sqrt i$ and $\sum_{i\le r}\sqrt i=\frac23r^{3/2}+O(\sqrt r)$ by comparison with the integral, which is not of the form $\sigma r\log r+O(r)$.
The formula at $n=0$ is~\eqref{h:eq:crit} with $\tau=0$.
(b) follows from Corollary~\ref{h:co:power}.
(c) Here $e_i=L_0\tau-1/i$, so $E_r=L_0\tau r-\sum_{i\le r}1/i$ is unbounded for every $\tau$.
\end{proof}

\subsection{Stability of the Hankel block}\label{h:su:stab}

The pivot $S_{n,m}$ is also the scale at which the Hankel block becomes unstable.
For a matrix $Y$ write $\|Y\|_\Sigma$ for the sum of the moduli of its entries, $\|Y\|_{\rm op}$ for its operator norm and $s_{\min}(Y)$ for its least singular value.
For $a>0$ and a polynomial $f=\sum_jf_jt^j$ put $\|f\|_{(a)}=\sum_j|f_j|a^j$, so that $\|fg\|_{(a)}\le\|f\|_{(a)}\|g\|_{(a)}$ and $\|t-x\|_{(a)}=a+|x|$.

\begin{lemma}[Stability]\label{h:le:stab}
There are $m_*$, $c_{\rm st}>0$ and $C$ such that the following holds for every tail slot $m\ge m_*$, every $n\ge0$, every $z\ne0$ and every complex $m\times m$ matrix $E$ with $\max|E_{ik}|\le c_{\rm st}S_{n,m}$.
Let $H=(u_{n+i+k})_{0\le i,k<m}$, $Z=\operatorname{diag}(z^j)_{0\le j<m}$ and
\[
P_a=\prod_{i<m}\max\Bigl(1,\frac a{|x_i|}\Bigr),\qquad a=\frac1{|z|}.
\]
\begin{enumerate}
\item[(a)] $\det(H+E)\ne0$ and $|\det(H+E)/\det H-1|\le C\max|E_{ik}|/S_{n,m}\le1/2$.
\item[(b)] $\|(Z(H+E)Z)^{-1}\|_\Sigma\le C\,|w_mx_m^n|^{-1}P_a^2$.
\item[(c)] $s_{\min}(H+E)\asymp S_{n,m}$.
\item[(d)] Changing only the entry $u_{n+2m-2}$ by $-\Delta_{n,m}/\Delta_{n,m-1}$, which has modulus $\asymp S_{n,m}$, makes $H$ singular.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $R=\{1,\dots,m\}$, $V=V_R$, $W=W_R(1)$, and let $c_s$ denote the Hermite cardinal polynomials of $R$, as in Subsection~\ref{c:su:trunc}.
The $s$-th row of $V^{-1}$ is the coefficient vector of $c_s$, so the $s$-th row of $\Gamma=V^{-1}Z^{-1}$ has $\ell^1$ norm $\|c_s\|_{(a)}$.

\emph{Step 1. Cardinal polynomials at radius $a$.}
We claim that for $m$ large and all $a>0$,
\begin{equation}\label{h:eq:card}
\|c_s\|_{(a)}\le C_5P_a\rho^{(m-s)(m-s-1)/2}\ \text{for tail slots } s,\qquad
\|c_{\xi,h}\|_{(a)}\le e^{-c_5m^2}P_a\ \text{for head rows}.
\end{equation}
For every $a$ the ratios $\min(a,|x_k|)/\max(a,|x_k|)$ over the tail slots form at most two geometric sequences of ratio at most $\rho$, so $\prod_k(a+|x_k|)/\max(a,|x_k|)\le B_1$ with $B_1=4^\kappa e^{2/(1-\rho)}$.
For a tail slot $s$, $c_s=\prod_{k\ne s}(t-x_k)/(x_s-x_k)$, and~\eqref{h:eq:pairs} gives
\[
\frac{\|c_s\|_{(a)}}{P_a}\le B_1C_P\prod_{k<m,k\ne s}\frac{|x_k|}{\max(|x_s|,|x_k|)}\cdot\frac{\max(a,|x_m|)}{\max(|x_s|,|x_m|)}\cdot\frac{|x_s|}{\max(a,|x_s|)}
\]
for $s<m$, and the same without the last two factors for $s=m$.
Since $|x_m|\le|x_s|$, the last two factors multiply to $\max(a,|x_m|)/\max(a,|x_s|)\le1$.
In the product every factor is at most one, and the factor of a tail slot $s<k<m$ is at most $\rho^{k-s}$.
This gives the first bound with $C_5=B_1C_P$.
For a head group $\xi$ of multiplicity $\mu$ we have $c_{\xi,h}=J_\xi\tau_{\xi,h}$.
Here $\|J_\xi\|_{(a)}\le B_1\prod_{x_k\ne\xi}\max(a,|x_k|)$, and $\tau_{\xi,h}=\sum_{e<\mu}\tau_e(t-\xi)^e$ with $|\tau_e|\le r_\xi^{-\mu}/\min|J_\xi|$ by Cauchy's estimate, the minimum taken over the circle $|t-\xi|=r_\xi$, where $r_\xi\le1$ is the radius used in the proof of Lemma~\ref{c:le:card}.
On that circle every factor of $J_\xi$ is at least $c_6\max(|\xi|,|x_k|)$ for a constant $c_6\in(0,1)$.
So, with $\|(t-\xi)^e\|_{(a)}=(a+|\xi|)^e$ and $e\le\mu-1$,
\[
\frac{\|c_{\xi,h}\|_{(a)}}{P_a}\le C\,c_6^{-m}\prod_{k<m,x_k\ne\xi}\frac{|x_k|}{\max(|\xi|,|x_k|)}\cdot\frac{\max(a,|x_m|)}{|\xi|}\Bigl(\frac{|\xi|}{\max(a,|\xi|)}\Bigr)^\mu(a+|\xi|)^{\mu-1}.
\]
The product of the last three factors is at most $2^\mu\max(1,\xi_1)^\mu$, since $\max(a,|x_m|)\le\max(a,|\xi|)$.
The remaining product is at most $\prod_{\kappa<k<m}|x_k|/|\xi|\le\theta^{m-\kappa-1}\rho^{(m-\kappa-1)(m-\kappa-2)/2}$, which proves the second bound for large $m$.

\emph{Step 2. Factorization.}
By the proof of Lemma~\ref{le:comparison} with $R=\{1,\dots,m\}$ and $g=1$, and with $\omega_l=w_{m+l}x_{m+l}^n$ and $u_l^*=x_{m+l}$,
\[
H+E=V(W+\Xi)V^{\mathsf T},\qquad
\Xi=\sum_{l\ge1}\omega_l\,c_R(u_l^*)c_R(u_l^*)^{\mathsf T}+V^{-1}EV^{-\mathsf T}=:\Xi_1+\Xi_2 .
\]
Hence $(Z(H+E)Z)^{-1}=\Gamma^{\mathsf T}(W+\Xi)^{-1}\Gamma$.

\emph{Step 3. Scaling.}
Let $\Omega$ be diagonal with entries $\delta_s=|w_sx_s^n|$ at tail slots and $\delta_s=|\xi|^n(1+n)^{-M}$ at the slots of a head group $\xi$, with $M$ from Lemma~\ref{c:le:trunc}(c).
Put $\widetilde W=\Omega^{-1/2}W\Omega^{-1/2}$ and $\widetilde\Xi=\Omega^{-1/2}\Xi\Omega^{-1/2}$.
The tail entries of $\widetilde W$ have modulus one and its head blocks are $(1+n)^M|\xi|^{-n}N_\xi(1)$, whose inverses have $\|\cdot\|_\Sigma\le C$ by Lemma~\ref{c:le:trunc}(c).
So every column of $\widetilde W^{-1}$ has absolute sum at most $C_W$, and $\|\widetilde W^{-1}\|_{\rm op}\le C_W$.
We claim
\begin{equation}\label{h:eq:sumbound}
\sum_s\delta_s^{-1/2}\|c_s\|_{(a)}\le C_7P_a|w_mx_m^n|^{-1/2}\quad\text{for all }a>0.
\end{equation}
For tail slots $|w_mx_m^n|/\delta_s\le\gamma^{m-s}\rho^{n(m-s)}\le1$, and~\eqref{h:eq:card} gives a sum $O(P_a|w_mx_m^n|^{-1/2})$.
For head slots $|w_mx_m^n|/\delta_s\le|w_{\kappa+1}|(1+n)^M\theta^n\le C$, and the factor $e^{-c_5m^2}$ makes their contribution smaller.

For $\widetilde\Xi_1$, the entry sum is at most $\sum_l|\omega_l|\bigl(\sum_s\delta_s^{-1/2}|c_s(u_l^*)|\bigr)^2$.
By Lemma~\ref{c:le:card}, $|c_s(u_l^*)|\le C_2\rho^{a(a+1)/2}$ with $a=m-s$ at tail slots, and $|c_s(u_l^*)|\le C_3e^{-c_0m^2}$ at head slots.
Also $|\omega_l|/\delta_s\le\gamma^{m-s+l}$ at tail slots and $|\omega_l|/\delta_s\le C\gamma^{l}$ at head slots.
Hence $\|\widetilde\Xi_1\|_\Sigma\le C\sum_l\gamma^l\le K$.
For $\widetilde\Xi_2$, each entry of $V^{-1}EV^{-\mathsf T}$ at $(s,s')$ is at most $\max|E_{ik}|\,\|c_s\|_{(1)}\|c_{s'}\|_{(1)}$, so~\eqref{h:eq:sumbound} at $a=1$ gives
\[
\|\widetilde\Xi_2\|_\Sigma\le C_7^2\max|E_{ik}|\frac{P_1^2}{|w_mx_m^n|}
=C_7^2\frac{\max|E_{ik}|}{S_{n,m}}\prod_{i<m}\max(1,|x_i|)^2\le C_8\frac{\max|E_{ik}|}{S_{n,m}} .
\]

\emph{Step 4. Determinant and inverse.}
Put $U=\widetilde W^{-1}\widetilde\Xi$ and $U_1=\widetilde W^{-1}\widetilde\Xi_1$.
The column bound gives $\|U\|_\Sigma\le C_W\|\widetilde\Xi\|_\Sigma$, and the same for $U_1$ and $U-U_1$.
Also $\det(I+U)=\det(H+E)/\Delta^0_{n,m}$ and $\det(I+U_1)=\Delta_{n,m}/\Delta^0_{n,m}$, of modulus at least $\varphi_1/2$ for large $m$ by Lemma~\ref{c:le:base}.
Inequality~\eqref{c:eq:detdiff} gives
\[
|\det(I+U)-\det(I+U_1)|\le C_WC_8\frac{\max|E_{ik}|}{S_{n,m}}\exp\bigl(2C_W(K+C_8c_{\rm st})\bigr).
\]
Choosing $c_{\rm st}$ small proves~(a), and $|\det(I+U)|\ge\varphi_1/4$.
Let $\sigma_1\ge\dots\ge\sigma_m$ be the singular values of $I+U$.
By the minimax characterization, $\sigma_k(I+U)\le1+\sigma_k(U)$, so $\prod_{k<m}\sigma_k\le\exp(\sum_k\sigma_k(U))\le\exp\|U\|_\Sigma$, since the sum of the singular values is at most the entry sum.
Hence $\sigma_m\ge(\varphi_1/4)\exp(-C_W(K+C_8c_{\rm st}))$, and $G=(\widetilde W+\widetilde\Xi)^{-1}=(I+U)^{-1}\widetilde W^{-1}$ has $\|G\|_{\rm op}\le C_9$.

\emph{Step 5. The inverse.}
We have $(Z(H+E)Z)^{-1}=\Gamma^{\mathsf T}\Omega^{-1/2}G\,\Omega^{-1/2}\Gamma$.
Let $y_k$ be the $k$-th column of $\Omega^{-1/2}\Gamma$.
The $(k,l)$ entry is $y_k^{\mathsf T}Gy_l$, of modulus at most $C_9\|y_k\|_1\|y_l\|_1$.
Summing over $k,l$ and using $\sum_k\|y_k\|_1=\sum_s\delta_s^{-1/2}\|c_s\|_{(a)}$ and~\eqref{h:eq:sumbound} gives~(b).

\emph{Step 6. Singular values.}
By~(b) at $z=1$, $s_{\min}(H+E)\ge1/\|(H+E)^{-1}\|_\Sigma\ge c\,|w_mx_m^n|P_1^{-2}\ge c'S_{n,m}$.
For the upper bound, $s_{\min}(H+E)\le1/|((H+E)^{-1})_{m-1,m-1}|$, and this entry is the ratio of the determinant of the leading block of size $m-1$ to $\det(H+E)$.
The leading block is $H_{n,m-1}$ plus an error at most $c_{\rm st}S_{n,m}\le c_{\rm st}S_{n,m-1}$, since $S_{n,m}/S_{n,m-1}\le\gamma|x_{m-1}|^2<1$.
By~(a) at sizes $m$ and $m-1$ and Theorem~\ref{h:th:det} the ratio is $\asymp S_{n,m}^{-1}$.
This proves~(c).
The determinant of $H$ is affine in its bottom right entry with slope $\Delta_{n,m-1}$, which gives~(d), and Theorem~\ref{h:th:det} gives the size.
\end{proof}

\subsection{Pivots and the error of the approximant}\label{h:su:markov}

The size pivot is also the scale of the error of the approximant.
For positive data this holds exactly, with explicit constants, on the whole interval $0<z\le1$ and for every order.
The identity below is the classical Markov representation of the error through orthogonality~\cite{Szego}.
We include its short proof because the bounds are used on the $q$-harmonic grid in Section~\ref{se:qharm}.

\begin{proposition}[Markov transfer]\label{h:pr:markov}
Let $w_i>0$ and let $x_i$ be distinct numbers in $(0,c]$, $i\ge1$, with $c<1$ and $\sum_iw_i<\infty$.
Put $F(z)=\sum_iw_i/(1-zx_i)$, fix $n\ge0$ and $r\ge1$, and let $(P,Q)$ be the normalized pair of type $[n+r-1/r]_F$, with monic reversed denominator $p$.
Then $p$ has $r$ simple zeros in $(0,c)$, and for $0<z\le1$
\begin{equation}\label{h:eq:markov}
F(z)-\frac{P(z)}{Q(z)}=\frac{z^{n+2r}}{Q(z)^2}\sum_i\frac{w_ix_i^np(x_i)^2}{1-zx_i},\qquad(1-c)^r\le Q(z)\le1 .
\end{equation}
Consequently
\[
z^{n+2r}\frac{\Delta_{n,r+1}}{\Delta_{n,r}}\le F(z)-\frac{P(z)}{Q(z)}\le(1-c)^{-2r-1}z^{n+2r}\frac{\Delta_{n,r+1}}{\Delta_{n,r}} .
\]
\end{proposition}

\begin{proof}
Let $\Lambda(f)=\sum_iw_ix_i^nf(x_i)$.
It is positive on nonzero polynomials that are nonnegative on $(0,c]$, since its support is infinite.
In particular the Hankel matrices are positive definite, $\Delta_{n,s}>0$, and Lemma~\ref{le:hankel} gives $p$ and the pair.
Let $\xi_1,\dots,\xi_k$ be the points of $(0,c)$ where $p$ changes sign, and suppose $k<r$.
Then $p\prod_j(X-\xi_j)$ has constant sign on $(0,c]$ and is not identically zero there, while orthogonality gives $\Lambda(p\prod_j(X-\xi_j))=0$.
This contradiction shows that $p$ has $r$ simple zeros in $(0,c)$.
Hence $Q(z)=\prod_j(1-z\xi_j)$ lies in $[(1-c)^r,1]$ for $0\le z\le1$.

By Lemma~\ref{le:hankel}(a), $QF-P=\sum_{i\ge r}\Lambda(X^ip)z^{n+r+i}=z^{n+r}\Lambda\bigl(p/(1-zX)\bigr)$, where the series converges absolutely for $|z|\le1$ since $|zx_i|\le c$.
The quotient $(p(1/z)-p(X))/(1-zX)$ is a polynomial in $X$ of degree less than $r$, so orthogonality gives
\[
p(1/z)\,\Lambda\Bigl(\frac p{1-zX}\Bigr)=\Lambda\Bigl(\frac{p^2}{1-zX}\Bigr)+\Lambda\Bigl(p\,\frac{p(1/z)-p}{1-zX}\Bigr)=\Lambda\Bigl(\frac{p^2}{1-zX}\Bigr).
\]
With $Q(z)=z^rp(1/z)$ this gives~\eqref{h:eq:markov}.
The sum lies between $\Lambda(p^2)$ and $\Lambda(p^2)/(1-c)$, and $\Lambda(p^2)=\Lambda(X^rp)=\Delta_{n,r+1}/\Delta_{n,r}$ by orthogonality and Lemma~\ref{le:hankel}(a).
\end{proof}

When the positive data also satisfy the hypotheses of Subsection~\ref{su:setting}, Theorem~\ref{h:th:det} turns Proposition~\ref{h:pr:markov} into $-\log(F(z)-P(z)/Q(z))=-\log S_{n,r+1}-(n+2r)\log z+O(r+1)$, uniformly for $0<z\le1$.
So the pivot predicts the error of the approximant at every positive point to within a factor $e^{O(r)}$.
It does not predict the arithmetic size of the rational number $P(z)/Q(z)$, which is the subject of Section~\ref{se:qharm}.

\subsection{Evaluation at the nodes and the roots of nearby polynomials}\label{h:su:eval}

For a tail slot $i\le r$ put
\[
\Theta_i(n,r)=n(\ell_{r+1}-\ell_i)+2\sum_{j=i+1}^r(\ell_j-\ell_i)+\varpi_{r+1}-\varpi_i .
\]
Then $\Theta_i-\Theta_{i+1}=(n+2(r-i))(\ell_{i+1}-\ell_i)+\varpi_{i+1}-\varpi_i$, as a direct computation shows.
So $\Theta_i$ decreases in $i$ along the tail, by at least $c(n+r-i)$ per step for large $i$.
Let $\eta$ be the constant of Theorem~\ref{th:pole} and $B_i=\{|t-x_i|<\eta|x_i|\}$.

\begin{lemma}\label{h:le:eval}
Fix $0<\delta<1$.
\begin{enumerate}
\item[(a)] Uniformly over $n\ge0$ and tail slots $i\le(1-\delta)r$,
\[
|p(x_i)|\asymp|x_i|\,|\pi_r'(x_i)|\,e^{-\Theta_i(n,r)},\qquad
|\pi_r'(x_i)|\asymp|x_i|^{r-i}\prod_{k<i}|x_k| .
\]
\item[(b)] Uniformly over $n\ge0$ and tail slots $i\le r$,
\begin{align*}
\Theta_i(n,r)&=L_0\bigl[(r-i)n+(r-i)^2\bigr]+o(r(n+r)),\\
-\log|p(x_i)|&=L_0\Bigl[(r-i)n+(r-i)^2+ir-\frac{i^2}2\Bigr]+o(r(n+r)),
\end{align*}
the second for $i\le(1-\delta)r$.
\item[(c)] Fix $0<\alpha<\gamma'<1$ and $0<\vartheta_0<1$, and put $J=[\alpha r,\gamma' r]$.
Let $V$ be a monic polynomial of degree $r$ with $\|V-p\|_1\le\vartheta_0|p(x_i)|$ for every tail slot $i\in J$.
Then for large $r$, uniformly in $n$, $V$ has exactly one zero $\rho_i$ in $B_i$ for every $i\in J$, it is simple, and
\[
\Bigl|\frac{\rho_i}{x_i}-1\Bigr|\asymp e^{-\Theta_i(n,r)},
\]
with constants depending on $\vartheta_0$ as well.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $r-i\ge\delta r\to\infty$, equation~\eqref{c:eq:center} in the proof of Theorem~\ref{th:pole} applies uniformly and gives
\[
p(x_i)=\frac{w_{r+1}x_{r+1}^n\pi_r(x_{r+1})^2}{w_ix_i^n(x_i-x_{r+1})\pi_r'(x_i)}(1+o(1)).
\]
By~\eqref{h:eq:pairs}, $|\pi_r(x_{r+1})|\asymp\prod_{k\le r}|x_k|$, $|x_i-x_{r+1}|\asymp|x_i|$ and $|\pi_r'(x_i)|\asymp\prod_{k\ne i}\max(|x_i|,|x_k|)$.
For $k<i$ the maximum is $|x_k|$ and for $k>i$ it is $|x_i|$, which gives the formula for $\pi_r'$.
Substituting gives $|p(x_i)|\asymp|w_{r+1}/w_i||x_{r+1}/x_i|^n|x_i|^{-1}\prod_{k\le r}|x_k|^2/|\pi_r'(x_i)|$, which is the claim after the formula for $\pi_r'$ is inserted twice.

(b) Use $\ell_j=L_0j+o(j)$ and $\varpi_j=O(j)$ in the definition of $\Theta_i$.
Part~(a) gives $-\log(|x_i||\pi_r'(x_i)|)=\sum_{k<i}\ell_k+(r-i+1)\ell_i+O(1)=L_0(ir-i^2/2)+o(r^2)$.

(c) Let $\Gamma_i=\partial B_i$.
For large $r$ all nodes $x_i$ with $i\in J$ have modulus less than $1/2$, so $|V-p|\le\|V-p\|_1$ on $\overline B_i$.
On $\Gamma_i$ every factor $|t-x_k|$, $k\ne i$, is at least $c_1'\max(|x_i|,|x_k|)$ with $c_1'=\frac34c_1$, as in the proof of Theorem~\ref{th:pole}.
Since $|x_i-x_k|\le2\max(|x_i|,|x_k|)$, this gives $\prod_{k\ne i}|t-x_k|\ge(c_1'/2)^r|\pi_r'(x_i)|$.
By~(a) and~(b), $\|V-p\|_1\le\vartheta_0|p(x_i)|\le e^{-cr(n+r)}|x_i||\pi_r'(x_i)|$ on $J$, since $\Theta_i\ge cr(n+r)$ there.
Put $G(t)=p(t)/\prod_{k\ne i}(t-x_k)$ and $G_V(t)=V(t)/\prod_{k\ne i}(t-x_k)$.
By the maximum principle, $|G_V-G|\le e^{-cr(n+r)}(2/c_1')^r|x_i|$ on $\overline B_i$.
In the proof of Theorem~\ref{th:pole} we found $|G(t)-(t-x_i)|\le\epsilon_r|x_i|$ on $\overline B_i$ with $\epsilon_r\to0$, uniformly in $i\in J$ and $n$.
So $|G_V(t)-(t-x_i)|\le\epsilon'_r|x_i|$ there, with $\epsilon'_r\to0$.
Rouch\'e's theorem gives one simple zero $\rho_i$ of $G_V$ in $B_i$.
Cauchy's estimate gives $|G_V'-1|\le2\epsilon'_r/\eta$ on the disk of radius $\eta|x_i|/2$, which contains $\rho_i$, so $\rho_i-x_i=-G_V(x_i)(1+o(1))$.
Finally $G_V(x_i)=V(x_i)/\pi_r'(x_i)$ and $(1-\vartheta_0)|p(x_i)|\le|V(x_i)|\le(1+\vartheta_0)|p(x_i)|$, so~(a) gives the claim.
\end{proof}

We next give a quantitative estimate at a fixed simple pole of $F$.
For a fixed simple slot $j$ with node $x$ put $A_x=\max(1,|x|)$ and
\[
\Psi_r(x)=-\log\Bigl|\frac{\Delta_{n,r+1}}{\Delta_{n,r}}\Bigr|+(n+r)\log|x|+r\log A_x .
\]

\begin{proposition}[Fixed simple poles]\label{h:pr:fixed}
Let $j$ be a fixed simple slot with node $x$.
Uniformly over $n\ge0$, as $r\to\infty$:
\begin{enumerate}
\item[(a)] $|p(x)|/A_x^r\asymp_xe^{-\Psi_r(x)}$ and $\Psi_r(x)=L_0r(n+r)+o(r(n+r))$.
\item[(b)] The least $\epsilon$ such that some change of the moments $u_n,\dots,u_{n+2r-1}$, each by at most $\epsilon$, makes $\det(xH_n-H_{n+1})$ vanish, with $H_n=(u_{n+i+k})_{i,k<r}$, is $\asymp_xS_{n,r+1}$.
It is attained up to a constant by changing $u_{n+2r-1}$ alone, which leaves $\Delta_{n,r}$ unchanged.
\item[(c)] The least $\|V-p\|_1$ over monic $V$ of degree $r$ with $V(x)=0$ is $|p(x)|/A_x^{r-1}\asymp_xe^{-\Psi_r(x)}$.
\item[(d)] If $|x|>1$, the unique zero $y$ of $p$ in $|t-x|<\eta|x|$ satisfies $|y-x|\asymp_xe^{-\Psi_r(x)}$.
The same holds for the unique zero in that disk of every monic $V$ of degree $r$ with $\|V-p\|_1\le ce^{-\Psi_r(x)}$, for a small constant $c$ depending on $x$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $j$ is fixed, equation~\eqref{c:eq:center} applies.
Here $h^0=\Delta^0_{n,r+1}/\Delta^0_{n,r}$, and Lemma~\ref{c:le:base} gives $|h^0|\asymp|\Delta_{n,r+1}/\Delta_{n,r}|$.
By~\eqref{h:eq:pairs}, $|\pi_r'(x)|\asymp_x|x|^{r-1}$, since all slots after $j$ have smaller modulus and only finitely many come before it, and $|x-x_{r+1}|\to|x|$.
So $|p(x)|\asymp_x|\Delta_{n,r+1}/\Delta_{n,r}|\,|x|^{-n-r}$.
The asymptotic formula follows from Theorem~\ref{h:th:det}, since $-\log S_{n,r+1}=\varpi_{r+1}+n\ell_{r+1}+2\sum_{i\le r}\ell_i=L_0r(n+r)+o(r(n+r))$.

(b) The matrix $xH_n-H_{n+1}$ is the Hankel matrix at shift $n$ of the sequence $\tilde u_k=xu_k-u_{k+1}$.
By Lemma~\ref{c:le:mero}, $\tilde u_k=L(X^k(x-X))$.
So $\tilde u$ satisfies~\eqref{eq:moments} with the slot $j$ removed, the weights $w_i(x-x_i)$ at the other simple slots and the head polynomials changed but of the same degrees, since the top coefficient at $\xi$ is multiplied by $x-\xi\ne0$.
The ratio limits are unchanged.
For large $r$ the slot $r+1$ of $F$ is the slot $r$ of $\tilde u$, and the pivot of $\tilde u$ at size $r$ is $\tilde S_{n,r}=S_{n,r+1}|x-x_{r+1}|/|x|^2\asymp_xS_{n,r+1}$.
Changing every $u_k$ by at most $\epsilon$ changes every $\tilde u_k$ by at most $(1+|x|)\epsilon$.
If $(1+|x|)\epsilon\le c_{\rm st}\tilde S_{n,r}$, Lemma~\ref{h:le:stab}(a) for $\tilde u$ keeps the determinant nonzero.
The entry $u_{n+2r-1}$ occurs only in $\tilde u_{n+2r-2}$, with coefficient $-1$, and this is the bottom right entry.
Lemma~\ref{h:le:stab}(d) for $\tilde u$ gives the upper bound.
The entry $u_{n+2r-1}$ does not occur in $H_n$.

(c) For monic $V$ with $V(x)=0$, $|p(x)|=|(p-V)(x)|\le\|p-V\|_1A_x^{r-1}$, since $p-V$ has degree less than $r$.
Equality holds for $V=p-p(x)t^k/x^k$ with $k=r-1$ if $|x|\ge1$ and $k=0$ otherwise.
Part~(a) gives the size.

(d) Theorem~\ref{th:pole} gives the zero $y$, and the proof of Theorem~\ref{th:pole} gives $y-x=-p(x)(1+o(1))/\pi_r'(x)$.
With $|\pi_r'(x)|\asymp_x|x|^{r-1}$ and $A_x=|x|$ this is $\asymp_x|x|e^{-\Psi_r(x)}$.
For $V$, $|(V-p)(x)|\le ce^{-\Psi_r(x)}A_x^{r-1}\le\frac12|p(x)|$ for small $c$, by~(a).
On the circle $|t-x|=\eta|x|$ we have $|V-p|\le ce^{-\Psi_r(x)}(2|x|)^{r-1}$, while $\prod_{k\ne j}|t-x_k|\ge(c_1'/2)^r|\pi_r'(x)|$ as in the proof of Lemma~\ref{h:le:eval}(c).
Since $e^{-\Psi_r(x)}$ decays faster than every exponential in $r$, the argument of Lemma~\ref{h:le:eval}(c) applies and gives $|y_V-x|\asymp|V(x)|/|\pi_r'(x)|\asymp_xe^{-\Psi_r(x)}$.
\end{proof}

\begin{corollary}\label{h:co:transfer}
In the setting of Lemma~\ref{h:le:eval}(c), the hypothesis of Lemma~\ref{h:le:eval}(c) follows, with $\|V-p\|_1\le e^{-cr(n+r)}|p(x_i)|$ on $J$, from either of the following: $\|V-p\|_1\le\vartheta_0|p(x_l)|$ at one tail slot $l\le(\alpha-\epsilon)r$, for fixed $\epsilon>0$, or $\|V-p\|_1\le\vartheta_0|p(x)|/\max(1,|x|)^r$ at one fixed simple slot with node $x$.
\end{corollary}

\begin{proof}
By Lemma~\ref{h:le:eval}(b), for $i\in J$ and $l\le(\alpha-\epsilon)r$,
\[
\log\frac{|p(x_i)|}{|p(x_l)|}=L_0(i-l)\Bigl[n+r-\frac{i+l}2\Bigr]+o(r(n+r))\ge L_0\epsilon(1-\gamma')r(n+r)-o(r(n+r)).
\]
Let $j$ be a fixed simple slot with node $x$.
Proposition~\ref{h:pr:fixed}(a) gives
\[
-\log\frac{|p(x)|}{\max(1,|x|)^r}=L_0r(n+r)+o(r(n+r)).
\]
For $i\ge\alpha r$, on the other hand, $-\log|p(x_i)|\le L_0[r(n+r)-\alpha rn-\alpha(1-\alpha/2)r^2]+o(r(n+r))$.
In either case $\|V-p\|_1\le e^{-cr(n+r)}|p(x_i)|$ for every $i\in J$ and large $r$, uniformly in $n$.
\end{proof}

\section{Heights of approximate denominators}\label{se:heightsthm}

We now turn to arithmetic.
A polynomial with algebraic coefficients is an exact finite object, and its height measures the size of the data that describe it.
For rational coefficients, scaled to coprime integers, the height is the logarithm of the largest coefficient.
Rounding the coefficients of $p$ gives a polynomial of height $O(r(n+r))$ that detects a pole.
The question is whether exact structure in the poles allows a much smaller height.
Theorem~\ref{h:th:height} shows that it does not when the nodes satisfy exact multiplicative relations on a positive proportion of the slots, as an exact geometric subsequence does.
Then $D(h(V)+\log(r+1))$ is at least of order $r(n+r)$ for every detecting polynomial $V$ whose coefficients generate a field of degree $D$.
Propositions~\ref{h:pr:nested} and~\ref{h:pr:edge} show that without such relations, or with a test at the last slot only, much smaller heights occur.
Without relations two different approximants still constrain each other (Theorem~\ref{h:th:twopair}).
At a single algebraic node the cost of detection is governed by the node's own height (Proposition~\ref{h:pr:algnode}).

\subsection{Heights}\label{h:su:heightsdef}

Let $K\subset\C$ be a number field with the given embedding, and $D=[K:\mathbb Q]$.
From now on $D$ always denotes such a degree, and the product $D(z)$ of Section~\ref{se:contracting} does not occur.
For each place $v$ of $K$ let $|\cdot|_v$ extend the usual or a $p$-adic absolute value of $\mathbb Q$, and let $D_v$ be the local degree.
The given embedding is a place $v_0$ with $D_{v_0}\in\{1,2\}$ and $|\cdot|_{v_0}=|\cdot|$.
The product formula says $\sum_vD_v\log|\alpha|_v=0$ for $\alpha\in K^\times$.
The height of a nonzero vector $a=(a_0,\dots,a_N)\in K^{N+1}$ is
\[
h(a)=\frac1D\sum_vD_v\log\max_k|a_k|_v .
\]
It does not depend on $K$ or on scaling.
The height of a polynomial is the height of its coefficient vector, and for a monic polynomial this vector contains the entry one.
We use four standard facts.
\begin{enumerate}
\item[(H1)] If $\alpha\in K^\times$ is a coefficient of a polynomial $V$ whose coefficient vector contains an entry one, then $-\log|\alpha|\le Dh(V)$.
Indeed $D_{v_0}\log|\alpha|=-\sum_{v\ne v_0}D_v\log|\alpha|_v\ge-\sum_vD_v\log\max_k|V_k|_v$.
\item[(H2)] For a monic $V$ of degree $r$ with roots $\rho_1,\dots,\rho_r$ in a finite extension $L$, and a place $w$ of $L$, put $M_w(V)=\prod_a\max(1,|\rho_a|_w)$.
If $w$ is not archimedean, $M_w(V)=\max_k|V_k|_w$ by Gauss's lemma, since $\max(1,|\rho|_w)$ is the Gauss norm of $X-\rho$.
If $w$ is archimedean, $M_w(V)\le\|V\|_{1,w}\le(r+1)\max_k|V_k|_w$, since Jensen's formula gives $\log M_w(V)=\int_0^1\log|V(e^{2\pi i\phi})|_w\,d\phi$.
\item[(H3)] $|V(t)|_w\le(r+1)^{[w\mid\infty]}\max_k|V_k|_w\max(1,|t|_w)^r$.
\item[(H4)] If $Z\in L$ is fixed by every automorphism of $L/K$, with $L/K$ normal, then $Z\in K$, and $|Z|_v=|Z|_w$ for every place $w$ of $L$ above a place $v$ of $K$, with the normalization $|\cdot|_w$ extending $|\cdot|_v$.
\end{enumerate}

We also use the height of an algebraic number, $h(\alpha)=h(1,\alpha)$.
The facts (H1)--(H4) combine into the following two estimates.
The first prices detection at a single algebraic node.
The second is the product over nonzero evaluations that all the height bounds below use.

\begin{proposition}[Detection at an algebraic node]\label{h:pr:algnode}
Let $x$ be algebraic, let $V$ be a monic polynomial of degree $r$ with algebraic coefficients, and let $K=\mathbb Q(x,\text{coefficients of }V)\subset\C$ and $E=[K:\mathbb Q]$.
Let $m$ be the local degree of the given embedding of $K$, so that $m=1$ if $K\subset\R$ and $m=2$ otherwise.
If $V(x)\ne0$, then
\begin{equation}\label{h:eq:algnode}
E\,h(V)\ge-m\log|V(x)|-E\bigl(r\,h(x)+\log(r+1)\bigr).
\end{equation}
Now let $x$ be a fixed simple slot of $F$.
Let $n\ge0$ and $r\ge1$ be such that $\Delta_{n,r}\ne0$, so that $p=p_{n,r}$ is defined by Lemma~\ref{le:hankel}(a), and such that $p(x)\ne0$.
If $V$ satisfies~(T3) of Subsection~\ref{h:su:height}, then $V(x)\ne0$ and
\begin{equation}\label{h:eq:algnodeT3}
E\,h(V)\ge m\bigl(-\log|p(x)|-\log(1+\vartheta_0)\bigr)-E\bigl(r\,h(x)+\log(r+1)\bigr).
\end{equation}
For all large $r$, uniformly in $n\ge0$, the polynomial $p$ exists, $p(x)\ne0$ and $-\log|p(x)|=L_0r(n+r)+o(r(n+r))$, by Theorem~\ref{th:pole} and Proposition~\ref{h:pr:fixed}(a).
\end{proposition}

\begin{proof}
Let $\beta=V(x)\in K^\times$.
At each place $v$ of $K$, (H3) gives $\log\max(1,|\beta|_v)\le[v\mid\infty]\log(r+1)+\log\max_k|V_k|_v+r\log\max(1,|x|_v)$, where $\max_k|V_k|_v\ge1$ by monicity.
Summing with the weights $D_v/E$ gives $h(\beta)\le h(V)+rh(x)+\log(r+1)$.
By the product formula, $-D_{v_0}\log|\beta|=\sum_{v\ne v_0}D_v\log|\beta|_v\le\sum_vD_v\log\max(1,|\beta|_v)=Eh(\beta)$, and $D_{v_0}=m$.
This proves~\eqref{h:eq:algnode}.
For the second statement, (T3) gives $|V(x)-p(x)|\le\|V-p\|_1\max(1,|x|)^r\le\vartheta_0|p(x)|$.
Since $p(x)\ne0$ and $\vartheta_0<1$, this gives $0<|V(x)|\le(1+\vartheta_0)|p(x)|$, and~\eqref{h:eq:algnode} gives~\eqref{h:eq:algnodeT3}.
\end{proof}

The hypothesis $p(x)\ne0$ cannot be dropped at a fixed size.
Take the nodes $x_j=2^{-j}$, $j\ge1$, with the weights $w_1=1$, $w_2=-5/12$ and $w_j=2^{-j}$ for $j\ge3$, and $x=1/2$.
Then $u_0=5/6$ and $u_1=5/12$, so for $r=1$ and $n=0$ the polynomial $p=X-1/2$ exists and vanishes at $x$.
The radius in~(T3) is zero, $V=p$ passes the test, and $V(x)=0$.
The local degree $m$ in~\eqref{h:eq:algnode} is sharp, and Subsection~\ref{h:su:algnode} determines the leading constants.

\begin{lemma}[Grouped products]\label{h:le:grouped}
Let $A$ and $U$ be monic polynomials of degrees $r$ and $k$ whose coefficients lie in a number field $K\subset\C$ of degree $E$, and let $e\in\{1,2\}$.
Let $\rho_1,\dots,\rho_r$ be the roots of $A$, with multiplicity, and let $S$ be a set of labels $a$ with $U(\rho_a^e)\ne0$.
Then
\begin{multline*}
\sum_{a\in S}-\log|U(\rho_a^e)|\le E\bigl[r\,(h(U)+\log(k+1))+ek\,(h(A)+\log(r+1))\bigr]\\
+r\log\|U\|_1+ek\log\prod_a\max(1,|\rho_a|).
\end{multline*}
\end{lemma}

\begin{proof}
Let $Z$ be the product of all nonzero values $U(\rho_a^e)$ over the labels $a$.
A normal closure $L$ of the splitting field of $A$ over $K$ permutes the labels, and the set of labels with $U(\rho_a^e)=0$ is stable.
So $Z$ is fixed by $\operatorname{Gal}(L/K)$ and $Z\in K^\times$ by~(H4).
At a place $w$ of $L$, (H3) bounds each factor by $(k+1)^{[w\mid\infty]}C_w(U)\max(1,|\rho_a|_w)^{ek}$, where $C_w$ is the largest coefficient modulus, and each such bound is at least one.
Their product over all labels is at most $((k+1)^{[w\mid\infty]}C_w(U))^rM_w(A)^{ek}\le((k+1)^{[w\mid\infty]}C_w(U))^r((r+1)^{[w\mid\infty]}C_w(A))^{ek}$ by~(H2).
At the given place we keep the actual values of the factors with $a\in S$ and bound the others by $\|U\|_1\max(1,|\rho_a|)^{ek}$.
The product formula for $Z$, with local degrees summing to $E$, gives the claim.
\end{proof}

For $U=A$, $e=2$ and bounded $\|A\|_1$ the right side is $3rE(h(A)+\log(r+1))+O(r)$, and for $e=1$ it is $E[rH_k(U)+kH_r(A)]+O(r+k)$ with $H_r(V)=h(V)+\log(r+1)$.

\subsection{The height of an approximate denominator}\label{h:su:height}

Fix $0<\alpha<\gamma'<1$ and $J=[\alpha r,\gamma'r]$.
We say that the nodes are \emph{structured on $J$} if there is $c_0>0$ such that for all large $r$ one of the following holds.
\begin{enumerate}
\item[(S1)] There are at least $c_0r^2$ triples $i<j<k$ of tail slots in $J$ with $x_ix_k=x_j^2$.
\item[(S2)] There are at least $c_0r$ pairs $i<j$ of tail slots in $J$ with $x_i^2=x_j$.
\end{enumerate}
An exact geometric subsequence on a residue class of slots gives~(S1) on every bulk interval.
The scale and the ratio of the subsequence may be transcendental, and no relation among the weights is required.
A monic polynomial $V$ of degree $r$ \emph{detects a pole} if, for a fixed $0<\vartheta_0<1$, one of the following holds.
\begin{enumerate}
\item[(T1)] $\|V-p\|_1\le\vartheta_0|p(x_i)|$ for every tail slot $i\in J$.
\item[(T2)] $\|V-p\|_1\le\vartheta_0|p(x_l)|$ at one tail slot $l\le(\alpha-\epsilon)r$, for a fixed $\epsilon>0$.
\item[(T3)] $\|V-p\|_1\le\vartheta_0|p(x)|/\max(1,|x|)^r$ at one fixed simple slot with node $x$.
\end{enumerate}
By Proposition~\ref{h:pr:fixed}(c), the radius in~(T3) is $\vartheta_0A_x$ times the least coefficient change that moves a zero of $p$ onto $x$.

\begin{theorem}[Structured height bound]\label{h:th:height}
Suppose the nodes are structured on $J$.
There are $c,C>0$ such that for all large $r$ and all $n\ge0$ the following holds. The constants $c$, $C$ and the threshold for $r$ depend only on the setting of Subsection~\ref{su:setting}, on $\alpha$, $\gamma'$, $\vartheta_0$ and $\epsilon$, and on the structure constant $c_0$.
Every monic $V$ of degree $r$ with algebraic coefficients that detects a pole satisfies
\begin{equation}\label{h:eq:height}
D\bigl(h(V)+\log(r+1)\bigr)\ge c\,r(n+r),
\end{equation}
where $D$ is the degree of the field generated by its coefficients.
Some $V$ with coefficients in $\mathbb Q(i)$, and in $\mathbb Q$ if the moments are real, detects a pole and has $h(V)\le Cr(n+r)$.
\end{theorem}

So the infimum of $D(h(V)+\log(r+1))$ over the detecting polynomials is $\asymp r(n+r)$.
A smaller tolerance keeps the lower bound.
No matching upper bound is claimed for arbitrarily small tolerances.

\begin{proof}
\emph{Roots.}
By Lemma~\ref{h:le:eval}(c) and Corollary~\ref{h:co:transfer}, for large $r$ every $i\in J$ carries one simple zero $\rho_i=x_i(1+u_i)$ of $V$ in $B_i$, with $|u_i|\asymp e^{-\Theta_i}$.
On $J$ we have $\Theta_i\ge c_1r(n+r)$ and $\Theta_i-\Theta_{i+1}\ge c_1(n+r)$.
So $|u_i|\le e^{-c_1r(n+r)}$, and $|u_i|/|u_j|\to0$ uniformly for $i<j$ in $J$.
Also $\|p\|_1=O(1)$, since $Q\to\prod_i(1-zx_i)$ uniformly on $|z|\le2$ by Theorem~\ref{th:error} and Cauchy's estimate bounds the coefficients of $Q$ by a constant times $2^{-k}$.
So $\|V\|_1\le\|p\|_1+1\le C_1$, hence $M_{v_0}(V)\le C_1$ by~(H2) and $\prod_a(1+|\rho_a|)\le2^rC_1$.
For $v_0$ we use the place of the splitting field given by an embedding into $\C$ that extends the given one, so that the roots are the complex numbers $\rho_a$.

\emph{Triples.}
Let $i<j<k$ be a triple of~(S1) and $t=\rho_j^2/\rho_i$.
Then $t=x_k(1+u_j)^2/(1+u_i)=x_k(1+2u_j+O(|u_i|+|u_j|^2))$, so $|t/x_k-1|\asymp|u_j|$.
Since $|u_j|/|u_k|\to0$, the point $t$ lies in $B_k$ and differs from $\rho_k$, the only zero of $V$ in $B_k$.
Hence $V(t)\ne0$, and $|V(t)|\le|t-\rho_k|\prod_{a\ne k}(|t|+|\rho_a|)\le2^rC_1\cdot2|x_k||u_k|\le e^{-c_2r(n+r)}$.
For root labels $a,b$ put $H_{ab}=\sum_{\ell=0}^rV_\ell\rho_b^{2\ell}\rho_a^{r-\ell}$, where $V_\ell$ are the coefficients, so $H_{ab}=\rho_a^rV(\rho_b^2/\rho_a)$ when $\rho_a\ne0$.
Let $Z$ be the product of all nonzero $H_{ab}$ over ordered pairs of labels.
The pairs $(a,b)=(i,j)$ coming from triples are distinct, since $j$ and $i$ determine $x_k$, and the corresponding $H_{ij}$ are nonzero with $|H_{ij}|\le|\rho_i|^re^{-c_2r(n+r)}\le e^{-c_2r(n+r)}$.
Let $L$ be a normal closure of the splitting field over $K$.
Its automorphisms over $K$ permute the root labels, so $Z\in K^\times$ by~(H4).
At a place $w$ of $L$, with $C_w=\max_\ell|V_\ell|_w\ge1$, every $|H_{ab}|_w$ is at most $(r+1)^{[w\mid\infty]}C_w\max(1,|\rho_b|_w)^{2r}\max(1,|\rho_a|_w)^r$.
The product over at most $r^2$ pairs is at most $((r+1)^{[w\mid\infty]}C_w)^{r^2}M_w(V)^{3r^2}\le((r+1)^{[w\mid\infty]}C_w)^{4r^2}$ by~(H2).
At $v_0$ each of the at least $c_0r^2$ selected factors gains $e^{-c_2r(n+r)}$ over this bound, since the bound for each factor is at least one.
The product formula for $Z$ therefore gives
\[
D_{v_0}c_0c_2r^3(n+r)\le4r^2\sum_vD_v\bigl(\log C_v+[v\mid\infty]\log(r+1)\bigr)=4r^2D\bigl(h(V)+\log(r+1)\bigr).
\]

\emph{Square pairs.}
Let $i<j$ be a pair of~(S2).
Then $\rho_i^2=x_j(1+2u_i+O(|u_i|^2))$, and as above $\rho_i^2\in B_j$, $\rho_i^2\ne\rho_j$, $V(\rho_i^2)\ne0$ and $|V(\rho_i^2)|\le e^{-c_2r(n+r)}$.
Let $Z$ be the product of the nonzero values $V(\rho_a^2)$ over all root labels $a$.
Again $Z\in K^\times$.
By~(H3) and~(H2) its local bounds are $((r+1)^{[w\mid\infty]}C_w)^rM_w(V)^{2r}\le((r+1)^{[w\mid\infty]}C_w)^{3r}$.
Distinct pairs have distinct first slots, so at least $c_0r$ factors gain $e^{-c_2r(n+r)}$ at $v_0$.
The product formula gives $c_0c_2r^2(n+r)\le3rD(h(V)+\log(r+1))$.

\emph{Upper bound.}
Under~(T1) the least tolerance is $\min_{i\in J}\vartheta_0|p(x_i)|$, and under~(T2) and~(T3) the tolerance is fixed.
By Lemma~\ref{h:le:eval}(b) and Proposition~\ref{h:pr:fixed}(a), its logarithm is $-O(r(n+r))$.
Write $\epsilon_*$ for this tolerance and choose $N=\lfloor2r/\epsilon_*\rfloor+1$, so that $2r/N<\epsilon_*$.
Round the real and imaginary parts of the lower coefficients of $p$ to the nearest multiples of $1/N$.
The resulting $V$ detects the pole.
Its coefficient vector times $N$ consists of Gaussian integers of modulus at most $N(\|p\|_1+2)$, so $h(V)\le\log N+O(1)=O(r(n+r))$.
For real moments $p$ is real and the rounding stays in $\mathbb Q$.
\end{proof}

The proof uses the exact relations only on the participating slots.
So the conclusion survives the erasure of any set of tests that leaves $\gg r^2$ triples or $\gg r$ square pairs with~(T1) on their slots.
For a single test at a moving slot $l\le(1-\delta)r$ it suffices that the nodes be structured on some interval $[\alpha r,\gamma'r]$ with $1-\delta<\alpha$, by Corollary~\ref{h:co:transfer}.
The next subsection shows that the hypotheses cannot simply be dropped.
For bounded $n/r$ no structure is needed at all, by the following estimate.

\begin{proposition}[Constant coefficient]\label{h:pr:floor}
Uniformly over $n\ge0$, $-\log|p(0)|=\sum_{i\le r}\ell_i+O(1)=L_0r^2/2+o(r^2)$.
If $\|V-p\|_1\le\vartheta_0|p(x_l)|$ at one tail slot $l\le(1-\delta)r$, for a fixed $\delta>0$, or $V$ satisfies~(T3), then $V(0)\ne0$ and
\[
Dh(V)\ge-\log|V(0)|=\frac{L_0r^2}2+o(r^2).
\]
\end{proposition}

\begin{proof}
By Proposition~\ref{c:pr:pair}, $|p(0)|=|\Delta_{n+1,r}/\Delta_{n,r}|$, and~\eqref{h:eq:pivot} gives the first statement.
Lemma~\ref{h:le:eval}(b) gives $-\log|p(x_l)|-L_0r^2/2=L_0[(r-l)n+(r-l)^2/2]+o(r(n+r))\ge c\,r(n+r)$ for $l\le(1-\delta)r$.
Similarly $\Psi_r(x)-L_0r^2/2\ge cr(n+r)$.
So $|V(0)-p(0)|\le\|V-p\|_1\le e^{-cr(n+r)}|p(0)|$, and~(H1) applies to the coefficient $V(0)$.
\end{proof}
\subsection{Unstructured data and the last slots}\label{h:su:counter}

Theorem~\ref{h:th:height} uses exact relations among the nodes.
We show that the ratio limits alone, even with algebraic limits and exponentially small relative deviations of the nodes, do not force~\eqref{h:eq:height}.
The examples have positive nodes and weights and no head.
For such data the Hankel determinants are sums of positive terms.
For an $r$-element set $I$ of slots write $\pi_I(t)=\prod_{i\in I}(t-x_i)$, $\mathcal V(I)=\prod_{i<k,\ i,k\in I}(x_k-x_i)$ and $\omega_I(n)=\mathcal V(I)^2\prod_{i\in I}w_ix_i^n$.

\begin{lemma}\label{h:le:heine}
Let $w_i>0$ and let $x_i>0$ be distinct with $\sum_iw_i\max(1,x_i)^k<\infty$ for all $k$.
For every polynomial $g$ and $r\ge1$, $\Delta_r[g]=\sum_I\omega_I(n)\prod_{i\in I}g(x_i)$, the sum over the $r$-element sets of slots, with absolute convergence.
In particular $\Delta_{n,r}>0$ and $p=\sum_I\omega_I(n)\pi_I/\sum_I\omega_I(n)$.
\end{lemma}

\begin{proof}
For a finite set $S$ of slots, $\sum_{i\in S}w_ix_i^ng(x_i)v(x_i)v(x_i)^{\mathsf T}$ has the stated determinant restricted to $I\subseteq S$, by the Cauchy--Binet formula.
Let $S$ increase to all slots.
The matrices converge, and the series converges absolutely since its terms with $g=1$ are positive with bounded partial sums.
The formula for $p$ is the case $g=t-X$ and Proposition~\ref{c:pr:pair}(b).
\end{proof}

\begin{proposition}[Unstructured nodes]\label{h:pr:nested}
Let $q=b=1/2$ and $w_i=2^{-i}$.
There are nodes $x_i$ with
\[
\Bigl|\frac{x_i}{2^{-i}}-1\Bigr|\le2^{-i-4}\qquad(i\ge1),
\]
orders $r_t\to\infty$, shifts $n_t\ge r_t^t$ and monic $U_t\in\mathbb Q[X]$ of degree $r_t$ such that, with $n=n_t$, $r=r_t$ and $p=p_{n,r}$,
\begin{equation}\label{h:eq:nested}
\|U_t-p\|_1<e^{-(n+r)^4}\min\Bigl(1,\min_{i\le r}\frac{|p(x_i)|}{(1+x_i)^r}\Bigr),\qquad h(U_t)\le2r^2 .
\end{equation}
\end{proposition}

So $U_t$ detects every pole $1/x_i$ with $i\le r_t$ in the sense of~(T1), on every interval $J$, while $h(U_t)/(r_t(n_t+r_t))\to0$.
By Proposition~\ref{h:pr:floor}, $h(U_t)\ge L_0r_t^2/2+o(r_t^2)$, so the order $r^2$ is attained.

\begin{proof}
Let $I_i=2^{-i}[1-2^{-i-4},1+2^{-i-4}]$ and $\mathcal Y=\prod_iI_i$ with the product topology, a compact space.
For $x\in\mathcal Y$ the nodes are distinct and decreasing, $x_{i+1}/x_i\le0.6$, $x_{i+1}/x_i\to1/2$, and the moments $u_k(x)=\sum_i2^{-i}x_i^k$ are continuous on $\mathcal Y$ by uniform convergence.
Write $p^x=p^x_{n,r}$.
By Lemma~\ref{h:le:heine}, $x\mapsto p^x$ is continuous for fixed $n,r$.
A \emph{cylinder} is a set $\{x\in\mathcal Y:x_i\in J_i\ (i\le N)\}$ with closed intervals $J_i\subseteq I_i$ that have rational midpoints.

\emph{Step 1. Fixed $r$, large $n$.}
Fix $r$ and let $I_0=\{1,\dots,r\}$.
For an $r$-set $I=\{i_1<\dots<i_r\}\ne I_0$ we have $i_s\ge s$ for all $s$ and $i_r>r$, so $\omega_I(n)/\omega_{I_0}(n)\le0.6^n\omega_I(0)/\omega_{I_0}(0)$.
Hence $\sum_{I\ne I_0}\omega_I(n)/\omega_{I_0}(n)\le0.6^n\Delta_{0,r}(x)/\omega_{I_0}(0)\le C_r0.6^n$ uniformly on $\mathcal Y$, by continuity and positivity.
Since $\|\pi_I\|_1\le\prod_i(1+x_i)\le3$, Lemma~\ref{h:le:heine} gives $\|p^x-\pi_{I_0}\|_1\le6C_r0.6^n$ uniformly on $\mathcal Y$.
Similarly fix $i\le r$ and let $I_i=\{1,\dots,r+1\}\setminus\{i\}$.
Every $r$-set $I\not\ni i$ other than $I_i$ has its ordered elements at least those of $I_i$, with strict inequality somewhere.
The same comparison gives $|\Delta_r[x_i-X]-\omega_{I_i}(n)\prod_{s\in I_i}(x_i-x_s)|\le C_r'0.6^n\omega_{I_i}(n)\prod_{s\in I_i}|x_i-x_s|$.
So there is $n_0(r)$ such that for $n\ge n_0(r)$ the function $x\mapsto p^x(x_i)$ is continuous and nonzero on $\mathcal Y$ for every $i\le r$.
For such $n$ the right side $\varepsilon(x)$ of the first inequality in~\eqref{h:eq:nested} is continuous and positive on $\mathcal Y$.

\emph{Step 2. An exact fit.}
Let $\mathcal K$ be a cylinder with constraints on $i\le N$, let $r>N$, and let $d_i$ be the midpoint of $J_i$ for $i\le N$ and $d_i=2^{-i}$ for $N<i\le r$.
Put $U=\prod_{i\le r}(X-d_i)$.
Choose $\eta_0>0$ so small that $[d_i-2\eta_02^{-i},d_i+2\eta_02^{-i}]$ lies in the interior of $J_i$ for $i\le N$ and of $I_i$ for $N<i\le r$.
Let $\mathcal Q=\prod_{i\le r}[d_i-\eta_02^{-i},d_i+\eta_02^{-i}]$, and for $y\in\mathcal Q$ let $x(y)\in\mathcal K$ have $x_i=y_i$ for $i\le r$ and $x_i=2^{-i}$ for $i>r$.
The polynomial $\prod_{s\le r}(t-y_s)$ has values of modulus at least $c_r>0$ at the points $y_i\pm\frac12\eta_02^{-i}$, uniformly on $\mathcal Q$, with opposite signs.
By Step~1, for large $n$ the polynomial $p^{x(y)}$ has the same signs there, so it has exactly one zero $\phi_i(y)$ with $|\phi_i(y)-y_i|<\frac12\eta_02^{-i}$ for each $i\le r$, and no other zero.
These zeros are simple, so $\phi$ is continuous on $\mathcal Q$.
The continuous map $y\mapsto d+y-\phi(y)$ sends $\mathcal Q$ into $\mathcal Q$.
By Brouwer's fixed point theorem there is $y^*\in\mathcal Q$ with $\phi(y^*)=d$, that is, $p^{x^*}=U$ for $x^*=x(y^*)$.
We choose $n$ also so large that $n\ge n_0(r)$ and $n\ge r^t$ at stage $t$ below.

\emph{Step 3. Persistence.}
The set $O=\{x\in\mathcal Y:\|p^x-U\|_1<\varepsilon(x)\}$ is open and contains $x^*$, since $\varepsilon(x^*)>0$.
So there are $N'\ge r$ and $\delta'>0$ such that $x\in O$ whenever $|x_i-x^*_i|<\delta'$ for all $i\le N'$.
Every $x^*_i$ with $i\le N$ lies in the interior of $J_i$.
Choose closed intervals $J_i'$ with rational midpoints, of length less than $2^{-r}$, with $x^*_i$ in their interior, inside $(x_i^*-\delta',x_i^*+\delta')$ and inside $J_i$ for $i\le N$ and $I_i$ for $N<i\le N'$.
The new cylinder $\mathcal K'$ given by the $J'_i$, $i\le N'$, lies in $\mathcal K\cap O$.

\emph{Step 4. Iteration.}
Start with $\mathcal K_0=\mathcal Y$.
At stage $t\ge1$ let $\mathcal K_{t-1}$ constrain the coordinates $i\le N_{t-1}$, and choose $r_t>N_{t-1}$ so large that the sum of the logarithms of the denominators of the midpoints of $\mathcal K_{t-1}$ is at most $r_t^2$.
Steps~2 and~3 give $n_t$, $U_t$ and $\mathcal K_t\subseteq\mathcal K_{t-1}$.
Clearing denominators shows that $U_t$ times the product of the denominators of the $d_i$ has integer coefficients, and this product is at most $e^{r_t^2}2^{r_t(r_t+1)/2}$.
Since $\prod_i(1+d_i)\le3$, the projective height satisfies $h(U_t)\le r_t^2+r_t(r_t+1)\log2/2+\log3\le2r_t^2$.
The cylinders are nonempty, compact and nested, and every coordinate is eventually confined to intervals of length tending to zero.
So their intersection is a single point $x$, which lies in every $O$ of every stage.
This $x$ satisfies~\eqref{h:eq:nested} for every $t$.
\end{proof}

The next example has exact geometric nodes, so the nodes are structured on every interval.
It shows that a single test at the last slot does not force~\eqref{h:eq:height}.
This is why~(T2) asks for a test a fixed fraction of $r$ before the structured interval.

\begin{proposition}[A test at the last slot]\label{h:pr:edge}
Let $x_i=w_i=2^{-i}$, with no head, and $n=r^4$.
For every $0<\vartheta_0<1$ and all large $r$ there is a monic $V\in\mathbb Q[X]$ of degree $r$ with
\[
\|V-p_{n,r}\|_1\le\vartheta_0|p_{n,r}(x_r)|,\qquad h(V)\le(n+r^3)\log2+\log5=o(r(n+r)).
\]
\end{proposition}

\begin{proof}
Here $\rho=\gamma=1/2$ in~\eqref{c:eq:norm}.
The first assertion of Lemma~\ref{le:comparison} with $R=\{1,\dots,r\}$ and $g=1$ gives $\Delta_{n,r}/\Delta^0_{n,r}=1+O(2^{-n})$.
By Lemma~\ref{h:le:heine} the terms of $\Delta_{n,r}$ are positive, so $\sum_{I\ne I_0}\omega_I(n)/\omega_{I_0}(n)=O(2^{-n})$, and with $\|\pi_I\|_1\le3$ we get $\|p-\pi_r\|_1=O(2^{-n})$.
Next take $R=\{1,\dots,r+1\}\setminus\{r\}$ and $g(X)=x_r-X$.
Then $|g(x_{r+1+l})/g(x_i)|\le2$ for $i\in R$, so~\eqref{eq:g5} holds with $T=1$, and $\mathcal A_R(g)=\Delta_r[x_r-X]$ since $g$ vanishes at the deleted slot.
Lemma~\ref{le:comparison} and Lemma~\ref{c:le:trunc}(b),(d) give
\[
p(x_r)=\frac{w_{r+1}x_{r+1}^n\prod_{s\le r}(x_{r+1}-x_s)^2}{w_rx_r^n\prod_{s\in R}(x_r-x_s)}\bigl(1+O(2^{-n})\bigr).
\]
Since $|x_{r+1}-x_s|\ge x_s/2$ and $|x_r-x_s|\le1$, this gives $|p(x_r)|\ge2^{-n-r^2-3r-2}$ for large $r$.
Round each nonleading coefficient of $p-\pi_r$ to the nearest multiple of $2^{-n-r^3}$, and let $V$ be $\pi_r$ plus the rounded polynomial.
Then $\|V-p\|_1\le r2^{-n-r^3}\le\vartheta_0|p(x_r)|$ for large $r$.
The coefficients of $\pi_r$ have denominators dividing $2^{r(r+1)/2}$, so $2^{n+r^3}V$ has integer coefficients of modulus at most $5\cdot2^{n+r^3}$.
\end{proof}

\subsection{Two approximants on one sequence}\label{h:su:twopair}

Propositions~\ref{h:pr:nested} and~\ref{h:pr:edge} show that one approximant alone may be cheap.
Two different approximants on the same moment sequence are not both cheap.
Their bulk roots lie near the same nodes, at relative distances governed by two different profiles $\Theta_i$, so the roots of one polynomial are small but nonzero values of the other.
For a monic $V$ of degree $r$ write $H_r(V)=h(V)+\log(r+1)$.
We say that a monic $V$ of degree $r$ has \emph{large-shift accuracy} at the pair $(r,n)$ if $-\log\|V-p_{n,r}\|_1\ge(L_0-\epsilon)nr$, where $\epsilon\to0$ along the sequence of pairs considered.

\begin{theorem}[Two pairs]\label{h:th:twopair}
Fix $C\ge1$.
Consider distinct pairs $(r,n)\ne(k,m)$ with $r\le k\le Cr$, $r\to\infty$, $C^{-1}N\le n,m\le CN$ and $N/r\to\infty$, and monic $V_1,V_2$ with algebraic coefficients, of degrees $r$ and $k$, with large-shift accuracy at their own pairs.
Let $E$ be the degree of the field generated by the coefficients of both.
Then
\begin{equation}\label{h:eq:twopair}
E\bigl[kH_r(V_1)+rH_k(V_2)\bigr]\ge L_0\int_0^r\min\{n(r-x),m(k-x)\}\,dx-o(Nr^2).
\end{equation}
If $k=r$ and $m>n$ with $r\to\infty$ and $n/r\to\infty$, without any bound on $m/n$, then $E(H_r(V_1)+H_r(V_2))\ge(L_0/2-o(1))nr$.
\end{theorem}

\begin{proof}
Fix $0<\epsilon<1/4$ and let $I_\epsilon$ be the set of tail slots $i$ with $\epsilon r\le i\le(1-\epsilon)r$.
These slots lie in a fixed bulk interval of both orders, since $i\ge(\epsilon/C)k$ and $i\le(1-\epsilon)k$.
By Lemma~\ref{h:le:eval}(b), $-\log|p_{n,r}(x_i)|\le L_0(1-\epsilon)nr+o(Nr)$ on $I_\epsilon$, so the accuracy hypothesis gives $\|V_1-p_{n,r}\|_1\le\frac12|p_{n,r}(x_i)|$ for large $r$, and similarly for $V_2$.
By Lemma~\ref{h:le:eval}(c), for $i\in I_\epsilon$ the polynomial $V_1$ has one zero $\rho_{1,i}=x_i(1+u_{1,i})$ in $B_i$ and $V_2$ has one zero $\rho_{2,i}=x_i(1+u_{2,i})$ in $B_i$, with
\[
-\log|u_{1,i}|=\Theta_i(n,r)+O(1),\qquad-\log|u_{2,i}|=\Theta_i(m,k)+O(1).
\]

\emph{Profiles.}
Expanding the definition gives $\Theta_i(n,r)=n\ell_{r+1}+2\sum_{j=i+1}^r\ell_j+\varpi_{r+1}-\varpi_i-(n+2(r-i))\ell_i$, so
\[
\delta_i=\Theta_i(m,k)-\Theta_i(n,r)=m\ell_{k+1}-n\ell_{r+1}+2\sum_{j=r+1}^k\ell_j+\varpi_{k+1}-\varpi_{r+1}-\bigl(m-n+2(k-r)\bigr)\ell_i .
\]
This is affine in $\ell_i$ with the integer slope $-(m-n+2(k-r))$.
By~\eqref{c:eq:norm}, $c'\le\ell_{j+1}-\ell_j\le C'$ for tail slots, with $c'=\log(1/\rho)$ and $C'=\log(1/\lambda)$, and $\varpi_{j+1}>\varpi_j$.
If the slope is nonzero, the slots with $|\delta_i|\le\sqrt r$ have $\ell_i$ in an interval of length at most $2\sqrt r$, so there are at most $1+2\sqrt r/c'$ of them.
If the slope is zero, then $k\ne r$, since $k=r$ would force $m=n$.
So $p=k-r\ge1$, $m=n-2p$, and
\[
\delta_i=n(\ell_{k+1}-\ell_{r+1})-2\sum_{j=r+1}^k(\ell_{k+1}-\ell_j)+\varpi_{k+1}-\varpi_{r+1}\ge c'np-C'p(p+1)\ge p\bigl(c'n-C'(Cr+1)\bigr),
\]
which exceeds $\sqrt r$ for large $r$, since $n\ge N/C$ and $N/r\to\infty$.
Let $I'\subseteq I_\epsilon$ be the set of slots with $|\delta_i|>\sqrt r$, so that $|I_\epsilon\setminus I'|\le1+2\sqrt r/c'$.

\emph{Nonzero values.}
For $i\in I'$ the two relative displacements differ in modulus by a factor at least $e^{\sqrt r-O(1)}$.
Hence $\rho_{1,i}\ne\rho_{2,i}$, and $|\rho_{1,i}-\rho_{2,i}|=|x_i|\,|u_{1,i}-u_{2,i}|$ is at most $2|x_i|\max(|u_{1,i}|,|u_{2,i}|)$.
Since $\rho_{2,i}$ is the only zero of $V_2$ in $B_i$, we get $V_2(\rho_{1,i})\ne0$.
By Theorem~\ref{th:error} and Cauchy's estimate, $\|p_{m,k}\|_1=O(1)$, so $\|V_2\|_1=O(1)$ and the roots of $V_2$ satisfy $\prod_b(1+|\rho_{2,b}|)\le2^k\|V_2\|_1$ by~(H2).
So
\[
|V_2(\rho_{1,i})|\le|\rho_{1,i}-\rho_{2,i}|\prod_{b\ne i}(|\rho_{1,i}|+|\rho_{2,b}|)\le2^{k+1}\|V_2\|_1\max(|u_{1,i}|,|u_{2,i}|),
\]
and Lemma~\ref{h:le:eval}(b) gives
\[
-\log|V_2(\rho_{1,i})|\ge\min\{\Theta_i(n,r),\Theta_i(m,k)\}-O(r)=L_0\min\{n(r-i),m(k-i)\}-o(Nr).
\]

\emph{The product.}
Apply Lemma~\ref{h:le:grouped} with $A=V_1$, $U=V_2$, $e=1$ and $S=I'$.
The last two terms there are $O(r+k)$, since $\|V_1\|_1,\|V_2\|_1=O(1)$.
Hence
\[
E\bigl[kH_r(V_1)+rH_k(V_2)\bigr]\ge L_0\sum_{i\in I'}\min\{n(r-i),m(k-i)\}-o(Nr^2).
\]
The function $f(x)=\min\{n(r-x),m(k-x)\}$ is nonnegative and decreasing on $[0,r]$, and $f\le CNr$.
The slots of $\{1,\dots,r\}$ outside $I'$ number at most $2\epsilon r+2+2\sqrt r/c'$, so restoring them changes the sum by $O((\epsilon r+\sqrt r)Nr)$.
Since $f$ decreases, $\sum_{i=1}^rf(i)\ge\int_1^{r}f\ge\int_0^rf-f(0)$, and $f(0)=O(Nr)$.
Letting $\epsilon\to0$ after $r\to\infty$ proves~\eqref{h:eq:twopair}.

If $k=r$ and $m>n$, then $\delta_i=(m-n)(\ell_{r+1}-\ell_i)\ge c'(r+1-i)\ge c'\epsilon r>\sqrt r$ on $I_\epsilon$ for large $r$.
So $I'=I_\epsilon$, the smaller profile is $\Theta_i(n,r)=L_0n(r-i)+o(nr)$, and the same argument, with the errors now $o(nr^2)$, gives $Er(H_r(V_1)+H_r(V_2))\ge L_0n\int_0^r(r-x)\,dx-o(nr^2)$.
\end{proof}

The theorem bounds how often single approximants can be cheap.
For a monic $V$ of degree $r$ and a field degree $D$ call the pair $(r,n)$ \emph{$c_0$-cheap} if some monic $V$ of degree $r$ with large-shift accuracy has coefficients generating a field of degree $D$ and $DH_r(V)<c_0nr$.

\begin{corollary}[Isolation]\label{h:co:isolation}
Let $R\to\infty$ and $N/R\to\infty$, and require each candidate witness to have large-shift accuracy as in Subsection~\ref{h:su:twopair}, with the allowance $\epsilon$ uniform over the rectangle $[R,2R]\times[N,2N]$. Fix $0<c_0<L_0/12$.
\begin{enumerate}
\item[(a)] For large $R$, at most one pair of the rectangle admits a witness $V$ with $DH_r(V)<c_0nr$ and coefficients in a fixed number field $K$ of degree $D$.
\item[(b)] Fix $D_0$.
For large $R$, at most one pair of the rectangle admits a witness $V$ whose coefficients generate a field of degree $D\le D_0$ with $DH_r(V)<(c_0/D_0)nr$.
\end{enumerate}
\end{corollary}

\begin{proof}
Suppose two distinct pairs admit witnesses $V_1,V_2$, ordered so that $r\le k$.
Then $k\le2R\le2r$, and $n,m\in[N,2N]$, so Theorem~\ref{h:th:twopair} applies with $C=2$.
The integrand of~\eqref{h:eq:twopair} is at least $\min(n,m)(r-x)$, so the right side is at least $(L_0/2-o(1))r^2\min(n,m)$.
Also $n+m\le3\min(n,m)$ and $k\le2r$.
In~(a), $E\le D$ and the left side is less than $c_0(knr+rmk)=c_0rk(n+m)\le6c_0r^2\min(n,m)$.
In~(b), $E\le D_1D_2\le D_0D_i$ for $i=1,2$, so $EH_r(V_1)<c_0nr$ and $EH_k(V_2)<c_0mk$, and the same bound follows.
Since $6c_0<L_0/2$, both contradict the theorem for large $R$.
\end{proof}

The corollary concerns distinct pairs.
It says nothing about the number of cheap witnesses at one pair, and it does not exclude a single cheap pair in each rectangle.
Proposition~\ref{p:pr:modified} below shows that isolated cheap pairs do occur for data that agree with a natural example in every analytic respect considered here.

\subsection{Sharp constants at a fixed algebraic node}\label{h:su:algnode}

The leading term of Proposition~\ref{h:pr:algnode} is $m\,L_0r(n+r)$, where $m$ is the local degree of the coefficient field together with $x$ at the given embedding.
We show by rounding in a ring of integers that this term is attained when the coefficients may use the field of $x$, and that the factor $m$ cannot be replaced by one.
Throughout this subsection $x$ is a fixed simple slot, $A_x=\max(1,|x|)$, $\delta=\vartheta_0|p(x)|/A_x^r$ is the radius in~(T3), and $T=L_0r(n+r)$.
By Proposition~\ref{h:pr:fixed}(a), $\log(1/\delta)=T+o(T)$ uniformly in $n\ge0$.

\begin{proposition}[Rounding in a number field]\label{h:pr:algupper}
Let $F\subset\C$ be a fixed number field, and let $m_F$ be the local degree of its given embedding.
If $m_F=1$, assume that the moments are real.
For all large $r$, uniformly in $n\ge0$, there is a monic $V\in F[X]$ of degree $r$ that satisfies~(T3) at $x$ and has
\[
[F:\mathbb Q]\,h(V)\le m_F\log\frac1\delta+m_F\log r+O(1),
\]
where the constant depends on $F$ and on the data.
\end{proposition}

\begin{proof}
Let $D_F=[F:\mathbb Q]$ and let $\mathcal O_F$ be the ring of integers.
Embed $F$ in the product of its archimedean completions, one for each real place and one for each pair of complex places, with the given place first.
The image of $\mathcal O_F$ is a lattice in this real vector space of dimension $D_F$, since the powers of an integral primitive element $\omega$ have a Vandermonde matrix of embeddings.
So there is $C\ge1$ such that every point of the product lies within $C$ of an image of $\mathcal O_F$ in each coordinate modulus.
By the proof of Theorem~\ref{h:th:height}, $\|p\|_1\le C_1$ for all large $r$, uniformly in $n$.

Write $p=X^r+\sum_{j<r}p_jX^j$ and put $M=4Cr/\delta$.
Choose $b\in\mathcal O_F$ within $C$ of the point with first coordinate $M$ and all other coordinates $0$.
For each $j<r$ choose $b_j\in\mathcal O_F$ within $C$ of the point with first coordinate $bp_j$ and all other coordinates $0$.
This is possible because $bp_j$ lies in the given completion, which is $\C$ if $m_F=2$ and $\R$ if $m_F=1$, when $p$ is real.
Since $\delta\to0$, we have $|b|\ge M-C\ge M/2$ for large $r$.
Put $V=X^r+\sum_{j<r}(b_j/b)X^j$.
Then $|b_j/b-p_j|\le C/|b|\le2C/M$, so $\|V-p\|_1\le2Cr/M=\delta/2$, and $V$ satisfies~(T3).

For the height use the integral vector $(b,b_{r-1},\dots,b_0)$, which represents $V$ projectively.
Its entries have absolute value at most $1$ at the finite places, at most $C$ at the other archimedean places, and at most $\max(M+C,(M+C)C_1+C)\le2(C_1+1)M$ at the given place.
So $D_Fh(V)\le m_F\log(2(C_1+1)M)+D_F\log C$, which is the claim, since $\log M=\log(1/\delta)+\log r+\log(4C)$.
\end{proof}

\begin{corollary}[Sharp leading constants]\label{h:co:algsharp}
Fix $E_0\ge[\mathbb Q(x):\mathbb Q]$ and consider the monic $V$ of degree $r$ that satisfy~(T3) at $x$, with $E=[\mathbb Q(x,\text{coefficients of }V):\mathbb Q]\le E_0$.
As $r\to\infty$, uniformly in $n\ge0$, the least value of $Eh(V)$ is
\begin{enumerate}
\item[(a)] $T+o(T)$, if $x$ and the moments are real, and
\item[(b)] $2T+o(T)$, if $x$ is not real, for arbitrary moments.
\end{enumerate}
In both cases it is attained with coefficients in $\mathbb Q(x)$.
\end{corollary}

\begin{proof}
For bounded $E$ the last term of~\eqref{h:eq:algnodeT3} is $O(r)=o(T)$, and $-\log|p(x)|=T+o(T)$.
So $Eh(V)\ge mT-o(T)$, with $m\ge1$ in~(a) and $m=2$ in~(b), since then $K$ contains the nonreal number $x$.
For the upper bounds apply Proposition~\ref{h:pr:algupper} with $F=\mathbb Q(x)$, which has $m_F=1$ in~(a) and $m_F=2$ in~(b), and $E=[F:\mathbb Q]$.
\end{proof}

The following examples show what goes wrong if the local degree is dropped, if the data are complex, or if only the field of the coefficients is charged.

\begin{example}\label{h:ex:algnode}
In each case the nodes and weights satisfy the hypotheses of Section~\ref{su:setting} with $q=b=1/2$.
\begin{enumerate}
\item[(i)] Take the simple head nodes $\pm i/2$ with weight $1$ each and the tail $x_j=w_j=2^{-j}$, $j\ge2$, so the moments are real.
At $x=i/2$ Corollary~\ref{h:co:algsharp}(b) gives the least cost $2T+o(T)$, so the factor $m=2$ in~\eqref{h:eq:algnode} is attained.
\item[(ii)] Take the simple head nodes $1/2$ and $i/3$ with weight $1$ each and the tail $x_j=w_j=2^{-j}$, $j\ge3$, and the real node $x=1/2$.
By Theorem~\ref{th:error}, $Q\to\prod_i(1-zx_i)$ uniformly on $|z|\le2$, so the coefficient of $X^{r-1}$ in $p$ tends to $-\sum_ix_i$, whose imaginary part is $-1/3$.
A detector satisfies $\|V-p\|_1\to0$, so it has a nonreal coefficient for large $r$, and $m=2$.
So~\eqref{h:eq:algnodeT3} gives $Eh(V)\ge2T-o(T)$ for bounded $E$, and Proposition~\ref{h:pr:algupper} with $F=\mathbb Q(i)$ gives a detector with $2h(V)\le2T+o(T)$.
For these complex moments the least cost at the real node is $2T+o(T)$.
\item[(iii)] Take the simple head node $x=\sqrt2/2$ with weight $1$ and the tail $x_j=w_j=2^{-j}$, $j\ge2$, so the data are positive.
Charge only the field of the coefficients, with $D=[\mathbb Q(\text{coefficients of }V):\mathbb Q]$ bounded.
At the fixed rational slot $y=1/4$, Proposition~\ref{h:pr:fixed}(a) gives $|p(x)|/|p(y)|\asymp(y/x)^{n+r}\to0$, so every detector at $x$ satisfies~(T3) at $y$ with $\vartheta_0=1/2$ for large $r$.
Then~\eqref{h:eq:algnodeT3} at $y$ gives $Dh(V)\ge T-o(T)$, while Proposition~\ref{h:pr:algupper} with $F=\mathbb Q$ gives a rational detector with $h(V)\le T+o(T)$.
So the least value of $Dh(V)$ is $T+o(T)$, twice the bound $T/2$ that~\eqref{h:eq:algnodeT3} at $x$ alone gives through $E\le2D$.
With a prescribed coefficient field another slot can thus force a larger constant.
\end{enumerate}
\end{example}

Example~(iii) shows that with a prescribed coefficient field the lower bound can fail to be optimal on a given grid, because a second arithmetic slot may impose more.
The next theorem shows that the per-node constant is nevertheless attained with rational coefficients on suitable data, for every algebraic node.
It needs a rounding lemma that uses the field of $x$ only through a sublattice.

\begin{lemma}[Rounding near an algebraic point]\label{h:le:round}
Let $x\ne0$ be algebraic of degree $e$, with $\kappa=1$ if $x$ is real and $\kappa=2$ otherwise.
Fix $r\ge e$, $0<\eta<1$ and $B>0$.
There is $C$, depending on $x$, $r$, $\eta$ and $B$, such that for every real monic $P$ of degree $r$ with $\|P\|_1\le B$ and every $0<\varepsilon\le1$ there is a monic $U\in\mathbb Q[X]$ of degree $r$ with
\[
\|U-P\|_1<\eta,\qquad|U(x)-P(x)|<\varepsilon,\qquad h(U)\le\frac\kappa e\log\frac1\varepsilon+C .
\]
\end{lemma}

\begin{proof}
Choose an integer $d_0\ge1$ such that $\omega=d_0x$ is an algebraic integer, and embed $\mathbb Z[\omega]$ in the product $\Sigma$ of the archimedean completions of $\mathbb Q(x)$, one for each real place and one for each pair of complex places, with the given place first.
This is a lattice of rank $e$ in the real space $\Sigma\cong\R^e$, as in the proof of Proposition~\ref{h:pr:algupper}.
For $R\ge1$ let $S_R$ multiply the first component by $R^{(e-\kappa)/\kappa}$ and all other components by $1/R$.
Its determinant is one, since the first component has real dimension $\kappa$ and the others have total dimension $e-\kappa$.
So the lattices $S_R\mathbb Z[\omega]$ have a fixed covolume, and Minkowski's convex body theorem gives a nonzero $\alpha_R\in\mathbb Z[\omega]$ whose image under $S_R$ has every coordinate modulus at most a constant $B_1$.
The $e$ elements $\alpha_R\omega^i$, $0\le i<e$, also have images under $S_R$ of bounded coordinates, since multiplication by $\omega^i$ acts componentwise and commutes with $S_R$.
They are linearly independent over $\R$, since the matrix of their conjugates is the diagonal matrix of the conjugates of $\alpha_R\ne0$ times the Vandermonde matrix of the conjugates of $\omega$.
They span a sublattice of $S_R\mathbb Z[\omega]$, and rounding coordinates in this basis shows that every point of $\Sigma$ lies within a constant $B_2$ of $S_R\mathbb Z[\omega]$.
Applying this to $S_R$ of the point with first component $w$ and other components $0$, we get, for every $w$ in the given completion with $|w|\le B_3$, an element $\alpha=J(x)$ with $J(X)=\sum_{i<e}k_id_0^iX^i\in\mathbb Z[X]$ and
\[
|J(x)-w|\le B_2R^{-(e-\kappa)/\kappa},\qquad\|J\|_1\le B_4R .
\]
The second bound holds because the coordinates $k_i$ are obtained from the embedded vector of $\alpha$, whose components are $O(R)$, by a fixed linear map.

Let $H\ge1$ be an integer.
Round each nonleading coefficient of $HP$ to a nearest integer, keep the leading coefficient $H$, and call the result $P_H$.
Then $w=HP(x)-P_H(x)$ satisfies $|w|\le rA_x^r$, and it lies in the given completion.
Let $J$ be as above with $R=c\eta H$, and put $U=(P_H+J)/H$, which is monic of degree $r$ since $e-1<r$.
Then $\|U-P\|_1\le(r+B_4c\eta H)/H<\eta$ for small $c$ and large $H$, and
\[
|U(x)-P(x)|=\frac{|J(x)-w|}H\le\frac{B_2(c\eta H)^{-(e-\kappa)/\kappa}}H=O\bigl(H^{-e/\kappa}\bigr).
\]
Take $H$ to be the least integer above a large constant times $\varepsilon^{-\kappa/e}$, so that this is less than $\varepsilon$.
The integral vector of $HU=P_H+J$ has entries $O(H)$, so $h(U)\le\log H+O(1)=(\kappa/e)\log(1/\varepsilon)+O(1)$.
\end{proof}

Rounding to the nearest rational grid would cost the whole exponent $\log(1/\varepsilon)$ even when $e>\kappa$.

\begin{theorem}[Rational detectors at an algebraic node]\label{h:th:ratnode}
Let $x\ne0$ be algebraic of degree $e$, with $\kappa=1$ if $x$ is real and $\kappa=2$ otherwise.
There are real moments satisfying the hypotheses of Section~\ref{su:setting} with $q=b=1/2$, for which $x$ is a simple head node, together with orders $r_t\to\infty$, shifts $n_t>r_t^{r_t}$, tolerances $\vartheta_t\downarrow0$ and monic $V_t\in\mathbb Q[X]$ of degree $r_t$, such that, with $n=n_t$, $r=r_t$ and $p=p_{n,r}$,
\[
\|V_t-p\|_1\le\vartheta_t\frac{|p(x)|}{A_x^r},\qquad h(V_t)=\Bigl(\frac\kappa e+o(1)\Bigr)(\log2)\,r(n+r).
\]
If $x>0$, all nodes and weights can be taken positive.
\end{theorem}

So $V_t$ satisfies~(T3) for every fixed $\vartheta_0$.
The lower bound $h(V_t)\ge(\kappa/e-o(1))(\log2)r(n+r)$ holds for every rational detector, by~\eqref{h:eq:algnodeT3} with $E=e$ and $m=\kappa$.
So for detectors with rational coefficients the constant $\kappa/e$ is attained, while by Example~\ref{h:ex:algnode}(iii) another slot can force a larger constant on a given grid.
The theorem constructs data for each prescribed node, and it makes no assertion about rational detectors for arbitrary data with that node.

\begin{proof}
\emph{The data.}
Fix $0<\lambda<\min(1,|x|)$.
The head is $y_1=x$ with weight $1$, together with $y_2=\bar x$ with weight $1$ if $x$ is not real.
For $j>\kappa$ the tail node $y_j$ ranges over $I_j=\lambda2^{-j}[1-2^{-j-4},1+2^{-j-4}]$, and its weight is $2^{-j}$.
Let $\mathcal Y=\prod_{j>\kappa}I_j$, a compact space in the product topology.
For $y\in\mathcal Y$ the tail nodes are distinct, positive and smaller than $|x|$, their consecutive ratios lie in a fixed compact subset of $(0,1)$ and tend to $1/2$, and the moments are real and continuous on $\mathcal Y$.
Write $p^y=p^y_{n,r}$, $\pi^y=\prod_{j\le r}(X-y_j)$ and $A=A_x$.

\emph{Step 1. Fixed $r$, large $n$.}
The proof of Lemma~\ref{h:le:heine} gives $\Delta_r[g]=\sum_I\omega_I(n)\prod_{i\in I}g(y_i)$ with absolute convergence also for complex weights, where $\omega_I(n)=\mathcal V(I)^2\prod_{i\in I}w_iy_i^n$.
Let $r>\kappa$ and $I_0=\{1,\dots,r\}$.
List the elements of an $r$-set $I$ in order of decreasing modulus, with $x$ before $\bar x$.
If $I\ne I_0$, each element of $I$ has modulus at most that of the corresponding element of $I_0$, and at least one ratio is at most $\rho_r=\sup_{\mathcal Y}|y_{r+1}|/\inf_{\mathcal Y}|y_r|<1$, or at most $\sup_{\mathcal Y}|y_{\kappa+1}|/|x|<1$.
So $|\omega_I(n)/\omega_{I_0}(n)|\le\rho^n|\omega_I(0)/\omega_{I_0}(0)|$ for some $\rho<1$ depending on $r$.
As in Step~1 of the proof of Proposition~\ref{h:pr:nested}, continuity and compactness give $\|p^y-\pi^y\|_1\le C_r\rho^n$ uniformly on $\mathcal Y$.
The sets that do not contain $x$ have the leading set $I_x=\{2,\dots,r+1\}$, and the same comparison gives
\[
p^y(x)=C_r(y)\Bigl(\frac{y_{r+1}}x\Bigr)^n\bigl(1+O(\rho^n)\bigr),\qquad C_r(y)=\frac{\omega_{I_x}(0)\,\pi_{I_x}(x)}{\omega_{I_0}(0)},
\]
uniformly on $\mathcal Y$, where $C_r$ is continuous and nowhere zero.

\emph{Step 2. The projection.}
For a real polynomial $f$ let $\mathcal If$ be its remainder modulo the real polynomial $\prod_{j\le\kappa}(X-y_j)$, and put $\Pi f=f-\mathcal If$.
So $\mathcal If$ is the constant $f(x)$ if $\kappa=1$, and the affine interpolant of $f(x)$ and $f(\bar x)=\overline{f(x)}$ if $\kappa=2$.
In both cases $\|\mathcal If\|_1\le C_x|f(x)|$ with $C_x\ge1$.
For monic $f$ of degree $r$, $\Pi f$ is monic of degree $r$ and vanishes at the head.

\emph{Step 3. One stage.}
A cylinder is a set of $y\in\mathcal Y$ with finitely many coordinates confined to closed subintervals of positive length.
Let $\mathcal K$ be a cylinder constraining the coordinates $j\le N_0$, let $0<\vartheta\le1/2$, and let $r>\max(N_0,e)$.
Choose a reference point $y^0$ with each constrained coordinate in the interior of its interval and the other coordinates at the centers of the $I_j$.
For $y$ in the box $\mathcal Q=\prod_{\kappa<j\le r}[y^0_j-\rho_02^{-j},y^0_j+\rho_02^{-j}]$, with $\rho_0>0$ small, let $y$ also denote the point of $\mathcal K$ with these coordinates and with $y_j=y^0_j$ for $j>r$.
Then $y_{r+1}$ does not vary, and by Step~1 we can shrink $\rho_0$ and then take $n$ large so that $|p^y(x)-p^{y^0}(x)|\le\tau|p^{y^0}(x)|$ on $\mathcal Q$, where $\tau=\vartheta/(8C_xA^r)$.
The polynomials $\Pi p^y$ converge uniformly on $\mathcal Q$ to $\Pi\pi^y=\pi^y$ as $n\to\infty$.
The nodes $y_j$, $\kappa<j\le r$, are real, simple and separated, so for large $n$ the polynomial $\Pi p^y$ has exactly one zero $\phi_j(y)$ within $\rho_02^{-j}/4$ of $y_j$ for each such $j$, and these zeros are real, simple and continuous on $\mathcal Q$.
Choose $\eta_0>0$ such that every real monic $U$ of degree $r$ with $\|U-\pi^{y^0}\|_1<2\eta_0$ has, for each $\kappa<j\le r$, one real zero of $\Pi U$ within $\rho_02^{-j}/4$ of $y^0_j$.
Take $n$ so large that also $\|p^{y^0}-\pi^{y^0}\|_1<\eta_0$.

Apply Lemma~\ref{h:le:round} to $P=p^{y^0}$ with $\eta=\eta_0$ and $\varepsilon=\tau|p^{y^0}(x)|$, and let $U$ be the resulting rational polynomial.
Let $d_j$ be the zero of $\Pi U$ near $y^0_j$.
The map $y\mapsto(d_j+y_j-\phi_j(y))_{\kappa<j\le r}$ is continuous and sends $\mathcal Q$ into itself, so it has a fixed point $y^*$ by Brouwer's theorem.
There $\Pi p^{y^*}$ and $\Pi U$ are monic of degree $r$ with the same zeros, so they are equal, and $U-p^{y^*}=\mathcal I(U-p^{y^*})$.
Hence
\[
\|U-p^{y^*}\|_1\le C_x|U(x)-p^{y^*}(x)|\le2C_x\tau|p^{y^0}(x)|\le4C_x\tau|p^{y^*}(x)|<\vartheta\frac{|p^{y^*}(x)|}{A^r}.
\]
By Lemma~\ref{h:le:round} and Step~1, $h(U)\le(\kappa/e)n\log|x/y_{r+1}|+C'$, with $C'$ depending on $r$, $\vartheta$, $\mathcal K$, $\rho_0$ and $\eta_0$ but not on $n$.
Since $\log|x/y_{r+1}|=r\log2+O(1)$ uniformly, we take $n>r^r$ so large that $C'\le n$, after all the previous choices.
Then $h(U)\le(\kappa/e)(\log2)nr+O(n)$.

\emph{Step 4. Iteration.}
The strict inequality at $y^*$ involves $p^y$ for fixed $n$ and $r$, which is continuous in $y$ where $\Delta_{n,r}\ne0$.
So it persists on a smaller cylinder $\mathcal K'\subset\mathcal K$ containing $y^*$, whose intervals have length less than $2^{-r}$ and constrain all coordinates up to some $N_0'>r$.
Start with $\mathcal K_0=\mathcal Y$ and apply Step~3 at stage $t$ with $\vartheta=\vartheta_t=1/(2t)$ and $r_t$ larger than all previously constrained indices.
The cylinders are compact and nested, and every coordinate is eventually confined to intervals of length tending to zero, so their intersection is a single point.
At this point every $U_t$ satisfies the stated test, and $h(U_t)\le(\kappa/e)(\log2)n_tr_t+O(n_t)=(\kappa/e+o(1))(\log2)r_t(n_t+r_t)$.
With the lower bound noted after the theorem, this proves the claim with $V_t=U_t$.
For $x>0$ all nodes and weights are positive.
\end{proof}

\section{Hankel blocks}\label{se:blocks}

We turn from the denominator to the Hankel block itself, in arbitrary units.
The pivots of Theorem~\ref{h:th:det} measure how close the block is to a matrix of smaller rank, and this gives a height bound for every exact matrix that agrees with the block up to a perturbation of bounded rank.

\subsection{Blocks after a perturbation of bounded rank}\label{h:su:block}

For a complex matrix $X\ne0$ let $M(X)$ be the largest modulus of an entry and $m_j(X)$ the largest modulus of a $j\times j$ minor.
Put $\Lambda_j(X)=\log\bigl((\sqrt jM(X))^j/m_j(X)\bigr)$, which is invariant under scaling.

\begin{lemma}\label{h:le:minor}
Let the entries of $X\ne0$, divided by one nonzero entry, lie in $K$.
Then $\Lambda_j(X)\le Dj\bigl(h(X)+\frac12\log j\bigr)$ for $1\le j\le\operatorname{rank}X$, where $h(X)$ is the height of the vector of entries.
\end{lemma}

\begin{proof}
Scale $X$ so that its entries lie in $K$, and let $\mu$ be a $j\times j$ minor with $|\mu|=m_j(X)$, nonzero since $j\le\operatorname{rank}X$.
At each place $v$, Hadamard's inequality and the ultrametric inequality give $\lambda_v=j\log\max|X_{ab}|_v+[v\mid\infty]\frac j2\log j-\log|\mu|_v\ge0$.
The product formula gives $\sum_vD_v\lambda_v=Dj(h(X)+\frac12\log j)$, and $\lambda_{v_0}=\Lambda_j(X)$ with $D_{v_0}\ge1$.
\end{proof}

\begin{theorem}[Blocks of bounded rank loss]\label{h:th:block}
Let $z\ne0$, let $|e_{ij}|\le c_{\rm st}S_{n,r}$ with the constant of Lemma~\ref{h:le:stab}, and put
\[
A=\bigl(z^{i+j}(u_{n+i+j}+e_{ij})\bigr)_{0\le i,j<r}.
\]
Let $X$ be a complex $r\times r$ matrix whose entries, divided by a nonzero entry, lie in a number field of degree $D$.
Suppose $\operatorname{rank}(\lambda A-X)\le s$ for some $\lambda\ne0$ and $0\le s<r$, and put $k_0=r-s$ and $w=(r-3s)_+$.
If $\ell_i=L_0i+O(1)$, then uniformly over $n\ge0$, $z$ and $s$,
\begin{equation}\label{h:eq:block}
D\Bigl(h(X)+\frac12\log k_0\Bigr)\ge\frac{L_0}{k_0}\Bigl(\frac{nw^2}2+\frac{w^3}3\Bigr)-O(n+r).
\end{equation}
In the general setting the same holds with $o(r(n+r))$ in place of $O(n+r)$.
For $s=0$ the bound is $(L_0+o(1))(nr/2+r^2/3)$, and it is attained in order: for $z=1$ some admissible choice of the $e_{ij}$ makes $X=A$ rational, or Gaussian rational for complex moments, with $h(X)=O(r(n+r))$.
\end{theorem}

\begin{proof}
Replacing $X$ by $X/\lambda$ changes neither side, so let $\lambda=1$.
Let $a'_0\ge\dots\ge a'_{r-1}$ be the singular values of $A$ and $l_j=\log a'_j$.
By Lemma~\ref{h:le:stab}(a), $A=Z(H+E)Z$ is invertible.

\emph{Step 1. Interlacing.}
Let $c_0\ge\dots\ge c_{r-1}$ be the singular values of $X$, and put $a'_j=\infty$ for $j<0$ and $a'_j=0$ for $j\ge r$.
The minimax characterization gives Weyl's inequality $\sigma_{i+k}(Y_1+Y_2)\le\sigma_i(Y_1)+\sigma_k(Y_2)$ for singular values indexed from zero.
Since $\sigma_s(A-X)=0$, it gives $a'_{j+s}\le c_j$ and $c_{j+s}\le a'_j$.
In particular $c_{k_0-1}\ge a'_{r-1}>0$, so $\operatorname{rank}X\ge k_0$.
Every $k_0\times k_0$ minor of $X$ is an entry of its $k_0$-th compound matrix, whose operator norm is $\prod_{j<k_0}c_j$, and $c_0\le rM(X)$.
So
\[
\Lambda_{k_0}(X)\ge\sum_{j<k_0}\log\frac{c_0}{c_j}-k_0\log r .
\]
For $j\ge s$ we have $c_j\le\min(c_0,a'_{j-s})$ and $c_0\ge a'_s$, so $\log(c_0/c_j)\ge\max(0,l_s-l_{j-s})$.
Keeping the terms with $j-s>s$ gives
\begin{equation}\label{h:eq:interlace}
\Lambda_{k_0}(X)\ge\sum_{i=s+1}^{r-2s-1}(l_s-l_i)-k_0\log r .
\end{equation}

\emph{Step 2. Corners.}
Fix $g>\kappa$ with $g\ge m_*$ such that $|x_i|<1$ and $\ell_{i+1}>\ell_i$ for $i\ge g$.
For $g\le m\le r$ and $0\le h\le2(r-m)$,
\begin{equation}\label{h:eq:admiss}
\frac{S_{n+h,m}}{S_{n,r}}=\Bigl|\frac{w_m}{w_r}\Bigr|\Bigl|\frac{x_m}{x_r}\Bigr|^n|x_m|^h\prod_{i=m}^{r-1}|x_i|^{-2}\ge1,
\end{equation}
since the weights and the moduli of the nodes decrease from $g$ on and $|x_i|\le|x_m|\le1$ for $i\ge m$.
The principal submatrix of $A$ on the rows and columns $t,\dots,t+m-1$ is $z^{2t}Z_m(H_{n+2t,m}+E_t)Z_m$, where $E_t$ consists of the corresponding $e_{ij}$.
By~\eqref{h:eq:admiss} with $h=2t$, Lemma~\ref{h:le:stab} applies to it for $t\in\{0,r-m\}$.
Put $b'_i=\log|z|-\ell_i$ and $v_j=\log|w_{j+1}x_{j+1}^n|$, and
\[
f_j=v_j+2\sum_{i\le j}\min(0,b'_i)+2(r-j-1)(b'_{j+1})_+ .
\]
We claim that $l_j\ge f_j-C$ for $g\le j<r$ and $\sum_{j=g}^{r-1}|l_j-f_j|\le Cr$.

The least singular value of a submatrix of size $m=j+1$ is at most $a'_j$.
By Lemma~\ref{h:le:stab}(b), the corner at $t$ has least singular value at least $c|z|^{2t}|w_mx_m^{n+2t}|P^{-2}$ with $P=\prod_{i\le j}\max(1,1/|zx_i|)$.
Its logarithm is $v_j+2tb'_{j+1}+2\sum_{i\le j}\min(0,b'_i)-C$, and the better of $t=0$ and $t=r-m$ gives $l_j\ge f_j-C$.
Next, $\sum_{j<r}l_j=\log|\det A|=r(r-1)\log|z|+\log|\Delta_{n,r}|+O(1)$ by Lemma~\ref{h:le:stab}(a).
By Lemma~\ref{c:le:base}, Lemma~\ref{h:le:delta0} and~\eqref{h:eq:pairs}, with $T(n)=\log|\Delta^0_{n,g}|$,
\[
\sum_{j<r}l_j=T(n)+g(g-1)\log|z|+\sum_{j=g}^{r-1}\Bigl(v_j+2\sum_{i\le j}b'_i\Bigr)+O(r).
\]
The product of the $g$ largest singular values is at least the modulus of the determinant of every $g\times g$ submatrix.
For the corners of size $g$ at $t=0$ and $t=r-g$, Lemma~\ref{h:le:delta0} gives $\log|\Delta^0_{n+2t,g}|=T(n)-2t\sum_{i\le g}\ell_i$.
Hence
\[
\sum_{j<g}l_j\ge T(n)+g(g-1)\log|z|+2(r-g)\Bigl(\sum_{i\le g}b'_i\Bigr)_+-C .
\]
Subtracting, and using $b=\min(0,b)+b_+$ and $\sum_{j=g}^{r-1}\sum_{i\le j}(b'_i)_+=(r-g)\sum_{i\le g}(b'_i)_++\sum_{i=g+1}^{r}(r-i)(b'_i)_+$, we get
\[
\sum_{j=g}^{r-1}(l_j-f_j)\le2(r-g)\Bigl[\sum_{i\le g}(b'_i)_+-\Bigl(\sum_{i\le g}b'_i\Bigr)_+\Bigr]+O(r).
\]
The bracket vanishes if the $b'_i$, $i\le g$, have one sign.
Otherwise each of them has modulus at most the spread $\max_{i\le g}\ell_i-\min_{i\le g}\ell_i$, so the bracket is $O(1)$.
With $l_j\ge f_j-C$ this proves the claim.

\emph{Step 3. The minimizing scale.}
We may assume $3s<r-1$, since otherwise the right side of~\eqref{h:eq:block} is at most $O(n+r)$.
Then $k_0>2r/3$.
Suppose first $s\ge g$.
By Step~2, $\sum_{i=s+1}^{r-2s-1}(l_s-l_i)\ge\sum_{i=s+1}^{r-2s-1}(f_s-f_i)-Cr$.
Fix $i>s$ and regard $f_s-f_i$ as a function of $\beta=\log|z|$:
\[
f_s-f_i=v_s-v_i-2\sum_{p=s+1}^i\min(0,\beta-\ell_p)+2(r-s-1)(\beta-\ell_{s+1})_+-2(r-i-1)(\beta-\ell_{i+1})_+ .
\]
For $\beta\le\ell_{s+1}$ the positive parts vanish and the sum decreases in $\beta$.
For $\beta\ge\ell_{s+1}$ the slope is at least $-2(i-s)+2(r-s-1)-2(r-i-1)=0$.
So the minimum is at $\beta=\ell_{s+1}$, and
\[
f_s-f_i\ge n(\ell_{i+1}-\ell_{s+1})+\varpi_{i+1}-\varpi_{s+1}+2\sum_{p=s+1}^i(\ell_p-\ell_{s+1}).
\]
The weight difference is positive.
With $h=i-s$ and $\ell_p=L_0p+O(1)$ the right side is $L_0(nh+h(h-1))-O(n+r)$.
Summing over $1\le h\le w-1$ gives $L_0(nw^2/2+w^3/3)-O(r(n+r))$.
With~\eqref{h:eq:interlace} and Lemma~\ref{h:le:minor} for $j=k_0$, division by $k_0$ proves~\eqref{h:eq:block}.
In the general setting $\max_{p\le r+1}|\ell_p-L_0p|=o(r)$, and the same summation gives the error $o(r^2(n+r))$ before division.

If $s<g$, then also $\operatorname{rank}(A-X)\le g$, and the case just proved gives the bound with $g$ in place of $s$.
Since $g$ is fixed, this changes the main term by $O(n+r)$, and $\log(r-g)\le\log k_0$.

\emph{Step 4. Attainment.}
Let $z=1$ and $s=0$.
Round each moment $u_{n+i+j}$ to a rational, or Gaussian rational, $y_{i+j}$ with denominator $N=\lceil1/(c_{\rm st}S_{n,r})\rceil$ and error at most $c_{\rm st}S_{n,r}$, and let $X=A$ be the resulting Hankel matrix.
The moments are $e^{O(n+r)}$ by~\eqref{eq:moments}, so $h(X)\le\log N+O(n+r)=O(r(n+r))$ by Theorem~\ref{h:th:det}.
\end{proof}

The tilt $z$ allows an arbitrary change of the unit of the variable, and the bound is uniform in it.
Erased lines of the block can be handled in two ways.

\begin{proposition}[Erasures]\label{h:pr:erase}
Suppose that $s$ lines of the $r\times r$ array, rows or columns, are erased, and that every other entry is observed as $\lambda z^{i+j}(u_{n+i+j}+e_{ij})$ with $|e_{ij}|\le c_{\rm st}S_{n,r}$ and a common $\lambda\ne0$.
Let the observed entries, divided by one of them, lie in a number field of degree $D$, and let $h_{\rm obs}$ be the height of their vector.
\begin{enumerate}
\item[(a)] Filling the erased entries with zeros gives a matrix $X$ with $\operatorname{rank}(\lambda A-X)\le s$ for every completion $A$, so Theorem~\ref{h:th:block} applies with rank loss $s$.
\item[(b)] Put $R=r-s$ and $N=n+s$ in general, and $R=r-\lceil s/2\rceil$ and a suitable $N=n+h$ with $0\le h\le2(r-R)$ if $s\le r/2$.
If $\ell_i=L_0i+O(1)$, then, as $R\to\infty$,
\[
D\Bigl(h_{\rm obs}+\frac12\log R\Bigr)\ge L_0\Bigl(\frac{NR}2+\frac{R^2}3\Bigr)-O(n+r).
\]
In the general setting the same holds with $o(r(n+r))$ in place of $O(n+r)$.
For $s\le r/2$ the size $R$ is the largest possible in general.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The difference $\lambda A-X$ vanishes outside the erased lines, so its rank is at most $s$.

(b) An antidiagonal $i+j=k$ of length $L$ has its entries in distinct rows and distinct columns.
If $L>s$, at least one of its entries is observed, and its observed value determines $u_{n+k}$ up to an admissible error.
The antidiagonals $s\le k\le2r-2-s$ have length greater than $s$.
Choosing one observed entry on each of them and repeating it along a square array gives $z^s$ times a matrix of the form in Theorem~\ref{h:th:block} at shift $N=n+s$ and size $R=r-s$.
Its errors are admissible by~\eqref{h:eq:admiss} with $h=s\le2(r-R)$.
Selection and repetition increase neither the height nor the field.
Theorem~\ref{h:th:block} with $s=0$ gives the bound.

Now let $s\le r/2$.
Let $a_1$ be the largest length of an entirely erased antidiagonal with $k\le r-1$, and $a_2$ the same for $k\ge r-1$, with $a_1=0$ or $a_2=0$ if there is none.
Both are at most $s$.
The low antidiagonal uses rows and columns below $a_1$, and the high one uses rows and columns at least $r-a_2$.
Since $a_1+a_2\le2s\le r$ these sets of lines are disjoint, and covering both antidiagonals needs at least $a_1+a_2$ lines, so $a_1+a_2\le s$.
By maximality every antidiagonal with $a_1\le k\le2r-2-a_2$ has an observed entry.
These are at least $2r-1-s$ consecutive indices, enough for a square of size $R=r-\lceil s/2\rceil$ starting at an offset $h$ with $a_1\le h\le2r-a_2-2R\le2(r-R)$.
The argument above applies at shift $N=n+h$.
If the last $s$ rows are erased, the observed antidiagonals are exactly $0\le k\le2r-2-s$, which allows no larger square.
\end{proof}
\section{Reduced denominators of signed Lambert sums}\label{se:lambert}

This section is purely arithmetic.
It determines, up to a small error, the reduced denominator of a finite signed Lambert sum $\sum_jb_j/(a^j-1)$.
The answer is needed in Section~\ref{se:qharm}, where the value of an ordinary Pad\'e approximant at $1$ turns out to contain two such sums.
It also gives the size of the reduced denominator of an arbitrary finite sum of reciprocal Mersenne numbers.
Cook determines the order of the base modulo the reduced denominator of finite reciprocal subsums, including coefficients $\pm1$, and proves prime-power survival for a M\"obius-weighted family~\cite[Theorem~B.1 and following remark]{CookLambert2026}\cite[Theorems~6.24--6.25]{CookMersenne2026}.
We estimate the logarithm of the reduced denominator for polynomially bounded signed rows.

Throughout, $a\ge2$ is an integer, $\Phi_d$ is the $d$-th cyclotomic polynomial, $\varphi$ is Euler's function, and $\mu_{\rm M}$ is the M\"obius function.
For a prime $p$, $v_p$ is the $p$-adic valuation, with $v_p(0)=+\infty$.
We write $L_M=\operatorname{lcm}(1,\dots,M)$ and $W(x)=\sum_{1\le d\le x}\varphi(d)$, with $W(x)=0$ for $x<1$.

\begin{theorem}[Signed Lambert sums]\label{l:th:signed}
Fix $a\ge2$ and $C\ge0$.
Let $N\ge1$ and let $b_1,\dots,b_N$ be integers with $|b_j|\le N^C$.
Put
\[
T(X)=\sum_{j=1}^N\frac{b_j}{X^j-1},\qquad h_d=\sum_{1\le k\le N/d}\frac{b_{kd}}k,
\]
and let $I=\{1\le d\le N:h_d\ne0\}$ and $D(X)=\prod_{d\in I}\Phi_d(X)$.
Then $D$ is the monic denominator of $T$ in lowest terms over $\mathbb Q$, the number $\operatorname{den}T(a)$ divides $D(a)$, and, uniformly over all such rows,
\begin{gather}
0\le\log D(a)-\log\operatorname{den}T(a)\ll_{a,C}N\log(2N),\label{l:eq:signed}\\
\log_a\operatorname{den}T(a)=\sum_{d\in I}\varphi(d)+O_{a,C}(N\log(2N)).\notag
\end{gather}
\end{theorem}

The symbolic statement and the divisor-union form of the main term are elementary.
The point of the theorem is the first estimate in~\eqref{l:eq:signed}: specialization at $X=a$ loses at most $O_{a,C}(N\log(2N))$ of the cyclotomic denominator, uniformly over signed rows, including prime powers.
A first-order argument modulo $p$ would only show that a prime survives, and it would leave possible large prime powers unpaid.
The loss is controlled at full multiplicity by the numerators of the harmonic sums $h_d$.

\begin{lemma}\label{l:le:alloc}
Let $p\nmid a$ be a prime, $f$ the multiplicative order of $a$ modulo $p$, and $e=v_p(a^f-1)$.
If $p$ is odd, then $v_p(\Phi_d(a))$ is $e$ for $d=f$, $1$ for $d=fp^j$ with $j\ge1$, and $0$ otherwise.
If $p=2$, then $a$ is odd, and $v_2(\Phi_d(a))$ is $v_2(a-1)$ for $d=1$, $v_2(a+1)$ for $d=2$, $1$ for $d=2^j$ with $j\ge2$, and $0$ otherwise.
No prime dividing $a$ divides any $\Phi_d(a)$.
\end{lemma}

\begin{proof}
The last statement holds since $\Phi_d(a)$ divides $a^d-1$.
Let $p$ be odd.
Then $v_p(a^m-1)=0$ unless $f\mid m$.
If $x=1+p^su$ with $s\ge1$ and $p\nmid u$, then $x^k\equiv1+kp^su\pmod{p^{2s}}$, so $v_p(x^k-1)=s$ for $p\nmid k$.
Also $x^p-1=p^{s+1}u+\sum_{i\ge2}\binom pip^{is}u^i$, where the terms with $2\le i<p$ have valuation at least $1+2s$ and the last at least $ps>s+1$, so $v_p(x^p-1)=s+1$.
Hence $v_p(a^m-1)=e+v_p(m/f)$ when $f\mid m$.
Since $a^m-1=\prod_{d\mid m}\Phi_d(a)$, the numbers $v_p(\Phi_d(a))$ are determined recursively by their divisor sums, and the stated values have the right divisor sums.
For $p=2$ and odd $a$, odd powers preserve $v_2(x-1)$, the first squaring gives $v_2(a^2-1)=v_2(a-1)+v_2(a+1)$, and every later squaring adds one, since an odd square is $1$ modulo $8$.
Divisor summation again gives the stated values.
\end{proof}

\begin{lemma}\label{l:le:lcm}
For $M\ge1$, $\log L_M\le4M\log2$.
For every nonzero $h_d$ in Theorem~\ref{l:th:signed} with $M=\lfloor N/d\rfloor$, the reduced numerator satisfies $\log|\operatorname{num}h_d|\le4M\log2+C\log N+\log(1+\log M)$.
\end{lemma}

\begin{proof}
For a prime $p$ the exponent $v_p(L_{2m})-v_p(L_m)$ is the number of powers $p^k$ in $(m,2m]$, and each such $k$ contributes $\lfloor2m/p^k\rfloor-2\lfloor m/p^k\rfloor=1$ to $v_p\binom{2m}m$, while all other contributions are nonnegative.
So $L_{2m}/L_m$ divides $\binom{2m}m\le4^m$.
Summing over $m=2^i$ up to the least power $2^K\ge M$ gives $\log L_M\le\log L_{2^K}\le\sum_{i<K}2^{i+1}\log2\le2^{K+1}\log2\le4M\log2$.
For the second statement, $L_Mh_d$ is an integer of modulus at most $L_MN^C\sum_{k\le M}1/k$, and it is a multiple of $\operatorname{num}h_d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{l:th:signed}]
\emph{Symbolic reduction.}
All poles of $T$ are simple and lie at roots of unity of order at most $N$.
At a primitive $d$-th root of unity $\zeta$ the summand $b_j/(X^j-1)$ has a pole only if $d\mid j$, and then its residue is $b_j\zeta/j$, since the derivative of $X^j-1$ at $\zeta$ is $j/\zeta$.
So the residue of $T$ at $\zeta$ is $\zeta h_d/d$, and $T$ has a pole at $\zeta$ exactly when $d\in I$.
The polynomial $\prod_{d\le N}\Phi_d$ is a common denominator with integral numerator, by the factorization of $X^j-1$.
Each $\Phi_d$ with $d\notin I$ divides the numerator, since $\Phi_d$ is irreducible and $T$ has no pole at its roots.
Division by these monic factors keeps the numerator integral.
So $T=U/D$ with $U\in\mathbb Z[X]$ and $\gcd(U,D)=1$, and specialization gives $\operatorname{den}T(a)\mid D(a)$.
This includes the case $T(a)=0$, where $\operatorname{den}T(a)=1$.

\emph{Sorting primes.}
By Lemma~\ref{l:le:alloc},
\[
\log D(a)-\log\operatorname{den}T(a)=\sum_{p\nmid a}\bigl(v_p(D(a))-v_p(\operatorname{den}T(a))\bigr)\log p,
\]
a sum of nonnegative terms.
Call $p$ \emph{retained} if its order $f$ satisfies $f>\sqrt N$ and $f\in I$.
For a retained prime, $fp\ge f(f+1)>N$, so $\Phi_f$ is the only factor of $D$ that $p$ divides, and $v_p(D(a))=e$ with $e=v_p(a^f-1)$.
Every other prime contributes to $\log D(a)$ only through factors $\Phi_d(a)$ with $d\le\sqrt N$, or through factors $\Phi_d(a)$ with $d>\sqrt N$ in which it is not of order $d$.
The first kind costs at most $\sum_{d\le\sqrt N}\log\Phi_d(a)\le\sum_{d\le\sqrt N}d\log a=O_a(N)$, since $1\le\Phi_d(a)\le a^d-1$.
In a factor of the second kind, Lemma~\ref{l:le:alloc} shows that the prime divides $d$ and occurs to the first power, except for the factor $\Phi_2(a)$ when $2>\sqrt N$.
This occurs only for $N\le3$.
So the second kind costs at most $\sum_{d\le N}\log d+O_a(1)\le N\log N+O_a(1)$.

\emph{Retained primes.}
Let $p$ be retained, of order $d$, and put $M=\lfloor N/d\rfloor$.
Then $M<\sqrt N<d\le p-1$, since $d$ divides $p-1$.
We work in $\mathbb Z_{(p)}$.
For $d\nmid j$ the number $a^j-1$ is a $p$-adic unit, so $b_j(a^d-1)/(a^j-1)\equiv0\pmod{p^e}$.
For $j=kd$ we have $(a^{kd}-1)/(a^d-1)=\sum_{l<k}a^{ld}\equiv k\pmod{p^e}$, and $k\le M<p$ is a unit.
Hence
\[
(a^d-1)T(a)\equiv\sum_{k\le M}\frac{b_{kd}}k=h_d\pmod{p^e},
\]
where $h_d$ has a $p$-unit denominator since its denominator divides $L_M$.
If $v_p(h_d)\ge e$, then $v_p(T(a))\ge0$ and $p\nmid\operatorname{den}T(a)$.
If $v_p(h_d)<e$, then $v_p(T(a))=v_p(h_d)-e$.
In both cases $v_p(\operatorname{den}T(a))=e-\min(e,v_p(h_d))$, so the loss at $p$ is $\min(e,v_p(h_d))\log p\le v_p(h_d)\log p$.
The retained primes of order $d$ therefore cost at most $\log|\operatorname{num}h_d|$ together, and by Lemma~\ref{l:le:lcm} the total over $d\le N$ is at most
\[
\sum_{d\le N}\Bigl(4\frac Nd\log2+C\log N+\log(1+\log N)\Bigr)=O_C(N\log(2N)).
\]
Since every prime is retained at most once, and the losses at the other primes were bounded by their full contributions, this proves the first estimate in~\eqref{l:eq:signed}.

\emph{The main term.}
M\"obius inversion of $a^m-1=\prod_{d\mid m}\Phi_d(a)$ and $\sum_{m\mid d}\mu_{\rm M}(d/m)m=\varphi(d)$ give
\[
\log_a\Phi_d(a)=\varphi(d)+\sum_{m\mid d}\mu_{\rm M}(d/m)\log_a(1-a^{-m}),
\]
and the correction is at most $\sum_{m\ge1}a^{-m}/((1-a^{-1})\log a)$ in modulus.
Summing over $d\in I$ gives $\log_aD(a)=\sum_{d\in I}\varphi(d)+O_a(N)$, and the first estimate gives the second.
\end{proof}

\begin{example}\label{l:ex:controls}
Cancellation can occur symbolically: $1/(X-1)-2/(X^2-1)=1/(X+1)$, where $h_1=0$.
It can also occur only after specialization: at $a=2$, $\sum_{j\le4}1/(2^j-1)+1=267/105=89/35$, although every $h_d$ is positive.
The theorem bounds the size of such losses, not their occurrence.
\end{example}

For a subset $J\subseteq\{1,\dots,N\}$ put $T_J(a)=\sum_{j\in J}1/(a^j-1)$ and $M_J=\operatorname{lcm}_{j\in J}(a^j-1)$, with $M_\emptyset=1$.

\begin{corollary}[Finite subsums]\label{l:co:subsets}
Fix $a\ge2$.
Uniformly over $N\ge1$ and all subsets $J\subseteq\{1,\dots,N\}$,
\[
0\le\log M_J-\log\operatorname{den}T_J(a)\ll_aN\log(2N),\qquad
\log_aM_J=\sum_{d\in I_J}\varphi(d)+O_a(N\log(2N)),
\]
where $I_J$ is the set of divisors of the elements of $J$.
If $|J|\ge\eta N$ with $0<\eta\le1$, then $\sum_{d\in I_J}\varphi(d)\ge c\,\eta^3N^2$ with an absolute constant $c>0$.
\end{corollary}

So the reduced denominator of a finite sum of reciprocal Mersenne numbers has the size of the least common multiple of its denominators, up to $O_a(N\log(2N))$ in the logarithm, simultaneously for all subsets of $\{1,\dots,N\}$.
The error is additive, and it may exceed the main term for sparse sets.
For example a singleton $\{1\}$ gives the denominator $a-1$ for every $N$.
Cook determines the order of the base modulo the reduced denominator of finite reciprocal subsums~\cite[Theorem~B.1 and following remark]{CookLambert2026}\cite[Theorems~6.24--6.25]{CookMersenne2026}; here the logarithm of the reduced denominator is estimated.

\begin{proof}
Take $b_j=\mathbf 1_{j\in J}$ and $C=0$ in Theorem~\ref{l:th:signed}.
Then $h_d>0$ exactly when some multiple of $d$ lies in $J$, so $I=I_J$.
The number $M_J$ is a common denominator of the summands, so $\operatorname{den}T_J(a)\mid M_J$.
Also $v_p(a^j-1)=\sum_{d\mid j}v_p(\Phi_d(a))\le v_p(D(a))$ for $j\in J$, so $M_J\mid D(a)$.
The first two statements follow from~\eqref{l:eq:signed}.
For the last, expanding $j/\varphi(j)=\prod_{p\mid j}(1-1/p)^{-1}=\sum_{d\mid j}\mu_{\rm M}(d)^2/\varphi(d)$ gives
\[
\sum_{j\le N}\frac j{\varphi(j)}=\sum_{d\le N}\frac{\mu_{\rm M}(d)^2}{\varphi(d)}\Bigl\lfloor\frac Nd\Bigr\rfloor\le N\sum_d\frac{\mu_{\rm M}(d)^2}{d\varphi(d)}=N\prod_p\Bigl(1+\frac1{p(p-1)}\Bigr)=:C_0N .
\]
At least $\eta N/2$ elements of $J$ exceed $\eta N/2$, and on them $\sum1/\varphi(j)\le(2/(\eta N))\sum j/\varphi(j)\le2C_0/\eta$.
Cauchy--Schwarz gives $\sum_{j\in J}\varphi(j)\ge(\eta N/2)^2\eta/(2C_0)$, and $I_J\supseteq J$.
\end{proof}

\begin{corollary}[Random subsums]\label{l:co:random}
Fix $a\ge2$ and $0<\delta<1$.
For each $N$ let $J_N$ contain each $j\le N$ independently with probability $\delta$, with arbitrary dependence between different $N$.
Then almost surely
\[
\lim_{N\to\infty}\frac{\log_a\operatorname{den}T_{J_N}(a)}{N^2}=\lim_{N\to\infty}\frac{\log_aM_{J_N}}{N^2}=\frac3{\pi^2}\,\frac{\delta\operatorname{Li}_2(1-\delta)}{1-\delta}.
\]
\end{corollary}

The limit for the least common multiple, in probability, is due to Sanna~\cite{SannaBinary,SannaQint}, after the normalizations noted in the proof.
Corollary~\ref{l:co:subsets} transfers it to the reduced denominator.
The new content is the almost sure form for the reduced denominator, which uses Theorem~\ref{l:th:signed}.

\begin{proof}
First, $W(x)=\frac12\sum_{k\le x}\mu_{\rm M}(k)\lfloor x/k\rfloor(\lfloor x/k\rfloor+1)$ by M\"obius inversion of $\sum_{d\mid m}\varphi(d)=m$.
Replacing the floor product by $(x/k)^2$ costs $O(x/k)$ per term, and extending the sum to all $k$ costs $O(x)$, so $W(x)=3x^2/\pi^2+O(x\log(2x))$ by $\sum_k\mu_{\rm M}(k)k^{-2}=6/\pi^2$.

Let $Y_N=\sum_{d\in I_{J_N}}\varphi(d)$.
The index $d$ lies in $I_{J_N}$ exactly when one of the $\lfloor N/d\rfloor$ multiples of $d$ up to $N$ is chosen, so
\[
\frac{\mathbb EY_N}{N^2}=\sum_{k=1}^N\bigl(1-(1-\delta)^k\bigr)\frac{W(N/k)-W(N/(k+1))}{N^2}.
\]
For fixed $k$ the fraction tends to $\frac3{\pi^2}(k^{-2}-(k+1)^{-2})$, and the terms with $k>K_0$ contribute at most $W(N/(K_0+1))/N^2\le(K_0+1)^{-2}$, since $W(x)\le x^2$.
So $\mathbb EY_N/N^2\to\frac3{\pi^2}\sum_{k\ge1}(1-(1-\delta)^k)(k^{-2}-(k+1)^{-2})$.
Summation by parts turns the sum into $\sum_{k\ge1}\delta(1-\delta)^{k-1}k^{-2}=\delta\operatorname{Li}_2(1-\delta)/(1-\delta)$.

Changing the choice of one index $j$ changes $Y_N$ by at most $\sum_{d\mid j}\varphi(d)=j$.
By the bounded differences inequality~\cite{McDiarmid},
\[
\mathbb P\bigl(|Y_N-\mathbb EY_N|\ge\epsilon N^2\bigr)\le2\exp\Bigl(-\frac{2\epsilon^2N^4}{\sum_{j\le N}j^2}\Bigr)\le2e^{-2\epsilon^2N},
\]
which is summable in $N$ for each $\epsilon>0$.
Borel--Cantelli for $\epsilon=1/m$, $m=1,2,\dots$, gives $Y_N/N^2\to$ the limit almost surely, and Corollary~\ref{l:co:subsets} transfers it to both quantities.
Sanna's statistics concern $\operatorname{lcm}(U_j)$ for $U_j=(a^j-1)/(a-1)$, which differs from $M_J$ by a factor dividing $a-1$ for nonempty $J$.
They also concern the degree of the least common multiple of the polynomials $1+X+\dots+X^{j-1}$, which omits the index $d=1$.
Neither difference changes the limit.
\end{proof}
\section{The ordinary Pad\'e tables of the \texorpdfstring{$q$}{q}-harmonic series and of \texorpdfstring{$\zeta_q(2)$}{zeta\_q(2)}}\label{se:qharm}

We now apply the pivots to the simplest contracting grid, $x_i=w_i=a^{-i}$ with an integer $a\ge2$, and compare their prediction with the actual arithmetic of the approximants.
Subsections~\ref{q:su:pair}--\ref{q:su:displaced} treat the $q$-harmonic series, and Subsection~\ref{q:su:qzeta} treats $\zeta_q(2)$, whose moments are $a^j/(a^j-1)^2$.
Throughout this section put
\[
F(z)=\sum_{k\ge0}\frac{z^k}{a^{k+1}-1}=\sum_{i\ge1}\frac{a^{-i}}{1-za^{-i}},\qquad
S_m=\sum_{i=1}^m\frac1{a^i-1},\qquad E=F(1)=\sum_{i\ge1}\frac1{a^i-1}.
\]
The two expansions agree for $|z|<a$ by absolute convergence, since $\sum_ia^{-i}/(1-|z|a^{-i})<\infty$.
The number $E$ is the $q$-harmonic series $\zeta_q(1)$ at $q=1/a$, and at $a=2$ it is the Erd\H{o}s--Borwein constant.
Put $L=\prod_{j\ge1}(1-a^{-j})>0$.

For integers $1\le r\le N$ let $(P,Q)=(P_{N,r},Q_{N,r})$ be a Pad\'e pair of type $[N-1/r]_F$, that is, of shift $n=N-r$ in the notation of Subsection~\ref{su:padeprelim}.
The grid satisfies the hypotheses of Section~\ref{su:setting} with no head and $q=b=1/a$, and Proposition~\ref{h:pr:markov} applies with $c=1/a$.
Its pivot is $S_{n,r+1}=a^{-(r+1)(n+1)-r(r+1)}=a^{-K}$ with $K=(N+1)(r+1)$.
So the error $E-P(1)/Q(1)$ has size $a^{-K}$ up to a factor $e^{O(r)}$, by Proposition~\ref{h:pr:markov} and Theorem~\ref{h:th:det}.
We compute the error exactly, and we compute the reduced denominator of $P(1)/Q(1)$.

\begin{theorem}[Fixed evaluation]\label{q:th:fixed}
Let $1\le r\le N$, write $A_{N,r}=P(1)/Q(1)=u/v$ in lowest terms with $v>0$, and put $K=(N+1)(r+1)$.
Then
\begin{gather}
A_{N,r}=S_N+S_r-\sum_{i=1}^N\sum_{j=1}^ra^{-ij},\qquad E-A_{N,r}=\sum_{i>N,\ j>r}a^{-ij},\label{q:eq:rectangle}\\
v=a^{Nr}\operatorname{den}(S_N+S_r).\notag
\end{gather}
Uniformly throughout the triangle $1\le r\le N$,
\begin{gather}
a^{-K}\le E-A_{N,r}\le(1-a^{-1})^{-2}a^{-K},\label{q:eq:fixed}\\
\log_av=Nr+\frac{3N^2}{\pi^2}+O_a(N\log(2N)),\qquad
\log_a(vE-u)=\frac{3N^2}{\pi^2}+O_a(N\log(2N)).\notag
\end{gather}
The primitive integral denominator $Q$ has $h(Q)=Nr\log a+O_a(1)$, and the primitive integral pair has $h(P,Q)=(Nr+3N^2/\pi^2)\log a+O_a(N\log(2N))$.
\end{theorem}

So the integer linear form $vE-u$ attached to the reduced value grows like $a^{(3/\pi^2+o(1))N^2}$, although $A_{N,r}$ converges to $E$ at the rate $a^{-K}$.
This holds on the whole triangle, including the diagonal $N=r+1$, the edge $N=r$, fixed $r$, and $N/r\to\infty$, so no subsequence of these values gives integer forms tending to zero.
Every other integral representation $u'/v'$ of the same rational number with $v'>0$ is a positive integer multiple of $u/v$ and has a larger form.
The reduction is exact: the bound for $v$ is attained by the actual reduced fraction.
The theorem says nothing about the irrationality measure of $E$, and nothing about approximants evaluated at other points or corrected by other rational numbers.
Proposition~\ref{q:pr:moving} shows that such a change succeeds.

The analytic factor $a^{-K}$ is the pivot.
The arithmetic factor $a^{3N^2/\pi^2}$ is the reduced denominator of the two Lambert strips in~\eqref{q:eq:rectangle}, which Theorem~\ref{l:th:signed} measures.
The denominator polynomial alone has height $Nr\log a+O_a(1)$, with optimal leading term for detection at the rational node $1/a$ when the coefficient-field degree is bounded (Proposition~\ref{q:pr:detect}).
So the ordinary table spends its extra cost in the evaluation, not in the polynomial.

\subsection{The explicit pair}\label{q:su:pair}

For $0\le i\le r$ put
\begin{equation}\label{q:eq:ci}
c_i=(-1)^ia^{i(i-1)/2}{r\brack i}_a{N+r-i\brack r}_a,\qquad Q(z)=\sum_{i=0}^rc_iz^i,
\end{equation}
and let $P$ be the truncation of $QF$ below degree $N$.

\begin{lemma}\label{q:le:pair}
\begin{enumerate}
\item[(a)] The numbers $c_i$ are integers with no common prime factor, $(P,Q)$ is a Pad\'e pair of type $[N-1/r]_F$, and it is the only one up to a scalar factor.
\item[(b)] Put $R(X)=\prod_{j=1}^r(X-a^{N+j})\big/\prod_{i=0}^r(X-a^i)$.
Then $R(X)=\sum_{i=0}^rc_i/(Xa^{-i}-1)$, and $[z^k](QF)=R(a^{k+1})$ for $k\ge r$.
\item[(c)] $Q(1)=a^{Nr}$ and $Q(a)=1$.
\item[(d)] $a^{Nr}\le c_0\le\|Q\|_1\le L^{-2}a^{Nr}\sum_{i\ge0}a^{-i(i+1)/2}$, so $h(Q)=Nr\log a+O_a(1)$.
\item[(e)] For every $r\ge1$ and $N\ge r$, the pivot satisfies $\Delta_{n,r+1}/\Delta_{n,r}=R(a^{N+r+1})/c_0\asymp_aa^{-K}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) The rational function $R$ has simple poles at $a^0,\dots,a^r$ and vanishes at infinity, so it is the sum of its principal parts.
The residue of $c_i/(Xa^{-i}-1)$ at $a^i$ is $a^ic_i$, so we must check that the residue of $R$ at $a^i$ is $a^ic_i$.
In the product for this residue the $r$ numerator factors give $\prod_j(a^i-a^{N+j})=(-1)^ra^{ir}G_{N+r-i}/G_{N-i}$.
The denominator factors below $i$ give $a^{i(i-1)/2}G_i$, and those above $i$ give $(-1)^{r-i}a^{i(r-i)}G_{r-i}$.
The quotient is $a^ic_i$ by the definition of the Gaussian binomials.
For $k\ge r$ every term $c_iu_{k-i}$ is present in $[z^k](QF)$, and $u_{k-i}=1/(a^{k+1-i}-1)$, which gives $[z^k](QF)=R(a^{k+1})$.

(a) The Gaussian binomials are integers by the recurrence ${m\brack j}_a={m-1\brack j-1}_a+a^j{m-1\brack j}_a$, which follows from $(a^j-1)+a^j(a^{m-j}-1)=a^m-1$.
By~(b), $[z^k](QF)=R(a^{k+1})=0$ for $N\le k<N+r$, since $R$ vanishes at $a^{N+1},\dots,a^{N+r}$.
So $QF-P=O(z^{N+r})$, with $\deg P\le N-1$ and $\deg Q\le r$.
The grid has positive weights and distinct positive nodes, so by Lemma~\ref{h:le:heine} the Hankel determinants are positive and Lemma~\ref{le:hankel} gives uniqueness up to scalars.
A common prime factor of the $c_i$ divides $Q(1)=a^{Nr}$ by~(c), hence divides $a$.
But $c_0={N+r\brack r}_a$, and both products in it consist of $r$ factors $a^{i}-1\equiv-1$ modulo every prime of $a$, so $c_0$ is a unit modulo those primes.

(c) At $X=0$, $R(0)=-\sum_ic_i=-Q(1)$, while the product gives
\[
R(0)=\frac{(-1)^ra^{Nr+r(r+1)/2}}{(-1)^{r+1}a^{r(r+1)/2}}=-a^{Nr}.
\]
At infinity $XR(X)\to1$, while $X\sum_ic_i/(Xa^{-i}-1)\to\sum_ic_ia^i=Q(a)$.

(d) For $0\le j\le m$, ${m\brack j}_a=a^{j(m-j)}\prod_{l=1}^j(1-a^{-(m-j+l)})/(1-a^{-l})$, and the product lies in $[1,L^{-1}]$, since each factor is at least one and the denominators multiply to at least $L$.
So $|c_i|\le L^{-2}a^{i(i-1)/2+i(r-i)+r(N-i)}=L^{-2}a^{Nr-i(i+1)/2}$, and $c_0\ge a^{Nr}$.
The vector $(c_i)$ is primitive, so $h(Q)=\log\max_i|c_i|$.

(e) The monic reversed denominator is $p(X)=X^rQ(1/X)/c_0$.
By Lemma~\ref{le:hankel}(a) and orthogonality, $\Delta_{n,r+1}/\Delta_{n,r}=\Lambda(X^rp)$, which is the coefficient of $z^{n+2r}=z^{N+r}$ in $QF$ divided by $c_0$, that is $R(a^{N+r+1})/c_0$ by~(b).
Factoring $a^{N+r+1}$ out of every factor of $R(a^{N+r+1})$ leaves $a^{-(N+r+1)}$ times $\prod_{j=1}^r(1-a^{j-r-1})\big/\prod_{i=0}^r(1-a^{i-N-r-1})$, which lies in $[L,L^{-1}]$.
With~(d) this gives $\Delta_{n,r+1}/\Delta_{n,r}\asymp_aa^{-(N+r+1)-Nr}=a^{-K}$.
\end{proof}

Part~(e) checks the pivot of Theorem~\ref{h:th:det} at every order, not only as $r\to\infty$.
The pair itself is classical.
On the diagonal it is the Pad\'e pair of Borwein~\cite{Borwein88} for the $q$-logarithm, and the denominator is a little $q$-Jacobi polynomial~\cite{VanAssche01}.
On the diagonal $N=r$ the pair belongs to the classical $q$-logarithm formulas~\cite[Section~4]{Borwein88}\cite[Section~3]{VanAssche01}.

\subsection{The neighbor identity and the missing quadrant}\label{q:su:neighbor}

\begin{lemma}\label{q:le:neighbor}
For $1\le r\le N$,
\[
A_{N+1,r}-A_{N,r}=\frac{a^{-r(N+1)}}{a^{N+1}-1},\qquad E-A_{N,r}=\sum_{i>N}\frac{a^{-ri}}{a^i-1}=\sum_{i>N,\ j>r}a^{-ij}.
\]
\end{lemma}

\begin{proof}
Write $(P_+,Q_+)$ for the pair at $N+1$ and the same $r$.
The polynomial $P_+Q-PQ_+=(QF-P)Q_+-(Q_+F-P_+)Q$ has degree at most $N+r$ and vanishes to order $N+r$ at $0$, so it is a monomial $\kappa z^{N+r}$.
The coefficient comes from the first term only, since the second vanishes to order $N+r+1$, and it is $R(a^{N+r+1})c_{0,+}$, where $c_{0,+}={N+r+1\brack r}_a$.
Factoring as in Lemma~\ref{q:le:pair}(e),
\[
R(a^{N+r+1})=\frac{\prod_{j=1}^r(a^{N+r+1}-a^{N+j})}{\prod_{i=0}^r(a^{N+r+1}-a^i)}=\frac{a^{Nr}G_rG_N}{G_{N+r+1}},
\qquad c_{0,+}=\frac{G_{N+r+1}}{G_rG_{N+1}},
\]
so $\kappa=a^{Nr}/(a^{N+1}-1)\ne0$.
Dividing by $Q(1)Q_+(1)=a^{Nr}a^{(N+1)r}$ at $z=1$ gives the first formula.
Since $Q(0)\ne0$ and $P_+Q-PQ_+$ is a nonzero monomial, the pairs are coprime.

For fixed $r$ and $k\ge N+r$, factoring $a^{k+1}$ out of every factor of $R(a^{k+1})$ gives $La^{-k-1}\le R(a^{k+1})\le L^{-1}a^{-k-1}$.
So by Lemma~\ref{q:le:pair}(b) the tail $Q(1)F(1)-P(1)=\sum_{k\ge N+r}R(a^{k+1})$ is at most $L^{-1}a^{-N-r}/(a-1)$, and $E-A_{N,r}\to0$ as $N\to\infty$ with $r$ fixed.
Summing the increments over $N'\ge N$ gives
\[
E-A_{N,r}=\sum_{i>N}\frac{a^{-ri}}{a^i-1}=\sum_{i>N}\sum_{j>r}a^{-ij}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{q:th:fixed}]
\emph{The rectangle and the error.}
The full quadrant $\sum_{i,j\ge1}a^{-ij}=\sum_i1/(a^i-1)$ equals $E$.
Its parts with $i\le N$ or $j\le r$ are $S_N+S_r-\sum_{i\le N,j\le r}a^{-ij}$ by inclusion and exclusion, so Lemma~\ref{q:le:neighbor} gives the first two identities of~\eqref{q:eq:rectangle}.
In the quadrant $i=N+1+s$, $j=r+1+t$ with $s,t\ge0$, the exponent is $K+(r+1)s+(N+1)t+st\ge K+s+t$.
The corner $s=t=0$ gives the lower bound and the geometric series gives the upper bound in~\eqref{q:eq:fixed}.

\emph{The reduced denominator.}
Write $S_N+S_r=b/d$ in lowest terms and $J=\sum_{i\le N,\ j\le r}a^{Nr-ij}$, an integer.
Then $A_{N,r}=(a^{Nr}b-dJ)/(a^{Nr}d)$.
The denominator $d$ divides $\prod_{j\le N}(a^j-1)$, so $\gcd(a,d)=1$.
Modulo a prime $p\mid d$ the numerator is $a^{Nr}b\not\equiv0$.
Modulo a prime $p\mid a$ the numerator is $-dJ$, and $J\equiv1$, since the only exponent $Nr-ij$ equal to zero is at $(i,j)=(N,r)$.
So the fraction is reduced, and $v=a^{Nr}d$.

\emph{The size of $d$.}
For $N\ge2$ apply Theorem~\ref{l:th:signed} with $C=1$ and $b_j=1+\mathbf 1_{j\le r}$, which satisfy $|b_j|\le2\le N$.
Every $h_d$ is positive, so $I=\{1,\dots,N\}$ and $\log_ad=W(N)+O_a(N\log(2N))=3N^2/\pi^2+O_a(N\log(2N))$, by the estimate for $W$ in the proof of Corollary~\ref{l:co:random}.
At $N=r=1$, $S_1+S_1=2/(a-1)$, so $v=a(a-1)/\gcd(2,a-1)$ directly, and this finite case is absorbed in the error term.
So $\log_av=Nr+3N^2/\pi^2+O_a(N\log(2N))$.
Finally $vE-u=v(E-A_{N,r})$, so $\log_a(vE-u)=\log_av-K+O_a(1)=3N^2/\pi^2-(N+r+1)+O_a(N\log(2N))$, and $N+r+1\le2N+1$.

\emph{Heights.}
The bound for $h(Q)$ is Lemma~\ref{q:le:pair}(d).
Put $D_N=\prod_{d\le N}\Phi_d(a)$.
Each coefficient of $P$ is $\sum_ic_iu_{k-i}$ with $k-i\le N-1$, and every $a^{k-i+1}-1$ divides $D_N$, so $D_N(P,Q)$ is integral.
Each coefficient of $P$ is at most $\|Q\|_1/(a-1)\le\|Q\|_1E$ in modulus.
So $h(P,Q)\le\log D_N+\log\|Q\|_1+\log\max(1,E)$, and $\log_aD_N=W(N)+O_a(N)$ by the main-term computation in the proof of Theorem~\ref{l:th:signed}.
For the lower bound let $(P',Q')$ be the primitive integral multiple of $(P,Q)$.
Then $Q'(1)\ne0$ and $P'(1)/Q'(1)=u/v$, so $v$ divides $Q'(1)$, and $|Q'(1)|\le(r+1)e^{h(P,Q)}$.
Hence $h(P,Q)\ge\log v-\log(r+1)$.
\end{proof}

The quadrant identity can also be obtained by a Heine transformation of the error series, and the error bound alone also follows from Proposition~\ref{h:pr:markov} up to a factor $e^{O(r)}$.
What the analytic arguments cannot see is the gcd, which is computed exactly here.

\subsection{Detection at the first node}\label{q:su:detect}

The polynomial $Q$ is cheap compared with the evaluated pair.
At the rational node $x=1/a$ its leading height is optimal among detecting polynomials with bounded coefficient-field degree.
The denominator is the known little $q$-Jacobi polynomial~\cite{KoornwinderSwarttouw}; the height conclusion concerns detection at a fixed slot.

\begin{proposition}[Sharp detection at $1/a$]\label{q:pr:detect}
Let $p=p_{n,r}$ be the monic reversed denominator, $x=1/a$, and $0<\vartheta_0<1$.
Then $p(x)=a^{-r}/c_0$, so $-\log_a|p(x)|=Nr+r+O_a(1)$.
Every monic $V$ of degree $r$ whose coefficients generate a field of degree $D$ and that satisfies $\|V-p\|_1\le\vartheta_0|p(x)|$ has $V(x)\ne0$ and
\[
Dh(V)\ge(Nr+r)\log a-\log(1+\vartheta_0)-D\bigl(r\log a+\log(r+1)\bigr).
\]
For bounded $D$ this is $Nr\log a\,(1-o(1))$ as $N\to\infty$, and $V=p$ has $h(p)=Nr\log a+O_a(1)$ with $D=1$.
\end{proposition}

\begin{proof}
By Lemma~\ref{q:le:pair}(c), $p(1/a)=a^{-r}Q(a)/c_0=a^{-r}/c_0$, and $c_0\in[a^{Nr},L^{-1}a^{Nr}]$.
Since $|x|<1$, $|V(x)-p(x)|\le\|V-p\|_1\le\vartheta_0|p(x)|$, so $0<|V(x)|\le(1+\vartheta_0)|p(x)|$.
Proposition~\ref{h:pr:algnode} with $h(1/a)=\log a$ gives the inequality.
The height of $p$ is that of $Q$.
\end{proof}

The same holds at every fixed slot $x=a^{-j}$, $j\ge1$.
The node is rational, so~\eqref{h:eq:algnodeT3} with Proposition~\ref{h:pr:fixed}(a) gives $Dh(V)\ge Nr\log a\,(1-o(1))$ for bounded $D$, and $V=p$ attains it, since $h(p)=Nr\log a+O_a(1)$ and $L_0r(n+r)=Nr\log a$.
By contrast, the unstructured nodes of Proposition~\ref{h:pr:nested}, whose ratios tend to $1/2$, admit rational detectors of height $O(r^2)$ at shifts $n\ge r^t$, and Proposition~\ref{h:pr:edge} gives cheap detectors at the last slot of the exact half grid.
So the cost $Nr\log a$ at the first node comes from the arithmetic of that node and not from the ratio limits.

\subsection{A moving evaluation}\label{q:su:moving}

Theorem~\ref{q:th:fixed} concerns the fixed point $z=1$.
Shifting the evaluation point along the grid and correcting by a partial sum changes the arithmetic completely.
This is the construction of Van Assche~\cite{VanAssche01}, and we recover it from the pivot and a direct integrality argument.

For $N=r$ and an integer $t\ge0$ put $z_t=a^{-t}$ and
\[
C_{r,t}=S_t+z_t\frac{P(z_t)}{Q(z_t)} .
\]
Shifting the index of summation by $t$ gives $E=S_t+z_tF(z_t)$, so $E-C_{r,t}=z_t(F(z_t)-P(z_t)/Q(z_t))$.

\begin{proposition}[Moving evaluation]\label{q:pr:moving}
\begin{enumerate}
\item[(a)] Uniformly in $r\ge1$ and $t\ge0$, $E-C_{r,t}\asymp_aa^{-r^2-2r-1-t(2r+1)}$.
\item[(b)] Let $t=r-1$ and $D_r=\prod_{d\le r}\Phi_d(a)$, and put $V_r=D_ra^{\binom r2}Q(z_{r-1})$ and $U_r=V_rC_{r,r-1}$.
Then $U_r$ and $V_r$ are integers, and with $\alpha=3/2+3/\pi^2$ and $\beta=3/2-3/\pi^2$,
\[
\log_aV_r=\alpha r^2+O_a(r\log(2r)),\qquad\log_a(V_rE-U_r)=-\beta r^2+O_a(r\log(2r)).
\]
\item[(c)] Consequently $E$ is irrational and $\mu(E)\le1+\alpha/\beta=2\pi^2/(\pi^2-2)$.
\end{enumerate}
\end{proposition}

The bound in~(c) is that of~\cite[p.~178]{BundschuhVaananen}, obtained by Pad\'e approximation in~\cite[Theorem~1]{VanAssche01}, and stronger bounds are known (Subsection~\ref{su:literature}).
We include the proof because it uses a sufficient integral multiplier, $V_r$, which need not be the reduced denominator.
A sufficient multiplier suffices for an upper bound on the irrationality measure.
A lower bound on the cost, as in Theorem~\ref{q:th:fixed}, needs the reduced fraction itself.

\begin{proof}
(a) On $[0,1]$ the polynomial $Q(z)/c_0$ is the reversal of $p$, a product of factors $1-z\xi$ with $\xi\in(0,1/a)$ by Proposition~\ref{h:pr:markov}, so it decreases, and $a^{r^2}=Q(1)\le Q(z_t)\le c_0\le L^{-1}a^{r^2}$.
By Lemma~\ref{q:le:pair}(b), $Q(z)F(z)-P(z)=\sum_{k\ge2r}R(a^{k+1})z^k$ with $La^{-k-1}\le R(a^{k+1})\le L^{-1}a^{-k-1}$.
At $z=z_t$ the first term is $\asymp a^{-2r-1}z_t^{2r}$ and the series is geometric with ratio at most $z_t/a\le1/2$.
Dividing by $Q(z_t)$ and multiplying by $z_t$ gives~(a).

(b) \emph{Integrality of $V_r$ and of $V_rS_{r-1}$.}
By~\eqref{q:eq:ci},
\[
a^{\binom r2}c_iz_{r-1}^i=(-1)^ia^{\binom r2+i(i-1)/2-(r-1)i}{r\brack i}_a{2r-i\brack r}_a,
\]
and $\binom r2+i(i-1)/2-(r-1)i=\binom{r-i}2\ge0$.
So $a^{\binom r2}Q(z_{r-1})$ is an integer, and so is $V_r$.
The denominators of $S_{r-1}$ divide $D_r$, so $V_rS_{r-1}$ is an integer.

\emph{Integrality of $D_ra^{\binom r2}z_{r-1}P(z_{r-1})$.}
Write $P=\sum_{m<r}P_mz^m$, so that $D_ra^{\binom r2}z_{r-1}P(z_{r-1})=\sum_{m=1}^rD_ra^{\binom r2-(r-1)m}P_{m-1}$.
Each $P_{m-1}=\sum_{i\le m-1}c_i/(a^{m-i}-1)$ has denominators dividing $D_r$, so $D_rP_{m-1}$ is $p$-integral at every prime $p\nmid a$.
Let $p\mid a$.
We show that $P_{m-1}/a^{\binom m2}$ is $p$-integral.
Since $(X-a^m)R(X)$ takes the nonzero value $a^mc_m$ at $X=a^m$, the regular part of $R$ at $a^m$ is its logarithmic derivative there times $a^mc_m$:
\[
\sum_{i\ne m}\frac{c_i}{a^{m-i}-1}=c_m\Bigl(\sum_{j=1}^r\frac{a^m}{a^m-a^{r+j}}-\sum_{0\le i\le r,\ i\ne m}\frac{a^m}{a^m-a^i}\Bigr).
\]
For $k>m$, $a^m/(a^m-a^k)=1/(1-a^{k-m})$, and for $k<m$, $a^m/(a^m-a^k)=a^{m-k}/(a^{m-k}-1)$, both $p$-integral.
So the left side has valuation at least $v_p(c_m)\ge\binom m2v_p(a)$.
The terms with $i>m$ on the left are $c_ia^{i-m}/(1-a^{i-m})$, of valuation at least $(\binom i2+i-m)v_p(a)\ge\binom m2v_p(a)$.
The remaining terms, $i<m$, add up to $P_{m-1}$.
So $v_p(P_{m-1})\ge\binom m2v_p(a)$, and since $\binom r2+\binom m2-(r-1)m=\binom{r-m}2\ge0$, every term $D_ra^{\binom r2-(r-1)m}P_{m-1}$ is $p$-integral.
Hence $U_r=V_rS_{r-1}+D_ra^{\binom r2}z_{r-1}P(z_{r-1})$ is an integer.

\emph{Sizes.}
By the main-term computation in the proof of Theorem~\ref{l:th:signed}, $\log_aD_r=W(r)+O_a(r)=3r^2/\pi^2+O_a(r\log(2r))$.
Also $\binom r2=r^2/2+O(r)$, and $\log_aQ(z_{r-1})=r^2+O_a(1)$ by the proof of~(a).
So $\log_aV_r=\alpha r^2+O_a(r\log(2r))$.
By~(a) with $t=r-1$ the error is $\asymp a^{-3r^2-r}$, which gives the second estimate.

(c) The errors $E-C_{r,r-1}$ are positive, and by~(a) their consecutive ratios are $O_a(a^{-6r})$, so the values $C_{r,r-1}$ are distinct for large $r$.
Fix $0<\epsilon<\beta$ and a large integer $s$, and let $r$ be the least integer with $a^{-(\beta-\epsilon)r^2}\le1/(2s)$.
By~(b), $s|V_jE-U_j|\le1/2$ for $j=r,r+1$ once $s$ is large.
For an integer $l$, one of the two distinct numbers $U_j/V_j$ differs from $l/s$, and then
\[
1\le|sU_j-lV_j|\le s|U_j-V_jE|+V_j|sE-l|\le\frac12+sV_j\Bigl|E-\frac ls\Bigr| .
\]
So $|E-l/s|\ge1/(2sV_j)$, which is positive, and $E\ne l/s$.
Since $V_j\le a^{(\alpha+\epsilon)(r+1)^2}$ and $(r-1)^2<\log_a(2s)/(\beta-\epsilon)$, we get $V_j\le s^{(\alpha+\epsilon)/(\beta-\epsilon)+o(1)}$.
Letting $\epsilon\to0$ gives $\mu(E)\le1+\alpha/\beta$, and $1+\alpha/\beta=3/\beta=2\pi^2/(\pi^2-2)$.
\end{proof}

In Van Assche's normalization the evaluation point is $a^r$ on the nodes $a^{-k}$, $k\ge0$, which is $t=r-1$ here, and his integral pair agrees with $(U_r,V_r)$ up to sign.
The comparison of Proposition~\ref{q:pr:moving} with Theorem~\ref{q:th:fixed} shows where the arithmetic is spent.
At $z=1$ the evaluated rational number carries the full denominator $a^{3N^2/\pi^2}$ of two Lambert strips, which exceeds the analytic gain.
At $z=a^{1-r}$ the base power $a^{\binom r2}$ and the cyclotomic product $D_r$ suffice, and the gain $3r^2$ of the pivot and the evaluation point dominates.

\subsection{Fixed displacements of the evaluation point}\label{q:su:displaced}

Proposition~\ref{q:pr:moving} moves the evaluation point with the order, and we now keep the displacement fixed.
For an integer $t\ge0$ the identity $E=S_t+a^{-t}F(a^{-t})$ suggests the corrected values
\[
A^{(t)}_{N,r}=S_t+a^{-t}\frac{P(a^{-t})}{Q(a^{-t})},\qquad1\le r\le N,
\]
with $A^{(0)}_{N,r}=A_{N,r}$.
The prime-to-$a$ part of the reduced denominator is controlled by comparison with $S_N+S_r$. When $r>t$, its complementary prime-power part is exactly $a^{(N-t)(r-t)}$.

\begin{theorem}[Fixed displacements]\label{q:th:displaced}
Fix an integer $t\ge0$, and write $A^{(t)}_{N,r}=u_t/v_t$ in lowest terms with $v_t>0$.
Uniformly for $1\le r\le N$,
\begin{gather}
E-A^{(t)}_{N,r}\asymp_aa^{-K-t(N+r+1)},\label{q:eq:displaced}\\
\log_av_t=Nr+\frac{3N^2}{\pi^2}+O_{a,t}(N\log(2N)),\qquad
\log_a(v_tE-u_t)=\frac{3N^2}{\pi^2}+O_{a,t}(N\log(2N)),\notag
\end{gather}
and the constants in~\eqref{q:eq:displaced} do not depend on $t$.
If $r>t$, then $v_p(v_t)=(N-t)(r-t)v_p(a)$ for every prime $p\mid a$.
For $0\le t<r$ the last two estimates hold with the error $O_a(N\log(2N)+tN)$, uniformly in $t$.
\end{theorem}

So no fixed displacement gives integer linear forms tending to zero, and neither does a displacement $t=o(N)$ with $t<r$.
The moving construction has $t=r-1$ and $N=r$, so the uniform error term $O_a(N\log(2N)+tN)$ can be of order $N^2$ there, and Proposition~\ref{q:pr:moving} uses a different integral multiplier.

We treat the base as an indeterminate $\xi$, so that the coefficients $c_i(\xi)$ of~\eqref{q:eq:ci} lie in $\mathbb Z[\xi]$, by the recurrence in the proof of Lemma~\ref{q:le:pair}(a).
Write $Q_t(\xi)=\sum_ic_i(\xi)\xi^{-ti}$, a Laurent polynomial with integer coefficients, so that $Q(a^{-t})=Q_t(a)$.
We use the classical $q$-Lucas congruence~\cite[(1.2.4)]{Olive1965}, in the root-of-unity form of~\cite[(13)]{Straub2019}.
At a primitive $d$-th root of unity $\zeta$ the formula is
\begin{equation}\label{q:eq:lucas}
{Ad+B\brack ld+w}_\zeta=\binom Al{B\brack w}_\zeta\qquad(0\le B,w<d),
\end{equation}
with ${B\brack w}=0$ for $w>B$.
To prove it, compare the coefficients of $Y^{ld+w}$ in $\prod_{j<Ad+B}(1+Y\zeta^j)=(1-(-Y)^d)^A\prod_{j<B}(1+Y\zeta^j)$ by the $q$-binomial theorem $\prod_{j<m}(1+Yq^j)=\sum_kq^{\binom k2}{m\brack k}_qY^k$.
This gives $\zeta^{\binom{ld+w}2}{Ad+B\brack ld+w}_\zeta=(-1)^{l(d+1)}\binom Al\zeta^{\binom w2}{B\brack w}_\zeta$, and $\zeta^{\binom{ld+w}2-\binom w2}=\zeta^{ld(ld-1)/2}=(-1)^{l(d-1)}$ by a parity check for $d$ odd and $d$ even.

\begin{lemma}\label{q:le:displaced}
Put $b_t=Nr-t(N+r)+\binom t2$ if $t\le r$, and $b_t=\binom r2-rt$ if $t>r$.
For a prime $p\mid a$ put $\nu=v_p/v_p(a)$.
\begin{enumerate}
\item[(a)] $Q_t=\xi^{b_t}F_t$ with $F_t\in\mathbb Z[\xi]$ and $F_t(0)=\pm1$.
So $Q(a^{-t})=a^{b_t}F_t(a)$, where $F_t(a)$ is a positive integer prime to $a$, with $\log F_t(a)\le(t(N+r)-\binom t2)\log a+\log(1/L)$ if $t\le r$.
\item[(b)] If $r>t$, then $\nu(P(a^{-t}))=-\binom t2$ and $\nu(v_t)=(N-t)(r-t)$.
\item[(c)] Let $S_m(\xi)=\sum_{i\le m}1/(\xi^i-1)$ and form $P$ with the base $\xi$.
Then $J_t(\xi)=\xi^{-t}P(\xi^{-t})-Q_t(\xi)\bigl(S_N(\xi)+S_r(\xi)\bigr)$ lies in $\mathbb Z[\xi,\xi^{-1}]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Lemma~\ref{q:le:pair}(b) holds identically in the base.
Expanding $c_i/(Xa^{-i}-1)=-c_i\sum_kX^ka^{-ik}$ gives $R(X)=-\sum_kQ(a^{-k})X^k$ at $X=0$.
Factoring $-a^{N+j}$ and $-a^i$ out of the factors of $R$, we get, as Laurent polynomials in $\xi$,
\[
Q_t=\xi^{Nr}\,[Y^t]\,\frac{\prod_{j=1}^r(1-Y\xi^{-N-j})}{\prod_{i=0}^r(1-Y\xi^{-i})} .
\]
A monomial of $[Y^t]$ chooses $t'$ distinct numerator indices $N+j$ and a multiset of $t-t'$ denominator indices $i$, and its exponent of $\xi$ is minus the sum of the chosen indices.
Every numerator index exceeds every denominator index, since $N+j>r\ge i$.
For $t\le r$ the most negative exponent therefore comes only from the indices $N+r,\dots,N+r-t+1$, with coefficient $(-1)^t$.
For $t>r$ it comes only from all $r$ numerator indices and $t-r$ copies of $r$, with coefficient $(-1)^r$.
This gives $b_t$ and $F_t(0)=\pm1$, so $F_t(a)\equiv\pm1$ modulo every prime of $a$.
Finally $F_t(a)=a^{-b_t}Q(a^{-t})>0$, and $Q(a^{-t})\le c_0\le L^{-1}a^{Nr}$ by Lemma~\ref{q:le:pair}(d) and the monotonicity of $Q$ on $[0,1]$ from the proof of Proposition~\ref{q:pr:moving}(a).

(b) For $t\le s\le N$ let $(P_s,Q_s)$ be the pair~\eqref{q:eq:ci} of type $[N-1/s]_F$, with $N$ fixed, and $c^{(s)}_i$ its coefficients.
The coefficient of $z^{m-1}$ in $P_s$ is $\sum_{i\le m-1}c^{(s)}_i/(a^{m-i}-1)$.
For $m\le s$ the argument in the proof of Proposition~\ref{q:pr:moving}(b), with the numerator factors $a^m/(a^m-a^{N+j})=1/(1-a^{N+j-m})$, gives $\nu\ge\binom m2$.
For $s<m\le N$ all terms are present, and the coefficient is $R_s(a^m)=\prod_{j=1}^s(a^m-a^{N+j})/\prod_{i=0}^s(a^m-a^i)$, with $\nu=sm-\binom{s+1}2$.
After multiplication by $a^{-t(m-1)}$ the first bound becomes $\binom{m-t}2-\binom t2\ge-\binom t2$, and the second agrees with it at $m=s+1$ and increases in $m$ with slope $s-t\ge0$.
So $\nu(P_s(a^{-t}))\ge-\binom t2$.
The cross product $P_{s+1}Q_s-P_sQ_{s+1}=(Q_sF-P_s)Q_{s+1}-(Q_{s+1}F-P_{s+1})Q_s$ has degree at most $N+s$ and vanishes to order $N+s$.
Its coefficient of $z^{N+s}$ is $R_s(a^{N+s+1})c^{(s+1)}_0=a^{Ns}/(a^{s+1}-1)$, by the factorizations in the proof of Lemma~\ref{q:le:neighbor}.
Take $s=r-1\ge t$ and $z=a^{-t}$, where the cross product has $\nu=Ns-t(N+s)$.
By~(a), $\nu(Q_s(a^{-t}))=Ns-t(N+s)+\binom t2$, so $\nu(P_rQ_s)\ge Ns-t(N+s)$ at $a^{-t}$, while $\nu(P_sQ_r)\ge Nr-t(N+r)=Ns-t(N+s)+(N-t)$ is larger.
So $\nu(P_r(a^{-t})Q_s(a^{-t}))=Ns-t(N+s)$ exactly, and $\nu(P(a^{-t}))=-\binom t2$.
Then $\nu(a^{-t}P(a^{-t})/Q(a^{-t}))=-t-\binom t2-b_r=-(N-t)(r-t)<0$.
The correction $S_t$ is $p$-integral, so $\nu(v_t)=(N-t)(r-t)$.

(c) Since $\xi^{-t}P(\xi^{-t})=\sum_ic_i\xi^{-ti}\sum_{j=1}^{N-i}\xi^{-tj}/(\xi^j-1)$, the function $J_t$ is a Laurent polynomial with integer coefficients divided by $\prod_{d\le N}\Phi_d(\xi)$.
It suffices to show that $J_t$ is regular at every primitive $d$-th root of unity $\zeta$ with $d\le N$, since division by these monic polynomials keeps the coefficients integral.
The poles are simple, $(\xi^d-1)/(\xi^{kd}-1)\to1/k$ at $\zeta$, and $1/(\xi^j-1)$ is regular for $d\nmid j$.
Write $N=Md+\nu_1$ and $r=Rd+\nu_2$ with $0\le\nu_1,\nu_2<d$, and $H_k=\sum_{l\le k}1/l$.
The limit of $(\xi^d-1)J_t$ at $\zeta$ is $\sum_ic_i(\zeta)\zeta^{-ti}H_{\lfloor(N-i)/d\rfloor}-Q_t(\zeta)(H_M+H_R)$.
Write $i=ld+w$ with $0\le w<d$, so that $N+r-i=(M+R-l)d+(\nu_1+\nu_2-w)$.
By~\eqref{q:eq:ci}, \eqref{q:eq:lucas} and $(-1)^{ld}\zeta^{\binom{ld+w}2}=(-1)^l\zeta^{\binom w2}$,
\[
c_{ld+w}(\zeta)=(-1)^l\binom Rl\binom{M+R-l}R\,\gamma_w,\qquad\gamma_w=(-1)^w\zeta^{\binom w2}{\nu_2\brack w}_\zeta{\nu_1+\nu_2-w\brack\nu_2}_\zeta,
\]
when $w\le\min(\nu_1,\nu_2)$ and $\nu_1+\nu_2-w<d$.
Otherwise $c_{ld+w}(\zeta)=0$, since for $\nu_1+\nu_2-w\ge d$ the residue $\nu_1+\nu_2-w-d$ is less than $\nu_2$.
For the surviving terms $\zeta^{-ti}=\zeta^{-tw}$ and $\lfloor(N-i)/d\rfloor=M-l$.
So the limit is $\Gamma_t(\Lambda_1-(H_M+H_R)\Lambda_0)$, and $Q_t(\zeta)=\Gamma_t\Lambda_0$, where
\[
\Gamma_t=\sum_w\gamma_w\zeta^{-tw},\qquad\Lambda_0=\sum_l(-1)^l\binom Rl\binom{M+R-l}R,
\]
and $\Lambda_1$ is $\Lambda_0$ with the extra factor $H_{M-l}$ in the $l$-th term.
At $t=0$, Theorem~\ref{q:th:fixed} gives $P(1)-Q(1)(S_N+S_r)=-Q(1)\sum_{i\le N,j\le r}a^{-ij}$ at every integer base $a\ge2$, hence as an identity of rational functions of $\xi$ whose right side is a Laurent polynomial.
So the limit vanishes at $t=0$.
Also $\Gamma_0\Lambda_0=Q_0(\zeta)=\zeta^{Nr}\ne0$ by Lemma~\ref{q:le:pair}(c), so $\Lambda_1=(H_M+H_R)\Lambda_0$.
This relation does not involve $t$, so the limit vanishes for every $t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{q:th:displaced}]
\emph{The error.}
By Lemma~\ref{q:le:pair}(b), $Q(z)F(z)-P(z)=\sum_{k\ge N+r}R(a^{k+1})z^k$ with $La^{-k-1}\le R(a^{k+1})\le L^{-1}a^{-k-1}$, as in the proof of Lemma~\ref{q:le:neighbor}.
At $z=a^{-t}$ the series is positive and geometric with ratio at most $1/2$, so it is $\asymp_aa^{-(N+r+1)-t(N+r)}$.
Also $a^{Nr}=Q(1)\le Q(a^{-t})\le L^{-1}a^{Nr}$, and $E-A^{(t)}_{N,r}=a^{-t}(F-P/Q)(a^{-t})$, which gives~\eqref{q:eq:displaced} with constants independent of $t$.

\emph{The denominator.}
By Lemma~\ref{q:le:displaced}(a),(c),
\[
A^{(t)}_{N,r}=S_N+S_r+S_t+\frac{J_t(a)}{a^{b_t}F_t(a)},\qquad J_t(a)\in\mathbb Z[1/a].
\]
Write $\operatorname{den}'$ for the part of a denominator prime to $a$.
The difference $A^{(t)}_{N,r}-(S_N+S_r)$ has $\operatorname{den}'$ dividing $\operatorname{den}(S_t)F_t(a)$.
Applying $\operatorname{den}x\mid\operatorname{den}(x+y)\operatorname{den}y$ in both directions, $\log\operatorname{den}'(A^{(t)}_{N,r})$ and $\log\operatorname{den}(S_N+S_r)$ differ by at most $\log F_t(a)+\log\operatorname{den}S_t$.
This is $O_a(1+tN)+O_a(t^2)$ by Lemma~\ref{q:le:displaced}(a) and $\operatorname{den}S_t\mid D_t$. For $t>r$, the same bound follows from $F_t(a)=a^{-b_t}Q(a^{-t})$, $b_t=\binom r2-rt$ and $Q(a^{-t})\le L^{-1}a^{Nr}$, since $r<t$.
In the proof of Theorem~\ref{q:th:fixed} we found $\log_a\operatorname{den}(S_N+S_r)=3N^2/\pi^2+O_a(N\log(2N))$.
For the primes of $a$ we use Lemma~\ref{q:le:displaced}(b) if $r>t$.
If $r\le t$, the coefficients of $P$ are integral at $p$, so $\nu(a^{-t}P(a^{-t}))\ge-tN$ and $\nu(v_t)\le tN+|b_t|=O_t(N)$, and $Nr=O_t(N)$ as well.
Together, $\log_av_t=Nr+3N^2/\pi^2+O_{a,t}(N\log(2N))$, and for $t<r$ the error is $O_a(N\log(2N)+tN)$, since $(N-t)(r-t)=Nr-t(N+r)+t^2$ and $t^2\le tN$.
Finally $v_tE-u_t=v_t(E-A^{(t)}_{N,r})$, and~\eqref{q:eq:displaced} gives $\log_a(v_tE-u_t)=\log_av_t-Nr-(N+r+1)-t(N+r+1)+O_a(1)$.
\end{proof}
\subsection{The ordinary table of \texorpdfstring{$\zeta_q(2)$}{zeta\_q(2)}}\label{q:su:qzeta}

We now replace the harmonic moments by squared ones.
Keep the integer $a\ge2$ and $q=1/a$, and put
\[
m_j=\frac{a^j}{(a^j-1)^2}=\sum_{i\ge1}ia^{-ij}\quad(j\ge1),\qquad Z_k=\sum_{j=1}^km_j,\quad Z_0=0,\qquad Z=\sum_{j\ge1}m_j .
\]
Then $Z=\sum_ii/(a^i-1)=\zeta_q(2)$.
The series $F_2(z)=\sum_{k\ge0}m_{k+1}z^k=\sum_{i\ge1}ia^{-i}/(1-za^{-i})$ has the nodes $a^{-i}$ and the weights $ia^{-i}$, and Proposition~\ref{h:pr:markov} applies with $c=1/a$.
For $1\le r\le N$ put $n=N-r$ and $K=(N+1)(r+1)$, let $\mathcal A_{N,r}=u/v$ be the value at $1$ of $[N-1/r]_{F_2}$ in lowest terms with $v>0$, and put $\mathcal E_{N,r}=vZ-u$.
A denominator $\sum_ib_iz^i$ of type $[N-1/r]_{F_2}$ satisfies
\begin{equation}\label{q:eq:qsystem}
\sum_{i=0}^rb_im_{N+t-i}=0\quad(1\le t\le r),\qquad\Bigl(\sum_ib_i\Bigr)\mathcal A_{N,r}=\sum_{i=0}^rb_iZ_{N-i},
\end{equation}
where the second identity is the value at $1$ of the truncation of $(\sum_ib_iz^i)F_2$ below degree $N$.
The partial fractions of Lemma~\ref{q:le:pair} apply to~\eqref{q:eq:qsystem} entrywise, through an identity of Borchardt.

Write $C_{ti}=1/(a^{N+t-i}-1)$ for $1\le t\le r$ and $0\le i\le r$, let $C_{\hat\imath}$ be the square matrix obtained by deleting the column $i$, and let $\operatorname{per}$ denote the permanent.
With the integers $c_i$ of~\eqref{q:eq:ci} put
\[
\beta_i=c_i\,a^i\operatorname{per}C_{\hat\imath},\qquad\beta=\sum_{i=0}^r\beta_i,\qquad
\Pi_{N,r}=\prod_{t=1}^r\frac{G_{N+t}}{G_{N+t-r-1}\,G_t\,G_{t-1}}.
\]
Let $z\in\R^r$ and the $r\times r$ matrix $H$ have the entries $z_i=m_{n+i+1}$ and $H_{ij}=m_{n+i+j+1}-m_{n+i+j+2}$, $0\le i,j<r$.

\begin{theorem}[The reduced values of the $\zeta_q(2)$ table]\label{q:th:qzeta}
Let $1\le r\le N$.
\begin{enumerate}
\item[(a)] The denominator of $[N-1/r]_{F_2}$ is proportional to $\sum_i\beta_iz^i$, with $\beta_0>0$ and $\beta>0$, and
\begin{equation}\label{q:eq:qvalue}
\mathcal A_{N,r}=\frac1\beta\sum_{i=0}^r\beta_iZ_{N-i} .
\end{equation}
\item[(b)] $\Pi_{N,r}$ is a positive integer, the numbers $B_i=\Pi_{N,r}\beta_i$ are integers, and $B_*=\sum_iB_i$ satisfies
\[
B_*\asymp_ar!\,\Pi_{N,r},\qquad\log_a\Pi_{N,r}=r(r+1)\Bigl(N-\frac{r-1}3\Bigr)+O_a(r).
\]
\item[(c)] $Z-\mathcal A_{N,r}=Z-Z_n-z^{\mathsf T}H^{-1}z>0$, and $Z-\mathcal A_{N,r}\asymp_a(r+1)a^{-K}$ uniformly on the triangle.
\item[(d)] Put $D_N=\prod_{d\le N}\Phi_d(a)$, $U=\sum_iB_iD_N^2Z_{N-i}$, $W=D_N^2B_*$ and $g=\gcd(U,W)$.
Then $U$ and $W$ are integers, $u=U/g$, $v=W/g$, and
\begin{gather*}
\log_av=2\log_aD_N+\log_a\Pi_{N,r}+\log_a(r!)-\log_ag+O_a(1),\\
\log_a\mathcal E_{N,r}=\log_av-K+\log_a(r+1)+O_a(1).
\end{gather*}
\end{enumerate}
\end{theorem}

So every reduced value is explicit up to the single integer $g$, the scalar greatest common divisor of the evaluated pair.

\begin{lemma}[Borchardt's identity]\label{q:le:borchardt}
Let $X_1,\dots,X_s,Y_1,\dots,Y_s$ be distinct and $M=(1/(X_i-Y_j))_{i,j\le s}$.
Then the matrix $M^{\circ2}$ of squared entries satisfies $\det M^{\circ2}=\det M\cdot\operatorname{per}M$.
\end{lemma}

The determinant--permanent identity is due to Borchardt~\cite{Borchardt1857}.
Singer gives a bijective proof~\cite[Theorem~1.1]{Singer2004}.

\begin{proof}
We use induction on $s$, and the case $s=1$ is clear.
Regard $f=\det M^{\circ2}/\det M$ as a rational function of $X_s$.
By the Cauchy determinant formula, $\det M$ has simple zeros at $X_s=X_i$, $i<s$, simple poles at the $Y_j$, and order exactly $X_s^{-1}$ at infinity.
At $X_s=X_i$ the matrix $M^{\circ2}$ has two equal rows, so $f$ is regular there.
At $X_s=Y_j$ the numerator has at most a double pole, so $f$ has at most a simple pole, and expanding both determinants along the last row gives the residue $\det M^{\circ2}_{\hat s\hat\jmath}/\det M_{\hat s\hat\jmath}=\operatorname{per}M_{\hat s\hat\jmath}$, by induction.
At infinity $\det M^{\circ2}=O(X_s^{-2})$, so $f\to0$.
Hence $f=\sum_j\operatorname{per}M_{\hat s\hat\jmath}/(X_s-Y_j)$, which is the expansion of $\operatorname{per}M$ along the last row.
\end{proof}

\begin{lemma}[Gram form of the error]\label{q:le:gram}
Let $1\le r\le N$, $\mu(f)=\sum_iiq^{(n+1)i}f(q^i)$ and $\nu(f)=\mu(f/(1-X))$.
Then $\mathcal A_{N,r}=Z_n+z^{\mathsf T}H^{-1}z$, and $Z-\mathcal A_{N,r}$ is the least value of $\nu(f^2)$ over the real polynomials $f$ of degree at most $r$ with $f(1)=1$.
\end{lemma}

The minimum is the Christoffel variational principle at $1$ for the positive measure representing the row functional~\cite[Theorem~9.2]{SimonCDKernel}.
The explicit squared pair, the matching count, the greatest common divisor and the two-sided error are the contributions here.

\begin{proof}
We have $\mu(X^k)=m_{n+k+1}$.
The Gram matrix of $\nu$ on $e_0=1$ and $e_{j+1}=(1-X)X^j$, $0\le j<r$, has the entries $\nu(1)=\sum_{k>n}m_k=Z-Z_n$, $\nu(e_0e_{j+1})=z_j$ and $\nu(e_{i+1}e_{j+1})=H_{ij}$.
The span of the $e_{j+1}$ consists of the polynomials of degree at most $r$ that vanish at $1$.
So the residual $\mathcal R=e_0-\sum_jy_je_{j+1}$ of $e_0$ after orthogonal projection on this span minimizes $\nu(f^2)$ over the $f$ of degree at most $r$ with $f(1)=1$, and it satisfies $\mathcal R(1)=1$ and $\mu(X^j\mathcal R)=0$ for $j<r$.
So $\mathcal R=p/p(1)$, where $p$ is the monic reversed denominator of $[N-1/r]_{F_2}$, and $p(1)>0$ by Proposition~\ref{h:pr:markov}.
Hence $\nu(\mathcal R^2)=\mu(p^2/(1-X))/p(1)^2=Z-\mathcal A_{N,r}$, by~\eqref{h:eq:markov} at $z=1$.
This is the Schur complement $Z-Z_n-z^{\mathsf T}H^{-1}z$ of $H$, which gives the first formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{q:th:qzeta}]
(a) The matrix of~\eqref{q:eq:qsystem} has the entries $m_{N+t-i}=a^{N+t}C_{ti}^2a^{-i}$.
By Lemma~\ref{q:le:pair}(a),(b), $\sum_ic_iC_{ti}=0$ for $1\le t\le r$, and $C$ has rank $r$ since its square minors are Cauchy determinants of distinct nodes.
So the signed maximal minors $(-1)^i\det C_{\hat\imath}$ are a common multiple of the $c_i$.
By Lemma~\ref{q:le:borchardt}, the signed maximal minors of $(C_{ti}^2)$ are $(-1)^i\det C_{\hat\imath}\operatorname{per}C_{\hat\imath}$, and they are not all zero.
Restoring the row factors $a^{N+t}$ and the column factors $a^{-i}$, the signed maximal minors of the matrix of~\eqref{q:eq:qsystem} are a common multiple of the $\beta_i$.
So $(\beta_i)$ spans its kernel, and~\eqref{q:eq:qvalue} follows from~\eqref{q:eq:qsystem}.
Here $\beta_0=c_0\operatorname{per}C_{\hat0}>0$, and $\beta/\beta_0=\prod_j(1-\xi_j)>0$, where $\xi_j\in(0,1/a)$ are the zeros of the reversed denominator, by Proposition~\ref{h:pr:markov}.

(b) We show that $\Pi_{N,r}$ times every term of every permanent $\operatorname{per}C_{\hat\imath}$ is an integer.
Treat the base as an indeterminate $\xi$, fix $d\ge1$, and write $r=ud+s$ with $0\le s<d$.
In the residue classes modulo $d$ the column labels $0,\dots,r$ occur with multiplicities $C_j=u+\mathbf 1_{j\in J}$, $J=\{0,\dots,s\}$, and the row labels $N+1,\dots,N+r$ with multiplicities $R_j=u+\mathbf 1_{j\in I}$, where $I$ consists of the classes of $N+1,\dots,N+s$.
The factor $\xi^{N+t-i}-1$ is divisible by $\Phi_d$ exactly when $N+t\equiv i\pmod d$.
A term of a permanent uses an injective assignment of columns to the $r$ rows, so it has at most $\sum_j\min(R_j,C_j)=ud+|I\cap J|$ factors divisible by $\Phi_d$.
In the numerator $\prod_{t,i}(\xi^{N+t-i}-1)$ of $\Pi_{N,r}$ the multiplicity of $\Phi_d$ is $\sum_jR_jC_j=du^2+u(2s+1)+|I\cap J|$.
In its denominator $\prod_{j\le r}(\xi^j-1)^{2(r-j)+1}$ it is $\sum_{k=1}^u(2(r-kd)+1)=du(u-1)+u(2s+1)$.
The difference is $ud+|I\cap J|\ge0$, so $\Pi_{N,r}$ and $\Pi_{N,r}$ times each term of each permanent are products of cyclotomic polynomials, and the $B_i$ are integers.

For the size, the exponents $N+t-j$ in a term of $\operatorname{per}C_{\hat\imath}$ add up to $Nr+i$.
So $a^i\operatorname{per}C_{\hat\imath}=a^{-Nr}\operatorname{per}\bigl((1-a^{-(N+t-j)})^{-1}\bigr)_{\hat\imath}$, whose $r!$ terms lie in $[1,L^{-1}]$, since $N+t-j\ge t$.
With $a^{Nr}\le c_0\le L^{-1}a^{Nr}$ from Lemma~\ref{q:le:pair}(d), this gives $r!\le\beta_0\le L^{-2}r!$.
Next list the zeros $\xi_j$ in decreasing order.
Multiplication by $X$, compressed to the polynomials of degree less than $r$ with the inner product $\mu(fg)$ of Lemma~\ref{q:le:gram}, is self-adjoint, and $p/(X-\xi_j)$ is an eigenvector with eigenvalue $\xi_j$.
The span of the eigenvectors for $\xi_1,\dots,\xi_j$ contains a nonzero $f$ vanishing at $q,\dots,q^{j-1}$.
Its Rayleigh quotient $\mu(Xf^2)/\mu(f^2)$ is at least $\xi_j$ and at most $q^j$, since $f^2\mu$ lives on the nodes $q^i$ with $i\ge j$.
So $\xi_j\le a^{-j}$, $L\le\beta/\beta_0\le1$, and $B_*=\Pi_{N,r}\beta\asymp_ar!\,\Pi_{N,r}$.
Finally $\log_a(a^k-1)=k+O(a^{-k})$, the numerator of $\Pi_{N,r}$ has total degree $r(r+1)(N+\frac12)$ with a bounded total error, and the denominator has total degree $r(r+1)(2r+1)/6$ with error $O_a(r)$.

(c) The identity is Lemma~\ref{q:le:gram}.
For the upper bound take $f=\prod_{k\le r}(X-q^k)/(1-q^k)$, so that $f(1)=1$ and $f(q^i)=0$ for $i\le r$.
For $i>r$, $|f(q^i)|\le\prod_{k\le r}q^k/(1-q^k)\le L^{-1}q^{r(r+1)/2}$, so
\[
\nu(f^2)\le\frac{q^{r(r+1)}}{L^2(1-q)}\sum_{i>r}iq^{(n+1)i}\le C_a(r+1)q^{(n+1)(r+1)+r(r+1)}=C_a(r+1)a^{-K}.
\]
For the lower bound, Proposition~\ref{h:pr:markov} at $z=1$ and its proof give $Z-\mathcal A_{N,r}\ge\mu(p^2)$, where $p$ is the monic reversed denominator.
Put $x_k=q^k$ and $\pi_k=\prod_{j\le r+1,\,j\ne k}(x_k-x_j)$.
The divided difference of order $r$ of the monic polynomial $p$ at $x_1,\dots,x_{r+1}$ gives $1=\sum_{k\le r+1}p(x_k)/\pi_k$.
By the Cauchy--Schwarz inequality, $1\le\mu(p^2)\sum_{k\le r+1}\bigl(kq^{(n+1)k}\pi_k^2\bigr)^{-1}$.
Since $|x_k-x_j|=q^{\min(j,k)}(1-q^{|j-k|})$ and each gap occurs at most twice, $kq^{(n+1)k}\pi_k^2\ge L^4kq^{\phi(k)}$ with $\phi(k)=(n+1)k+k(2r+1-k)$.
Here $\phi(r+1)=K$ and $\phi(r+1)-\phi(k)=(r+1-k)(n+1+r-k)\ge r+1-k$.
So the last sum is at most $L^{-4}a^K\sum_{k\le r+1}q^{r+1-k}/k\le C_aa^K/(r+1)$, splitting the sum at $k=(r+1)/2$, and $\mu(p^2)\ge(r+1)a^{-K}/C_a$.

(d) Every $a^j-1$ with $j\le N$ divides $D_N$, so $D_N^2Z_{N-i}$ is an integer, and $U/W=\mathcal A_{N,r}$ by~\eqref{q:eq:qvalue}.
So $u=U/g$ and $v=W/g$, and the formula for $\log_av$ follows from~(b).
Finally $\mathcal E_{N,r}=v(Z-\mathcal A_{N,r})$, and~(c) gives the last formula.
\end{proof}

For small orders the reduced denominator is governed by the squared form of Theorem~\ref{l:th:signed}.

\begin{lemma}[Squared Lambert sums]\label{q:le:sqlambert}
Uniformly for $k\ge1$, $\log_a\operatorname{den}Z_k=2\log_aD_k+O_a(k\log(2k))=6k^2/\pi^2+O_a(k\log(2k))$.
\end{lemma}

\begin{proof}
Let $k\ge2$, so that $\operatorname{den}Z_k\mid D_k^2$.
By the proof of Theorem~\ref{l:th:signed}, $\log_aD_k=W(k)+O_a(k)$, and $W(k)=3k^2/\pi^2+O(k\log(2k))$ by the proof of Corollary~\ref{l:co:random}.
For the lower bound sort the primes as in the proof of Theorem~\ref{l:th:signed}.
The orders $d\le\sqrt k$ cost $O_a(k)$, and the primes not of the order of their cyclotomic factor cost $O_a(k\log(2k))$, now counted twice.
Let $p$ be an odd prime with $\operatorname{ord}_p(a)=d$, $\sqrt k<d\le k$, and put $z=a^d-1$, $e=v_p(z)$ and $M=\lfloor k/d\rfloor<p$.
By Lemma~\ref{l:le:alloc}, $v_p(D_k^2)=2e$.
For $d\nmid j$ the moment $m_j$ is $p$-integral, so $z^2m_j\equiv0\pmod{p^{2e}}$.
For $j=ld$ with $l\le M$,
\[
z^2m_{ld}=\frac{z^2(1+z)^l}{((1+z)^l-1)^2}=\frac{(1+z)^l}{l^2(1+\frac{l-1}2z+O(z^2))^2}=\frac{1+z}{l^2}+O(z^2),
\]
with a $p$-integral remainder, since $l$ is a unit.
So $z^2Z_k\equiv(1+z)H^{(2)}_M\pmod{p^{2e}}$, where $H^{(2)}_M=\sum_{l\le M}l^{-2}$ has a denominator prime to $p$.
As in the proof of Theorem~\ref{l:th:signed}, the loss at $p$ is $\min(2e,v_p(H^{(2)}_M))$.
The primes $p$ with $\operatorname{ord}_p(a)=d$ together lose at most $\log|\operatorname{num}H^{(2)}_M|\le\log(2L_M^2)\le8M\log2+\log2$, by Lemma~\ref{l:le:lcm}.
Summing over $d\le k$ gives $O(k\log(2k))$.
\end{proof}

\begin{theorem}[Sizes on the triangle]\label{q:th:qsize}
For $1\le r\le N$,
\[
\Bigl|\log_av-\frac{6N^2}{\pi^2}\Bigr|\le r(r+1)\Bigl(N-\frac{r-1}3\Bigr)+2Nr+O_a(N\log(2N)).
\]
In particular $\log_av$ and $\log_a\mathcal E_{N,r}$ are $(6/\pi^2+o(1))N^2$ when $r=o(\sqrt N)$, and $\mathcal E_{N,r}\ge a^{cN^2}$ for some $c>0$ along every sequence with $\limsup r/\sqrt N<\sqrt6/\pi$.
\end{theorem}

\begin{proof}
The upper bound follows from Theorem~\ref{q:th:qzeta}(b),(d) with $g\ge1$, and Lemma~\ref{q:le:sqlambert}, since $\log_a(r!)=O(N\log(2N))$.
For the lower bound, \eqref{q:eq:qvalue} gives $\mathcal A_{N,r}-Z_N=-\sum_iB_i(Z_N-Z_{N-i})/B_*$, whose denominator divides $B_*\prod_{N-r<j\le N}(a^j-1)^2$.
Since $\operatorname{den}x\mid\operatorname{den}(x+y)\operatorname{den}y$, applied with $x=Z_N$ and $y=\mathcal A_{N,r}-Z_N$,
\[
\log_av\ge\log_a\operatorname{den}Z_N-\log_aB_*-2\sum_{N-r<j\le N}j,
\]
and Lemma~\ref{q:le:sqlambert} with Theorem~\ref{q:th:qzeta}(b) gives the lower bound.
For the consequences, $\log_a\mathcal E_{N,r}=\log_av-K+O(\log N)$, and if $r=o(\sqrt N)$ the right side of the display and $K$ are $o(N^2)$.
If $r^2\le(6/\pi^2-\epsilon)N$, then $\log_a\mathcal E_{N,r}\ge6N^2/\pi^2-r^2N(1+o(1))-O(N^{3/2})\ge\epsilon N^2/2$ for large $N$.
\end{proof}

For larger $r$ the factor $\Pi_{N,r}$ has $\log_a\Pi_{N,r}=r(r+1)(N-(r-1)/3)+O_a(r)$, and the only unknown is the cancellation $g$ of Theorem~\ref{q:th:qzeta}(d), which can be genuine.
At $(a,N,r)=(2,4,4)$ the coefficients $B_i$ have the common factor $4$ and $g=252$, and at $(a,N,r)=(22,15,4)$ both $\gcd_iB_i$ and $g$ equal $328=8\cdot41$, where $41$ divides neither $a$ nor any $a^j-1$ with $j\le N+r$, since $22$ has order $40$ modulo $41$.
These values come from exact rational computation, and they are finite controls only.

\subsection{Rows with an exponential saving}\label{q:su:qcount}

We do not determine $g$, but a fixed fractional saving below $K$ can still occur only on few rows.
Two distinct reduced values with small denominators approximate $\zeta_q(2)$ well in $\R$, and at each prime of $a$ they approximate one $p$-adic number to order about $eK$.
Their cross determinant is then a nonzero integer that is too divisible.
The $p$-adic approximation holds outside a logarithmic set of rows, and its proof is the main work of this subsection.

\begin{theorem}[Rows with an exponential saving]\label{q:th:qcount}
Fix $a\ge2$ and $\epsilon>0$.
For $N_0\ge1$, at most $O_{a,\epsilon}(\log(2N_0))$ rows $1\le r\le N\le N_0$ satisfy
\begin{equation}\label{q:eq:saving}
\log_av\le(1-\epsilon)(N+1)(r+1).
\end{equation}
\end{theorem}

The theorem concerns the reduced denominator $v$, and its proof uses no estimate of $g$.

\begin{corollary}[Regular scales]\label{q:co:qregular}
Fix $a\ge2$ and $Z=\zeta_q(2)$ with $q=1/a$.
There is no selection of ordinary reduced rows, each used at most a uniformly bounded number of times, and positive scales $t_j\to\infty$ with $t_{j+1}/t_j\to1$, such that for some $C,c>0$ one has $\log_av_j\le Ct_j$ and $\log_a(v_jZ-u_j)\le-ct_j$ eventually.
In particular the usual regular-scale exponential linear-form criterion cannot furnish an irrationality-measure bound from these reduced rows.
\end{corollary}

So arguments of this kind with the ordinary reduced rows cannot improve on the bound $\mu(\zeta_q(2))\le10\pi^2/(5\pi^2-24)$ of Smet and Van Assche~\cite[Theorem~1.1]{SmetVanAssche}.
The proof uses that bound only to know that $\mu(\zeta_q(2))$ is finite.
Irregular scales and other approximants are outside the corollary.
Theorem~\ref{q:th:qcount} also allows isolated rows with bounded $\mathcal E_{N,r}$ on arbitrarily large scales, so the uniform question of Section~\ref{se:open} below remains open.

Throughout the rest of this subsection $p$ is a prime dividing $a$ and $e=v_p(a)$.
We write $\mathbb Z_p\subset\mathbb Q_p\subset\mathbb C_p$ for the $p$-adic integers, the $p$-adic numbers and the completed algebraic closure, with $|x|_p=p^{-v_p(x)}$.
In $\mathbb Q_p$ we have $m_j=a^j/(1-a^j)^2=\sum_{i\ge1}ia^{ij}$ and $v_p(m_j)=ej$, so $Z^{(p)}=\sum_{j\ge1}m_j$ converges in $\mathbb Q_p$.
For a partition $\lambda$ we write $\ell(\lambda)$ for its length, $|\lambda|$ for its size, $\lambda'$ for the conjugate partition, $h(c)$ for the hook length of a cell $c$, and
\[
\varsigma_n(\lambda)=(n+1)|\lambda|+2\sum_i(i-1)\lambda_i\ge\ell(\lambda)\bigl(n+\ell(\lambda)\bigr).
\]
The lower bound is attained by $\lambda=(1^\ell)$.
We use the classical description of hook lengths.
Fix $s\ge\ell(\lambda)$ and put $\chi_i=\lambda_i+s-i$ for $i\le s$.
Walk along the boundary of the diagram, padded to $s$ rows, from the bottom left corner to the top right corner, and number the unit steps $0,1,\dots,\lambda_1+s-1$.
The vertical steps get the numbers $\chi_i$, the horizontal steps get the numbers $y_j=s-1+j-\lambda'_j$, and $h(i,j)=\chi_i-y_j$.
So the hook lengths in row $i$ are the numbers $\chi_i-y$ over the horizontal steps $y<\chi_i$, and together with the numbers $\chi_i-\chi_k$, $k>i$, they are $1,\dots,\chi_i$.

\begin{lemma}[The $p$-adic error]\label{q:le:padic}
Let $1\le r\le N$ and $s\ge1$.
For a partition $\lambda$ with $\ell=\ell(\lambda)\le s$ put
\[
\psi^\pm_s(\lambda)=a^{\varsigma_n(\lambda)}\prod_{(i,j)\in\lambda}\Bigl(\frac{1-a^{s+j-i}}{1-a^{h(i,j)}}\Bigr)^2\prod_{i=1}^{\ell}\frac{s+1-i+\lambda_i}{s+1-i}\Bigl(\frac{1-a^{s+1-i+\lambda_i}}{1-a^{s+1-i}}\Bigr)^{\pm1},
\]
and $\Upsilon^\pm_s=\sum_{\ell(\lambda)\le s}\psi^\pm_s(\lambda)$, a convergent sum in $\mathbb Q_p$.
\begin{enumerate}
\item[(a)] $\Upsilon^+_r\ne0$ and
\[
Z^{(p)}-\mathcal A_{N,r}=\frac{(r+1)a^K}{1-a^{r+1}}\cdot\frac{\Upsilon^-_{r+1}}{\Upsilon^+_r}.
\]
\item[(b)] For the empty partition $\psi_s^\pm(\emptyset)=1$. If $\ell\ge1$, then $v_p(\psi^\pm_s(\lambda))\ge e\varsigma_n(\lambda)-v_p\bigl(s(s-1)\cdots(s-\ell+1)\bigr)$, and $v_p(s(s-1)\cdots(s-\ell+1))\le\log_ps+v_p((\ell-1)!)$.
Hence $v_p(\psi^\pm_s(\lambda))\ge e\ell(n+\ell)-\log_ps-\ell+1\ge-\log_ps$ and $v_p(\psi^\pm_s(\lambda))\ge|\lambda|\,(e(n+1)-\log_ps)$.
\item[(c)] $v_p(\Upsilon^-_{r+1})\ge-\log_p(r+1)$.
If $e(n+1)>\log_p(r+1)$, then $v_p(Z^{(p)}-\mathcal A_{N,r})=eK+v_p(r+1)$.
If $\theta\ge1$, $e(n+1)\ge\theta+\log_p(r+1)$ and $r+1\ge\theta$, then $Z^{(p)}-\mathcal A_{N,r}\in a^K\bigl(r+1+p^\theta\mathbb Z_p\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mu_p(f)=\sum_iia^{(n+1)i}f(a^i)$ and $\nu_p(f)=\mu_p(f/(1-X))$ for polynomials $f$, both convergent in $\mathbb Q_p$.
Since $\mu_p(X^k)=m_{n+k+1}$, the Gram matrix of $\nu_p$ on the basis of Lemma~\ref{q:le:gram} has the same rational entries $z_j$ and $H_{ij}$ as that of $\nu$, and the corner $\nu_p(1)=\sum_{k>n}m_k=Z^{(p)}-Z_n$.
The matrix $H$ is the Gram matrix of a positive functional, so $\det H>0$.
By Lemma~\ref{q:le:gram}, $Z^{(p)}-\mathcal A_{N,r}=Z^{(p)}-Z_n-z^{\mathsf T}H^{-1}z$ is the quotient of the two Gram determinants.
The change from $1,X,\dots,X^r$ to that basis has determinant $\pm1$.
So the numerator is the Gram determinant of the weights $\varpi^-(i)=ia^{(n+1)i}/(1-a^i)$ at the nodes $a^i$ on $1,\dots,X^r$, and $\det H$ is that of the weights $\varpi^+(i)=ia^{(n+1)i}(1-a^i)$ on $1,\dots,X^{r-1}$.
By the Cauchy--Binet formula, which applies since the terms tend to $0$ in $\mathbb Q_p$, a Gram determinant of size $s$ is the sum over $i_1>\dots>i_s\ge1$ of $\prod_k\varpi(i_k)\prod_{k<l}(a^{i_k}-a^{i_l})^2$.
Write $i_k=s+1-k+\lambda_k$.
The term of $\lambda=\emptyset$ is nonzero, and for the weights $\varpi^\pm$ the quotient of the terms of $\lambda$ and $\emptyset$ is $\psi^\pm_s(\lambda)$.
Indeed $a^{i_k}-a^{i_l}=a^{i_l}(a^{i_k-i_l}-1)$ gives the power $a^{2\sum_l(l-1)\lambda_l}$, the weights give $a^{(n+1)|\lambda|}$ and the linear and weight ratios, and the row-by-row description of hook lengths gives
\[
\prod_{k<l\le s}\frac{1-a^{\chi_k-\chi_l}}{1-a^{l-k}}=\prod_{k=1}^{\ell}\frac{\prod_{m\le\chi_k}(1-a^m)}{\prod_{m\le s-k}(1-a^m)\prod_{j\le\lambda_k}(1-a^{h(k,j)})}=\prod_{(k,j)\in\lambda}\frac{1-a^{s+j-k}}{1-a^{h(k,j)}}.
\]
So $\det H=t_r^+\Upsilon^+_r$ and the numerator is $t_{r+1}^-\Upsilon^-_{r+1}$, where $t_s^\pm=\prod_{i\le s}\varpi^\pm(i)\prod_{1\le k<l\le s}(a^l-a^k)^2$.
Since $\prod_{k\le r}(a^{r+1}-a^k)^2=a^{r(r+1)}\prod_{j\le r}(1-a^j)^2$ and $(n+1)(r+1)+r(r+1)=K$, the quotient $t^-_{r+1}/t^+_r$ is $(r+1)a^K/(1-a^{r+1})$.

(b) For $x\ge1$ the number $1-a^x$ is a $p$-adic unit, and the numerators $s+1-i+\lambda_i$ are integers, which gives the first inequality.
Removing from $\ell$ consecutive positive integers one of maximal valuation leaves at most $\lfloor(\ell-1)/p^t\rfloor$ multiples of each $p^t$, which gives the second.
The remaining bounds follow from $\varsigma_n(\lambda)\ge\ell(n+\ell)$, $v_p((\ell-1)!)\le\ell-1$, and, for the last bound, from $\varsigma_n(\lambda)\ge(n+1)|\lambda|$, $\ell\le|\lambda|$ and the bound $\log_ps$ for each denominator factor.

(c) The first statement follows from (b), since the term of $\emptyset$ is $1$.
If $e(n+1)>\log_p(r+1)$, then by (b) every nonempty term in $\Upsilon^\pm_s$, $s\in\{r,r+1\}$, has positive valuation, so both are units, and (a) gives the valuation.
Under the last hypothesis every nonempty term has valuation at least $\theta$, so $\Upsilon^\pm_s\in1+p^\theta\mathbb Z_p$, and $(1-a^{r+1})^{-1}\in1+p^{r+1}\mathbb Z_p\subset1+p^\theta\mathbb Z_p$.
\end{proof}

For the large shifts we need a Taylor determinant that encodes the arithmetic of the same squared moments.
For $k\ge1$ and a partition $\lambda$ put $\kappa_\lambda(X)=X^{|\lambda|}a^{\varsigma_0(\lambda)}\prod_{c\in\lambda}(1-a^{h(c)})^{-2}$ and
\[
G_k(y,X)=y\sum_\lambda\kappa_\lambda(X)\prod_{i=1}^{\ell(\lambda)}\frac{k-i+\lambda_i+y}{k-i+y}.
\]
When $\ell(\lambda)\ge k$ the factor $i=k$ cancels the prefactor $y$, and the factors with $i\ne k$ are expanded at $y=0$.
This gives $G_k=y+\sum_{b\ge1,\,j\ge0}\omega_{b,j}X^by^j$ in $\mathbb Q[[X,y]]$, and there is a unique $f_k\in X\mathbb Q[[X]]$ with $G_k(f_k(X),X)=0$.
Iterating $f_k=-\sum\omega_{b,j}X^bf_k^j$ expresses $[X^d]f_k^b$ as a sum over ordered forests of $b$ rooted plane trees, with a label $b_v\ge1$ at each vertex $v$ and $\sum_vb_v=d$, of the products of the numbers $-\omega_{b_v,j_v}$, where $j_v$ is the number of children of $v$.
A forest has at most $d$ vertices, so $\sum_vj_v\le d-b$.
In turn $\omega_{b,j}$ is a sum over $\lambda$ of size $b$ and over the distributions of $y^j$ among the factors, at most $4^{b+j}e^{O(\sqrt b)}$ terms.
Each is $\pm a^{\varsigma_0(\lambda)}\prod_c(1-a^{h(c)})^{-2}$ times at most $b$ integers of modulus at most $k+b$ and the reciprocals of at most $b+j$ nonzero integers $k-i$ with $i\le\ell(\lambda)$.

\begin{lemma}[A Taylor determinant]\label{q:le:taylor}
Fix an integer $w\ge2$.
For all sufficiently large $M\equiv1\pmod{w!}$ and all $1\le k\le M$, the determinant
\[
\Xi_{M,k,w}=\det\bigl([X^d]X^jf_k^b\bigr)_{0\le d<wM;\ 0\le j<M,\ 0\le b<w}
\]
is nonzero, and its valuation at every prime is at most $C_{a,w}M^3$.
\end{lemma}

\begin{proof}
\emph{Hooks.}
For a partition $\lambda$ and $t\ge1$, at most $|\lambda|/t$ cells have hook length divisible by $t$.
Indeed, take $s=\ell(\lambda)$.
By the description of hook lengths, such cells in row $i$ correspond to the horizontal steps $y<\chi_i$ with $y\equiv\chi_i\pmod t$.
In each residue class modulo $t$, slide the vertical steps down to the lowest positions of the class, keeping their order.
The total displacement is $t$ times the number of such cells.
It equals $\sum_i\chi_i$ minus a sum of $s$ distinct nonnegative integers, so it is at most $\sum_i\chi_i-s(s-1)/2=|\lambda|$.
Applied with $t=1,\dots,b$ this also shows that $\prod_{c\in\lambda}(a^{h(c)}-1)$ divides $\prod_{t\le b}(a^t-1)$ for $|\lambda|=b$, since the cyclotomic factor $\Phi_t(a)$ occurs at most $\lfloor b/t\rfloor$ times on the left.

\emph{Size.}
The entries use $[X^{d'}]f_k^b$ with $d'<wM$, so the vertex labels and the partitions have size less than $wM$, and the integers $k-i$ have modulus less than $2wM$.
By the hook divisibility, the inequality $\sum_v\lfloor b_v/t\rfloor\le\lfloor d/t\rfloor$ and the forest expansion, $\mathcal D=L_{2wM}^{2wM}\prod_{t<wM}(a^t-1)^2$ is a common denominator of all entries, and $\log\mathcal D=O_{a,w}(M^2)$ by Lemma~\ref{l:le:lcm}.
Each term of the expansion has modulus at most $a^{\sum_v b_v^2}(2wM)^{2wM}$, and there are $e^{O_w(M\log(2M))}$ terms.
So $\mathcal D^{wM}\Xi_{M,k,w}$ is an integer of modulus $e^{O_{a,w}(M^3)}$, and the valuation bound follows once $\Xi_{M,k,w}\ne0$.

\emph{A prime of order $M$.}
By the theorem of Bang and Zsigmondy~\cite{Bang1886,Zsigmondy1892}, for $M>6$ the number $a^M-1$ has a prime factor $P$ that divides no $a^j-1$ with $j<M$, so $\operatorname{ord}_P(a)=M$.
Then $P=tM+1$, and $t\ge w$: for $1\le t<w$ the number $t+1$ divides $w!$, so $tM+1\equiv t+1\equiv0\pmod{t+1}$.
Hence $P>wM$, and every integer $k-i$ above is a $P$-unit.
Put $b_P=v_P(a^M-1)$.
For $j<wM$, $v_P(a^j-1)$ is $b_P$ if $M\mid j$ and $0$ otherwise.
By the hook count, $v_P([X^d]f_k^b)\ge-2b_P\lfloor d/M\rfloor$ for $d<wM$, since $\sum_v\lfloor b_v/M\rfloor\le\lfloor d/M\rfloor$.
In $[X^M]f_k$ every term is $P$-integral except a one-vertex term with $\lambda$ a hook $(M-l+1,1^{l-1})$, whose other hook lengths are less than $M$.
Its $y^0$ coefficient is $\lambda_k\prod_{i\ne k}(k-i+\lambda_i)/(k-i)$ if $l\ge k$ and $0$ if $l<k$.
For $l>k$ it vanishes by the factor $i=k+1$, where $\lambda_{k+1}=1$.
For $l=k$ it equals $M$, by telescoping, also for $k=1$.
So $v_P([X^M]f_k)=-2b_P$.

\emph{Triangularity.}
Multiply the row $d=tM+i$, $0\le i<M$, $0\le t<w$, by $(a^M-1)^{2t}$, so that the matrix is $P$-integral.
Group the rows by $i$ and the columns by $j$.
For $i<j$ the entry at index $tM+i-j$ has valuation at least $2b_P$, so these blocks vanish modulo $P$.
In the diagonal block $i=j$ the entry $(t,b)$ is $(a^M-1)^{2t}\sum\prod_{l\le b}[X^{d_l}]f_k$ over $d_1+\dots+d_b=tM$ with $d_l\ge1$.
A product reaches the valuation $-2b_Pt$ only if $\sum_l\lfloor d_l/M\rfloor=t$, that is, only if every $d_l$ is a positive multiple of $M$.
This is impossible for $t<b$, and for $t=b$ it leaves the unit $((a^M-1)^2[X^M]f_k)^b$.
So the scaled determinant is a $P$-adic unit, and $\Xi_{M,k,w}\ne0$.
\end{proof}

\begin{lemma}[The $p$-adic contact]\label{q:le:qcontact}
There is $C_a$ such that for $N_0\ge1$, outside a set of $O_a(\log(2N_0))$ rows with $N\le N_0$, every row satisfies $v_p(Z^{(p)}-\mathcal A_{N,r})\ge eK-C_a\log^2(2N)$ for every prime $p\mid a$.
\end{lemma}

\begin{proof}
Fix $p$.
By Lemma~\ref{q:le:padic}(c) the claim holds when $e(n+1)>\log_p(r+1)$.
The rows with bounded $r$ and bounded $n$ are finitely many.
For $\eta=2^t$ with an integer $t\ge0$ consider the block $p^{\eta/2}<r\le p^\eta$, where $\log_p(r+1)\le\eta+1$, so only $0\le n\le\eta+1$ matter.
We show that at most $O_a(\eta)$ rows of the block, for large $\eta$, have $v_p(\Upsilon^+_r)\ge4\eta^2$.
Outside them Lemma~\ref{q:le:padic}(a),(c) gives $v_p(Z^{(p)}-\mathcal A_{N,r})\ge eK-\eta-1-4\eta^2$, and summing $O_a(\eta)$ over the blocks with $p^{\eta/2}<N_0$ proves the lemma.

\emph{Reduction to a polynomial.}
Put $\kappa_\lambda=\kappa_\lambda(a^n)$, $Y^{\underline j}=Y(Y-1)\cdots(Y-j+1)$, and for $j\ge1$
\[
\mathcal P_j(Y)=\sum_{\ell(\lambda)\le j}\kappa_\lambda\prod_{i\le\ell(\lambda)}(Y+1-i+\lambda_i)\prod_{\ell(\lambda)<i\le j}(Y+1-i).
\]
This is a polynomial of degree $j$ over $\mathbb Z_p$ with leading coefficient in $1+p\mathbb Z_p$.
Then $v_p(\Upsilon^+_r-\mathcal P_{3\eta}(r)/r^{\underline{3\eta}})\ge5\eta^2$ for large $\eta$.
Indeed the terms of $\Upsilon^+_r$ with $\ell(\lambda)>3\eta$ have valuation at least $\ell^2-\eta-1-\ell>5\eta^2$ by Lemma~\ref{q:le:padic}(b).
For $\ell(\lambda)\le3\eta$, $\psi^+_r(\lambda)$ is the corresponding term of $\mathcal P_{3\eta}(r)/r^{\underline{3\eta}}$ times a factor in $1+p^{r+1-3\eta}\mathbb Z_p$, and it has valuation at least $-\eta-1$, while $r+1-3\eta-\eta-1>5\eta^2$.
So $v_p(\Upsilon^+_r)\ge4\eta^2$ implies $v_p(\mathcal P_{3\eta}(r))\ge4\eta^2$.
Since $\mathcal P_{3\eta}$ is a unit times the product of $Y-\rho$ over its $3\eta$ roots $\rho\in\mathbb C_p$, which are integral, some root satisfies $|r-\rho|_p<p^{-\eta}$.
Two integers $r\ne r'$ of the block have $v_p(r-r')<\eta$, so each root serves at most one $r$.

\emph{Small shifts.}
Let $n\le C\sqrt\eta$ for a constant $C$ fixed below.
Put $J=\lceil4\sqrt\eta\rceil$, $\tau=\lceil\log_p(3\eta+1)\rceil$ and $Q=\mathcal P_J\prod_{J<i\le3\eta}(Y+1-i)$.
Every term of $\mathcal P_{3\eta}-Q$ comes from a $\lambda$ with $J<\ell(\lambda)\le3\eta$, so it is an integral polynomial times $\kappa_\lambda$, and $v_p(\kappa_\lambda)\ge(J+1)^2$.
Distinct integers in $[0,3\eta)$ are more than $p^{-\tau}$ apart, so at most $J$ of the centers $c=i-1$, $J<i\le3\eta$, lie within $p^{-\tau}$ of a root of $\mathcal P_J$.
At every other center, on the circle $|Y-c|_p=p^{-\eta-2}$ in $\mathbb C_p$ we have
\[
v_p(Q(Y))<\eta+2+\tau J+v_p((3\eta)!)<(J+1)^2
\]
for large $\eta$.
After the substitution $Y=c+p^{\eta+2}u$ the polynomial $Q$ has a unique coefficient of maximal absolute value, the linear one, and this persists after adding $\mathcal P_{3\eta}-Q$.
So $\mathcal P_{3\eta}$ has exactly one root in the disk $|Y-c|_p\le p^{-\eta-2}$, by counting roots in the closed unit disk with the Gauss norm.
Such a root serves no $r$, since $0<r-c\le p^\eta$ gives $v_p(r-c)\le\eta$.
The disks are disjoint, so at most $2J$ roots remain, and the shifts $n\le C\sqrt\eta$ cost $O_a(\eta)$ rows.

\emph{Large shifts: a contact for an implicit function.}
Let $C\sqrt\eta<n\le\eta+1$ and $v_p(\Upsilon^+_r)\ge4\eta^2$.
Some nonempty term of $\Upsilon^+_r$ then has valuation at most $0$, and by the reduction its length $\ell$ is at most $3\eta$.
By Lemma~\ref{q:le:padic}(b) some $k\le\ell$ has $v_p(r+1-k)\ge e\ell(n+\ell)-(\ell-1)\ge en\ell$, and $en\ell\le\eta+1$ gives $k\le2\eta/n$.
Such a $k$ is unique, since $p^{en}>3\eta$.
Put $z=r+1-k$, so that $v_p(z)\ge en$.
Let $G_{k,\eta}$ and $f_{k,\eta}$ be defined as $G_k$ and $f_k$ with only the partitions of length at most $3\eta$.
Their coefficients have $v_p(\omega_{b,j})\ge-(b+j)\tau$, since the hook factors are units, so $v_p([X^d]f_{k,\eta}^b)\ge-2d\tau$ by the forest expansion.
At $X=a^n$ the map $y\mapsto G_{k,\eta}(y,a^n)-y$ is a strict contraction of the disk $v_p(y)>\tau$ into itself.
Indeed $v_p(\omega_{b,j}a^{nb})\ge enb-(b+j)\tau$, and $y^j-y'^j$ is $y-y'$ times a sum of valuation at least $(j-1)\tau$, so the gain is at least $enb-(b+1)\tau>0$.
So $f_{k,\eta}(a^n)$ converges to the unique zero in that disk, and $v_p(G_{k,\eta}(z,a^n))=v_p(z-f_{k,\eta}(a^n))$, where the expansions in $y$ converge at $z$ since $v_p(z)>\tau$.
Since $G_{k,\eta}(z,a^n)=z\,\mathcal P_{3\eta}(r)/r^{\underline{3\eta}}$,
\begin{equation}\label{q:eq:implicit}
v_p\bigl(r+1-k-f_{k,\eta}(a^n)\bigr)\ge4\eta^2.
\end{equation}
For fixed $(k,n)$ at most one $r$ of the block satisfies~\eqref{q:eq:implicit}.

\emph{Large shifts: interpolation.}
Let $\gamma=\log_pa$, choose an integer $w\ge8\gamma/e+4$ and choose $A\ge2\,w!$ sufficiently large in terms of $a,w$ that $M\ge A/2$ exceeds the threshold in Lemma~\ref{q:le:taylor} and $wM\ge20$. Let $C$ be large in terms of $a,w,A$.
Group the shifts in intervals $[T,1.1T)$ with $C\sqrt\eta\le T\le\eta+1$.
Fix $k\le2\eta/T$, let $M\equiv1\pmod{w!}$ be least with $M\ge A\eta/T$, so that $k\le M\le2A\eta/T$ and $wM\le3\eta$ for large $\eta$, and put $M_1=\lceil3wM/4\rceil$.
Suppose that $2wM$ distinct shifts $n_i$ in the interval have rows with~\eqref{q:eq:implicit}, and put $x_i=a^{n_i}$ and $z_i=r_i+1-k$.
Consider the integer matrix with rows indexed by $i$ and columns $(x_i^jz_i^b)_i$, $0\le j<M$, $0\le b<w$.
Take a minor of order $M_1$.
Replacing each $z_i$ by $f_{k,\eta}(x_i)$ changes it by a multiple of $p^{4\eta^2}$.
After the replacement, expand each column in powers of $x_i$.
Only distinct powers survive, so the minor has valuation at least $(eT-2\tau)M_1(M_1-1)/2$.
This bound is less than $4\eta^2$, since $T(wM)^2=O_a(\eta^{3/2})$, so it also holds for the original minor.
A nonzero minor has $\log_p$ of its modulus at most
\[
\log_p(M_1!)+M\eta\frac{w(w-1)}2+1.1\gamma Tw\frac{M(M-1)}2,
\]
by summing the exponents of $x_i$ and $z_i\le p^\eta$ over all columns.
Dividing by $eT(wM)^2$, the real upper bound is at most $1/(2eA)+0.55\gamma/(ew)+o(1)<1/8$ for large $\eta$. The lower bound after the same division is at least
\[
\left(1-\frac{2\tau}{eT}\right)\left(\frac9{32}-\frac3{8wM}\right)>\frac15,
\]
since $wM\ge20$ and $2\tau/(eT)\le1/10$ for large $\eta$.
Since the valuation of a nonzero integer is at most $\log_p$ of its modulus, every such minor vanishes, and the rank is less than $M_1$.
The kernel in $\mathbb Z_p^{wM}$ is saturated, so a basis of it of size at least $wM-M_1+1$ extends to a basis of $\mathbb Z_p^{wM}$.

For a kernel vector $(c_{jb})$ put $R(X)=\sum c_{jb}X^jf_{k,\eta}(X)^b$.
Then $v_p([X^d]R)\ge-2d\tau$ and $v_p(R(x_i))\ge4\eta^2$ for all $i$.
We claim that $v_p([X^d]R)\ge wMeT/2$ for $d<wM$.
Put $X=p^{2\tau+1}Y$ and $y_i=x_ip^{-2\tau-1}$.
Then $\tilde R(Y)=R(p^{2\tau+1}Y)$ has integral coefficients tending to $0$, and $v_p(y_i-y_{i'})\le1.1eT$ for $i\ne i'$.
The Lagrange interpolant of $\tilde R$ at the $2wM$ points has coefficients of valuation at least $4\eta^2-2.2wMeT$.
The difference vanishes at every $y_i$, and division by the factors $Y-y_i$ keeps integral coefficients tending to $0$, by the formula for $Y^m-y^m$.
So the difference is $\prod_i(Y-y_i)$ times such a series, and its coefficient of degree $d<wM$ has valuation at least $(2wM-d)(eT-2\tau-1)$.
Undoing the substitution loses at most $wM(2\tau+1)$, which proves the claim for large $\eta$.

The coefficients of degree less than $wM$ of the functions $X^jf_k^b$ form the matrix of $\Xi_{M,k,w}$, since $wM\le3\eta$.
Change its columns by the unimodular basis.
At least $wM-M_1+1\ge wM/4$ columns have entries of valuation at least $wMeT/2$, and the others at least $-2wM\tau$.
So $v_p(\Xi_{M,k,w})\ge(wM)^2(eT/8-2\tau)$.
This contradicts Lemma~\ref{q:le:taylor} once $C$ is large, since $T/M\ge T^2/(2A\eta)\ge C^2/(2A)$.
Hence each interval has fewer than $2wM=O_a(\eta/T)$ shifts for each of the $O(\eta/T)$ values of $k$, hence $O_a((\eta/T)^2)$ rows.
Summing over the intervals gives $O_a(\eta)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{q:th:qcount}]
We may assume $\epsilon<1$.
By Theorem~\ref{q:th:qsize}, for large $N$ the rows with $r\le\sqrt N/2$ have $\log_a\mathcal E_{N,r}>0$, hence $\log_av>K-\log_a(r+1)-O_a(1)$, and they violate~\eqref{q:eq:saving}.
For the other rows $K\le(4r^2+1)(r+1)$, so $r\gg_aK^{1/3}$.
By Theorem~\ref{q:th:qzeta}(c) there is $c_a\ge1$ with $c_a^{-1}(r+1)a^{-K}\le Z-\mathcal A_{N,r}\le c_a(r+1)a^{-K}$.
Group the remaining rows by $Y\le K<(1+\epsilon)Y$ with $Y$ large.
Since $K\le(N_0+1)^2$, there are $O_\epsilon(\log(2N_0))$ groups.

\emph{Distinct values.}
Let two rows of a group outside the set of Lemma~\ref{q:le:qcontact} satisfy~\eqref{q:eq:saving} and have distinct values $u_1/v_1$ and $u_2/v_2$, with $K_1\le K_2$.
The nonzero integer $u_1v_2-u_2v_1$ equals $v_1v_2\bigl((Z^{(p)}-\mathcal A_2)-(Z^{(p)}-\mathcal A_1)\bigr)$, so it has $p$-adic valuation at least $v_p(a)K_1-C_a\log^2(2K_2)$ for every $p\mid a$.
In $\R$ its modulus is at most $2c_a\sqrt{K_2}\,v_1v_2a^{-K_1}$.
Hence $\log_a(v_1v_2)\ge2K_1-O_a(\log^2(2K_2))$.
But~\eqref{q:eq:saving} gives $\log_a(v_1v_2)\le(1-\epsilon)(2+\epsilon)K_1=(2-\epsilon-\epsilon^2)K_1$, a contradiction for large $Y$.
So the rows of a group outside the exceptional set have one value.

\emph{Multiplicity.}
Let two rows of a group have the same value, with $K_1\le K_2$, and put $\delta=K_2-K_1$.
We treat separately the rows with $n<10\log_2(2Y)$ and those with $n\ge10\log_2(2Y)$.
The real estimate gives $a^{\delta}(r_1+1)/(r_2+1)\le c_a^2$.
If $n_1,n_2<10\log_2(2Y)$, then $r_l+1=\sqrt{K_l}+O(\log Y)$, so $\delta$ is bounded in terms of $a$.
In this range $K$ determines the row, since $(N+r+2)^2=4K+n^2$ and consecutive squares near $4K$ differ by more than $100\log_2^2(2Y)$, so the sum and the difference of $N+1$ and $r+1$ are determined.
If $n_1,n_2\ge10\log_2(2Y)$, put $\theta=\lfloor3\log_2(2Y)\rfloor$.
Then $r_l+1\ge\theta$ and $e(n_l+1)\ge\theta+\log_p(r_l+1)$ for large $Y$, since $r_l+1\le\sqrt{2Y}$.
Lemma~\ref{q:le:padic}(c) gives $a^{K_1}(r_1+1+\varepsilon_1)=a^{K_2}(r_2+1+\varepsilon_2)$ with $\varepsilon_l\in p^\theta\mathbb Z_p$, for every $p\mid a$.
As $p^\theta>r_l+1$, comparing valuations gives $v_p(a)\delta\le v_p(r_1+1)$ for every $p\mid a$, so $a^\delta\mid r_1+1$.
Then $r_1+1-a^\delta(r_2+1)$ is an integer divisible by $p^\theta$ and of modulus less than $4Y<p^\theta$, so $r_1+1=a^\delta(r_2+1)$.
The real estimate now gives $a^{2\delta}\le c_a^2$.
So the row of least $K$ determines the others through $\delta$, which is bounded.
These rows have $v_p(Z^{(p)}-\mathcal A)=v_p(a)K+v_p(r+1)$ by Lemma~\ref{q:le:padic}(c), so they lie outside the exceptional set.

Hence each group contains $O_a(1)$ rows with~\eqref{q:eq:saving} outside the set of Lemma~\ref{q:le:qcontact}, in each of the two ranges of $n$, and the theorem follows.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{q:co:qregular}]
Suppose such a selection exists, write $(N_j,r_j)$ for its rows and $K_j$ for $(N_j+1)(r_j+1)$, and let each row occur at most $B$ times.
Since $Z$ is irrational and $v_jZ-u_j\to0$, we have $v_j\to\infty$.
Fix $\lambda_0>10\pi^2/(5\pi^2-24)$.
By~\cite[Theorem~1.1]{SmetVanAssche}, $Z-u_j/v_j\ge v_j^{-\lambda_0}$ eventually, and Theorem~\ref{q:th:qzeta}(c) gives $Z-u_j/v_j\le c_a(r_j+1)a^{-K_j}$.
So $K_j\le\lambda_0Ct_j+O_a(\log K_j)$, and $K_j=O(t_j)$.
By Theorem~\ref{q:th:qzeta}(d), $K_j-\log_av_j\ge ct_j-O_a(\log K_j)$.
So the rows satisfy~\eqref{q:eq:saving} with a fixed $\epsilon>0$ for large $j$, and $N_j\le K_j=O(t_j)$.
By Theorem~\ref{q:th:qcount}, the number of indices $j$ with $t_j\le t$ is $O(B\log t)$.
But $t_{j+1}/t_j\to1$ gives $\log t_j=o(j)$, so taking $t=\max_{j\le J}t_j$ gives $J=O(B\log t)=o(J)$, a contradiction for large $J$.
\end{proof}
\section{The Feigenbaum resolvent and its companion}\label{se:application}

This section treats the example that motivates the paper: a scalar function attached to the period-doubling fixed point, together with a companion built from it.
We show that both have exactly the moment structure~\eqref{eq:moments}, so that the results of Sections~\ref{se:contracting}--\ref{se:blocks} apply.
The inputs about the operator are proved in the companion paper~\cite{Resolvent}, and we state each where it is used.
Subsections~\ref{p:su:heights} and~\ref{p:su:companion} draw the arithmetic consequences.
The section makes no arithmetic statement about the Taylor coefficients or about the Feigenbaum constants.

\subsection{The two functions}\label{p:su:functions}

Let $g$ be the even fixed point of period-doubling renormalization with a quadratic critical point, normalized by $g(0)=1$ and $g(g(qx))=qg(x)$ with $q=g(1)\in(-1,0)$.
Write $g(x)=f(x^2)$ and $a=-q=|q|$.
Numerically $a=0.3995\ldots$, and we use only $a<2/5$.
Let $\mathbf T$ be the derivative of the renormalization operator at $g$ with the scale held fixed, in the coordinate of~\cite[Sections~1 and~2]{Resolvent}, and let
\[
\mathcal R(z)=\bigl[(I-z\mathbf T)^{-1}1\bigr](1)=\sum_{k\ge0}d_kz^k,\qquad d_k=(\mathbf T^k1)(1).
\]
Thus $d_0=1$.
The companion is
\[
\mathcal C(z)=\frac{1-d_1z-1/\mathcal R(z)}{z^2},
\]
which is regular at $0$, as in~\cite[definition preceding Theorem~2]{Resolvent}.
In this section we keep the letters $R=P/Q$ for the Pad\'e approximant of Section~\ref{se:contracting}, and we write $\mathcal R$ and $\mathcal C$ for the two functions.

We use the following facts from~\cite{Resolvent}.
\begin{enumerate}
\item[(R1)] \emph{The pole census}~\cite[Theorem~1]{Resolvent}.
The function $\mathcal R$ is meromorphic in the plane and has only simple poles.
Its poles are $1/\delta$, where $\delta=4.669\ldots$ is the expanding eigenvalue, and the points $1/\lambda_m$, $m\ge1$.
Here $\lambda_m$ is real, $\lambda_m=q^{2l}$ for $m=2l+1$, and $\lambda_m<0$ for even $m$.
There are exactly ten eigenvalues of modulus greater than $1.6a^9$, namely $\delta,\lambda_1,\dots,\lambda_9$.
For every $m\ge6$ the eigenvalue $\lambda_m$ is the only eigenvalue in the annulus $(5/8)a^{m-1}\le|\lambda|\le(8/5)a^{m-1}$, and
\[
\Bigl|\frac{\lambda_m}{q^{m-1}}-1\Bigr|<0.005\quad(6\le m\le15),\qquad
\Bigl|\frac{\lambda_m}{q^{m-1}}-1\Bigr|<0.031\,(0.823)^{m-16}\quad(m\ge16).
\]
\item[(R2)] \emph{The amplitudes}~\cite[Theorem~1(e) and Proposition~5.5]{Resolvent}.
Every amplitude $\mathbf a_m=\lim_{z\to1/\lambda_m}(1-\lambda_mz)\mathcal R(z)$ is nonzero, and so is the amplitude $\mathbf a_\delta$ at $1/\delta$.
As $m\to\infty$,
\[
\mathbf a_m=C_*q^{m-1}m^{-3/2}\bigl(1+O(1/m)\bigr),\qquad C_*=\frac{2W_*(0)}{\sqrt{\pi\beta}}\ne0,
\]
where $\beta=-h'(1)$ for the branch $h$ of $f^{-1}$ with $h(1)=0$, and $W_*(0)\in(-0.12,-0.105)$ is the constant defined there.
\item[(R3)] \emph{The function between the poles}~\cite[Proposition~4.2(c), Lemma~5.2, Corollary~5.3 and Lemma~5.4]{Resolvent}.
Write $1/z=q^{m-1}\zeta$ and consider the band $5/8\le|\zeta|\le8/5$.
There is $m_1$ such that for $m\ge m_1$ there are functions $s,d,\psi,\varphi$ of $\zeta$, holomorphic on the band, with
\begin{equation}\label{p:eq:exact}
z\mathcal R(z)=\varphi(\zeta)+\frac{d(\zeta)\psi(\zeta)}{s(\zeta)}
\end{equation}
wherever $s(\zeta)\ne0$.
In the notation of~\cite{Resolvent}, the denominator is $s$, while $d=d_m^*$, $\psi=\mathcal EU$ and $\varphi=-\mathcal E Y_m$.
Uniformly on the band, with a constant $0<\vartheta<1$,
\begin{equation}\label{p:eq:asym}
s=1-\zeta+O(\vartheta^m),\quad s'=-1+O(\vartheta^m),\quad d=c_m+O(\vartheta^m),\quad \psi=-2+O(\vartheta^m),
\end{equation}
\begin{equation}\label{p:eq:phi}
\varphi=-B_*+2\sum_{j\ge0}(1-p_j)c_j+O(\vartheta^m),\qquad B_*=2q^2\varrho(1)\ne0 .
\end{equation}
Here $\varrho=1/h'$.
The numbers $c_j$ do not depend on $\zeta$, and $c_j=\tfrac12C_*j^{-3/2}(1+O(1/j))$.
The multipliers are $p_m=0$ and $p_j=(1-\zeta q^{m-j})^{-1}$ for $j\ne m$.
They satisfy $|1-p_j|\le4.45(0.4)^{m-j}$ for $j<m$ and $|p_j|\le4.45(0.4)^{j-m}$ for $j>m$.
These estimates follow directly from the displayed multiplier formula, $|q|<0.4$ and $5/8\le|\zeta|\le8/5$; see \cite[Lemma~4.1 and its proof]{Resolvent} for the comparison with the multipliers in the elimination.
The function $s$ has exactly one zero $\zeta_m$ in the band, and $\lambda_m=q^{m-1}\zeta_m$.
\end{enumerate}
The proofs of~(R1) and of the sign of $W_*(0)$ in~(R2) are computer assisted in~\cite{Resolvent}.
The other facts are proved there by analysis.

\subsection{The moment structure}\label{p:su:moments}

The functions $\mathcal R$ and $\mathcal C$ are meromorphic in the plane.
To show that they belong to the class~\eqref{eq:moments} we must also exclude an entire summand.
The next lemma does this by residues.

\begin{lemma}\label{p:le:residues}
Let $F$ be meromorphic in $\C$ and holomorphic at $0$, with $F(z)=\sum_ku_kz^k$ near $0$.
Suppose there are radii $\varsigma_m\uparrow\infty$ such that $F$ has no pole on $|z|=\varsigma_m$ and $\varsigma_m\max_{|z|=\varsigma_m}|F(z)|\le K$ for all $m$.
At a pole $1/\xi$ of order $\mu$ write the principal part as $\sum_{e=1}^{\mu}\beta_{\xi,e}(1-\xi z)^{-e}$ and put $P_\xi(k)=\sum_{e=1}^\mu\beta_{\xi,e}\binom{k+e-1}{e-1}$.
Then $P_\xi$ is a polynomial of degree exactly $\mu-1$, and for every $k\ge0$
\[
u_k=\lim_{m\to\infty}\sum_{|1/\xi|<\varsigma_m}P_\xi(k)\,\xi^k .
\]
\end{lemma}

\begin{proof}
The polynomial $\binom{k+e-1}{e-1}$ has degree $e-1$ in $k$, so $P_\xi$ has degree $\mu-1$.
By the residue theorem, $u_k+\sum_{|1/\xi|<\varsigma_m}\operatorname{Res}_{z=1/\xi}F(z)z^{-k-1}$ equals the integral of $F(z)z^{-k-1}/(2\pi i)$ over $|z|=\varsigma_m$, which is at most $K\varsigma_m^{-k-1}\to0$.
The rational function $(1-\xi z)^{-e}z^{-k-1}$ is $O(|z|^{-2})$ at infinity, so its residues at $1/\xi$ and at $0$ add up to zero, and the latter is $\binom{k+e-1}{e-1}\xi^k$.
Hence $\operatorname{Res}_{z=1/\xi}F(z)z^{-k-1}=-P_\xi(k)\xi^k$.
\end{proof}

For $m\ge1$ let $\Gamma_m$ be the circle $|z|=\tfrac56a^{1-m}$.
In the coordinate of~(R3) it is the circle $|\zeta|=6/5$, which lies in the band.

\begin{lemma}\label{p:le:circle}
There is $m_2\ge\max(10,m_1)$ such that for $m\ge m_2$ the following hold.
\begin{enumerate}
\item[(a)] Uniformly on the band, $\varphi=-B_*+O(m^{-1/2})$, and $\varphi'=O(m^{-1/2})$, $d'=O(\vartheta^m)$, $\psi'=O(\vartheta^m)$ on the disk $|\zeta-1|\le1/5$.
\item[(b)] Uniformly on $\Gamma_m$, $z\mathcal R(z)=-B_*+O(m^{-1/2})$. In particular $\mathcal R$ has neither zeros nor poles on $\Gamma_m$, and $|z\mathcal R(z)|\ge|B_*|/2$ there.
\item[(c)] Inside $\Gamma_m$ the function $\mathcal R$ has exactly $m$ poles, all simple, at $1/\delta$ and $1/\lambda_k$ for $1\le k\le m-1$.
\item[(d)] Inside $\Gamma_m$ the function $\mathcal R$ has exactly $m-1$ zeros, counted with multiplicity.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By (R3), $|c_j|\le C(j+1)^{-3/2}$ for all $j\ge0$.
In~\eqref{p:eq:phi} split the sum at $j=m$.
For $j<m$ the bound $|1-p_j|\le4.45(0.4)^{m-j}$ gives a contribution $O(m^{-3/2})$.
For $j\ge m$ we have $|1-p_j|\le1+4.45\cdot0.4<3$, so the contribution is at most $3C\sum_{j\ge m}(j+1)^{-3/2}=O(m^{-1/2})$.
This gives the bound for $\varphi$.
The disk $|\zeta-1|\le3/8$ lies in the band.
Cauchy's estimate on circles of radius $1/8$ about the points of $|\zeta-1|\le1/5$ turns the bounds $\varphi+B_*=O(m^{-1/2})$, $d-c_m=O(\vartheta^m)$ and $\psi+2=O(\vartheta^m)$ into the derivative bounds, since $c_m$ is constant in $\zeta$.

(b) On $|\zeta|=6/5$ we have $|1-\zeta|\ge1/5$, so $|s|\ge1/10$ for $m$ large.
Also $d\psi=O(m^{-3/2})$.
So~\eqref{p:eq:exact} and part~(a) give $z\mathcal R(z)=-B_*+O(m^{-1/2})$.
The remaining assertions follow for $m$ large.

(c) The poles of $\mathcal R$ inside $\Gamma_m$ are the points $1/\lambda$ with $\lambda\in\{\delta\}\cup\{\lambda_k\}$ and $|\lambda|>\tfrac65a^{m-1}$.
Let $m\ge10$.
The ten eigenvalues $\delta,\lambda_1,\dots,\lambda_9$ have modulus greater than $1.6a^9\ge\tfrac65a^{m-1}$.
Every other eigenvalue has modulus at most $1.6a^9$.
The annuli $(5/8)a^{k-1}\le|\lambda|\le(8/5)a^{k-1}$ overlap and cover $0<|\lambda|\le1.6a^9$ for $k\ge10$.
So every other eigenvalue is one of the $\lambda_k$ with $k\ge10$.
For $k\ge10$, (R1) gives $|\lambda_k/q^{k-1}-1|<0.04$.
So for $10\le k\le m-1$ we get $|\lambda_k|>0.96a^{k-1}\ge0.96a^{m-2}>\tfrac65a^{m-1}$, since $\tfrac65a<0.96$.
For $k\ge m$ we get $|\lambda_k|<1.04a^{k-1}\le1.04a^{m-1}<\tfrac65a^{m-1}$.
This proves~(c).

(d) By~(b), the function $z\mathcal R(z)$ stays in the disk of radius $|B_*|/2$ about $-B_*$ on $\Gamma_m$.
So its winding number on $\Gamma_m$ is $0$, and the winding number of $\mathcal R$ is $-1$.
By the argument principle the number of zeros minus the number of poles inside $\Gamma_m$ is $-1$.
Part~(c) gives $m-1$ zeros.
\end{proof}

\begin{proposition}\label{p:pr:zeros}
For every $m\ge m_2$, after enlarging $m_2$ if necessary, the function $\mathcal R$ has exactly one zero between $\Gamma_{m+1}$ and $\Gamma_m$.
It is simple and equals $1/\nu_m$, where
\begin{equation}\label{p:eq:nu}
\nu_m=q^{m-1}\Bigl(1+\frac{C_*}{B_*}m^{-3/2}\bigl(1+O(m^{-1/2})\bigr)\Bigr).
\end{equation}
The companion $\mathcal C$ has a simple pole at $1/\nu_m$, and
\begin{equation}\label{p:eq:omega}
\omega_m:=\lim_{z\to1/\nu_m}(1-\nu_mz)\,\mathcal C(z)=\frac{C_*}{B_*^2}\,q^{m-1}m^{-3/2}\bigl(1+O(m^{-1/2})\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Put $N=\varphi s+d\psi$.
By~\eqref{p:eq:exact}, $z\mathcal R(z)=N(\zeta)/s(\zeta)$ wherever $s\ne0$.
At $\zeta_m$ we have $N(\zeta_m)=d(\zeta_m)\psi(\zeta_m)\ne0$ for $m$ large, by~\eqref{p:eq:asym} and $c_m\ne0$.
So the zeros of $\mathcal R$ in the band are the points $z=q^{1-m}/\zeta$ with $N(\zeta)=0$, with the same multiplicities, because $s\ne0$ there.

Consider the circle $|\zeta-1|=1/10$, which lies in the band.
By Lemma~\ref{p:le:circle}(a), $\varphi\ne0$ on the closed disk for $m$ large, and $N/\varphi=s+d\psi/\varphi$.
On the circle $|s-(1-\zeta)|=O(\vartheta^m)$ and $|d\psi/\varphi|=O(m^{-3/2})$, while $|1-\zeta|=1/10$.
By Rouch\'e's theorem $N/\varphi$ has exactly one zero $\zeta'_m$ in the disk $|\zeta-1|<1/10$, and it is simple.
At this zero
\begin{align*}
s(\zeta'_m)&=-\frac{d\psi}{\varphi}(\zeta'_m)
=-\frac{\tfrac12C_*m^{-3/2}(1+O(1/m))\cdot(-2)}{-B_*}\bigl(1+O(m^{-1/2})\bigr)\\
&=-\frac{C_*}{B_*}m^{-3/2}\bigl(1+O(m^{-1/2})\bigr).
\end{align*}
Since $s(\zeta'_m)=1-\zeta'_m+O(\vartheta^m)$ and $\vartheta^m=o(m^{-2})$, we get $\zeta'_m-1=(C_*/B_*)m^{-3/2}(1+O(m^{-1/2}))$.
Put $\nu_m=q^{m-1}\zeta'_m$.
This is~\eqref{p:eq:nu}.
The point $1/\nu_m$ is a simple zero of $\mathcal R$.
Its modulus satisfies $|\nu_m|\in(0.9,1.1)\,a^{m-1}$, so $1/\nu_m$ lies inside $\Gamma_{m+1}$ and outside $\Gamma_m$.
By Lemma~\ref{p:le:circle}(d) for $m$ and $m+1$, there are exactly $m-(m-1)=1$ zeros of $\mathcal R$ between the two circles.
So $1/\nu_m$ is the only one.

In the definition of $\mathcal C$ only the term $-1/(z^2\mathcal R)$ is singular at $1/\nu_m$.
Near this point $z^2\mathcal R(z)=zN(\zeta)/s(\zeta)$.
With $z=q^{1-m}/\zeta$ we have $1-\nu_mz=(\zeta-\zeta'_m)/\zeta$ and $\zeta z=q^{1-m}$.
Hence
\[
(1-\nu_mz)\,\mathcal C(z)=(1-\nu_mz)\frac{1-d_1z}{z^2}-\frac{q^{m-1}\,s(\zeta)\,(\zeta-\zeta'_m)}{N(\zeta)}.
\]
As $z\to1/\nu_m$ the first term tends to $0$ and the second tends to $-q^{m-1}s(\zeta'_m)/N'(\zeta'_m)$.
So $\mathcal C$ has a simple pole there, provided $N'(\zeta'_m)\ne0$, which we now check.
We have $N'=\varphi's+\varphi s'+d'\psi+d\psi'$.
At $\zeta'_m$, Lemma~\ref{p:le:circle}(a) and~\eqref{p:eq:asym} give $\varphi's=O(m^{-2})$, $\varphi s'=B_*+O(m^{-1/2})$, $d'\psi=O(\vartheta^m)$ and $d\psi'=O(\vartheta^m)$.
So $N'(\zeta'_m)=B_*(1+O(m^{-1/2}))$.
Substituting the value of $s(\zeta'_m)$ gives~\eqref{p:eq:omega}.
\end{proof}

\begin{proposition}\label{p:pr:moments}
\begin{enumerate}
\item[(a)] The coefficients of $\mathcal R$ are
\[
d_k=\mathbf a_\delta\delta^k+\sum_{m\ge1}\mathbf a_m\lambda_m^k\qquad(k\ge0),
\]
with absolute convergence.
With the slots $x_1=\delta$, $w_1=\mathbf a_\delta$ and $x_{m+1}=\lambda_m$, $w_{m+1}=\mathbf a_m$ for $m\ge1$, the function $\mathcal R$ satisfies the hypotheses of Section~\ref{su:setting} with $b=q$ and every slot simple.
The eigenvalue $\lambda_m$ occupies the slot $j=m+1$.
\item[(b)] Let $m_2$ be as in Proposition~\ref{p:pr:zeros}.
The coefficients $c_k^{\mathcal C}$ of $\mathcal C$ are
\[
c^{\mathcal C}_k=\sum_\xi P_\xi(k)\xi^k+\sum_{m\ge m_2}\omega_m\nu_m^k\qquad(k\ge0),
\]
with absolute convergence.
The first sum is finite.
It runs over the reciprocals $\xi$ of the zeros of $\mathcal R$ inside $\Gamma_{m_2}$, and $P_\xi$ is a nonzero polynomial whose degree is the order of the zero minus one.
With these $m_2-1$ head slots, counted with multiplicity, and the tail $x_m=\nu_m$, $w_m=\omega_m$ for $m\ge m_2$, the function $\mathcal C$ satisfies the hypotheses of Section~\ref{su:setting} with $b=q$.
The node $\nu_m$ occupies the slot $j=m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Apply Lemma~\ref{p:le:residues} to $F=\mathcal R$ with $\varsigma_m=\tfrac56a^{1-m}$.
By Lemma~\ref{p:le:circle}(b), $\varsigma_m\max_{\Gamma_m}|\mathcal R|\le|B_*|+1$ for $m\ge m_2$.
All poles are simple, so $P_\xi$ is the constant amplitude.
By Lemma~\ref{p:le:circle}(c) the poles inside $\Gamma_m$ are $1/\delta$ and $1/\lambda_k$, $k<m$.
So $d_k$ is the limit of the partial sums $\mathbf a_\delta\delta^k+\sum_{l<m}\mathbf a_l\lambda_l^k$.
By (R1) and (R2), $|\mathbf a_l\lambda_l^k|\le C(1.04a)^{(l-1)(k+1)}$ for $l\ge6$, so the series converges absolutely.
The nodes are distinct and nonzero, and the amplitudes are nonzero by (R2).
By (R1), $\lambda_{m+1}/\lambda_m=q(1+o(1))$.
By (R2), $\mathbf a_{m+1}/\mathbf a_m=q(1+o(1))$.
Hence the ratio limits are $q$ for the nodes and $b=q$ for the weights, and $0<|q|<1$.
The index of $\lambda_m$ is $m+1$ because $\delta$ occupies the first slot.

(b) By Lemma~\ref{p:le:circle}(b), on $\Gamma_m$ we have $|1/\mathcal R(z)|=|z|/|z\mathcal R(z)|\le2|z|/|B_*|$.
Hence $|\mathcal C(z)|\le\bigl(1+|d_1||z|+2|z|/|B_*|\bigr)/|z|^2$, and $\varsigma_m\max_{\Gamma_m}|\mathcal C|$ is bounded.
The poles of $\mathcal C$ are the zeros of $\mathcal R$, since $\mathcal C$ is regular at $0$ and at the poles of $\mathcal R$, where $1/\mathcal R$ vanishes.
The order of a pole of $\mathcal C$ equals the order of the zero of $\mathcal R$.
Lemma~\ref{p:le:residues} gives $c^{\mathcal C}_k$ as the limit of the sums over the zeros of $\mathcal R$ inside $\Gamma_m$.
By Lemma~\ref{p:le:circle}(d) and Proposition~\ref{p:pr:zeros}, these are the zeros inside $\Gamma_{m_2}$ together with $1/\nu_l$ for $m_2\le l<m$.
The zeros inside $\Gamma_{m_2}$ number $m_2-1$ with multiplicity.
Their reciprocals have modulus greater than $\tfrac65a^{m_2-1}$, while $|\nu_m|<1.1a^{m-1}$ for $m\ge m_2$.
So the head nodes are distinct from the tail nodes and larger in modulus.
By~\eqref{p:eq:nu} and~\eqref{p:eq:omega}, $\nu_{m+1}/\nu_m\to q$ and $\omega_{m+1}/\omega_m\to q$, and the tail series converges absolutely.
The head occupies the slots $1,\dots,m_2-1$, so $\nu_m$ occupies the slot $(m_2-1)+1+(m-m_2)=m$.
\end{proof}

By Proposition~\ref{p:pr:moments}, Theorems~\ref{th:pole} and~\ref{th:error} apply to both functions.
The $q$-Bessel limit at the last slots and the fixed-shift count of unresolved slots for $\mathcal C$, including the diagonal, are given in~\cite[Theorem~12]{PadeGeometric}.
For the companion the slot index and the eigenvalue index agree, and for $\mathcal R$ they differ by one.
Using the wrong offset would change the reference grid by a factor of $q$.
\subsection{Determinants and heights for $\mathcal R$ and $\mathcal C$}\label{p:su:heights}

We now apply Section~\ref{se:heights} to the two functions.
For $\mathcal R$ the even slots carry the exact nodes $q^{2l}$, which supply the relations of Theorem~\ref{h:th:height}.
For the companion, the relative drift is of order $j^{-3/2}$.
Proposition~\ref{p:pr:Cstructure} rules out late square pairs and a quadratic density of progression triples on any fixed bulk interval.
For $\mathcal C$ we prove weaker height bounds and show that the drift alone cannot give more.
All statements of this subsection concern the heights of polynomials and matrices that approximate the Pad\'e denominators and Hankel blocks.
They give no information about the arithmetic of the Feigenbaum constants $\delta$ and $\alpha=1/a$, or of the coefficients $d_k$.

Throughout, $L_0=\log(1/a)$, the slots are those of Proposition~\ref{p:pr:moments}, and
\[
\iota=2\ \text{for}\ \mathcal R,\qquad\iota=1\ \text{for}\ \mathcal C .
\]
By~(R1), (R2), \eqref{p:eq:nu} and~\eqref{p:eq:omega}, for large slots $i$,
\begin{equation}\label{p:eq:logs}
\ell_i=L_0(i-\iota)+O(\epsilon_i),\qquad
\varpi_i=L_0(i-\iota)+\tfrac32\log i+\varpi_*+O(i^{-1/2}),
\end{equation}
with a constant $\varpi_*$, and $\epsilon_i=(0.823)^i$ for $\mathcal R$, $\epsilon_i=i^{-3/2}$ for $\mathcal C$.
The weight ratio is $b=q$, so $L_b=L_0$.

\begin{theorem}[Determinants of $\mathcal R$ and $\mathcal C$]\label{p:th:det}
Let $F$ be $\mathcal R$ or $\mathcal C$.
Uniformly over $n\ge0$,
\begin{equation}\label{p:eq:det}
-\log|\Delta_{n,r}|=L_0\Bigl[(n+1)\frac{r(r+1-2\iota)}2+\frac{r(r-1)(r+1-3\iota)}3\Bigr]+\frac32r\log r+O(n+r),
\end{equation}
\begin{equation}\label{p:eq:pivotRC}
-\log S_{n,r}=L_0\bigl[(n+1)(r-\iota)+(r-1)(r-2\iota)\bigr]+\frac32\log r+O(1+n\epsilon_r),
\end{equation}
and $-\log|\Delta_{n+1,r}/\Delta_{n,r}|=L_0r(r+1-2\iota)/2+O(1)$.
The formula~\eqref{p:eq:det} also holds for $\det(H_{n,r}+E)$ whenever $\max|E_{ik}|\le c_{\rm st}S_{n,r}$.
\end{theorem}

\begin{proof}
By~\eqref{p:eq:logs}, Corollary~\ref{h:co:power} applies with $|A|=a^{-\iota}$ and $\nu=3/2$, so~\eqref{h:eq:sigma} holds with $\tau=\iota$ and $\sigma=3/2$.
With $\beta=1$ one has $P_\iota(n,r)=(n+1)r(r+1-2\iota)/2+r(r-1)(r+1-3\iota)/3+\iota r$, and the last term is absorbed in $O(r)$.
For~\eqref{p:eq:pivotRC} write $-\log S_{n,r}=\varpi_r+n\ell_r+2\sum_{i<r}\ell_i$.
Here $\sum_i|\ell_i-L_0(i-\iota)|<\infty$, so $2\sum_{i<r}\ell_i=L_0(r-1)(r-2\iota)+O(1)$, and~\eqref{p:eq:logs} gives the other two terms.
Theorem~\ref{h:th:det} gives $|\Delta_{n+1,r}/\Delta_{n,r}|\asymp\prod_{i\le r}|x_i|$, and $\sum_{i\le r}\ell_i=L_0r(r+1-2\iota)/2+O(1)$.
Lemma~\ref{h:le:stab}(a) gives the last statement.
\end{proof}

So the coefficient of $r\log r$ is $3/2$ for both functions.
It comes from the factor $m^{-3/2}$ in the amplitude law~(R2), through Corollary~\ref{h:co:power}.

At a real critical order $d$ near two the coefficient becomes $2-1/d$ for both functions.
This is Theorem~\ref{p:th:orders} in Section~\ref{se:orders}, which applies the order-$d$ analogues of~(R1)--(R3) proved in~\cite[Section~12]{Resolvent}.
So the Hankel determinants of the Taylor coefficients determine the critical order (Corollary~\ref{p:co:dorder}).

\begin{theorem}[Height bounds for $\mathcal R$ and $\mathcal C$]\label{p:th:heights}
Let $F$ be $\mathcal R$ or $\mathcal C$.
\begin{enumerate}
\item[(a)] Theorem~\ref{h:th:block} and Proposition~\ref{h:pr:erase} hold for $F$ with the error $O(n+r)$.
\item[(b)] Proposition~\ref{h:pr:fixed} holds at every fixed simple slot of $F$.
For $\mathcal R$ at its expanding pole and at $Q=q^2$,
\[
\Psi_r(\delta)=-\log\Bigl|\frac{\Delta_{n,r+1}}{\Delta_{n,r}}\Bigr|+(n+2r)\log\delta,\qquad
\Psi_r(Q)=-\log\Bigl|\frac{\Delta_{n,r+1}}{\Delta_{n,r}}\Bigr|-2(n+r)L_0,
\]
and the zero of $p$ near $\delta$ lies at distance $\asymp e^{-\Psi_r(\delta)}$ from it.
\item[(c)] If $V$ satisfies~(T3) at a fixed simple slot, then $Dh(V)\ge L_0r^2/2-O(r)$.
\item[(d)] For $F=\mathcal R$ the nodes are structured on every bulk interval, so Theorem~\ref{h:th:height} holds.
In particular, for the tests~(T3) at $\delta$ and at $Q$ the infimum of $D(h(V)+\log(r+1))$ is $\asymp r(n+r)$.
\item[(e)] Let $F=\mathcal R$, $n/r\to\infty$, and let $V$ be monic of degree $r$ with algebraic coefficients and
$\liminf(-\log\|V-p\|_1)/(nr)\ge L_0$, with $-\log0=\infty$.
Then
\begin{equation}\label{p:eq:24}
D\bigl(h(V)+\log(r+1)\bigr)\ge\Bigl(\frac{L_0}{24}-o(1)\Bigr)nr .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By~\eqref{p:eq:logs}, $\ell_i=L_0i+O(1)$.
(b) The node $\delta$ is the first slot of $\mathcal R$, with $A_\delta=\delta$.
The node $Q=\lambda_3$ is a simple slot of modulus less than one.
Proposition~\ref{h:pr:fixed}(d) applies at $\delta>1$.
(c) is Proposition~\ref{h:pr:floor} with Theorem~\ref{p:th:det}.

(d) By~(R1), $\lambda_{2l+1}=q^{2l}$, so the even slot $i=2l+2$ has $x_i=q^{i-2}$.
Even slots $i<j<k$ in arithmetic progression give $x_ix_k=x_j^2$, and every bulk interval contains $\gg r^2$ such triples.
No relation among the weights or the value of $q$ is used.

(e) Fix $0<\epsilon<1/8$ and let $J_\epsilon=[\epsilon r,(1-\epsilon)r]$.
By Lemma~\ref{h:le:eval}(a) and~\eqref{p:eq:logs}, for $j\in J_\epsilon$,
\begin{equation}\label{p:eq:evalR}
-\log|p(x_j)|=L_0n(r-j)+O(n+r^2).
\end{equation}
Since $r^2=o(nr)$, the hypothesis gives $\|V-p\|_1\le\frac12|p(x_j)|$ on $J_\epsilon$ for large $r$.
By Lemma~\ref{h:le:eval}(c), $V$ has one zero $\rho_j=x_j(1+u_j)$ in $B_j$, with $-\log|u_j|=\Theta_j(n,r)+O(1)=L_0n(r-j)+O(n+r^2)$.
Let $i\in J_\epsilon$ be even with $j=2i-2\in J_\epsilon$, so $x_i^2=x_j$.
Then $|\rho_i^2-x_j|\le3|x_j||u_i|\le\exp(-L_0n(r-i)+O(n+r^2))$.
Since $\|V\|_1=O(1)$, the derivative of $V$ is bounded on $|t|\le1/2$, so $|V(\rho_i^2)-V(x_j)|\le C|\rho_i^2-x_j|$.
As $j-i\ge\epsilon r-2$, this is $o(|V(x_j)|)$, so $V(\rho_i^2)=V(x_j)(1+o(1))\ne0$ and
\[
-\log|V(\rho_i^2)|=L_0n(r-2i+2)+O(n+r^2).
\]
Let $Z$ be the product of the nonzero values $V(\rho_a^2)$ over all root labels $a$.
As in the proof of Theorem~\ref{h:th:height}, $Z\in K^\times$ and its local bounds are $((r+1)^{[w\mid\infty]}C_w)^{3r}$.
At $v_0$ the unselected factors contribute at most $\|V\|_1^rM_{v_0}(V)^{2r}=e^{O(r)}$.
The selected $i$ are the even integers with $\epsilon r\le i\le((1-\epsilon)r+2)/2$, and $\sum(r-2i+2)$ over them is $r^2/8+O(\epsilon r^2+r)$.
Hence $-\log|Z|\ge L_0nr^2(1/8-O(\epsilon))-O(nr+r^3)$.
The product formula gives $3rD(h(V)+\log(r+1))\ge-\log|Z|$.
Divide by $3r$, use $r^2=o(nr)$, and let $\epsilon\to0$.
\end{proof}

The constant $L_0/24$ comes from the triangular sum $r^2/8$ and the degree $3r$ of the product.
No claim is made that it is optimal.

\subsection{The companion}\label{p:su:companion}

The proof of Theorem~\ref{p:th:heights}(d),(e) does not apply to $\mathcal C$.

\begin{proposition}\label{p:pr:Cstructure}
On every bulk interval $[\alpha r,\gamma'r]$ the companion has $o(r^2)$ triples $i<j<k$ with $x_ix_k=x_j^2$.
For large $i$ there is no $j$ with $x_i^2=x_j$.
\end{proposition}

\begin{proof}
By~\eqref{p:eq:nu} and Proposition~\ref{p:pr:moments}(b), the node at slot $i\ge m_2$ is $x_i=\nu_i=q^{i-1}(1+Ai^{-3/2}+o(i^{-3/2}))$ with $A=C_*/B_*\ne0$.
For large slots, $|x_ix_k/x_j^2|=a^{i+k-2j}(1+o(1))$, so an exact triple has $i+k=2j$.
Write $i=j-h$ and $k=j+h$.
Then $x_ix_k/x_j^2-1=A\bigl(i^{-3/2}+k^{-3/2}-2j^{-3/2}\bigr)+o(r^{-3/2})$ on the bulk interval.
For $h\ge\epsilon r$ the bracket is at least $c_\epsilon r^{-3/2}$ by strict convexity of $t^{-3/2}$, so such triples do not exist for large $r$.
There are at most $\epsilon r^2$ triples with $h<\epsilon r$.
Similarly $|x_i^2/x_j|=1$ forces $j=2i-1$ for large $i$, and then $x_i^2/x_j-1=A(2-(2-1/i)^{-3/2})i^{-3/2}+o(i^{-3/2})\ne0$.
\end{proof}

So the companion fails both conditions~(S1) and~(S2).
This does not show that its height bound fails.
The following theorem gives the two estimates that hold for every shift, and a bound for large shifts that allows at most one exception in each range of orders and shifts.
For a monic $V$ of degree $r$ write $H_r(V)=h(V)+\log(r+1)$.

\begin{theorem}[Heights for the companion]\label{p:th:C}
Let $F=\mathcal C$, and fix a simple slot with node $x$ and the radius $ce^{-\Psi_r(x)}$ of Proposition~\ref{h:pr:fixed}.
\begin{enumerate}
\item[(a)] Uniformly over $n\ge0$, the infimum of $DH_r(V)$ over monic algebraic $V$ of degree $r$ with $\|V-p_{n,r}\|_1\le ce^{-\Psi_r(x)}$ lies between $L_0r^2/2-O(r)$ and $L_0r(n+r)+O(n+r)$.
\item[(b)] Let $r\to\infty$, $n<m$, $n/r\to\infty$, and let $V_n,V_m$ be monic algebraic of degree $r$ with $-\log\|V_s-p_{s,r}\|_1\ge(L_0-o(1))sr$ for $s=n,m$.
If $E$ is the degree of the field generated by the coefficients of both, then
\begin{equation}\label{p:eq:twoshift}
E\bigl(H_r(V_n)+H_r(V_m)\bigr)\ge\Bigl(\frac{L_0}2-o(1)\Bigr)nr .
\end{equation}
\item[(c)] Let $R\to\infty$ and $N/R\to\infty$, and consider the pairs $(r,n)$ with $R\le r\le2R$ and $N\le n\le2N$, with radii $e_{n,r}$ satisfying $-\log e_{n,r}\ge(L_0-o(1))nr$ uniformly.
Fix $0<c_0<L_0/12$.
Call a pair exceptional if some monic $V$ with coefficients in a fixed number field $K$ of degree $E$ has $\|V-p_{n,r}\|_1\le e_{n,r}$ and $EH_r(V)<c_0nr$.
Then for large $R$ at most one pair is exceptional.
The same holds if each $V$ has its own field, of degree $D\le D_0$, and the threshold is $(c_0/D_0)nr$ for $D H_r(V)$.
\end{enumerate}
\end{theorem}

The radius $ce^{-\Psi_r(x)}$ satisfies the hypothesis of~(b) and~(c) when $n/r\to\infty$, by Proposition~\ref{h:pr:fixed}(a).
By~(b), in one field at most one shift $s\in[N,2N]$ can admit $EH_r(V_s)<(L_0/8)sr$, since two would give less than $(L_0/8)(n+m)r\le(3L_0/8)nr$ on the left of~\eqref{p:eq:twoshift}, and $3/8<1/2$.

\begin{proof}
(a) The lower bound is Theorem~\ref{p:th:heights}(c).
For the upper bound round the coefficients of $p$, which are real, to the common denominator $N_0=\lceil r/(ce^{-\Psi_r(x)})\rceil$, so that $r/N_0\le ce^{-\Psi_r(x)}$, as in the proof of Theorem~\ref{h:th:height}.
This gives $h(V)\le\Psi_r(x)+O(\log r)$, and~\eqref{p:eq:pivotRC} with Theorem~\ref{h:th:det} gives $\Psi_r(x)=L_0r(n+r)+O(n+r)$.

(b) This is the last statement of Theorem~\ref{h:th:twopair}, since $\mathcal C$ satisfies the hypotheses of Section~\ref{su:setting} by Proposition~\ref{p:pr:moments}(b).

(c) This is Corollary~\ref{h:co:isolation}, for the same reason.
\end{proof}

The next construction shows that the analytic data used so far cannot decide whether exceptions occur.
It keeps the poles of $\mathcal R$, the leading constants and the drift of the companion nodes to every order, and still attains the floor of Theorem~\ref{p:th:C}(a) at large shifts.

\begin{proposition}[A modified resolvent]\label{p:pr:modified}
There is a real meromorphic function $\widetilde{\mathcal R}$ with the following properties.
\begin{enumerate}
\item[(a)] $\widetilde{\mathcal R}$ has the same poles as $\mathcal R$, all simple, with amplitudes $\tilde{\mathbf a}_m=\mathbf a_m(1+O(e^{-cm}))$ for some $c>0$, and $\widetilde{\mathcal R}(0)=1$, $\widetilde{\mathcal R}'(0)=d_1$.
At least three of its amplitudes differ from those of $\mathcal R$, among them the amplitude at $1/\delta$.
\item[(b)] The function $\widetilde{\mathcal C}=(1-d_1z-1/\widetilde{\mathcal R})/z^2$ satisfies~\eqref{eq:moments}.
Its tail nodes $y_i$ satisfy $|y_i/x_i-1|\le e^{-i}$, where $x_i$ are the tail nodes of $\mathcal C$, and its amplitudes satisfy $\tilde\omega_i\sim C_*B_*^{-2}q^{i-1}i^{-3/2}$.
\item[(c)] There are orders $r_t\to\infty$, shifts $n_t>r_t^{r_t}$ and monic $U_t\in\mathbb Q[X]$ of degree $r_t$ with $h(U_t)=O(r_t^2)$ and $\|U_t-\tilde p_{n_t,r_t}\|_1<\exp(-2L_0r_t(n_t+r_t))$, where $\tilde p$ is the denominator for $\widetilde{\mathcal C}$.
\end{enumerate}
Consequently, at every fixed simple slot of $\widetilde{\mathcal C}$ the infimum of $DH_r(V)$ at the radius of Proposition~\ref{h:pr:fixed} is $\asymp r_t^2$ along $(r_t,n_t)$.
\end{proposition}

So the pole list of $\mathcal R$, the leading laws, the reciprocal relation between the two functions and the expansion of the companion nodes to every algebraic order do not force a bound like~\eqref{p:eq:24} for the companion.
The function $\widetilde{\mathcal R}$ is not claimed to come from the renormalization operator.

\begin{proof}
\emph{The parameters.}
Fix $M\ge\max(m_2,3)$, with $m_2$ from Proposition~\ref{p:pr:moments}, so that the slots $i>M$ of $\mathcal C$ carry the real nodes $x_i=\nu_i$.
They are real as the unique zeros of a real function in disks symmetric about the real axis.
Let $H(z)=\prod_{i\le M}(1-x_iz)=1+H_1z+\dots+H_Mz^M$, a real polynomial whose zeros are the zeros of $\mathcal R$ inside $\Gamma_{M+1}$ with multiplicity.
The parameter space $\mathcal P$ consists of pairs $(J,y)$, where $J=1+J_1z+\dots+J_Mz^M$ is real with $\max_k|J_k-H_k|\le\varepsilon_0$, and $y=(y_i)_{i>M}$ with $y_i$ real and $|y_i/x_i-1|\le e^{-i}$, subject to
\begin{equation}\label{p:eq:constraints}
\frac{J_M}{H_M}\prod_{i>M}\frac{y_i}{x_i}=1,\qquad H_1-J_1+\sum_{i>M}(y_i-x_i)=0 .
\end{equation}
With the product topology $\mathcal P$ is compact, since both constraints are continuous by uniform convergence.
For $(J,y)\in\mathcal P$ put
\[
T(z)=\frac{J(z)}{H(z)}\prod_{i>M}\frac{1-y_iz}{1-x_iz},\qquad\widetilde{\mathcal R}=\mathcal RT .
\]
We take $\varepsilon_0$ so small that the zeros of $J$ stay in fixed small disks about those of $H$.
The intervals for the $y_i$ miss the poles of $\mathcal R$ and each other, by~\eqref{p:eq:nu} and~(R1).

\emph{Step 1. Poles, zeros and normalization.}
Since $|(y_i-x_i)z|\le e^{-i}|x_iz|$, the product converges normally on compact sets off the points $1/x_i$.
At a zero of $\mathcal R$ of order $\mu$, $T$ has a pole of order $\mu$, so $\widetilde{\mathcal R}$ is regular there.
Hence the zeros of $\widetilde{\mathcal R}$ are the zeros of $J$ and the points $1/y_i$, and its poles are those of $\mathcal R$, with amplitudes multiplied by the finite nonzero values of $T$.
Also $T(0)=1$ and $T'(0)=J_1-H_1+\sum_{i>M}(x_i-y_i)=0$ by~\eqref{p:eq:constraints}, so $\widetilde{\mathcal R}(0)=1$ and $\widetilde{\mathcal R}'(0)=d_1$.

\emph{Step 2. The multiplier far out.}
We claim that, uniformly on $\mathcal P$, $T=1+O(e^{-cm})$ on $\Gamma_m$ and at $1/\lambda_m$, and that $T_m(z)=T(z)(1-x_mz)/(1-y_mz)$ satisfies $T_m(1/y_m)=1+O(e^{-cm})$.
At these points $|z|\asymp a^{1-m}$.
For $i\le m/2$, including the head, $(1-y_iz)/(1-x_iz)=(y_i/x_i)(1+O(a^{m-i}))$, and $J(z)/H(z)=(J_M/H_M)(1+O(a^m))$.
For $i>m/2$, $i\ne m$, we have $|1-x_iz|\ge c$, so the factor is $1+O(e^{-i})$.
For $i=m$ on $\Gamma_m$ also $|1-x_mz|\ge c$.
At $z=1/\lambda_m$ the drift gives $|1-x_m/\lambda_m|\ge cm^{-3/2}$ by~\eqref{p:eq:nu} and~(R1), so the factor is $1+O(m^{3/2}e^{-m})$.
Multiplying, $T=(J_M/H_M)\prod_{M<i\le m/2}(y_i/x_i)\cdot(1+O(e^{-cm}))$.
By~\eqref{p:eq:constraints} the prefactor is $\prod_{i>m/2}(x_i/y_i)=1+O(e^{-m/2})$.
The same computation gives the claim for $T_m(1/y_m)$.

\emph{Step 3. Moments and amplitudes.}
By Step~2 and Lemma~\ref{p:le:circle}(b), $z\widetilde{\mathcal R}(z)=-B_*+O(m^{-1/2})$ on $\Gamma_m$, uniformly on $\mathcal P$.
The proofs of Lemma~\ref{p:le:circle}(c),(d) and Proposition~\ref{p:pr:moments} therefore apply to $\widetilde{\mathcal R}$ and $\widetilde{\mathcal C}$, which is regular at $0$ by Step~1.
The poles of $\widetilde{\mathcal C}$ are the zeros of $\widetilde{\mathcal R}$.
For the amplitude at $1/y_m$ use the coordinate $\zeta=1/(q^{m-1}z)$ of~(R3), with $\xi=x_m/q^{m-1}$ and $\eta=y_m/q^{m-1}$.
As in the proof of Proposition~\ref{p:pr:zeros},
\[
\tilde\omega_m=-\lim_{z\to1/y_m}\frac{1-y_mz}{z^2\widetilde{\mathcal R}(z)}=-\frac{q^{m-1}s(\eta)}{T_m(1/y_m)}\cdot\frac{\eta-\xi}{N(\eta)} .
\]
Here $N(\eta)/(\eta-\xi)=N'(\xi)+O(|\eta-\xi|)=B_*(1+O(m^{-1/2}))$, and $s(\eta)=s(\xi)(1+O(m^{3/2}e^{-m}))$ since $|s(\xi)|\asymp m^{-3/2}$ and $|\eta-\xi|\le2e^{-m}$.
With Step~2 this gives $\tilde\omega_m=\omega_m(1+O(m^{-1/2}))$, uniformly on $\mathcal P$.
This proves~(b), and~(a) apart from the changed amplitudes.

\emph{Step 4. The initial point.}
Let $\varepsilon\ne0$ be real and small, $J^0=H+\varepsilon z^2$ and $y^0_i=x_i$.
Since $M\ge3$, $J^0$ has the same leading and linear coefficients as $H$, so~\eqref{p:eq:constraints} holds.
At $z_\delta=1/\delta$ we get $T(z_\delta)=1+\varepsilon z_\delta^2/H(z_\delta)\ne1$.
Let $\mathcal N_0$ be a relatively open neighborhood of this point in $\mathcal P$ whose closure keeps $T(z_\delta)\ne1$.
All later steps stay in $\mathcal N_0$, so the amplitude at $1/\delta$ changes.
The sums $\sum\tilde{\mathbf a}_\lambda\lambda^k$ over the poles equal the coefficients of $\widetilde{\mathcal R}$, by Step~3.
For $k=0,1$ they equal those of $\mathcal R$, by Step~1.
Two distinct nodes have an invertible $2\times2$ Vandermonde matrix, so at least three amplitudes differ.

\emph{Step 5. One stage.}
Let the current point $P\in\mathcal N_0$ differ from the initial point in finitely many coordinates, and let $\mathcal N\ni P$ be relatively open.
Choose $r$ larger than all changed indices.
The free parameters are $v=(J_1,\dots,J_M,y_{M+1},\dots,y_r)$, the slots $r+1,r+2$ are reserved, and all later $y_i$ keep their values $x_i$.
Write $y_j=x_j(1+u_j)$ for $j=r+1,r+2$.
Take the logarithm of the first constraint and divide the second by $x_{r+1}$.
The Jacobian in $(u_{r+1},u_{r+2})$ at zero has rows $(1,1)$ and $(1,x_{r+2}/x_{r+1})$, so its determinant tends to $q-1\ne0$, and the second derivatives are bounded near zero.
Fix $K_0>L_0+3$.
Moving every free parameter by at most $e^{-K_0r}$ changes both constraint functions by $O(re^{-(K_0-L_0)r})$.
The inverse function theorem gives continuous reserved values $u_{r+1},u_{r+2}=O(re^{-(K_0-L_0)r})$, inside their intervals for large $r$.
The free cube $\mathcal F$ of side $2e^{-K_0r}$ about $P$ stays in $\mathcal P$, since the allowed widths are $\asymp e^{-(1+L_0)i}$ and the finitely many changed coordinates are interior.
For large $r$ it also stays in $\mathcal N$.

Choose $d$ in the middle half of $\mathcal F$ with rational coordinates of common denominator $\lceil e^{2K_0r}\rceil$, such that $J_d$ has simple zeros.
This is possible since the discriminant of $J$ is a nonzero polynomial of fixed degree in its coefficients, and a nonzero polynomial cannot vanish on a grid with more points per coordinate than its degree.
Put
\[
U_d(X)=X^MJ_d(1/X)\prod_{M<i\le r}(X-d_i),
\]
whose height is $O(r^2)$ by the common denominator and the bounded coefficient norm.
Let $\mathcal F'\subseteq\mathcal F$ be a closed cube about $d$ on which all initial nodes stay simple.
For fixed $r$, the first $r$ nodes are separated in modulus from the later ones uniformly on $\mathcal F'$, and the amplitudes at the first $r$ nodes are continuous and nonzero.
Write the Hankel matrix as $H^0+H^{\rm tail}$, where $H^0=VWV^{\mathsf T}$ comes from the first $r$ slots.
Then $\|(H^0)^{-1}\|_\Sigma\le C_r|y_r|^{-n}$ and the entries of $H^{\rm tail}$ are $O_r(|y_{r+1}|^n)$, uniformly on $\mathcal F'$.
The monic solution for $H^0$ is the polynomial with zeros at the first $r$ nodes, namely $U_v=X^MJ_v(1/X)\prod_{M<i\le r}(X-v_i)$.
Comparing the two linear systems gives $\|\tilde p_{n,r}-U_v\|_1=O_r((|y_{r+1}|/|y_r|)^n)$, uniformly on $\mathcal F'$.
Reading the $r-M$ separated real zeros near the $v_i$ and reversing the remaining monic factor recovers $v$ from $U_v$, continuously on a neighborhood of $\{U_v\}$.
Applied to $\tilde p_{n,r}$ this gives $f_n(v)=v+o(1)$ uniformly on $\mathcal F'$.
Choose $n>r^r$ so large that $v\mapsto d+v-f_n(v)$ maps $\mathcal F'$ into itself.
Brouwer's theorem gives $v^*$ with $f_n(v^*)=d$, that is, $\tilde p_{n,r}=U_d$ at the point $P'$ with free parameters $v^*$.

\emph{Step 6. Persistence and the limit.}
The moments of $\widetilde{\mathcal C}$ depend continuously on the point of $\mathcal P$, and $\Delta_{n,r}\ne0$ at $P'$.
So the strict inequality $\|\tilde p_{n,r}-U_d\|_1<\exp(-2L_0r(n+r))$ holds on a relatively open neighborhood of $P'$.
Choose a closed neighborhood of $P'$, constraining finitely many coordinates, inside it and inside $\mathcal N$, and repeat with a larger $r$.
The nested closed sets in the compact space $\mathcal P$ have a common point, which passes all the tests.
This proves~(c).
By Proposition~\ref{h:pr:fixed}(a) for $\widetilde{\mathcal C}$, the radius $ce^{-\Psi_r(x)}$ exceeds $\exp(-2L_0r(n+r))$ for large $r$, so $U_t$ detects every fixed simple pole.
Proposition~\ref{h:pr:floor} gives the matching lower bound $L_0r^2/2+o(r^2)$.
\end{proof}

\begin{remark}[Locating an exceptional pair]\label{p:re:test}
Whether the actual companion has exceptional pairs is open.
In a fixed field, Theorem~\ref{p:th:C}(c) allows at most one in each doubling range of orders and shifts, and that pair can be located from the unshifted nodes alone.
Indeed, if $V$ is exceptional at $(r,n)$, then by Lemma~\ref{h:le:eval}(c) it has one zero $\rho_i$ in each bulk disk $B_i$, with $-\log|\rho_i/x_i-1|=\Theta_i(n,r)+O(1)$.
A polynomial $W$ that is small at the nodes $x_i$, with degree and height below the bounds of~\cite[Theorem~37]{LitseyCombined2612}, must vanish at more than half of these zeros, by the product formula applied to the nonzero values $W(\rho_i)$.
This is the argument in the proof of Theorem~\ref{h:th:twopair}.
As in that proof, the displacement profiles $\Theta_i$ of two distinct pairs differ either by an affine function of $\ell_i$ with nonzero slope or by a constant of order $n$.
So the zeros of $W$ near the nodes determine the pair.
Theorem~37 of the original combined Pad\'e paper~\cite{LitseyCombined2612} completes this location step to a decision procedure.
It reconstructs $V$ from a short initial segment of the poles of $\mathcal C$, and it accepts or rejects by one scalar condition that involves the Taylor coefficients $d_{n+2r+1}$ and $d_{n+2r+2}$ of $\mathcal R$.
That procedure needs these coefficients exactly, so it is not an effective test, and no result of the present paper uses it.
Proposition~\ref{p:pr:modified} shows that the acceptance condition cannot be replaced by a condition on the poles of $\mathcal R$, the leading laws or the drift of the companion nodes.
\end{remark}
\section{Nearby critical orders}\label{se:orders}\label{p:su:orders}

The coefficient $3/2$ of $r\log r$ in Theorem~\ref{p:th:det} is the exponent of the amplitude law~(R2), read off from the Hankel determinants through Corollary~\ref{h:co:power}.
This section shows that the exponent records the order of the critical point.
For a critical point of real order $d$ near two the coefficient becomes $2-1/d$, for the resolvent and for its companion (Theorem~\ref{p:th:orders}).
So the Hankel determinants of the Taylor coefficients alone determine $d$ (Corollary~\ref{p:co:dorder}).
The spectral input is the analysis of the resolvent at order $d$ in~\cite[Section~12]{Resolvent}, which we quote as~(R4)--(R8) below.
What this section adds is the Pad\'e content.
First, the pivot theory of Section~\ref{se:heights} turns the spectral input into the determinant law at each fixed order (Theorem~\ref{p:th:orders}).
Second, a contour description of the head makes the law uniform in $d$ (Theorem~\ref{p:th:unifdet}).
Third, exact eigenvalues at rational orders supply the relations needed by the structured height bound (Theorem~\ref{p:th:rational}).
Finally, the slot offset of the determinant law is identified with the visibility of the spectrum (Proposition~\ref{p:pr:index}).

Throughout this section $d>1$ denotes the critical order.
The letters $d_k$ and $d(\zeta)$ of Subsection~\ref{p:su:functions} do not appear here.

\subsection{The inputs at order \texorpdfstring{$d$}{d}}\label{p:su:dinputs}

For real $d>1$ we consider even maps $g_d(x)=f_d(|x|^d)$ of $[-1,1]$, with $f_d$ real analytic near $[0,1]$ and $f_d'<0$ on $[0,1]$, normalized by
\begin{equation}\label{p:eq:dfixed}
g_d(0)=1,\qquad -1<q_d=g_d(1)<0,\qquad g_d(g_d(q_dx))=q_dg_d(x).
\end{equation}
For $d=2$ this is the equation of Subsection~\ref{p:su:functions}.
Put $a_d=-q_d$, $Q_d=a_d^d$ and $S_d(t)=f_d(Q_dt)^d$, and let
\[
(\mathbf T_dw)(t)=\frac{w(Q_dt)}{Q_d}+\frac{w(S_d(t))}{S_d'(t)}
\]
on functions real analytic near $[0,1]$.
This is the derivative of the return map at $f_d$ with the scale $q_d$ held fixed, in the coordinate in which a variation of $f_d$ is divided by $f_d'$, and $\mathbf T_2=\mathbf T$.
Define the resolvent and the companion of order $d$ by
\begin{equation}\label{p:eq:dRC}
\mathcal R_d(z)=\sum_{k\ge0}(\mathbf T_d^k1)(1)\,z^k,\qquad
\mathcal C_d(z)=\frac{1-e_dz-1/\mathcal R_d(z)}{z^2},\qquad e_d=(\mathbf T_d1)(1).
\end{equation}
Thus $\mathcal R_2=\mathcal R$ and $\mathcal C_2=\mathcal C$.
We write $\sigma_d=2-1/d$, and $\Gamma_{d,m}$ for the circle $|z|=\tfrac56a_d^{1-m}$, so that $\Gamma_{2,m}=\Gamma_m$.
Let $P_d(m)$ be the number of poles of $\mathcal R_d$ inside $\Gamma_{d,m}$, counted with order.

We use the following facts from~\cite[Section~12]{Resolvent}.
There are open intervals $J_0\subset J_2\subset J_1$ containing $2$, with the closure of $J_2$ in $J_1$, for which they hold.
The operator $\mathcal T_d$ in~(R7) is $\mathbf T_d$ written in the inverse coordinate of~\cite[Section~3]{Resolvent}, acting on the disk algebra of radius $1.77$, as in~\cite[Section~12.2]{Resolvent}.
\begin{enumerate}
\item[(R4)] \emph{The fixed points and the band}~\cite[Lemmas~12.1, 12.3(a) and~12.4, and Proposition~12.6]{Resolvent}.
For $d\in J_1$ the fixed point $g_d$ exists, $g_2=g$, $f_d\to f$ uniformly near $[0,1]$ as $d\to2$, and $(5/8)^2<a_d<2/5$.
The function $\mathcal R_d$ is meromorphic in the plane.
There are $m_1$ and $0<\vartheta<1$ such that for $m\ge m_1$ the closed annulus $(5/8)a_d^{m-1}\le|1/z|\le(8/5)a_d^{m-1}$ contains exactly one pole of $\mathcal R_d$.
It is $1/\lambda_m$, where $\lambda_m=q_d^{m-1}\zeta_m$ with $\zeta_m$ real and $|\zeta_m-1|=O(\vartheta^m)$.
It is simple, and its amplitude satisfies
\[
\mathbf a_{d,m}=\lim_{z\to1/\lambda_m}(1-\lambda_mz)\mathcal R_d(z)=C_{*,d}\,q_d^{m-1}m^{-\sigma_d}\bigl(1+O(m^{-1/d})\bigr),
\]
with an explicit constant $C_{*,d}\ne0$ such that $C_{*,2}=C_*$.
\item[(R5)] \emph{Poles and zeros between the circles}~\cite[Proposition~12.7]{Resolvent}.
For $d\in J_1$ there is $m_2\ge m_1$ such that for $m\ge m_2$ the following hold, with a constant $B_{*,d}\ne0$ such that $B_{*,2}=B_*$.
On $\Gamma_{d,m}$ the function $\mathcal R_d$ has neither zeros nor poles, $|B_{*,d}|/2\le|z\mathcal R_d(z)|\le|B_{*,d}|+1$, and $|\mathcal C_d(z)|\le(1+|e_d||z|+2|z|/|B_{*,d}|)/|z|^2$.
Also $P_d(m+1)=P_d(m)+1$, and $\mathcal R_d$ has exactly $P_d(m)-1$ zeros inside $\Gamma_{d,m}$, counted with multiplicity.
Between $\Gamma_{d,m+1}$ and $\Gamma_{d,m}$ the only pole of $\mathcal R_d$ is $1/\lambda_m$, with $|\lambda_m|\le1.1a_d^{m-1}$, and its only zero is a simple zero $1/\nu_m$, with $0.9a_d^{m-1}<|\nu_m|<1.1a_d^{m-1}$ and
\[
\nu_m=q_d^{m-1}\Bigl(1+\frac{C_{*,d}}{B_{*,d}}m^{-\sigma_d}\bigl(1+o(1)\bigr)\Bigr).
\]
The poles of $\mathcal C_d$ are the zeros of $\mathcal R_d$, with the same orders, and $\mathcal C_d$ has a simple pole at $1/\nu_m$ with amplitude
\[
\omega_{d,m}=\lim_{z\to1/\nu_m}(1-\nu_mz)\,\mathcal C_d(z)=\frac{C_{*,d}}{B_{*,d}^2}\,q_d^{m-1}m^{-\sigma_d}\bigl(1+o(1)\bigr).
\]
\item[(R6)] \emph{Uniformity}~\cite[Lemma~12.8 and~(12.18), (12.19)]{Resolvent}.
On $J_2$ the numbers $m_1$, $m_2$, $\vartheta$ and all implied constants in~(R4) and~(R5) can be chosen independent of $d$, and $|C_{*,d}|$ and $|B_{*,d}|$ are bounded above and away from zero.
The terms $o(1)$ in~(R5) are then $O(m^{-\eta})$ for every fixed $0<\eta<\inf_{d\in J_2}\min(1/d,\sigma_d-1)$, uniformly in $d$.
\item[(R7)] \emph{The census and the visibility deficit}~\cite[Propositions~12.10, 12.11 and~12.15]{Resolvent}.
There is $m_3$, independent of $d\in J_2$, such that for $m\ge m_3$ the operator $\mathcal T_d$ has exactly $m$ eigenvalues of modulus greater than $\tfrac65a_d^{m-1}$, counted with algebraic multiplicity.
For $d\in J_0$ every nonzero eigenvalue of $\mathcal T_d$ is real, algebraically simple and visible, so $\mathcal R_d$ has only simple poles, at the reciprocals of the nonzero eigenvalues.
There is $m_0\ge\max(m_2,m_3)$, independent of $d\in J_0$, such that $P_d(m)=m$ for $d\in J_0$ and $m\ge m_0$.
For $d\in J_2$ and $m\ge\max(m_2,m_3)$ let $b_\lambda$ be the algebraic multiplicity of an eigenvalue $\lambda$ of modulus greater than $\tfrac65a_d^{m-1}$, and $o_\lambda\le b_\lambda$ the order of the pole of $\mathcal R_d$ at $1/\lambda$, with $o_\lambda=0$ if there is none.
Then the visibility deficit $c_d=\sum_\lambda(b_\lambda-o_\lambda)\ge0$ does not depend on $m$, and $P_d(m)=m-c_d$.
\item[(R8)] \emph{Rational orders}~\cite[Proposition~12.14]{Resolvent}.
Let $d\in J_0$ be rational, $d=A/B$ in lowest terms, and $t=\operatorname{lcm}(2,A)$.
Then $q_d^{tj}$ is an eigenvalue of $\mathcal T_d$ for every $j\ge0$, with an explicit eigenfunction coming from a coordinate change of the fixed point, and $\lambda_{tj+1}=q_d^{tj}$ for all large $j$.
\end{enumerate}
These facts rest on~(R1)--(R3) at $d=2$, on the renormalization fixed points of Gorbovickis and Yampolsky~\cite{GY} and of Epstein~\cite{Epstein}, and on an exterior count of the spectrum by finite sections.
We use no other property of the operator.

\subsection{The moment structure and the determinant law}\label{p:su:dlaw}

The first step places $\mathcal R_d$ and $\mathcal C_d$ in the class~\eqref{eq:moments}.

\begin{proposition}\label{p:pr:dmoments}
Let $d\in J_1$.
The integer $\iota_d=P_d(m)-m+2$ does not depend on $m\ge m_2$, and $\iota_2=2$.
Both $\mathcal R_d$ and $\mathcal C_d$ satisfy the hypotheses of Section~\ref{su:setting} with node ratio $q_d$ and weight ratio $b=q_d$.
The finite head of $\mathcal R_d$ consists of its poles inside $\Gamma_{d,m_2}$, and its tail consists of the nodes $\lambda_m$ with weights $\mathbf a_{d,m}$, $m\ge m_2$, the node $\lambda_m$ occupying the slot $m+\iota_d-1$.
The head of $\mathcal C_d$ consists of the zeros of $\mathcal R_d$ inside $\Gamma_{d,m_2}$, and its tail consists of the nodes $\nu_m$ with weights $\omega_{d,m}$, $m\ge m_2$, the node $\nu_m$ occupying the slot $m+\iota_d-2$.
\end{proposition}

\begin{proof}
By~(R5), $P_d(m+1)=P_d(m)+1$ for $m\ge m_2$, so $\iota_d$ does not depend on $m$.
Apply Lemma~\ref{p:le:residues} with $\varsigma_m=\tfrac56a_d^{1-m}$.
By~(R5), $\varsigma_m\max_{\Gamma_{d,m}}|\mathcal R_d|\le|B_{*,d}|+1$, and $\varsigma_m\max_{\Gamma_{d,m}}|\mathcal C_d|$ is bounded.
The poles of $\mathcal C_d$ are the zeros of $\mathcal R_d$, with the same orders.
By~(R4) and~(R5) the poles of $\mathcal R_d$ inside $\Gamma_{d,m}$ are those inside $\Gamma_{d,m_2}$ together with $1/\lambda_k$ for $m_2\le k<m$, and similarly for the zeros with $1/\nu_k$.
Lemma~\ref{p:le:residues} expresses the coefficients as limits of the corresponding finite sums.
Each head term is $P_\xi(k)\xi^k$ with $P_\xi$ a nonzero polynomial whose degree is the order minus one.
The tail weights $\mathbf a_{d,m}$ and $\omega_{d,m}$ are nonzero by~(R4) and~(R5).
The tail series converge absolutely, since $|\lambda_m|,|\nu_m|\le1.1a_d^{m-1}$ and the weights are bounded.
The head nodes have modulus greater than $\tfrac65a_d^{m_2-1}$, larger than every tail node.
The tail nodes are distinct and nonzero.
By~(R4) and~(R5), the ratios of consecutive tail nodes and of consecutive weights tend to $q_d$.
The head of $\mathcal R_d$ has $P_d(m_2)=m_2+\iota_d-2$ slots and that of $\mathcal C_d$ has $P_d(m_2)-1$, which gives the slots of $\lambda_m$ and $\nu_m$.
At $d=2$, Lemma~\ref{p:le:circle}(c) gives $P_2(m)=m$ for all large $m$, so $\iota_2=2$.
\end{proof}

\begin{theorem}[Nearby critical orders]\label{p:th:orders}
Let $d\in J_1$, let $F$ be $\mathcal R_d$ or $\mathcal C_d$, and let $\Delta_{n,r}$ be the Hankel determinants of its Taylor coefficients.
Put $L_d=\log(1/a_d)$, and let $\iota=\iota_d$ for $\mathcal R_d$ and $\iota=\iota_d-1$ for $\mathcal C_d$.
Then, uniformly over $n\ge0$,
\begin{equation}\label{p:eq:ddet}
-\log|\Delta_{n,r}|=L_d\Bigl[(n+1)\frac{r(r+1-2\iota)}2+\frac{r(r-1)(r+1-3\iota)}3\Bigr]+\Bigl(2-\frac1d\Bigr)r\log r+O(n+r).
\end{equation}
The coefficient $2-1/d$ of $r\log r$ is the unique number $\sigma$ for which~\eqref{h:eq:sigma} holds.
For $d\ne2$ it is not a half-integer, and it determines $d$.
\end{theorem}

\begin{proof}
By Proposition~\ref{p:pr:dmoments} the function $F$ belongs to the class~\eqref{eq:moments} with $q=b=q_d$, so $L_0=L_b=L_d$ and $\beta=1$ in Lemma~\ref{h:th:crit}.
For $\mathcal R_d$ the slot $i=m+\iota_d-1$ carries $\lambda_m$.
By~(R4), $|x_i|=a_d^{i-\iota_d}|\zeta_m|$ with $|\zeta_m|-1=O(\vartheta^i)$, and $|w_i|=|\mathbf a_{d,m}|\asymp a_d^ii^{-\sigma_d}$.
For $\mathcal C_d$ the slot $i=m+\iota_d-2$ carries $\nu_m$.
By~(R5), $|x_i|=a_d^{i-\iota_d+1}(1+\eta_i)$ with $\eta_i=O(i^{-\sigma_d})$, which is summable since $\sigma_d>1$, and $|w_i|\asymp a_d^ii^{-\sigma_d}$.
So Corollary~\ref{h:co:power} applies with $|A|=a_d^{-\iota}$ and $\nu=\sigma_d$.
It gives~\eqref{h:eq:sigma} with $\tau=\iota$ and $\sigma=\sigma_d$.
As in the proof of Theorem~\ref{p:th:det}, $P_\iota(n,r)$ is the bracket in~\eqref{p:eq:ddet} plus $\iota r$, and the last term is absorbed in $O(r)$.
Uniqueness of $\sigma$ is part of Lemma~\ref{h:th:crit}.
For $d>1$ the number $2-1/d$ lies in $(1,2)$ and increases strictly with $d$.
The only half-integer in $(1,2)$ is $3/2$, which is the value at $d=2$.
\end{proof}

At $d=2$, Theorem~\ref{p:th:orders} is the first statement of Theorem~\ref{p:th:det}, since $\iota_2=2$.
The exponent comes from the inverse branch of the fixed point.
At $d=2$ the square root in the inverse coordinate has a branch point at the end of a slit, which produces amplitudes of order $m^{-3/2}$.
At order $d$ the square root becomes a $d$-th root, and the amplitudes become of order $m^{-(2-1/d)}$~\cite[Section~12]{Resolvent}.
The pivots read this exponent off the determinants.

The last statement of the theorem can be made explicit.
The determinants at the single shift $n=0$ recover $d$, without knowing $a_d$ or $\iota_d$ in advance.

\begin{corollary}[The determinants determine the critical order]\label{p:co:dorder}
Let $d\in J_1$, let $F$ be $\mathcal R_d$ or $\mathcal C_d$, and put $\Xi_r=-\log|\Delta_{0,r}|$, where $\Delta_{0,r}$ are the Hankel determinants of the Taylor coefficients of $F$.
Then the limits
\[
L=\lim_{r\to\infty}\frac{3\Xi_r}{r^3},\qquad
\iota=\frac12-\lim_{r\to\infty}\frac{\Xi_r-Lr^3/3}{Lr^2},\qquad
\sigma=\lim_{r\to\infty}\frac{\Xi_r-Lr^3/3-L(1/2-\iota)r^2}{r\log r}
\]
exist, with $L=L_d$, $\iota$ the integer of Theorem~\ref{p:th:orders}, and $\sigma=2-1/d$.
In particular $d=1/(2-\sigma)$ and $a_d=e^{-L}$, so the sequence $(\Delta_{0,r})_{r\ge1}$ of either function determines $d$.
\end{corollary}

\begin{proof}
At $n=0$ the bracket in~\eqref{p:eq:ddet} equals $r^3/3+(1/2-\iota)r^2+c_\iota r$ with $c_\iota=(1-2\iota)/2+(3\iota-1)/3$.
So $\Xi_r=L_dr^3/3+L_d(1/2-\iota)r^2+\sigma_dr\log r+O(r)$ with $\sigma_d=2-1/d$.
Dividing by $r^3$ gives the first limit.
Since $a_d<2/5$ by~(R4), $L_d>0$, and dividing $\Xi_r-L_dr^3/3$ by $L_dr^2$ gives the second.
The third quotient is $\sigma_d+O(1/\log r)$.
Finally $\sigma_d=2-1/d$ gives $d=1/(2-\sigma_d)$.
\end{proof}

Theorem~\ref{p:th:orders} and Corollary~\ref{p:co:dorder} do not use the value of the offset $\iota_d$.
On $J_0$ the census~(R7) fixes it.

\begin{corollary}[The offsets]\label{p:co:offsets}
Let $d\in J_0$.
Then $\iota_d=2$, so in Theorem~\ref{p:th:orders} the offsets are $\iota=2$ for $\mathcal R_d$ and $\iota=1$ for $\mathcal C_d$.
In Corollary~\ref{p:co:dorder} the coefficient of $r^2$ in $\Xi_r$ is $-\tfrac32L_d$ for $\mathcal R_d$ and $-\tfrac12L_d$ for $\mathcal C_d$.
The node $\lambda_m$ occupies the slot $m+1$ of $\mathcal R_d$ and $\nu_m$ the slot $m$ of $\mathcal C_d$, for $m\ge m_2$.
\end{corollary}

\begin{proof}
By~(R7), $P_d(m)=m$ for $m\ge m_0$, so $\iota_d=P_d(m)-m+2=2$ by Proposition~\ref{p:pr:dmoments}.
The rest follows from Theorem~\ref{p:th:orders}, the proof of Corollary~\ref{p:co:dorder} and Proposition~\ref{p:pr:dmoments}.
\end{proof}

\begin{remark}\label{p:re:iota}
Continuity in $d$ of the poles alone would not give the value of the offset.
Locally uniform convergence off a pole allows splitting: for $\epsilon\ne0$ the function $(z-p)/((z-p)^2-\epsilon^2)$ has simple poles at $p\pm\epsilon$ and a simple zero at $p$, and it tends to $1/(z-p)$ locally uniformly on $\C\setminus\{p\}$ as $\epsilon\to0$.
The difference of the numbers of poles and zeros inside a circle is the same for all $\epsilon$, so a count of this difference does not see the extra pole.
For the same reason the winding number of $z\mathcal R_d$, which fixes the slot of $\nu_m$ relative to $\lambda_m$, does not fix $\iota_d$.
The census in~(R7) rests instead on the algebraic multiplicity of the spectrum of $\mathcal T_d$ outside each reciprocal circle~\cite[Proposition~12.10 and Remark~12.12]{Resolvent}.
Proposition~\ref{p:pr:index} below expresses $\iota_d$ through the visibility of this spectrum on $J_2$.
\end{remark}
\subsection{A determinant law uniform in the order}\label{p:su:unifdet}

Theorem~\ref{p:th:orders} gives the determinant law for each fixed $d$, with a remainder whose constant depends on $d$.
We now make the constant independent of $d$ near $2$.
By~(R6), uniformly in $d\in J_2$ and $m\ge m_2$,
\begin{equation}\label{p:eq:unifnodes}
\Bigl|\frac{\lambda_m}{q_d^{m-1}}-1\Bigr|\le C\vartheta^m,\qquad
\frac{\nu_m}{q_d^{m-1}}=1+\frac{C_{*,d}}{B_{*,d}}m^{-\sigma_d}\bigl(1+O(m^{-\eta})\bigr),
\end{equation}
and the amplitudes satisfy
\[
\mathbf a_{d,m}=C_{*,d}q_d^{m-1}m^{-\sigma_d}\bigl(1+O(m^{-\eta})\bigr),\qquad\omega_{d,m}=\frac{C_{*,d}}{B_{*,d}^2}q_d^{m-1}m^{-\sigma_d}\bigl(1+O(m^{-\eta})\bigr).
\]
The tail is therefore uniform.
The head is not.
The constant in Theorem~\ref{h:th:det} depends on the confluent head, and for $\mathcal C_d$ the multiplicities of the head zeros may change with $d$.
We therefore write the head functional as a contour integral, which is insensitive to collisions.

Let $F$ be $\mathcal R_d$ or $\mathcal C_d$ with $d\in J_0$, and fix an integer $m_4\ge m_0$, independent of $d$, to be chosen.
Call the poles of $F$ that lie inside $\Gamma_{d,m_4}$ the head, and let $\kappa$ be their number with order, so $\kappa=m_4$ for $\mathcal R_d$ and $\kappa=m_4-1$ for $\mathcal C_d$ by~(R5), (R7) and Corollary~\ref{p:co:offsets}.
In the variable $X=1/z$ the head nodes are points $\xi$, listed with multiplicity, and the tail consists of the simple nodes $y_j=x_{\kappa+j}$ with weights $v_j=w_{\kappa+j}$, $j\ge1$.
These are $\lambda_m$ and $\mathbf a_{d,m}$, respectively $\nu_m$ and $\omega_{d,m}$, with $m=m_4+j-1$.
Put $G_d(X)=\prod_\xi(X-\xi)$ and $P_d=\prod_\xi\xi$.

\begin{lemma}[The head as a contour integral]\label{p:le:headfun}
After shrinking $J_0$ there are finitely many disjoint closed disks $\Delta_1,\dots,\Delta_\gamma$ in $\C\setminus\{0\}$, independent of $d\in J_0$, with the following properties for every $d\in J_0$.
\begin{enumerate}
\item[(a)] The head nodes lie in the interiors of the disks, the number $k_c$ of them in $\Delta_c$, with multiplicity, does not depend on $d$, and the tail nodes lie outside all disks.
The function $F(1/X)$ is holomorphic on a neighborhood of each boundary $\partial\Delta_c$.
\item[(b)] The functional $A_d(f)=\frac1{2\pi i}\sum_c\oint_{\partial\Delta_c}f(X)F(1/X)\,\frac{dX}X$ on polynomials satisfies $u_k=A_d(X^k)+\sum_{j\ge1}v_jy_j^k$ for $k\ge0$.
\item[(c)] $A_d(fG_d)=0$ for every polynomial $f$, and the bilinear form $(f,g)\mapsto A_d(fg)$ is nondegenerate on $\C[X]/(G_d)$.
The number $D_{A,d}=\det(A_d(X^{i+k}))_{0\le i,k<\kappa}$ satisfies $c\le|D_{A,d}|\le C$.
\item[(d)] The coefficients of $G_d$ are bounded, $|P_d|$ is bounded above and below, and there is $b_*$ with $\sup|y_1|<b_*<\min_\xi|\xi|$ and $|G_d(y)|$ bounded above and below for $|y|\le\sup|y_1|$, all uniformly in $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The disks are those of~\cite[Lemma~12.13]{Resolvent}, applied to $F_d=\mathcal R_d$ for every $d$ or to $F_d=\mathcal C_d$ for every $d$.
That lemma gives, after shrinking $J_0$, disjoint closed disks in $\C\setminus\{0\}$, independent of $d$ and contained in $|X|>\tfrac65a_d^{m_4-1}$, such that the head lies in their interiors with a number $k_c$ of points in $\Delta_c$ that does not depend on $d$.
The other reciprocal poles, which are the tail nodes, have modulus at most $1.1a_d^{m_4-1}$ and lie outside all disks.
It also gives that $F(1/X)$ is holomorphic near each $\partial\Delta_c$ and converges uniformly there to its value at $d=2$ as $d\to2$, and that the head nodes in $\Delta_c$ converge to the center $\xi_c$, a head node of order $k_c$ at $d=2$.

(b) By Lemma~\ref{p:le:residues} and the proof of Proposition~\ref{p:pr:dmoments}, $u_k$ is the sum of the head terms $\sum_\xi P_\xi(k)\xi^k$, over distinct head nodes $\xi$, and the absolutely convergent tail $\sum_jv_jy_j^k$. The head sum over $\Delta_c$ below uses the same convention.
In the proof of Lemma~\ref{p:le:residues} we found $P_\xi(k)\xi^k=-\operatorname{Res}_{z=1/\xi}F(z)z^{-k-1}$.
The map $X\mapsto z=1/X$ takes $\Delta_c$ onto a closed disk not containing $0$ and preserves the orientation of the boundary.
Since $z^{-k-1}dz=-X^{k-1}dX$, the residue theorem gives $\sum_{\xi\in\Delta_c}P_\xi(k)\xi^k=\frac1{2\pi i}\oint_{\partial\Delta_c}X^kF(1/X)\,dX/X$.

(c) Inside $\Delta_c$ the function $F(1/X)/X$ has poles only at the head nodes, of the orders of their multiplicities, because the pole order of $\mathcal C_d$ at $1/\xi$ is the order of the zero of $\mathcal R_d$ by~(R5).
So $fG_dF(1/X)/X$ is holomorphic on each $\Delta_c$ and $A_d(fG_d)=0$.
By the Chinese remainder theorem, $\C[X]/(G_d)$ is the product of the local algebras $\C[X]/((X-\xi)^e)$ over the distinct head nodes $\xi$, with multiplicity $e$.
The value $A_d(fg)$ is the sum of the residues of $fgF(1/X)/X$ at these nodes, and the residue at $\xi$ depends only on $fg$ modulo $(X-\xi)^e$.
So the form is the orthogonal sum of local forms.
At a node of multiplicity $e$ write $F(1/X)/X=\sum_{t=1}^e\beta_t(X-\xi)^{-t}+{}$a holomorphic function, with $\beta_e\ne0$.
In the basis $(X-\xi)^a$, $a<e$, the local form has the entries $\beta_{a+b+1}$ for $a+b<e$ and $0$ otherwise, so its determinant is $\pm\beta_e^e\ne0$.
This proves nondegeneracy, hence $D_{A,d}\ne0$.
The entries $A_d(X^{i+k})$ are integrals over fixed contours of functions converging uniformly as $d\to2$, by~(a), so $D_{A,d}\to D_{A,2}\ne0$, which gives the bounds after shrinking $J_0$.

(d) follows from the convergence of the head nodes to the $\xi_c$ in~(a) and from~\eqref{p:eq:unifnodes}, with $b_*$ between $1.1a^{m_4-1}$ and $1.15a^{m_4-1}$, after shrinking $J_0$.
\end{proof}

For a finite set $S$ of tail indices write
\[
T_S(v)=\prod_{j\in S}v_jy_j^n\prod_{j<k,\ j,k\in S}(y_j-y_k)^2,
\]
and $T_s(v)=T_{\{1,\dots,s\}}(v)$.
By~\eqref{p:eq:unifnodes} and the uniform amplitude laws we may choose $m_4$ so large that, for all $d\in J_0$ and $j\ge1$,
\begin{equation}\label{p:eq:tailratios}
|y_{j+1}/y_j|\le\rho,\qquad|v_{j+1}/v_j|\le\gamma,\qquad|y_{j+1}/y_j-q_d|+|v_{j+1}/v_j-q_d|\le\varepsilon_j,
\end{equation}
with constants $\rho,\gamma<1$ and a sequence $\varepsilon_j\to0$ independent of $d$.
For $u\ge1$, the modified weights $\widehat v_j=v_jG_d(y_j)^2$ satisfy $|\widehat v_{j+u}/\widehat v_j|\le C_w\gamma^u$ by Lemma~\ref{p:le:headfun}(d). Their consecutive ratios still tend uniformly to $q_d$, since $G_d(y)=G_d(0)+O(|y|)$ uniformly for fixed $m_4$, with $|G_d(0)|=|P_d|$ bounded below.

\begin{lemma}[Selection sums]\label{p:le:majorant}
Let $(y_j,v_j)_{j\ge1}$ be nonzero numbers with $|y_{j+1}/y_j|\le\rho$ and $|v_{j+u}/v_j|\le C_w\gamma^u$ for all $j,u\ge1$, where $\rho,\gamma<1$ and $C_w\ge1$.
Then there is $C_1$, depending only on $\rho,\gamma,C_w$, such that for all $s\ge1$ and $n\ge0$
\[
\sum_{|S|=s}|T_S(v)|\le C_1|T_s(v)|,\qquad\sum_{|S|=s,\ S\ne\{1,\dots,s\}}|T_S(v)|\le C_1\rho^n|T_s(v)| .
\]
If moreover the ratios converge to $q,b$ with a common rate as in~\eqref{p:eq:tailratios}, and the limits lie in a fixed compact subset of $\{z:0<|z|<1\}$, then $\sum_{|S|=s}T_S(v)/T_s(v)=\Phi(bq^n)+o(1)$ as $s\to\infty$, uniformly in $n$ and the data, where $\Phi$ is the function of Lemma~\ref{c:le:base}.
\end{lemma}

\begin{proof}
Write $S=\{i_1<\dots<i_s\}$ with $i_t=t+e_t$ and $0\le e_1\le\dots\le e_s$.
The positions with $e_t>0$ form a final segment $s-u<t\le s$.
For $t<t'$ write $y_{i_t}-y_{i_{t'}}=y_{i_t}(1-y_{i_{t'}}/y_{i_t})$ and similarly for the first selection.
Factors $1-y_{i_{t'}}/y_{i_t}$ have modulus in $[1-\rho^{h},1+\rho^h]$ with $h\ge t'-t$.
Pairs of unmoved positions give identical factors in $T_S$ and $T_s$.
Every pair involving a moved position $t$ has its other position at a distance $h\ge1$, and each distance occurs at most twice for a given $t$.
So these factors contribute at most $B^{2u}$ to $|T_S/T_s|$, with $B=\prod_{h\ge1}(1+\rho^h)^2/(1-\rho^h)^2$.
The remaining factors are $\prod_t|v_{i_t}/v_t|\,|y_{i_t}/y_t|^{n+2(s-t)}$, and only moved positions contribute, each at most $C_w(\gamma\rho^{n+2(s-t)})^{e_t}$.
Dropping the monotonicity of the $e_t$ and summing each over $e_t\ge1$,
\[
\sum_S\Bigl|\frac{T_S}{T_s}\Bigr|\le\sum_{u\ge0}(B^2C_w)^u\prod_{t=s-u+1}^s\frac{\gamma\rho^{n+2(s-t)}}{1-\gamma}\le\sum_{u\ge0}\Bigl(\frac{B^2C_w\gamma}{1-\gamma}\Bigr)^u\rho^{nu+u(u-1)} .
\]
The series converges, and its terms with $u\ge1$ are $O(\rho^n)$.

For the limit, suppose the claim fails along a sequence of data, orders $s\to\infty$ and shifts $n$.
Pass to a subsequence along which $q\to q_\infty$, $b\to b_\infty$, and $n$ is constant or tends to infinity.
If $n\to\infty$, the first part gives the ratio $1+O(\rho^n)\to1$, while $\Phi(bq^n)\to1$.
Let $n$ be fixed.
Encode $S$ by $u$ and the displacements $(e_{s-u+1},\dots,e_s)$, read from the end.
For a fixed code the ratio $T_S/T_s$ is a finite product of ratios of nodes and weights with indices within a bounded distance of $s$, times the factors $(1-y_{i_{t'}}/y_{i_t})/(1-y_{t'}/y_t)$ with an unmoved partner.
Those with a partner at distance greater than $H$ differ from one by at most $C\rho^H$ in total, uniformly, and the others converge, since all ratios of consecutive nodes and weights near the end converge to $q_\infty$ and $b_\infty$.
So each coded term converges to its value for the grid $y_j=q_\infty^j$, $v_j=b_\infty^j$ in the limit $s\to\infty$.
The majorant above is summable over codes, so dominated convergence reduces the claim to that grid.
There the Hankel entries are $b_\infty q_\infty^{n+i+k}/(1-b_\infty q_\infty^{n+i+k})$, and by~\eqref{eq:cauchy} the full sum over $S$ divided by $T_s$ is $\prod_{i,k<s}(1-b_\infty q_\infty^{n+i+k})^{-1}$, which tends to $\Phi(b_\infty q_\infty^n)$.
The same dominated convergence on the grid identifies this limit with the sum of the limiting coded terms.
Finally $\Phi$ is continuous and nonzero on the compact set of parameters, by the bounds in Lemma~\ref{c:le:base}.
\end{proof}

\begin{theorem}[Uniform determinant law]\label{p:th:unifdet}
Let $F$ be $\mathcal R_d$ or $\mathcal C_d$.
Then, uniformly over $d\in J_0$ and $n\ge0$ as $r\to\infty$,
\begin{equation}\label{p:eq:unifdet}
-\log|\Delta_{n,r}|=\sum_{i=1}^r\bigl[(n+2(r-i))\ell_i+\varpi_i\bigr]+O(r),
\end{equation}
with $\varpi_i=0$ on the head.
Consequently~\eqref{p:eq:ddet} holds with $\iota=2$ for $\mathcal R_d$ and $\iota=1$ for $\mathcal C_d$, with a remainder $O(n+r)$ whose constant does not depend on $d\in J_0$.
At $n=0$ the coefficients of $r^3$, $r^2$ and $r\log r$ are $L_d/3$, $L_d(1/2-\iota)$ and $\sigma_d$.
\end{theorem}

\begin{proof}
By Lemma~\ref{p:le:headfun}(b) the functional $L(f)=A_d(f)+\sum_jv_jf(y_j)$ has $L(X^k)=u_k$.
It is integration against the complex measure $\mu$ formed by the densities $F(1/X)/(2\pi iX)\,dX$ on the circles $\partial\Delta_c$ and the point masses $v_j$ at $y_j$.
This measure has finite total variation and bounded support.
Andr\'eief's identity~\cite{Forrester} gives
\[
\Delta_{n,r}=\frac1{r!}\int\prod_{t=1}^rX_t^n\,\mathcal V(X_1,\dots,X_r)^2\,d\mu(X_1)\cdots d\mu(X_r),
\]
where $\mathcal V$ is the Vandermonde product, with absolute convergence.
Split each variable into its circle and point parts.
By symmetry, the terms with $l$ variables on the circles contribute $\binom rl$ equal integrals.
In the point variables, tuples with a repeated index vanish, and the others give $(r-l)!$ times a sum over sets $S$ of $r-l$ tail indices.
So
\[
\Delta_{n,r}=\sum_{l=0}^r\frac1{l!}\sum_{|S|=r-l}\int\prod_{t\le l}X_t^n\,\mathcal V(X)^2\prod_{t\le l,\ j\in S}(X_t-y_j)^2\,T_S(v)\,dA^{\otimes l}(X),
\]
where $A$ is the circle part of $\mu$.

\emph{Overfilled circles vanish.}
Suppose more than $k_c$ variables, say $X_1,\dots,X_p$, lie on $\partial\Delta_c$, and freeze the others.
The integrand is $\prod_{t\le p}\phi(X_t)\cdot\mathcal V(X_1,\dots,X_p)^2$ times factors free of $X_1,\dots,X_p$, with a polynomial $\phi$.
By Andr\'eief's identity again, the integral over these variables is $p!$ times the Hankel determinant of size $p$ of the functional $f\mapsto\frac1{2\pi i}\oint_{\partial\Delta_c}f\phi F(1/X)\,dX/X$.
This functional vanishes on multiples of $\prod_{\xi\in\Delta_c}(X-\xi)$, as in Lemma~\ref{p:le:headfun}(c), so the Hankel matrix has rank at most $k_c<p$ and its determinant is zero.
So only $l\le\kappa$ contributes, with at most $k_c$ variables on each circle.

\emph{The saturated term.}
For $l=\kappa$ and fixed $S$, Andr\'eief's identity turns the circle integral divided by $\kappa!$ into $\det\bigl(A_d(X^{i+k}\psi)\bigr)_{i,k<\kappa}$ with $\psi(X)=X^n\prod_{j\in S}(X-y_j)^2$.
The form $(f,g)\mapsto A_d(fg\psi)$ on $\C[X]/(G_d)$ is the form of Lemma~\ref{p:le:headfun}(c) composed with multiplication by $\psi$, whose determinant on this algebra is $\prod_\xi\psi(\xi)$, by triangularity in a local basis.
Since $\prod_\xi\psi(\xi)=P_d^n\prod_{j\in S}G_d(y_j)^2$, the saturated term is $D_{A,d}P_d^n\sum_{|S|=r-\kappa}T_S(\widehat v)$.
With $s=r-\kappa$, Lemma~\ref{p:le:majorant} for the weights $\widehat v$ gives $c\le|\sum_ST_S(\widehat v)/T_s(\widehat v)|\le C$ for large $s$, uniformly in $d$ and $n$.

\emph{Deficient terms.}
Let $l=\kappa-p$ with $p\ge1$, and let $l_c\le k_c$ variables lie on $\partial\Delta_c$, so $|S|=s+p$.
Let $\mu_c=\max_{\partial\Delta_c}|X|$.
The circle Vandermonde, the total variation of $A$ and the at most $\kappa r$ cross factors are bounded by $C^r$.
So the term is at most $C^r\prod_c\mu_c^{nl_c}\sum_{|S|=s+p}|T_S(v)|$.
At $d=2$ the limiting value of $\prod_c|\xi_c|^{l_c}/|P_2|$ is $\prod_c|\xi_c|^{l_c-k_c}<b_*^{-p}$.
After shrinking the disks and $J_0$, $\prod_c\mu_c^{l_c}\le|P_d|b_*^{-p}$ for each of the finitely many choices of the $l_c$.
By Lemma~\ref{p:le:majorant}, $\sum_{|S|=s+p}|T_S(v)|\le C_1|T_{s+p}(v)|$.
In $T_{s+p}(v)/T_s(\widehat v)$, removing the factors $G_d(y_j)^2$ costs $C^s$, the $p$ extra weights are bounded and their powers are at most $(\sup|y_1|)^{np}$.
The extra squared differences of the first extra node with the first $s$ nodes are at most $\prod_{j\le s}(2|y_j|)^2\le4^s|y_1|^{2s}\rho^{s(s-1)}$, and the other extra differences cost at most $C^{\kappa r}$.
Hence for each fixed deficient allocation the contribution is at most
\[
C^r\Bigl(\frac{\sup|y_1|}{b_*}\Bigr)^{np}\rho^{s(s-1)}\,|P_d|^n|T_s(\widehat v)|
\le C^r\rho^{s(s-1)}\,|P_d|^n|T_s(\widehat v)|.
\]
Summing the finitely many allocations gives $o(1)$ relative to the saturated term by~\eqref{p:eq:tailratios} and the bounds for $D_{A,d}$ and the normalized saturated sum, uniformly in $d$ and $n$.

\emph{Summation.}
So $|\Delta_{n,r}|\asymp|P_d|^n|T_s(\widehat v)|$ uniformly.
By~\eqref{h:eq:pairs} for the tail and Lemma~\ref{p:le:headfun}(d), $-\log|T_s(\widehat v)|=\sum_{j\le s}[\varpi_{\kappa+j}+(n+2(s-j))\ell_{\kappa+j}]+O(s)$, with a constant independent of $d$.
Also $-\log|P_d|^n=n\sum_{i\le\kappa}\ell_i$.
The difference between this total and the right side of~\eqref{p:eq:unifdet} is $2\sum_{i\le\kappa}(r-i)\ell_i=O(r)$, since the head moduli are bounded above and below.
This proves~\eqref{p:eq:unifdet}.

For the law~\eqref{p:eq:ddet}, Corollary~\ref{p:co:offsets} places $\lambda_m$ at the slot $m+1$ of $\mathcal R_d$ and $\nu_m$ at the slot $m$ of $\mathcal C_d$.
By~\eqref{p:eq:unifnodes}, $\sum_i|\ell_i-L_d(i-\iota)|\le C$ uniformly, since $\sum_mm^{-\inf\sigma_d}<\infty$ and the head contributes a bounded amount.
By the amplitude laws, $\varpi_i=L_d(i-\iota)+\sigma_d\log i+O(1)$ uniformly.
Lemma~\ref{h:th:crit} then gives~\eqref{p:eq:ddet} with a common constant, and the coefficients at $n=0$ follow as in the proof of Corollary~\ref{p:co:dorder}.
\end{proof}

So the uniform remainder is in fact $O(r)$ before the node errors are inserted, and the term $O(n)$ in~\eqref{p:eq:ddet} comes only from $nE_r$ in Lemma~\ref{h:th:crit}.
The sharper fixed-$d$ estimates of Theorem~\ref{p:th:det} at $d=2$ are not replaced by this uniform statement.

\subsection{Exact relations at rational orders}\label{p:su:rational}

At a rational critical order some eigenvalues of $\mathcal T_d$ are exact powers of $q_d$, by~(R8).
They come from coordinate changes of the fixed point, as at the quadratic order, where the even slots of $\mathcal R$ carry the nodes $q^{2l}$.
By the census each such eigenvalue is a node of $\mathcal R_d$, at a slot identified below for all large $j$.
This turns spectral information into exact multiplicative relations, which is what Theorem~\ref{h:th:height} needs.

\begin{theorem}[Rational orders]\label{p:th:rational}
Let $d\in J_0$ be rational, write $d=A/B$ in lowest terms, and put $t=\operatorname{lcm}(2,A)$, the least even multiple of $A$.
\begin{enumerate}
\item[(a)] For all large $j$ the resolvent $\mathcal R_d$ has the node $x_{tj+2}=q_d^{tj}$.
In particular $x_i^2=x_{2i-2}$ for all large $i\equiv2\pmod t$, and the nodes of $\mathcal R_d$ are structured on every bulk interval, so Theorem~\ref{h:th:height} applies to $\mathcal R_d$.
\item[(b)] Let $r\to\infty$ and $n/r\to\infty$ and let $V$ be monic of degree $r$ with algebraic coefficients and $-\log\|V-p_{n,r}\|_1\ge(L_d-o(1))nr$.
Then
\[
D\bigl(h(V)+\log(r+1)\bigr)\ge\Bigl(\frac{L_d}{12t}-o(1)\Bigr)nr .
\]
\end{enumerate}
\end{theorem}

At $d=2$, $t=2$, and~(b) is Theorem~\ref{p:th:heights}(e).
For $d=(2B+1)/B$ with $B$ large, which lies in $J_0$, the numerator is odd and $t=4B+2$.
The constant depends on the fixed rational order through $t$. The exact relations and the height bound just proved apply to $\mathcal R_d$ at those rational orders.

\begin{proof}
(a) By~(R8), $\lambda_{tj+1}=q_d^{tj}$ for all large $j$.
By Corollary~\ref{p:co:offsets} the node $\lambda_m$ occupies the slot $m+1$, so $x_{tj+2}=q_d^{tj}$.
For $i=tj+2$ we get $x_i^2=q_d^{2tj}=x_{2tj+2}=x_{2i-2}$.
Members of the class $i\equiv2\pmod t$ in arithmetic progression satisfy $x_ix_k=x_j^2$.
A bulk interval $[\alpha r,\gamma'r]$ contains $s=(\gamma'-\alpha)r/t+O(1)$ consecutive members of the class, and each step $1\le v\le s/4$ in the class numbering gives at least $s/2$ such triples, so~(S1) holds.

(b) Fix $0<\epsilon<1/8$.
Since $n/r\to\infty$, Lemma~\ref{h:le:eval}(a),(b) give $-\log|p(x_i)|=L_dn(r-i)+o(nr)$ for $\epsilon r\le i\le(1-\epsilon)r$, so the hypothesis gives $\|V-p\|_1\le\frac12|p(x_i)|$ there for large $r$.
By Lemma~\ref{h:le:eval}(c), $V$ has one zero $\rho_i=x_i(1+u_i)$ in $B_i$ for each such $i$, with $-\log|u_i|=\Theta_i(n,r)+O(1)=L_dn(r-i)+o(nr)$.
Take $i=tj+2\ge\epsilon r$ with $k=2i-2\le(1-\epsilon)r$.
Then $x_i^2=x_k$, and
\[
\rho_i^2-\rho_k=x_k(2u_i+u_i^2-u_k)=-x_ku_k(1+o(1)),
\]
since $\Theta_i-\Theta_k\ge L_dn(k-i)-o(nr)\ge cnr$.
So $\rho_i^2$ lies in $B_k$ and differs from $\rho_k$, the only zero of $V$ there, and $V(\rho_i^2)\ne0$.
The other roots $\rho$ of $V$ lie outside $B_k$, at distance at least $\eta|x_k|/2$ from $\rho_i^2$ and at most a fixed constant, so $-\log|V(\rho_i^2)|=-\log|\rho_i^2-\rho_k|+O(r^2)=L_dn(r-k)+o(nr)$.
Apply Lemma~\ref{h:le:grouped} with $A=U=V$, $e=2$ and these labels.
Its last two terms are $O(r)$, since $\|V\|_1=O(1)$.
The selected $k=2tj+2$ run over $\epsilon r\le(k+2)/2$ and $k\le(1-\epsilon)r$, and $\sum(r-k)=r^2/(4t)+O_t(\epsilon r^2+r)$.
Hence $3rD(h(V)+\log(r+1))\ge L_dnr^2/(4t)(1-O_t(\epsilon))-o(nr^2)$.
Divide by $3r$ and let $\epsilon\to0$ after $r\to\infty$.
\end{proof}

\subsection{The offset and the visibility of the spectrum}\label{p:su:index}

Corollary~\ref{p:co:offsets} fixes the offset on $J_0$.
On the larger interval $J_2$ the visibility deficit of~(R7) identifies the offset of the determinant law with the visibility of the spectrum.

\begin{proposition}[Offset and visibility]\label{p:pr:index}
Let $d\in J_2$, and let $c_d\ge0$ be the visibility deficit of~(R7).
Then $\iota_d=2-c_d$.
So in Theorem~\ref{p:th:orders} the offset is $2-c_d$ for $\mathcal R_d$ and $1-c_d$ for $\mathcal C_d$, and in Corollary~\ref{p:co:dorder} the coefficient of $r^2$ in $\Xi_r$ is $L_d(c_d-\tfrac32)$ for $\mathcal R_d$ and $L_d(c_d-\tfrac12)$ for $\mathcal C_d$.
\end{proposition}

\begin{proof}
By Proposition~\ref{p:pr:dmoments}, $\iota_d=P_d(m)-m+2$ for $m\ge m_2$, and by~(R7), $P_d(m)=m-c_d$ for $m\ge\max(m_2,m_3)$.
Hence $\iota_d=2-c_d$.
The offset of $\mathcal C_d$ is $\iota_d-1$ by Theorem~\ref{p:th:orders}, and the coefficients of $r^2$ follow from the proof of Corollary~\ref{p:co:dorder}.
\end{proof}

So $\iota_d\le2$ on $J_2$, with equality exactly when every eigenvalue of $\mathcal T_d$ outside one reciprocal circle is visible with full order.
The determinants therefore detect a failure of visibility through the coefficient of $r^2$.
The exterior rank alone does not decide visibility, nor does it combined with the winding number of $z\mathcal R_d$: a two-mode example in~\cite[Remark~12.16]{Resolvent} has fixed rank and winding while the deficit jumps from $0$ to $1$.
\subsection{The unit node}\label{p:su:irrational}

The positive-exponent construction behind~(R8) uses an even integer $l>0$ with $l/d\in\mathbb N$, which requires a rational order.
The exponent-zero construction gives the eigenvalue $1$ for every $d\in J_0$, the rescaling eigenvalue of~\cite[Subsection~2.2]{Resolvent}, where it is a simple node of $\mathcal R_d$.

We use the inverse coordinate of~\cite[Section~12.2]{Resolvent}.
For $d\in J_1$ the inverse $h_d$ of $f_d$ is holomorphic on a neighborhood of $|y|\le19/10$, with $h_d'\ne0$ there, $h_d(1)=0$ and $h_d(q_d)=1$.
Put $\varrho_d=1/h_d'$ and $u_d=h_d^{1/d}$ with the principal root on the disk $|y|<19/10$ slit along $[1,19/10)$.
The operator of~(R7) acts on the disk algebra $X_1$ of radius $M=1.77$ by
\[
\mathcal T_dY(y)=\frac{\bigl((I+\mathcal K_d)Y\bigr)(q_dy)}{q_d},\qquad\mathcal K_dY(y)=d\,u_d(y)^{d-1}\varrho_d(y)\,Y(u_d(y)),\qquad\mathcal E_dY=\frac{Y(q_d)}{\varrho_d(q_d)} .
\]
By~\cite[Lemma~12.2]{Resolvent} the Taylor coefficients of $\mathcal R_d$ are $\mathcal E_d\mathcal T_d^k\varrho_d$.

\begin{proposition}[The unit node]\label{p:pr:unit}
Let $d\in J_0$.
Then $1$ is an eigenvalue of $\mathcal T_d$, with eigenfunction $Y(y)=y-d\varrho_d(y)h_d(y)$, and $1$ is a fixed simple node of $\mathcal R_d$.
Let $r\to\infty$ and $n/r\to\infty$, and let $V$ be monic of degree $r$ with algebraic coefficients and $-\log\|V-p_{n,r}\|_1\ge(c-o(1))nr$ for a constant $c>0$.
Then, along the indices with $V(1)\ne0$,
\begin{equation}\label{p:eq:unit}
D\,H_r(V)\ge\bigl(\min(c,L_d)-o(1)\bigr)nr .
\end{equation}
If $V$ satisfies~(T3) at the node $1$, or at a fixed simple slot whose node $x$ has $|x|>1$, then $V(1)\ne0$ and $DH_r(V)\ge(L_d-o(1))r(n+r)$, for every $n\ge0$ as $r\to\infty$.
\end{proposition}

\begin{proof}
We drop the index $d$ in $h_d,\varrho_d,u_d,q_d,Q_d$.
The function $Y$ lies in $X_1$, since $h$ and $\varrho$ are holomorphic on a neighborhood of $|y|\le19/10$.
It is not zero, since $Y(0)=-dh(0)/h'(0)$ and $h(0)$ is the zero of $f_d$, which is positive.
First, $\mathcal K(y)(w)=du(w)^{d-1}\varrho(w)u(w)=d\varrho(w)h(w)$, since the principal powers satisfy $u^{d-1}u=h$ off the slit.
Second, the functional equation~\cite[(12.3)]{Resolvent} at $y=w/q$ reads $h(u(w))=Qh(w/q)$.
On $|w|<\min(1,\tfrac{19}{10}a_d)$ the slit is avoided, $|w/q|<19/10$, and $|u(w)|<M$ by~\cite[Lemma~12.3(a)]{Resolvent}. So both sides are holomorphic there, and the identity theorem extends the real identity to this disk.
By~\cite[(12.10)]{Resolvent}, $du(w)^{d-1}\varrho(w)Q\varrho(u(w))=q\varrho(w/q)$ on the same disk.
Multiplying the two identities gives
\[
\mathcal K(\varrho h)(w)=du(w)^{d-1}\varrho(w)\varrho(u(w))h(u(w))=q\varrho(w/q)h(w/q).
\]
Let $|y|\le M$ and $w=qy$.
By~(R4), $|q|<2/5$ and $a_d>(5/8)^2$, so $|w|<0.71<\min(1,\tfrac{19}{10}a_d)$.
Hence
\[
\mathcal T_dY(y)=\frac1q\bigl(qy-d\varrho(qy)h(qy)+d\varrho(qy)h(qy)-dq\varrho(y)h(y)\bigr)=Y(y).
\]
By~(R7), for $d\in J_0$ every nonzero eigenvalue of $\mathcal T_d$ is real, simple and visible.
So $\mathcal R_d$ has a simple pole at $z=1$.
Its node $1$ has modulus larger than every tail node, so it occupies a fixed head slot, and it is a fixed simple slot in the sense of Proposition~\ref{h:pr:fixed}, by Proposition~\ref{p:pr:dmoments}.

By Proposition~\ref{h:pr:fixed}(a) with $x=1$, $|p_{n,r}(1)|=e^{-(L_d+o(1))r(n+r)}$ uniformly in $n$.
Since $|V(1)-p(1)|\le\|V-p\|_1$, we get $|V(1)|\le e^{-(\min(c,L_d)-o(1))nr}$, because $r(n+r)=(1+o(1))nr$.
When $V(1)\ne0$, Proposition~\ref{h:pr:algnode} at the rational node $1$, with $h(1)=0$, gives $Dh(V)\ge-\log|V(1)|-D\log(r+1)$, which is~\eqref{p:eq:unit}.

Under~(T3) at $1$ we have $|V(1)-p(1)|\le\vartheta_0|p(1)|$, so $V(1)\ne0$ and $|V(1)|\le2|p(1)|$.
Under~(T3) at $x$ with $|x|>1$, Proposition~\ref{h:pr:fixed}(a) at $x$ and at $1$ gives $\vartheta_0|p(x)|/(|x|^r|p(1)|)\asymp_xe^{\Psi_r(1)-\Psi_r(x)}=|x|^{-(n+2r)}\to0$, so again $|V(1)-p(1)|\le\tfrac12|p(1)|$ for large $r$.
In both cases Proposition~\ref{h:pr:algnode} at the node $1$ gives $D H_r(V)\ge-\log|p(1)|-\log2=(L_d-o(1))r(n+r)$.
\end{proof}

The tests of Subsection~\ref{h:su:height} supply the constant $c$ in~\eqref{p:eq:unit} as $r,n/r\to\infty$.
By Lemma~\ref{h:le:eval}(b), (T1) on $J=[\alpha r,\gamma'r]$ gives $c=L_d(1-\alpha)$ and (T2) gives $c=L_d(1-\alpha+\epsilon)$, while~(T3) and large-shift accuracy give $c=L_d$.
So every sequence of detecting polynomials with $DH_r(V)=o(nr)$ has $V(1)=0$ eventually, that is, $X-1$ divides $V$.
At a fixed smaller node $0<|x|<1$ it gives nothing, since $|p(1)|/|p(x)|=O_x(|x|^{n+r})$ and the polynomial $p-p(1)$ already lies in the ball of~(T3) at $x$ with the value zero at $1$.
\section{Open problems}\label{se:open}

We list the questions that the results above leave open.

\begin{enumerate}
\item\label{op:feig} \emph{Exceptional pairs for the Feigenbaum companion.}
In a fixed embedded number field, Theorem~\ref{p:th:C}(c) allows at most one exceptional pair in each doubling range with large shifts, for every fixed $0<c_0<L_0/12$, where $L_0=\log(1/a)$ and $a=|q|$ is the Feigenbaum constant of Section~\ref{se:application}, provided the prescribed radii satisfy $-\log e_{n,r}\ge(L_0-o(1))nr$ uniformly.
Does the companion $\mathcal C$ have exceptional pairs along a sequence with $r\to\infty$ and $n/r\to\infty$ for some fixed $c_0>0$?
Is $D(h(V)+\log(r+1))\gg nr$ for every polynomial that detects a fixed simple pole of $\mathcal C$, uniformly at large shifts?
Remark~\ref{p:re:test} explains how such a pair is located from the nodes, and Theorem~37 of the original combined Pad\'e paper~\cite{LitseyCombined2612} reduces each range of orders and shifts to an exact test. Proposition~\ref{p:pr:modified} shows that the poles of $\mathcal R$, the leading laws and the drift of the companion nodes do not decide the question.
\item\label{op:iota} \emph{The offset away from the quadratic order.}
Is $\iota_d=2$ for every $d$ in $J_1$, or for every real $d>1$ at which the fixed point exists?
By Proposition~\ref{p:pr:index}, on $J_2$ this is equivalent to the visibility, with full order, of every eigenvalue of $\mathcal T_d$ outside one reciprocal circle.
Corollary~\ref{p:co:offsets}, through the census of~\cite[Proposition~12.11]{Resolvent}, proves it on a neighborhood $J_0$ of $2$ without explicit endpoints, and~\cite[Remark~12.16]{Resolvent} shows that the exterior rank and the winding number do not suffice.
An extension needs the operator spaces, slit margins, inner inverse and forcing along the branch of fixed points, and a direct control of the visibility of the finite head.
\item\label{op:irrational} \emph{Unrestricted pointwise heights at irrational orders.}
Fix an irrational $d\in J_0$ and one of the tests~(T1)--(T3) of Section~\ref{se:heightsthm}, with its bulk parameters or fixed slot and its tolerance fixed.
Is there $c>0$, depending on the order and the test, and thresholds $r_0,M_0$ such that every pair with $r\ge r_0$ and $n\ge M_0r$ and every monic algebraic detector $V$ satisfies
\[
[\mathbb Q(\text{coefficients of }V):\mathbb Q]\,\bigl(h(V)+\log(r+1)\bigr)\ge c\,nr\,?
\]
The exact unit node forces $X-1\mid V$ eventually in every sequence with charge $o(nr)$, by Proposition~\ref{p:pr:unit}.
The unrestricted pointwise bound at a specified irrational order remains open.
\item \emph{Optimal constants.}
The constants $L_d/(12t)$ of Theorem~\ref{p:th:rational}, $L_0/24$ of Theorem~\ref{p:th:heights}(e) and $L_0/12$ of Corollary~\ref{h:co:isolation} come from the counting in the proofs.
Their optimal values are not known, and neither is the optimal constant at a fixed algebraic node on a given grid with a prescribed coefficient field (Example~\ref{h:ex:algnode}(iii)).
\item\label{op:qzeta} \emph{Reduced denominators for the squared-moment table.}
Fix an integer base $a\ge2$ and $m_j=a^j/(a^j-1)^2$, $j\ge1$.
Form the series $\sum_{j\ge1}m_jz^{j-1}$.
For $1\le r\le N$ let $u_{N,r}/v_{N,r}$ be the ordinary $[N-1/r]$ value at $1$, in lowest terms with positive denominator.
By Theorem~\ref{q:th:qcount}, for every fixed $\epsilon>0$ at most $O_{a,\epsilon}(\log(2X))$ rows $1\le r\le N\le X$ satisfy $\log_av_{N,r}\le(1-\epsilon)(N+1)(r+1)$, and Corollary~\ref{q:co:qregular} excludes regular-scale exponential linear-form arguments from these rows.
Determine the pointwise size of $v_{N,r}$ beyond the small-order range of Theorem~\ref{q:th:qsize}.
Is it true that for every real $M$ there is $N_0(a,M)$ such that for all $N\ge N_0(a,M)$ and $1\le r\le N$
\[
\log_av_{N,r}>(N+1)(r+1)-\log_a(r+1)+M\,?
\]
Equivalently, is there no sequence of rows with $N\to\infty$ and bounded positive primitive error $v_{N,r}\zeta_q(2)-u_{N,r}$, with $q=1/a$?
This is the uniform divergence of the minimum of $\log_av_{N,r}-(N+1)(r+1)+\log_a(r+1)$, and Theorem~\ref{q:th:qzeta}(c) gives the equivalence.
The count tests a fixed fractional saving below $(N+1)(r+1)$, whereas bounded primitive error only requires $\log_av_{N,r}\le (N+1)(r+1)-\log_a(r+1)+O(1)$ along the sequence.
The count allows isolated rows with bounded primitive error on arbitrarily large scales.
By Theorem~\ref{q:th:qsize} a counterexample sequence may be taken with $\liminf r/\sqrt N\ge\sqrt6/\pi$.
The remaining arithmetic input is the scalar gcd of the integer pair of Theorem~\ref{q:th:qzeta}(d).
\end{enumerate}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}